\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\makeatletter\g@addto@macro\UrlBreaks{\do\_}\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{result}[theorem]{Result}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Chat}{\widehat{\mathbb{C}}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Om}{\Omega}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cN}{\mathcal{N}}

\newcommand{\cE}{\mathcal{E}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\conj}[1]{\overline{#1}}
\newcommand{\Dbar}{\overline{D}}
\newcommand{\dbar}{\bar\partial}
\newcommand{\bom}{\boldsymbol{\omega}}

\newcommand{\EE}{\mathbb{E}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\vt}{\vartheta}
\newcommand{\eps}{\varepsilon}
\providecommand{\LL}{\mathbb{L}}
\providecommand{\cD}{\mathcal{D}}
\providecommand{\cI}{\mathcal{I}}
\providecommand{\wt}{\operatorname{wt}}
\providecommand{\bet}{\boldsymbol{\eta}}
\providecommand{\Dl}{\Delta_\lambda}
\providecommand{\detf}{\mathfrak{t}}
\providecommand{\dethat}{\widehat{\mathfrak{t}}}
\providecommand{\uu}{\mathfrak{u}}

\begin{document}

\title{Elementary proofs of the subadditivity of analytic capacity}

\author{Amar Deep Sarkar}
\address{ADS: School of Basic Sciences, Indian Institute of Technology Bhubaneswar, Argul, Khordha 752050, Odisha, India}
\email{amar@iitbbs.ac.in}


\begin{abstract}
In this article, we give proofs of the strong subadditivity of analytic capacity, i.e., of the inequality $\gamma(E\cup F)+\gamma(E\cap F)\le\gamma(E)+\gamma(F)$ for all compact sets $E,F\subset\C$, that do not use compact Riemann surfaces or Fay's identities for theta functions. We first prove this inequality directly, by establishing a monotonicity theorem for a function attached to a bounded density with compact support. For domains bounded by finitely many circles, we then give three further proofs of the theorem that the rate at which $\gamma$ increases when a small disk is added does not increase with the radii: through a pointwise upper bound for the density of the derivative of this rate, through the formula for the rate as a quotient of lattice sums, and through a formula expressing a quotient of two Fredholm determinants by lattice sums.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $E\subset\C$ be a compact set. The \emph{analytic capacity} of $E$ is the number
\[
\gamma(E):=\sup|f'(\infty)|,\qquad f'(\infty):=\lim_{z\to\infty}zf(z),
\]
where the supremum is taken over all functions $f$ that are holomorphic on $\Chat\setminus E$ and satisfy $|f|\le1$ and $f(\infty)=0$. In this article we are concerned with the inequality
\begin{equation}\label{eq:subadd}
\gamma(E\cup F)\le\gamma(E)+\gamma(F)\qquad\text{for all compact sets }E,F\subset\C
\end{equation}
and with its strong form, in which $\gamma(E\cap F)$ is added to the left side. Both inequalities were proved in \cite[Theorems~1.4 and~1.6]{Sar26}. The proof given there passes from compact sets to circle domains and from a circle domain to its Schottky double, and it uses Fay's determinant formula for the theta function of the double. The purpose of this article is to give proofs that use no compact Riemann surfaces and no identities of Fay. The lattice sums that occur in two of these proofs are, up to constant factors, values of the theta function of the double (see Remark~\ref{IV:rem:detB}), but they are used here only as explicit series. This is what the word ``elementary'' in the title means.

We give four proofs, and they do not all have the same scope. The first one, in Sections~\ref{sec:soft}--\ref{sec:ginibre}, is a proof of the strong form of \eqref{eq:subadd} for all compact sets. Apart from a few standard facts it is complete in itself, and it does not depend on \cite{Sar26}. The other three, in Sections~\ref{sec:circle}--\ref{sec:identity}, are proofs of a monotonicity theorem for circle domains, \cite[Theorem~1.9]{Sar26}, from which the two inequalities are deduced in \cite{Sar26}. They replace Sections~4 and~5 of \cite{Sar26}, but they rest on the rest of that paper: on its Sections~2 and~3 for the definitions and the basic properties of the kernel functions and for the variation formula \eqref{eq:dPsi} below, and on its Section~6 for the deduction of the theorems on compact sets.

\subsection{The subadditivity problem}\label{ssec:problem}

Ahlfors~\cite{Ahl47} introduced $\gamma$ in his work on Painlev\'e's problem and showed that the removable sets for bounded holomorphic functions are the compact sets $E$ with $\gamma(E)=0$. In the theory of uniform rational approximation, Vitushkin~\cite{Vit67} was led to ask for an absolute constant $C$ such that $\gamma(E\cup F)\le C(\gamma(E)+\gamma(F))$ for all compact sets $E$ and $F$; the consequences of such an inequality are discussed by Davie~\cite{Dav72}. Tolsa \cite[Theorem~1.4]{Tol03} established it, and he obtained the corresponding inequality for countable unions. Whether $C=1$ is admissible, i.e., whether \eqref{eq:subadd} holds, is the subject of Smith's thesis~\cite{SmiTh}, and the question was listed among the open problems on analytic capacity by Tolsa \cite[Section~5, Problem~1]{Tol06} and by Younsi \cite[Problem~4.1]{You18}. For subsets of a line, \eqref{eq:subadd} is a consequence of a theorem of Pommerenke~\cite{Pom60}, by which $\gamma(E)$ is a quarter of the length of $E$. The case of two disjoint continua is due to Suita \cite[Theorem~2]{Sui84}, and Murai~\cite{Mur92} treated it by a variational method. Younsi--Ransford \cite[Theorem~7.1]{YR13}, who started from a discretization of Mel'nikov~\cite{Mel95}, reduced the general case to disjoint finite unions of disks of one radius. Numerical evidence for \eqref{eq:subadd} was given in \cite{YR13} and by Nasser, Green and Vuorinen~\cite{NGV24}.

Another line of work concerns the effect on $\gamma$ of adding a small disk. Let $E$ be a compact set and let $w$ be a finite point of the component of $\Chat\setminus E$ that contains $\infty$. Smith \cite[Theorems~2.2 and~3.1]{Smi74} proved that the limit
\[
a_E(w):=\lim_{\varepsilon\to0^+}\frac{\gamma(E\cup\Dbar(w,\varepsilon))-\gamma(E)}\varepsilon
\]
exists, expressed it by extremal functions of $E$, and observed that \eqref{eq:subadd} would imply $a_E(w)\le1$ \cite[p.~300]{Smi74}. Recently, Zhong \cite[Theorem~A]{Zho26} proved this bound for every compact set $E$, and he showed that it is equivalent to the case of \eqref{eq:subadd} in which $F$ is a disk \cite[Theorem~B]{Zho26}. He also proved \eqref{eq:subadd} when $F$ is a continuum, and the strong form when, in addition, $E\cap F$ is a continuum \cite[Corollary~4.3]{Zho26}, or when $E$ or $F$ is contained in a line \cite[Corollary~4.4]{Zho26}. For two arbitrary compact sets both inequalities are proved in \cite{Sar26}. The proof there starts with circle domains, for which $a_E(w)$ is shown to be a nonincreasing function of the radii of the disks; the sign of its derivatives is found on the Schottky double from a determinant formula of Fay~\cite{Fay73} and an inequality of Regev and Stephens-Davidowitz~\cite{RSD17} for lattices.

\subsection{Compact sets and densities}\label{ssec:densities}

Now we present our first main result. It is the strong form of \eqref{eq:subadd}, i.e., \cite[Theorem~1.6]{Sar26}; we state it as a theorem because we give a complete proof.

\begin{theorem}\label{thm:strong}
Let $E$ and $F$ be compact subsets of $\C$. Then
\[
\gamma(E\cup F)+\gamma(E\cap F)\le\gamma(E)+\gamma(F).
\]
\end{theorem}

Since $\gamma\ge0$, Theorem~\ref{thm:strong} contains the following statement, which is \cite[Theorem~1.4]{Sar26}.

\begin{corollary}\label{cor:subadd}
Let $E$ and $F$ be compact subsets of $\C$. Then $\gamma(E\cup F)\le\gamma(E)+\gamma(F)$.
\end{corollary}

Theorem~\ref{thm:strong} says that the increase of $\gamma$ from $E\cap F$ to $E$ is not smaller than the increase from $F$ to $E\cup F$. We deduce this from a monotonicity property of a derivative. In order to differentiate, we replace compact sets by functions. A \emph{density} is a bounded measurable function $\rho\ge0$ on $\C$ with compact support. Let $dA$ be the area measure on $\C$, and for a bounded measurable function $\varphi$ with compact support let
\[
\cC\varphi(w):=\int_\C\frac{\varphi(x)}{w-x}\,dA(x),\qquad w\in\C,
\]
be its Cauchy transform. By Lemma~\ref{lem:system}, for every density $\rho$ there is exactly one pair $(q_\rho,H_\rho)$ of bounded continuous functions on $\C$ such that
\begin{equation}\label{eq:system}
q_\rho=1+\cC(\conj{H_\rho}\,\rho),\qquad H_\rho=\cC(\conj{q_\rho}\,\rho)\qquad\text{on }\C .
\end{equation}
We put $\Psi_\rho:=|q_\rho|^2-|H_\rho|^2$. The system \eqref{eq:system} is modeled on the extremal problem for $\gamma$. Indeed, if $E$ is a finite union of pairwise disjoint closed disks, then the supremum in the definition of $\gamma(E)$ is attained by a quotient $H/q$ of two functions that are holomorphic near the closure of $\Chat\setminus E$, and by \eqref{II:eq:qHbdry} and Cauchy's formula $q$ and $H$ satisfy \eqref{eq:system} on $\C\setminus E$ if $\rho\,dA$ is replaced by the measure $\frac1{2\pi}ds$ on $\partial E$, where $ds$ is arc length. Our next main result shows that $\Psi_\rho$ does not increase when $\rho$ increases.

\begin{theorem}\label{thm:mono}
Let $\rho$ and $\rho'$ be densities such that $\rho\le\rho'$ almost everywhere. Then
\[
0\le\Psi_{\rho'}(w)\le\Psi_\rho(w)\qquad\text{for every }w\in\C.
\]
\end{theorem}

\begin{remark}\label{rem:mono}
Taking $\rho=0$, for which $q_\rho=1$ and $H_\rho=0$, we get $0\le\Psi_{\rho'}\le1$ for every density $\rho'$. Theorem~\ref{thm:strong} is deduced from Theorem~\ref{thm:mono} as follows. For a density $\rho$ put $g(\rho):=\lim_{w\to\infty}wH_\rho(w)$. If $\rho$ and $\eta$ are densities, then the derivative of $t\mapsto g(\rho+t\eta)$ is $\int_\C\Psi_{\rho+t\eta}\,\eta\,dA$ (see Lemma~\ref{I:lem:der}). Hence, by Theorem~\ref{thm:mono}, the difference $g(\rho+\eta)-g(\rho)$ does not increase when $\rho$ increases, which gives
\[
g(\max(\rho_1,\rho_2))+g(\min(\rho_1,\rho_2))\le g(\rho_1)+g(\rho_2)\qquad\text{for all densities }\rho_1,\rho_2 .
\]
For the densities that are equal to a constant $\lambda$ on the closed $\delta$-neighborhoods of $E$ and $F$ and to $0$ elsewhere, this inequality becomes Theorem~\ref{thm:strong} as $\lambda\to\infty$ and then $\delta\to0$, by Lemmas~\ref{lem:upper} and~\ref{lem:lower}.

The number $g(\rho)$ is the minimum of a quadratic functional (see Remark~\ref{I:rem:murai}). A minimum problem of this kind, with arc length on a union of arcs in place of $\rho\,dA$, occurs in the work of Murai~\cite{Mur90}. In the proof of Theorem~\ref{thm:mono} we express $\Psi_\rho(w)$ by determinants, and there we follow Zhong's computation for radial slits \cite[Section~3.3]{Zho26}; the monotonicity is then a consequence of an inequality of Ginibre~\cite{Gin70}. To the best of our knowledge, correlation inequalities have not been used before in the study of analytic capacity.
\end{remark}

\subsection{Circle domains}\label{ssec:circledomains}

The other results of this article concern \emph{circle domains}, i.e., domains of the form $\Om=\Chat\setminus\bigcup_{j=1}^n\Dbar(z_j,r_j)$, where $n\ge1$ and the closed disks $\Dbar(z_j,r_j)$ are pairwise disjoint. We write $D_j:=D(z_j,r_j)$ and $E:=\Chat\setminus\Om$. In Section~\ref{sec:circle} we recall from \cite{Sar26} the Szeg\H{o} kernel $S$ and the Garabedian kernel $L$ of $\Om$ and the functions $q$ and $H$, which are holomorphic near $\conj\Om$ and satisfy $q(\infty)=1$ and $H(\infty)=0$. The quotient $H/q$ is an extremal function for $\gamma(E)$. The function $\Psi_\Om:=|q|^2-|H|^2$ is positive on $\Om$ and vanishes on $\partial\Om$, and it is the coefficient in Smith's expansion: for $w\in\Om\setminus\{\infty\}$,
\begin{equation}\label{eq:smith}
\gamma\big(E\cup\Dbar(w,\varepsilon)\big)=\gamma(E)+\varepsilon\,\Psi_\Om(w)+O(\varepsilon^2)\qquad(\varepsilon\to0^+).
\end{equation}

To describe how $\Psi_\Om(w)$ depends on the radii, let $\tau$ be the unit tangent to $\partial\Om$, oriented as the boundary of $E$, and put
\[
\begin{gathered}
F_w:=\conj{q(w)}\,L(\cdot,w)-H(w)\,S(\cdot,w),\qquad G_w:=q(w)\,S(\cdot,w)-\conj{H(w)}\,L(\cdot,w),\\
\Lambda_w:=q\,F_w+H\,G_w,\qquad K_w:=-2\re\big[(q\,F_w'-q'F_w)\,\tau^2\big]\quad\text{on }\partial\Om
\end{gathered}
\]
(see Definition~\ref{def:FGK}). By \cite[Corollary~3.3]{Sar26}, quoted as Result~\ref{res:variation} below,
\begin{equation}\label{eq:dPsi}
\frac{\partial\Psi_\Om(w)}{\partial r_j}=-\frac1{2\pi}\int_{\partial D_j}K_w\,ds,\qquad j=1,\dots,n.
\end{equation}
The following result corresponds to Theorem~\ref{thm:mono}. It is the monotonicity theorem on which the proofs in \cite{Sar26} are based, and the rest of this article is devoted to other proofs of it.

\begin{result}[{\cite[Theorem~1.9]{Sar26}}]\label{res:main}
Let $\Om=\Chat\setminus\bigcup_{j=1}^n\Dbar(z_j,r_j)$ be a circle domain and let $w\in\Om\setminus\{\infty\}$. Then, for each $j\in\{1,\dots,n\}$, the quantity $\Psi_\Om(w)$, regarded as a function of $r_j$ with the centers and the other radii fixed, is differentiable, and
\[
\frac{\partial\Psi_\Om(w)}{\partial r_j}\le0.
\]
\end{result}

How Result~\ref{res:main} implies Theorem~\ref{thm:strong} is recalled in Section~\ref{II:ssec:deduce}. Conversely, Theorem~\ref{thm:strong} and \eqref{eq:smith} imply Result~\ref{res:main}; see Corollary~\ref{cor:first}. We now state three theorems on $\Psi_\Om$ and $K_w$ that lead to three further proofs of Result~\ref{res:main}.

By \eqref{eq:dPsi}, it suffices to show that $K_w\ge0$ on $\partial\Om$. Our next theorem gives a lower bound for $K_w$. The bound is contained in \cite[Theorem~5.6]{Sar26}; we shall prove it by the maximum principle.

\begin{theorem}\label{thm:hopf}
Let $\Om$ be a circle domain and let $w\in\Om\setminus\{\infty\}$. Then
\[
K_w(\zeta)\ge\frac{|\Lambda_w(\zeta)|^2}{\Psi_\Om(w)}\qquad\text{for every }\zeta\in\partial\Om.
\]
\end{theorem}

The second theorem is a formula for $\Psi_\Om(w)$, from which its derivatives can be computed. We need some notation before we can state it. Let $\partial_n$ denote the derivative along the unit normal of $\partial\Om$ that points into $\Om$, and put $\LL:=\{m\in\Z^n:\sum_jm_j=0\}$. For $m\in\LL$ let $u_m$ be the harmonic function on a neighborhood of $\conj\Om$ in $\Chat$ that is constant on each circle $\partial D_j$ and satisfies
\[
u_m(\infty)=0,\qquad\int_{\partial D_j}\partial_nu_m\,ds=2\pi m_j\quad(j=1,\dots,n).
\]
Let $V_m$ be the value at $w$ of the harmonic conjugate of $u_m$ that vanishes at $\infty$, continued along a path in $\Om$ from $\infty$ to $w$. By the condition on the fluxes, another path changes $V_m$ by an integral multiple of $2\pi$, and so $\cos2V_m$ is well defined. We put
\[
\eps(m):=\frac1{2\pi}\int_\Om|\nabla u_m|^2\,dA .
\]
Finally, let $h_w$ be the function that is holomorphic on a neighborhood of $\conj\Om$ except for a simple pole at $\infty$, has a simple zero at $w$ and no other zero on $\conj\Om$, satisfies $h_w(z)/z\to1$ as $z\to\infty$, and has constant argument on each circle $\partial D_j$. This is the classical conformal mapping of $\Om$ onto a domain bounded by radial slits. We put $\cE(w):=\log|h_w'(w)|$. In Remark~\ref{rem:formula} we show that $u_m$ and $h_w$ exist and are unique, and we relate them to the notation of Section~\ref{sec:formula}. We can now state our result.

\begin{theorem}\label{thm:formula}
Let $\Om$ be a circle domain, let $w\in\Om\setminus\{\infty\}$, and let $\eps(m)$, $V_m$ and $\cE(w)$ be as above. Then
\[
\Psi_\Om(w)=e^{\cE(w)}\,\frac{\sum_{m\in\LL}e^{-\eps(m)}\cos2V_m}{\sum_{m\in\LL}e^{-\eps(m)}} .
\]
\end{theorem}

The third theorem is a formula for a determinant, which in our last proof takes the place of the theta function of the Schottky double. It concerns the operator $\cK$ from which the kernels $S$ and $L$ are constructed in \cite{Sar26}. Let $\cH$ be the direct sum of $n$ copies of $\ell^2(\N)$, and for $j\in\{1,\dots,n\}$ and $k\ge1$ let $\varphi_{j,k}(z):=r_j^{k-1/2}(z-z_j)^{-k}$. For $i\ne j$ let $K_{ji}$ be the infinite matrix for which
\[
\varphi_{i,k}(\zeta)=\sum_{l\ge1}(K_{ji})_{lk}\,r_j^{1/2-l}(\zeta-z_j)^{l-1}\qquad(\zeta\in\Dbar_j,\ k\ge1),
\]
and let $\cK$ be the operator on $\cH$ with the blocks $K_{ji}$ for $i\ne j$ and with zero blocks on the diagonal; the entries are given in \eqref{II:eq:Kentries}. For $\lambda\in(\C\setminus\{0\})^n$ let $\Delta_\lambda$ be the operator on $\cH$ that multiplies the $j$-th block by $\lambda_j$. Since $\cK$ is a Hilbert--Schmidt operator (see Result~\ref{res:laurent}), $\cK\Delta_\lambda^{-1}\cK^*\Delta_\lambda$ is of trace class, and the Fredholm determinants below are defined. Now let $n\ge2$. For $1\le k\le n-1$ let $\omega_k$ be the harmonic measure of $\partial D_k$ with respect to $\Om$, i.e., the harmonic function on $\Om$ with the boundary values $1$ on $\partial D_k$ and $0$ on the other circles, and put
\[
P:=\Big(-\frac1{2\pi}\int_{\partial D_j}\partial_n\omega_k\,ds\Big)_{j,k=1}^{n-1},\qquad Z(x):=\sum_{m\in\Z^{n-1}}\exp\big(-\pi^2(m+x)^TP(m+x)\big)\quad(x\in\R^{n-1}).
\]
The matrix $P$ is real, symmetric and positive definite. Our last main result is the following.

\begin{theorem}\label{thm:det}
Let $\Om$ be a circle domain with $n\ge2$ boundary circles, let $\theta\in\R^n$, and put $\lambda:=(e^{i\theta_1},\dots,e^{i\theta_n})$ and $x:=\frac1{2\pi}(\theta_1-\theta_n,\dots,\theta_{n-1}-\theta_n)$. Then
\[
\frac{\det\big(I+\cK\Delta_\lambda^{-1}\cK^*\Delta_\lambda\big)}{\det\big(I+\cK\cK^*\big)}=\frac{Z(x)}{Z(0)} .
\]
\end{theorem}

We now comment on these three theorems and on their relation to earlier work.

\begin{remark}\label{rem:hopf}
Since $\Psi_\Om(w)>0$, Theorem~\ref{thm:hopf} and \eqref{eq:dPsi} give Result~\ref{res:main}. The positivity of $\Psi_\Om$ rests on a theorem of Bell on the zeros of the Szeg\H{o} and Garabedian kernels, \cite[Theorem~13.1]{Bel16}, quoted in \cite[Result~2.7]{Sar26}. In \cite[(5.7)]{Sar26}, $K_w$ is written as the sum of $|\Lambda_w|^2/\Psi_\Om(w)$ and a quadratic form, which is shown to be nonnegative in \cite[Theorem~5.6]{Sar26} by means of theta functions. Thus Theorem~\ref{thm:hopf} is not stronger than the earlier result; it is the proof that is different. For $n=1$ equality holds at every point $\zeta\in\partial\Om$ (see Remark~\ref{II:rem:hopf}). For domains of connectivity at most two, Murai \cite[Theorem~3]{Mur92} determined the sign of a related second variation of $\gamma$, and Zhong \cite[Proposition~4.1]{Zho26} proved that $a_B\le a_C$ outside $B$ if the compact set $B$ contains the continuum $C$.
\end{remark}

\begin{remark}\label{rem:formula}
Theorem~\ref{thm:formula} is \cite[Lemma~5.1]{Sar26} in a form that does not involve the Schottky double: there $\Psi_\Om(w)$ is a quotient of two values of the theta function of the double multiplied by a quotient of prime forms. Hence the formula is known, and only its proof is different. Expressions of the kernel functions of planar domains by theta functions are due to Hejhal~\cite{Hej72} and Fay~\cite{Fay73}; cf.\ \cite{BC96,Yam99}. From the formula we compute $\partial\Psi_\Om(w)/\partial r_j$ in Theorem~\ref{thm:B}, whose part~(3) is Result~\ref{res:main}. This proof uses only Section~2 of \cite{Sar26}, and not the theorem of Bell mentioned above.

The precise form of Theorem~\ref{thm:formula} is Theorem~\ref{thm:A}, where the same quantities are given by convergent series in terms of the centers, the radii and $w$. We use the notation of Section~\ref{sec:formula} to show that the two forms agree. Let $m\in\LL$, let $\zeta^{(m)}$ and $\zeta^{(w)}$ be the vectors defined in Section~\ref{III:ssec:system}, and put
\[
F_m(z):=\sum_jm_j\log(z-z_j)+\lambda(z)\cdot\zeta^{(m)},\qquad h_w(z):=(z-w)\,e^{\lambda(z)\cdot\zeta^{(w)}} .
\]
By \eqref{III:eq:decay}, the series $\lambda(z)\cdot\zeta^{(m)}$ and $\lambda(z)\cdot\zeta^{(w)}$ converge to holomorphic functions on a neighborhood of $\conj\Om$, and they vanish at $\infty$. By the proof of Lemma~\ref{III:lem:pos}, $u_m:=\re F_m$ has the properties required above, where $u_m(\infty)=0$ because $\sum_jm_j=0$, and $\eps(m)$ is the number in Definition~\ref{III:def:data}. Since $\sum_jm_j=0$, the function $\im F_m$ vanishes at $\infty$ for a suitable choice of the logarithms, and so $V_m=\im F_m(w)$ is the number in Definition~\ref{III:def:data}, up to an integral multiple of $2\pi$. Next, by \eqref{III:eq:taylor} and by the system \eqref{III:eq:sys} for $\mu=0$ and $\kappa=1$, on the circle $z=z_j+r_je^{it}$ we have
\[
\log h_w(z)=\mathrm{const}+\sum_{k\ge1}\frac1{\sqrt k}\big(\eta^{(w)}_{j,k}e^{ikt}-\zeta^{(w)}_{j,k}e^{-ikt}\big)=\mathrm{const}-2\sum_{k\ge1}\frac1{\sqrt k}\re\big(\zeta^{(w)}_{j,k}e^{-ikt}\big),
\]
because $\eta^{(w)}=-\conj{\zeta^{(w)}}$ by \eqref{III:eq:real}. Hence $\arg h_w$ is constant on $\partial D_j$. Moreover, $h_w$ has a simple zero at $w$ and no other zero, and $h_w(z)/z\to1$ as $z\to\infty$. Since $h_w'(w)=e^{\lambda(w)\cdot\zeta^{(w)}}$, the number $\log|h_w'(w)|=\re(\zeta^{(w)}\cdot\lambda(w))$ is the number $\cE(w)$ in Definition~\ref{III:def:data}. For the uniqueness, let $v$ be the difference of two functions $u_m$, or the real part of the logarithm of the quotient of two functions $h_w$. Then $v$ is harmonic near $\conj\Om$ and $v(\infty)=0$. In the first case $v$ is constant on each circle $\partial D_j$ and has zero flux through it, and in the second case $\partial_nv=0$ on $\partial\Om$. By Green's formula $\int_\Om|\nabla v|^2\,dA=0$, and so $v=0$. In the second case the quotient is therefore a holomorphic function of modulus $1$ with the value $1$ at $\infty$, and hence it is equal to $1$.
\end{remark}

\begin{remark}\label{rem:det}
The precise form of Theorem~\ref{thm:det} is Theorem~\ref{thm:detB}. We use it to prove the formula \cite[(5.7)]{Sar26} for $K_w$ in Theorem~\ref{thm:identity}, which shows again that $K_w\ge0$ and gives the last proof of Result~\ref{res:main}; for $n=1$ see Remark~\ref{IV:rem:n1}. For a determinant that arises in genus two, and for general multipliers, a relation of this kind between a Fredholm determinant and a theta function is due to Tuite--Zuevsky~\cite{TZ11}; for lattice sums that arise from fermions on multiply connected planar domains see \cite{BIVW25}. The proof uses twisted forms of the kernels $S$ and $L$. Kernels of this kind occur in the theory of Hardy spaces of functions with a character, for which we refer the reader to Widom~\cite{Wid69} and Abrahamse~\cite{Abr79}; for their expressions by theta functions see Ball--Clancey~\cite{BC96}.
\end{remark}

\subsection{Outline of the proofs}\label{ssec:outline}

We first describe the proof of Theorem~\ref{thm:mono}. Fix a density $\rho$ and a point $w$, and divide the plane into small squares of side $s$. We replace the system \eqref{eq:system} by a finite linear system on the centers $z_j$ of the squares and write $\Psi_\rho(w)$ as the limit, as $s\to0$, of quotients $P/Z$ of two sums $P$ and $Z$ (not to be confused with the matrix $P$ and the function $Z$ in Theorem~\ref{thm:det}) over the minors of a matrix with the entries $\sqrt{\eps_j\eps_l}/(z_j-z_l)$, where $\eps_j$ is the integral of $\rho$ over the $j$-th square (Proposition~\ref{prop:det}). The terms of $Z$ are the squares of the moduli of the minors, and the terms of $P$ contain in addition a phase that depends only on $w$ and on the points $z_j$. If the sets of rows and columns of a minor are disjoint, then the minor is given by Cauchy's determinant formula; the relative contribution of the other minors tends to $0$. Hence $Z$ is, up to a small relative error, the partition function of a gas of charges $\pm1$ with logarithmic interaction. That such a gas can be solved at one temperature is due to Gaudin~\cite{Gau85} and Cornu--Jancovici~\cite{CJ87}. We then show that multiple charges at one point may be admitted as well, with an error that tends to $0$ with $s$, and we replace $P/Z$ by a quotient of two expectations over a Gaussian vector (Proposition~\ref{prop:gas}), in which $\rho$ occurs only through finitely many parameters $\zeta_j\ge0$, and each $\zeta_j$ increases with $\rho$. Ginibre's inequality, in the form with phases that is proved in Lemma~\ref{lem:ginibre}, says that the quotient is a nonincreasing function of each $\zeta_j$. Since it is positive, this gives Theorem~\ref{thm:mono}. The use of this inequality for two-component gases goes back to Fr\"ohlich--Park \cite[Theorem~3.1]{FP78}.

To prove Theorem~\ref{thm:hopf}, we fix a point $\zeta\in\partial D_i$. We extend the kernel $L$ to pairs of boundary points (Lemma~\ref{lem:ext}) and form from $L$, $q$, $H$, $F_w$ and $G_w$ a function that is holomorphic near $\conj\Om$ and is, up to a constant factor, the complex derivative of a harmonic function $u$. This function $u$ is constant on each boundary circle, and
\[
K_w(\zeta)=\frac{|\Lambda_w(\zeta)|^2}{\Psi_\Om(w)}+\Psi_\Om(w)\,\partial_nu(\zeta).
\]
On every circle $\partial D_j$ with $j\ne i$ there is a point at which $\partial_nu\le0$, because a certain real-valued function changes its sign when the circle is traversed once. By the Hopf lemma, the minimum of $u$ over $\conj\Om$ is therefore attained on $\partial D_i$, and so $\partial_nu(\zeta)\ge0$. The same argument applied to $L(\cdot,\zeta)$ gives a zero of this function on each circle $\partial D_j$, $j\ne i$, which is due to Bell \cite[Section~2]{Bel11}.

To prove Theorem~\ref{thm:formula}, we write $\Psi_\Om(w)$ as a quotient of two Fredholm determinants and expand the numerator in minors of $\cK$, which are again given by Cauchy's determinant formula. Summing the expansion over one disk after another, we obtain the formula for small radii, and it extends to all radii by analytic continuation. The scheme of this proof is that of Tuite--Zuevsky~\cite{TZ11}. Differentiating the formula with respect to $r_j$, we get the derivative of $-\log\Psi_\Om(w)$ as an integral of the sum of a square and the difference of two variances (Theorem~\ref{thm:B}). This difference is nonnegative by the inequality of Regev and Stephens-Davidowitz \cite[Theorem~2.1]{RSD17}, whose short proof we include in Lemma~\ref{lem:RSD}. This inequality and that of Ginibre are both proved by means of the change of variables $(x,y)\mapsto(x+y,x-y)$, and thus the first and the third proof have some arguments in common.

The last proof uses Theorem~\ref{thm:det} in place of the theta functions of the double. We regard the determinant in the numerator as a holomorphic function of $\lambda\in(\C\setminus\{0\})^n$ and show that it satisfies a functional equation when the $\lambda_j$ are multiplied by certain constants, which are given by the matrix $P$. Together with a symmetry and a positivity property, this equation determines the Laurent coefficients up to a common factor, and we obtain Theorem~\ref{thm:detB}. In particular, the determinant does not vanish if $|\lambda_j|=1$ for every $j$. Hence there are kernels $S^\theta$ and $L^\theta$ for which the boundary relation between $S$ and $L$ holds with the additional factor $e^{i\theta_j}$ on $\partial D_j$. Expressing $K_w$ by these kernels and computing the second derivatives of the logarithm of the determinant, we get the formula for $K_w$ in Theorem~\ref{thm:identity}, and its last term is nonnegative by the inequality of Regev and Stephens-Davidowitz.

\smallskip
We now present the plan of the paper. In Section~\ref{sec:soft} we study the functions $q_\rho$, $H_\rho$ and $g$ and deduce Theorem~\ref{thm:strong} from Theorem~\ref{thm:mono}, which is then proved in Sections~\ref{sec:det}--\ref{sec:ginibre}. In Section~\ref{sec:circle} we collect what we need about circle domains and explain how Result~\ref{res:main} follows from each of the theorems above. Theorem~\ref{thm:hopf} is proved in Section~\ref{sec:hopf}. Theorems~\ref{thm:formula} and~\ref{thm:B} are proved in Sections~\ref{sec:formula} and~\ref{sec:minors}, and Theorems~\ref{thm:det} and~\ref{thm:identity} in Sections~\ref{sec:twisted} and~\ref{sec:identity}.

\section{The functional \texorpdfstring{$g$}{g} and the function \texorpdfstring{$\Psi_\rho$}{Psi\_rho}}\label{sec:soft}

In Sections~\ref{sec:soft}--\ref{sec:ginibre} we prove Theorems~\ref{thm:strong} and~\ref{thm:mono}. In this section we construct the functions $q_\rho$ and $H_\rho$ attached to a density $\rho$, define the functional $g(\rho)$, and deduce Theorem~\ref{thm:strong} from Theorem~\ref{thm:mono}. The proof of Theorem~\ref{thm:mono} is given in Sections~\ref{sec:det}--\ref{sec:ginibre}; of the present section it uses only Section~\ref{I:ssec:system} and an argument from the proof of Lemma~\ref{I:lem:conv}, which does not depend on Theorem~\ref{thm:mono}.

\subsection{Notations and conventions}\label{I:ssec:notation}

\begin{itemize}
\item $\Chat:=\C\cup\{\infty\}$ is the Riemann sphere, and $dA$ is the area measure on $\C$. For $z\in\C$ and $r>0$, $D(z,r)$ and $\Dbar(z,r)$ denote the open and the closed disk with center $z$ and radius $r$. We write $\dbar:=\partial/\partial\bar z$.

\item Let $E\subset\C$ be compact. A function $f$ is said to be \emph{admissible} for $E$ if $f$ is holomorphic on $\Chat\setminus E$, $|f|\le1$ there, and $f(\infty)=0$. The \emph{analytic capacity} $\gamma(E)$ is the supremum of $|f'(\infty)|$ over all admissible $f$, where $f'(\infty):=\lim_{z\to\infty}z(f(z)-f(\infty))$. The condition $f(\infty)=0$ does not change the supremum. Indeed, let $f$ be holomorphic on $\Chat\setminus E$ with $|f|\le1$. If $|f(\infty)|=1$, then $f$ is constant near $\infty$ and $f'(\infty)=0$. If $|f(\infty)|<1$, then $f_0:=(f-f(\infty))/(1-\conj{f(\infty)}f)$ is admissible, and $|f_0'(\infty)|=|f'(\infty)|/(1-|f(\infty)|^2)\ge|f'(\infty)|$. By definition $\gamma$ is monotone, and $\gamma(\emptyset)=0$ by Liouville's theorem.

\item For a compact set $E\subset\C$ and $\delta>0$ let $E_\delta:=\{z\in\C:\dist(z,E)\le\delta\}$, with $\emptyset_\delta:=\emptyset$. By the outer regularity of $\gamma$ \cite[Proposition~1.16]{Dud10}, $\gamma(E_\delta)\to\gamma(E)$ as $\delta\to0^+$.

\item A \emph{density} is a bounded measurable function $\rho\ge0$ on $\C$ with compact support. Here $\supp\rho$ is the support of the measure $\rho\,dA$, so that $\rho=0$ almost everywhere on $\C\setminus\supp\rho$. Given a density $\rho$, or finitely many densities, we choose $R_0\ge1$ and $M\ge1$ such that
\[
\supp\rho\subset B:=\Dbar(0,R_0)\qquad\text{and}\qquad\rho\le M\ \text{ almost everywhere}.
\]
The functions $q_\rho$, $H_\rho$, $\Psi_\rho$ and the number $g(\rho)$ defined below do not depend on the choice of $R_0$ and $M$, because these two numbers do not occur in the system \eqref{I:eq:system}, which determines $q_\rho$ and $H_\rho$ uniquely.

\item $C$ denotes a positive constant that depends only on $R_0$ and $M$ and, from Section~\ref{sec:det} on, also on the point $w$ fixed there; it never depends on the side $s$ of the grid. Its value may change from line to line.

\item For a function $\varphi$ on $\C$ we write
\[
\cC\varphi(w):=\int_\C\frac{\varphi(x)}{w-x}\,dA(x)
\]
for its \emph{Cauchy transform}, whenever the integral converges absolutely.

\item Functions on $B$ are extended by $0$ to $\C$. We write $\norm{\cdot}_p$ for the norm of $L^p(B)=L^p(B,dA)$, and $\norm{\cdot}$ for the norm of $L^2(B)$ or of $\C^N$ and for the corresponding operator norm. For a matrix $X$, $X^T$ is the transposed matrix, $\conj X$ the matrix with the complex conjugate entries, and $X^*=\conj X^{\,T}$ the adjoint. The inner products of $L^2(B)$ and of $\C^n$ are denoted by $\ip{\cdot}{\cdot}$ and are linear in the first variable. For a set $S\subset\C$, $1_S$ is the function that is $1$ on $S$ and $0$ on $\C\setminus S$. The identity is denoted by $I$.

\item Apart from $\gamma$, $dA$ and the definition of an admissible function, the notation of Sections~\ref{sec:soft}--\ref{sec:ginibre} is used only in these sections. In Sections~\ref{sec:circle}--\ref{sec:identity} the letters $\Psi$, $q$ and $H$ denote the corresponding functions of a circle domain.
\end{itemize}

\subsection{The functions \texorpdfstring{$q_\rho$}{q\_rho} and \texorpdfstring{$H_\rho$}{H\_rho}}\label{I:ssec:system}

We begin with some standard estimates for kernels that are bounded by a multiple of $1/|x-y|$. Part~(2) of the next lemma is Schur's test, and part~(3) is a case of Young's inequality; we include the short proofs because we use the same estimates for a discretized kernel in Section~\ref{sec:det}.

\begin{lemma}\label{I:lem:kernel}
Let $R_0\ge1$ and $B=\Dbar(0,R_0)$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $p\in[1,2)$ and every $w\in\C$,
\[
\int_B\frac{dA(x)}{|w-x|^p}\le\frac{2\pi R_0^{2-p}}{2-p}.
\]
\item Let $\kappa$ be a measurable function on $B\times B$ and let $\alpha\ge0$ be such that $\int_B|\kappa(x,y)|\,dA(y)\le\alpha$ for almost every $x\in B$ and $\int_B|\kappa(x,y)|\,dA(x)\le\alpha$ for almost every $y\in B$. Then $T\varphi(x):=\int_B\kappa(x,y)\varphi(y)\,dA(y)$ defines a bounded operator on $L^2(B)$, and $\norm{T}\le\alpha$.
\item Let $c_0\ge0$ and let $\kappa$ be a measurable function on $B\times B$ with $|\kappa(x,y)|\le c_0/|x-y|$ for $x\ne y$. Let $T$ be defined as in \textup{(2)}. Then there is a constant $C'$, which depends only on $R_0$, such that $\norm{T\varphi}_6\le C'c_0\norm{\varphi}_2$ for $\varphi\in L^2(B)$ and $\norm{T\varphi}_\infty\le C'c_0\norm{\varphi}_6$ for $\varphi\in L^6(B)$.
\item Let $\varphi\in L^\infty(B)$. Then $\cC\varphi$ is defined at every point of $\C$, and
\[
|\cC\varphi(w)|\le2\pi R_0\norm{\varphi}_\infty,\qquad|\cC\varphi(w)-\cC\varphi(w')|\le8\pi R_0^{1/2}\norm{\varphi}_\infty|w-w'|^{1/2}
\]
for all $w,w'\in\C$. Moreover, $w\,\cC\varphi(w)\to\int_B\varphi\,dA$ as $w\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The sets $B\setminus\Dbar(w,R_0)$ and $\Dbar(w,R_0)\setminus B$ have the same area. On the first set $|w-x|^{-p}\le R_0^{-p}$, and on the second set $|w-x|^{-p}\ge R_0^{-p}$. Hence
\[
\int_B\frac{dA(x)}{|w-x|^p}\le\int_{\Dbar(w,R_0)}\frac{dA(x)}{|w-x|^p}=2\pi\int_0^{R_0}t^{1-p}\,dt=\frac{2\pi R_0^{2-p}}{2-p}.
\]

(2) By the Cauchy--Schwarz inequality, for almost every $x\in B$,
\[
\begin{aligned}
\Big(\int_B|\kappa(x,y)|\,|\varphi(y)|\,dA(y)\Big)^2&\le\int_B|\kappa(x,y)|\,dA(y)\int_B|\kappa(x,y)|\,|\varphi(y)|^2\,dA(y)\\
&\le\alpha\int_B|\kappa(x,y)|\,|\varphi(y)|^2\,dA(y).
\end{aligned}
\]
Integrating over $x$ and using Fubini's theorem, we get
\[
\norm{T\varphi}^2\le\alpha\int_B\Big(\int_B|\kappa(x,y)|\,dA(x)\Big)|\varphi(y)|^2\,dA(y)\le\alpha^2\norm{\varphi}^2 .
\]

(3) Put $\alpha_1:=4\pi R_0^{1/2}$; by (1), $\int_B|x-y|^{-3/2}\,dA(y)\le\alpha_1$ for every $x\in\C$. Let $\varphi\in L^2(B)$. We write
\[
\frac{|\varphi(y)|}{|x-y|}=\Big(\frac{|\varphi(y)|^2}{|x-y|^{3/2}}\Big)^{1/6}\big(|\varphi(y)|^2\big)^{1/3}\Big(\frac1{|x-y|^{3/2}}\Big)^{1/2}
\]
and apply H\"older's inequality with the exponents $6$, $3$ and $2$. Raising the result to the sixth power, we get
\[
\Big(\int_B\frac{|\varphi(y)|}{|x-y|}\,dA(y)\Big)^6\le\alpha_1^3\,\norm{\varphi}_2^4\int_B\frac{|\varphi(y)|^2}{|x-y|^{3/2}}\,dA(y).
\]
Integrating over $x\in B$, we obtain $\norm{T\varphi}_6^6\le c_0^6\,\alpha_1^4\norm{\varphi}_2^6$. Now let $\varphi\in L^6(B)$. By H\"older's inequality with the exponents $6/5$ and $6$, and by (1) with $p=6/5$,
\[
\int_B\frac{|\varphi(x)|}{|w-x|}\,dA(x)\le\Big(\int_B\frac{dA(x)}{|w-x|^{6/5}}\Big)^{5/6}\norm{\varphi}_6\le\Big(\frac{5\pi R_0^{4/5}}2\Big)^{5/6}\norm{\varphi}_6\qquad\text{for every }w\in\C.
\]
This gives the second bound.

(4) The first bound follows from (1) with $p=1$. For the second bound let $w\ne w'$. Since $|w-w'|^{1/2}\le|w-x|^{1/2}+|w'-x|^{1/2}$,
\[
\Big|\frac1{w-x}-\frac1{w'-x}\Big|=\frac{|w-w'|}{|w-x|\,|w'-x|}\le|w-w'|^{1/2}\Big(\frac1{|w-x|^{1/2}|w'-x|}+\frac1{|w-x|\,|w'-x|^{1/2}}\Big).
\]
By H\"older's inequality with the exponents $3$ and $3/2$, and by (1) with $p=3/2$, the integral over $B$ of each of the two terms in parentheses is at most $4\pi R_0^{1/2}$. This proves the second bound. Finally, for $|w|\ge2R_0$ and $x\in B$ we have $|w/(w-x)|\le2$, so the last assertion follows from the dominated convergence theorem.
\end{proof}

Let $\rho$ be a density, and let $R_0$, $M$ and $B$ be as in Section~\ref{I:ssec:notation}. We define an operator $k$ on $L^2(B)$ by
\[
k\varphi(x):=\int_Bk(x,y)\varphi(y)\,dA(y),\qquad k(x,y):=\frac{\sqrt{\rho(x)\rho(y)}}{x-y}.
\]
By Lemma~\ref{I:lem:kernel}(1) with $p=1$, $\int_B|k(x,y)|\,dA(y)\le2\pi R_0M$ for almost every $x$, and $|k(x,y)|=|k(y,x)|$. Hence, by Lemma~\ref{I:lem:kernel}(2), $k$ is bounded and $\norm{k}\le2\pi R_0M$. Moreover $k(y,x)=-k(x,y)$. Thus the adjoint $k^*$, whose kernel is $\conj{k(y,x)}=-\conj{k(x,y)}$, is given by
\begin{equation}\label{I:eq:kstar}
k^*\varphi=-\conj{k\conj\varphi}\qquad(\varphi\in L^2(B)).
\end{equation}
Since $I+kk^*\ge I$, the operator $I+kk^*$ is invertible and $\norm{(I+kk^*)^{-1}}\le1$.

\begin{lemma}\label{lem:system}
Let $\rho$ be a density, and let $R_0$, $M$, $B$ and $k$ be as above. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There exists exactly one pair $(q_\rho,H_\rho)$ of bounded continuous functions on $\C$ such that
\begin{equation}\label{I:eq:system}
q_\rho=1+\cC(\conj{H_\rho}\,\rho),\qquad H_\rho=\cC(\conj{q_\rho}\,\rho)\qquad\text{on }\C.
\end{equation}
\item The functions $a:=\sqrt\rho\,q_\rho$ and $b:=\sqrt\rho\,H_\rho$ satisfy $a=(I+kk^*)^{-1}\sqrt\rho$ and $b=k\conj a$ in $L^2(B)$.
\item There is a constant $C$, which depends only on $R_0$ and $M$, such that $|q_\rho|\le C$ and $|H_\rho|\le C$ on $\C$.
\item $q_\rho$ and $H_\rho$ are holomorphic on $\C\setminus\supp\rho$. As $w\to\infty$, we have $q_\rho(w)\to1$ and $wH_\rho(w)\to\int_\C\conj{q_\rho}\,\rho\,dA$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: Existence.} Put
\[
a:=(I+kk^*)^{-1}\sqrt\rho,\qquad b:=k\conj a .
\]
Conjugating the definition of $b$ and using \eqref{I:eq:kstar} with $\varphi=a$, we get $\conj b=\conj{k\conj a}=-k^*a$. Hence $k\conj b=-kk^*a=a-\sqrt\rho$, i.e.,
\begin{equation}\label{I:eq:ab}
a=\sqrt\rho+k\conj b,\qquad b=k\conj a .
\end{equation}
We now bound $a$ and $b$. First, $\norm{a}_2\le\norm{\sqrt\rho}_2\le(\pi R_0^2M)^{1/2}$, and $\norm{b}_2\le\norm{k}\norm{a}_2\le C$. Since $|k(x,y)|\le M/|x-y|$, Lemma~\ref{I:lem:kernel}(3) and $b=k\conj a$ give $\norm{b}_6\le C\norm{a}_2\le C$. The same lemma and $a=\sqrt\rho+k\conj b$ give $\norm{a}_\infty\le\sqrt M+C\norm{b}_6\le C$. Since $\norm{a}_6\le C\norm{a}_\infty$, one more application of the lemma gives $\norm{b}_\infty\le C$.

Therefore $\sqrt\rho\,\conj a$ and $\sqrt\rho\,\conj b$ are bounded functions with support in $B$, and by Lemma~\ref{I:lem:kernel}(4) the functions
\[
q_\rho:=1+\cC(\sqrt\rho\,\conj b),\qquad H_\rho:=\cC(\sqrt\rho\,\conj a)
\]
are defined, continuous and bounded by a constant $C$ on $\C$. By \eqref{I:eq:ab} and the definition of $k$, for almost every $x\in B$,
\[
a(x)=\sqrt{\rho(x)}\Big(1+\int_B\frac{\sqrt{\rho(y)}\,\conj{b(y)}}{x-y}\,dA(y)\Big)=\sqrt{\rho(x)}\,q_\rho(x),\qquad b(x)=\sqrt{\rho(x)}\,H_\rho(x).
\]
Hence $\sqrt\rho\,\conj b=\conj{H_\rho}\,\rho$ and $\sqrt\rho\,\conj a=\conj{q_\rho}\,\rho$ almost everywhere, and \eqref{I:eq:system} holds. This proves the existence in (1), and it proves (2) and (3) for the pair that we have constructed.

\emph{Step 2: Uniqueness.} Let $(q,H)$ be a pair of bounded continuous functions on $\C$ that satisfies \eqref{I:eq:system}, and put $a_1:=\sqrt\rho\,q$ and $b_1:=\sqrt\rho\,H$. These functions belong to $L^2(B)$. Multiplying \eqref{I:eq:system} by $\sqrt\rho$, we get $a_1=\sqrt\rho+k\conj{b_1}$ and $b_1=k\conj{a_1}$. By \eqref{I:eq:kstar}, $\conj{b_1}=-k^*a_1$, so $a_1=\sqrt\rho-kk^*a_1$, i.e., $(I+kk^*)a_1=\sqrt\rho$. Hence $a_1=a$, and then $b_1=k\conj{a}=b$. It follows that $\conj q\,\rho=\sqrt\rho\,\conj a$ and $\conj H\rho=\sqrt\rho\,\conj b$ almost everywhere, and \eqref{I:eq:system} gives $q=q_\rho$ and $H=H_\rho$ on $\C$.

\emph{Step 3: Proof of} (4). Differentiation under the integral sign in \eqref{I:eq:system} shows that $q_\rho$ and $H_\rho$ are holomorphic on $\C\setminus\supp\rho$. The two limits follow from \eqref{I:eq:system} and the last assertion of Lemma~\ref{I:lem:kernel}(4). This completes the proof.
\end{proof}

In particular, $q_\rho$ and $H_\rho$ are holomorphic near $\infty$, with $q_\rho(\infty)=1$ and $H_\rho(\infty)=0$. We can now define the functional $g$ and recall the definition of $\Psi_\rho$.

\begin{definition}\label{I:def:g}
Let $\rho$ be a density. We put
\[
g(\rho):=\lim_{w\to\infty}wH_\rho(w)=\int_\C\conj{q_\rho}\,\rho\,dA,\qquad\Psi_\rho:=|q_\rho|^2-|H_\rho|^2 .
\]
\end{definition}

\begin{example}\label{I:ex:disk}
Let $R,\lambda>0$ and $\rho:=\lambda1_{D(0,R)}$. Let $I_0$ and $I_1$ be the modified Bessel functions of the first kind, so that $I_0'=I_1$ and $(tI_1(t))'=tI_0(t)$. Integration in polar coordinates shows that, for a bounded measurable function $\phi$ on $(0,R)$, for $w\ne0$ and $m(w):=\min(|w|,R)$,
\[
\int_{D(0,R)}\frac{\phi(|x|)}{w-x}\,dA(x)=\frac{2\pi}w\int_0^{m(w)}\phi(t)\,t\,dt,\qquad\int_{D(0,R)}\frac{x}{|x|}\,\frac{\phi(|x|)}{w-x}\,dA(x)=-2\pi\int_{m(w)}^R\phi(t)\,dt .
\]
With these formulas one checks that the solution of \eqref{I:eq:system} is
\[
q_\rho(w)=\frac{I_0(2\pi\lambda|w|)}{I_0(2\pi\lambda R)},\qquad H_\rho(w)=\frac{\conj w}{|w|}\,\frac{I_1(2\pi\lambda|w|)}{I_0(2\pi\lambda R)}\qquad(0<|w|\le R),
\]
and $q_\rho(w)=1$, $H_\rho(w)=g(\rho)/w$ for $|w|\ge R$, where $g(\rho)=R\,I_1(2\pi\lambda R)/I_0(2\pi\lambda R)$. Thus $g(\rho)<R=\gamma(\Dbar(0,R))$, and $g(\rho)\to R$ as $\lambda\to\infty$.
\end{example}

\begin{remark}\label{I:rem:murai}
Let $a$ and $b$ be as in Lemma~\ref{lem:system}. Then $g(\rho)$ is the minimum of $\norm{\sqrt\rho+k\varphi}^2+\norm{\varphi}^2$ over $\varphi\in L^2(B)$, and it is attained at $\varphi=\conj b$. Indeed, $\sqrt\rho+k\conj b=a$ and $\conj b=-k^*a$, so for $\varphi=\conj b+\psi$ the expression equals $\norm{a}^2+\norm{b}^2+\norm{k\psi}^2+\norm{\psi}^2$, and $\norm{a}^2+\norm{b}^2=g(\rho)$ by Lemma~\ref{lem:diff}(2) below. A minimum problem of this kind, with arc length in place of $\rho\,dA$, occurs in the work of Murai \cite{Mur90}. We do not use this remark.
\end{remark}

\subsection{The variation of \texorpdfstring{$g$}{g}}\label{I:ssec:variation}

The next lemma compares the values of $g$ at two densities.

\begin{lemma}\label{lem:diff}
Let $\rho$ and $\rho'$ be densities. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\displaystyle g(\rho')-g(\rho)=\int_\C\big(q_\rho\,\conj{q_{\rho'}}-\conj{H_\rho}\,H_{\rho'}\big)(\rho'-\rho)\,dA$.
\item $\displaystyle g(\rho)=\int_\C\big(|q_\rho|^2+|H_\rho|^2\big)\rho\,dA$. In particular, $g(\rho)\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
We multiply the first equation in \eqref{I:eq:system} by $\conj{q_{\rho'}}\,\rho'$ and integrate. All functions are bounded, so the resulting double integral converges absolutely, and by Fubini's theorem
\[
\int_\C q_\rho\,\conj{q_{\rho'}}\,\rho'\,dA=\int_\C\conj{q_{\rho'}}\,\rho'\,dA+\int_\C\conj{H_\rho(x)}\,\rho(x)\Big(\int_\C\frac{\conj{q_{\rho'}(w)}\,\rho'(w)}{w-x}\,dA(w)\Big)dA(x).
\]
The inner integral is $-\cC(\conj{q_{\rho'}}\,\rho')(x)=-H_{\rho'}(x)$. Hence
\begin{equation}\label{I:eq:cross}
\int_\C q_\rho\,\conj{q_{\rho'}}\,\rho'\,dA=g(\rho')-\int_\C\conj{H_\rho}\,H_{\rho'}\,\rho\,dA .
\end{equation}
For $\rho'=\rho$ this is (2); in particular, $g(\rho)$ is real for every density $\rho$. Now we exchange $\rho$ and $\rho'$ in \eqref{I:eq:cross} and take complex conjugates. This gives
\[
\int_\C q_\rho\,\conj{q_{\rho'}}\,\rho\,dA=g(\rho)-\int_\C\conj{H_\rho}\,H_{\rho'}\,\rho'\,dA .
\]
Subtracting this identity from \eqref{I:eq:cross}, we obtain (1).
\end{proof}

\begin{lemma}\label{I:lem:conv}
Let $\rho$ and $\rho_m$, $m\ge1$, be densities with supports in $B$ such that $\norm{\rho_m-\rho}_\infty\to0$ as $m\to\infty$. Then $q_{\rho_m}\to q_\rho$ and $H_{\rho_m}\to H_\rho$ uniformly on $\C$.
\end{lemma}

\begin{proof}
We choose $M$ such that $\rho\le M$ and $\rho_m\le M$ almost everywhere for all $m$. Let $k_m$, $a_m$, $b_m$ and $k$, $a$, $b$ be the operators and functions of Lemma~\ref{lem:system} for $\rho_m$ and $\rho$, respectively. Put $\theta_m:=\norm{\rho_m-\rho}_\infty^{1/2}$. Since $|\sqrt s-\sqrt t|\le|s-t|^{1/2}$ for $s,t\ge0$, we have $\norm{\sqrt{\rho_m}-\sqrt\rho}_\infty\le\theta_m$. Therefore
\[
\begin{aligned}
\big|\sqrt{\rho_m(x)\rho_m(y)}-\sqrt{\rho(x)\rho(y)}\big|&\le\sqrt{\rho_m(x)}\,\big|\sqrt{\rho_m(y)}-\sqrt{\rho(y)}\big|+\sqrt{\rho(y)}\,\big|\sqrt{\rho_m(x)}-\sqrt{\rho(x)}\big|\\
&\le2\sqrt M\,\theta_m
\end{aligned}
\]
for almost all $x,y$, and Lemma~\ref{I:lem:kernel}(1),(2) gives $\norm{k_m-k}\le4\pi R_0\sqrt M\,\theta_m\to0$. Moreover
\[
(I+k_mk_m^*)^{-1}-(I+kk^*)^{-1}=(I+k_mk_m^*)^{-1}(kk^*-k_mk_m^*)(I+kk^*)^{-1}\to0
\]
in the operator norm, and $\sqrt{\rho_m}\to\sqrt\rho$ in $L^2(B)$. Hence $a_m\to a$ and $b_m=k_m\conj{a_m}\to k\conj a=b$ in $L^2(B)$.

It follows that $\varphi_m:=\sqrt{\rho_m}\,\conj{a_m}-\sqrt\rho\,\conj a\to0$ in $L^2(B)$. By Lemma~\ref{lem:system}(3), $\norm{\varphi_m}_\infty\le C$ for all $m$. Since $\norm{\varphi_m}_3^3\le\norm{\varphi_m}_\infty\norm{\varphi_m}_2^2$, we get $\varphi_m\to0$ in $L^3(B)$. By H\"older's inequality with the exponents $3/2$ and $3$, and by Lemma~\ref{I:lem:kernel}(1) with $p=3/2$,
\[
|H_{\rho_m}(w)-H_\rho(w)|=|\cC\varphi_m(w)|\le\big(4\pi R_0^{1/2}\big)^{2/3}\norm{\varphi_m}_3\qquad\text{for every }w\in\C.
\]
Hence $H_{\rho_m}\to H_\rho$ uniformly on $\C$. The same argument with $b_m$ and $b$ in place of $a_m$ and $a$ gives $q_{\rho_m}\to q_\rho$ uniformly on $\C$.
\end{proof}

\begin{lemma}\label{I:lem:der}
Let $\rho$ and $\eta$ be densities. Then the function $t\mapsto g(\rho+t\eta)$ is continuously differentiable on $[0,1]$, and
\begin{equation}\label{I:eq:der}
g(\rho+\eta)-g(\rho)=\int_0^1\int_\C\Psi_{\rho+t\eta}\,\eta\,dA\,dt .
\end{equation}
\end{lemma}

\begin{proof}
For $t\in[0,1]$ the function $\rho_t:=\rho+t\eta$ is a density. Let $t,t'\in[0,1]$ with $t\ne t'$. By Lemma~\ref{lem:diff}(1),
\[
\frac{g(\rho_{t'})-g(\rho_t)}{t'-t}=\int_\C\big(q_{\rho_t}\,\conj{q_{\rho_{t'}}}-\conj{H_{\rho_t}}\,H_{\rho_{t'}}\big)\,\eta\,dA .
\]
Since $\norm{\rho_{t'}-\rho_t}_\infty\le|t'-t|\,\norm{\eta}_\infty$, Lemma~\ref{I:lem:conv} shows that the right side tends to $\int_\C\Psi_{\rho_t}\,\eta\,dA$ as $t'\to t$, and that this limit is a continuous function of $t$. Now \eqref{I:eq:der} is the fundamental theorem of calculus.
\end{proof}

\subsection{Proof of Theorem \ref{thm:strong}}\label{I:ssec:strong}

Theorem~\ref{thm:mono} is proved in Section~\ref{sec:ginibre}. In this subsection we assume it and deduce Theorem~\ref{thm:strong}. We first compare $g$ with analytic capacity.

\begin{lemma}\label{lem:upper}
Let $\rho$ be a density. Then $g(\rho)\le\gamma(\supp\rho)$.
\end{lemma}

\begin{proof}
Put $E:=\supp\rho$. By Theorem~\ref{thm:mono}, $\Psi_\rho\ge0$, i.e., $|H_\rho|\le|q_\rho|$ on $\C$. We define a function $f$ on each component $U$ of $\Chat\setminus E$. If $q_\rho\equiv0$ on $U$, we put $f:=0$ on $U$. Otherwise the zeros of $q_\rho$ in $U$ are isolated, and $H_\rho/q_\rho$ is holomorphic and bounded by $1$ off these zeros. By Riemann's theorem on removable singularities it extends to a holomorphic function $f$ on $U$ with $|f|\le1$. Since $q_\rho(\infty)=1$, the component that contains $\infty$ is of the second kind, and there $f(\infty)=0$ and
\[
f'(\infty)=\lim_{w\to\infty}\frac{wH_\rho(w)}{q_\rho(w)}=g(\rho).
\]
Thus $f$ is admissible for $E$, and $g(\rho)=|f'(\infty)|\le\gamma(E)$ by Lemma~\ref{lem:diff}(2).
\end{proof}

\begin{lemma}\label{lem:lower}
Let $E\subset\C$ be a compact set and let $V$ be a bounded open neighborhood of $E$. Then there is a constant $c\ge0$, which depends only on $E$ and $V$, such that
\[
\gamma(E)\le\Big(1+\frac c\lambda\Big)g(\rho)
\]
for every $\lambda>0$ and every density $\rho$ with $\rho\ge\lambda$ almost everywhere on $V$.
\end{lemma}

\begin{proof}
We fix $\psi\in C^\infty(\C)$ with $0\le\psi\le1$ such that $\psi=0$ on a neighborhood of $E$ and $\psi=1$ outside a compact subset of $V$, and we put $c:=\frac1\pi\sup_\C|\dbar\psi|$. Let $\lambda$ and $\rho$ be as in the statement, let $f$ be admissible for $E$, and write $q:=q_\rho$ and $H:=H_\rho$.

\emph{Step 1: A formula for $f'(\infty)$.} We claim that
\begin{equation}\label{I:eq:finfty}
f'(\infty)=\frac1\pi\int_\C f\,\big(q^2\,\dbar\psi+2\pi\,\psi\,q\,\conj H\,\rho\big)\,dA,
\end{equation}
where the integrand is taken to be $0$ on $E$. Let $F:=\psi f$ on $\C\setminus E$ and $F:=0$ on $E$. Since $\psi=0$ near $E$ and $f$ is holomorphic off $E$, we have $F\in C^\infty(\C)$, and $\dbar F=f\,\dbar\psi$ on $\C\setminus E$, $\dbar F=0$ near $E$.

Next we approximate $q$ by smooth functions. Let $(\chi_\eps)_{\eps\in(0,1)}$ be a family of nonnegative functions in $C_c^\infty(\C)$ with $\int\chi_\eps\,dA=1$ and $\supp\chi_\eps\subset\Dbar(0,\eps)$. Put $h:=\conj H\,\rho$, $h_\eps:=h*\chi_\eps$ and $q_\eps:=q*\chi_\eps$. Since $q=1+\cC h$, Fubini's theorem gives $q_\eps=1+\cC h_\eps$. The Cauchy--Pompeiu formula \cite[Theorem~2.1]{Bel16}, applied to $h_\eps\in C_c^\infty(\C)$ on a large disk, gives $h_\eps=\frac1\pi\cC(\dbar h_\eps)$. Since $q_\eps(z)=1+\int_\C h_\eps(z-x)\,x^{-1}\,dA(x)$, we may differentiate under the integral sign. Therefore $q_\eps\in C^\infty(\C)$ and
\begin{equation}\label{I:eq:dbarq}
\dbar q_\eps=\cC(\dbar h_\eps)=\pi h_\eps .
\end{equation}
Let $r>0$ be so large that $D(0,r-1)$ contains $\conj V$ and $\supp\rho$. Since $F q_\eps^2$ is smooth, Green's formula and \eqref{I:eq:dbarq} give
\[
\frac1{2\pi i}\int_{|w|=r}Fq_\eps^2\,dw=\frac1\pi\int_{D(0,r)}\dbar\big(Fq_\eps^2\big)\,dA=\frac1\pi\int_{D(0,r)}\big(q_\eps^2\,\dbar F+2\pi F\,q_\eps\,h_\eps\big)\,dA .
\]
As $\eps\to0$, $q_\eps\to q$ uniformly on $\Dbar(0,r)$, because $q$ is continuous, and $h_\eps\to h$ in $L^1(\C)$. Hence
\[
\frac1{2\pi i}\int_{|w|=r}Fq^2\,dw=\frac1\pi\int_{D(0,r)}\big(q^2\,\dbar F+2\pi F\,q\,\conj H\,\rho\big)\,dA .
\]
On $|w|\ge r$ we have $F=f$, and $fq^2$ is holomorphic there. Since $f(\infty)=0$ and $q(\infty)=1$, we have $f(w)q(w)^2=f'(\infty)/w+O(|w|^{-2})$ as $w\to\infty$, so the left side equals $f'(\infty)$. The integrand on the right vanishes outside $D(0,r)$. This proves \eqref{I:eq:finfty}.

\emph{Step 2: The estimate.} We have $|f|\le1$, $0\le\psi\le1$, and $\dbar\psi=0$ outside $V$. Hence, by \eqref{I:eq:finfty},
\[
|f'(\infty)|\le c\int_V|q|^2\,dA+\int_\C2|q|\,|H|\,\rho\,dA .
\]
Since $\rho\ge\lambda$ almost everywhere on $V$, the first integral is at most $\frac1\lambda\int_V|q|^2\rho\,dA$. In the second integral we use $2|q||H|\le|q|^2+|H|^2$. Therefore
\[
|f'(\infty)|\le\Big(\frac c\lambda+1\Big)\int_\C\big(|q|^2+|H|^2\big)\rho\,dA=\Big(1+\frac c\lambda\Big)g(\rho),
\]
where the last equality is Lemma~\ref{lem:diff}(2). Taking the supremum over all admissible $f$, we obtain the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strong}]
Let $E$ and $F$ be compact subsets of $\C$, and let $\delta,\lambda>0$. Recall that $E_\delta$ and $F_\delta$ are the closed $\delta$-neighborhoods. For every $\lambda>0$ the functions
\[
\rho_1:=\lambda1_{E_\delta},\quad\rho_2:=\lambda1_{F_\delta},\quad\rho_{\max}:=\max(\rho_1,\rho_2)=\lambda1_{E_\delta\cup F_\delta},\quad\rho_{\min}:=\min(\rho_1,\rho_2)=\lambda1_{E_\delta\cap F_\delta}
\]
are densities, and so is $\eta:=\max(\rho_2-\rho_1,0)$. Hence Theorem~\ref{thm:mono} and the lemmas above apply to them for every $\lambda$.

\emph{Step 1: Strong subadditivity of $g$.} In this step $\rho_1$ and $\rho_2$ may be any two densities, with $\rho_{\max}$, $\rho_{\min}$ and $\eta$ formed from them as above. We have $\rho_{\max}=\rho_1+\eta$ and $\rho_2=\rho_{\min}+\eta$. For $t\in[0,1]$, $\rho_{\min}+t\eta\le\rho_1+t\eta$, so $\Psi_{\rho_1+t\eta}\le\Psi_{\rho_{\min}+t\eta}$ on $\C$ by Theorem~\ref{thm:mono}. Since $\eta\ge0$, applying \eqref{I:eq:der} twice we get
\[
g(\rho_{\max})-g(\rho_1)=\int_0^1\int_\C\Psi_{\rho_1+t\eta}\,\eta\,dA\,dt\le\int_0^1\int_\C\Psi_{\rho_{\min}+t\eta}\,\eta\,dA\,dt=g(\rho_2)-g(\rho_{\min}),
\]
i.e.,
\begin{equation}\label{I:eq:gsub}
g(\rho_{\max})+g(\rho_{\min})\le g(\rho_1)+g(\rho_2).
\end{equation}

\emph{Step 2: Passage to $\gamma$.} The interior $V_1$ of $E_\delta\cup F_\delta$ is a bounded open neighborhood of $E\cup F$, and $\rho_{\max}=\lambda$ on $V_1$. The interior $V_2$ of $E_\delta\cap F_\delta$ is a bounded open neighborhood of $E\cap F$, and $\rho_{\min}=\lambda$ on $V_2$. The sets $V_1$ and $V_2$ do not depend on $\lambda$. Hence, by Lemma~\ref{lem:lower}, there is a constant $c\ge0$, which depends on $E$, $F$ and $\delta$ but not on $\lambda$, such that
\[
\gamma(E\cup F)\le\Big(1+\frac c\lambda\Big)g(\rho_{\max})\qquad\text{and}\qquad\gamma(E\cap F)\le\Big(1+\frac c\lambda\Big)g(\rho_{\min}).
\]
If $E\cap F=\emptyset$, the second inequality also follows from $\gamma(\emptyset)=0\le g(\rho_{\min})$. Moreover, by Lemma~\ref{lem:upper} and the monotonicity of $\gamma$, $g(\rho_1)\le\gamma(E_\delta)$ and $g(\rho_2)\le\gamma(F_\delta)$. Combining these inequalities with \eqref{I:eq:gsub}, we get
\[
\gamma(E\cup F)+\gamma(E\cap F)\le\Big(1+\frac c\lambda\Big)\big(g(\rho_1)+g(\rho_2)\big)\le\Big(1+\frac c\lambda\Big)\big(\gamma(E_\delta)+\gamma(F_\delta)\big).
\]
We first let $\lambda\to\infty$ with $\delta$ fixed; since $c$ does not depend on $\lambda$, we obtain $\gamma(E\cup F)+\gamma(E\cap F)\le\gamma(E_\delta)+\gamma(F_\delta)$. Now we let $\delta\to0$ and use the outer regularity of $\gamma$. This completes the proof.
\end{proof}

Since $\gamma\ge0$, Theorem~\ref{thm:strong} contains Corollary~\ref{cor:subadd}.

\section{Discretization and a determinant}\label{sec:det}

In this section and the next two we prove Theorem~\ref{thm:mono}. Throughout, we fix a density $\rho$, a point $w\in\C$ and numbers $R_0,M\ge1$ and the disk $B$ as in Section~\ref{I:ssec:notation}. We write $q:=q_\rho$, $H:=H_\rho$, and $k$, $a=\sqrt\rho\,q$, $b=\sqrt\rho\,H$ are as in Section~\ref{I:ssec:system}. In this section we write $\Psi_\rho(w)$ as a limit of ratios $P/Z$ of two finite sums over the minors of a matrix.

\subsection{The grid}\label{I:ssec:grid}

Let $0<s<\frac12$. We divide $\C$ into the half-open squares of side $s$ with vertices in $w+s(\Z+i\Z)$, so that $w$ is a common vertex of four squares. Let $Q_1,\dots,Q_N$ be the squares that meet $B$, and let $z_j$ be the center of $Q_j$. The squares $Q_j$ are pairwise disjoint and are contained in $D(0,R_0+2)$; hence $N\le Cs^{-2}$. We put
\[
z_{jl}:=z_j-z_l,\qquad\eps_j:=\int_{Q_j}\rho\,dA\in[0,Ms^2].
\]
Then
\begin{equation}\label{I:eq:gridsize}
|z_{jl}|\ge s\quad(j\ne l),\qquad|w-z_j|\ge\frac s{\sqrt2},\qquad|x-z_j|\le\frac s{\sqrt2}\quad(x\in Q_j).
\end{equation}
Let $A$ be the $N\times N$ matrix with the entries
\[
A_{jl}:=\frac{\sqrt{\eps_j\eps_l}}{z_{jl}}\quad(j\ne l),\qquad A_{jj}:=0,
\]
and let $\mathbf v,\mathbf u\in\C^N$ be the column vectors with the entries
\[
\mathbf v_j:=\sqrt{\eps_j},\qquad\mathbf u_j:=\frac{\sqrt{\eps_j}}{w-z_j}.
\]
These objects depend on $s$. Since $A^T=-A$, we have
\begin{equation}\label{I:eq:Abar}
\conj A=-A^* .
\end{equation}
We put
\begin{equation}\label{I:eq:absys}
\mathbf a:=(I+AA^*)^{-1}\mathbf v,\qquad\mathbf b:=A\conj{\mathbf a},\qquad q_s:=1+\mathbf u^T\conj{\mathbf b},\qquad H_s:=\mathbf u^T\conj{\mathbf a}.
\end{equation}
By \eqref{I:eq:Abar}, $\conj{\mathbf b}=\conj A\mathbf a=-A^*\mathbf a$, so $A\conj{\mathbf b}=-AA^*\mathbf a=\mathbf a-\mathbf v$. Thus
\begin{equation}\label{I:eq:absys2}
\mathbf a=\mathbf v+A\conj{\mathbf b},\qquad\conj{\mathbf b}=\conj A\mathbf a .
\end{equation}
This is the discrete form of \eqref{I:eq:ab}, and $q_s$, $H_s$ correspond to the values of $q$ and $H$ at $w$. We shall also need the following estimates.

\begin{lemma}\label{I:lem:sums}
Let $0<s<\frac12$, and let $\eps_j$, $z_j$ be as above. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\sum_{j=1}^N\eps_j\le C$.
\item $\displaystyle\sum_{j=1}^N\frac{\eps_j}{|w-z_j|^2}\le C\log\frac1s$.
\item $\displaystyle\sum_{l\ne j}\frac{\eps_l}{|z_{jl}|^2}\le C\log\frac1s$ for every $j\in\{1,\dots,N\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The sum is $\int_\C\rho\,dA\le\pi R_0^2M$.

(2) Let $x\in Q_j$. By \eqref{I:eq:gridsize}, $|w-x|\le|w-z_j|+s/\sqrt2\le2|w-z_j|$ and $s\le2|w-z_j|$. Hence $|w-z_j|\ge\frac12\max(|w-x|,s)$, and since $\eps_j\le Ms^2$,
\[
\frac{\eps_j}{|w-z_j|^2}\le\frac{4M\,s^2}{\max(|w-x|,s)^2}\quad(x\in Q_j),\qquad\text{so}\qquad\frac{\eps_j}{|w-z_j|^2}\le4M\int_{Q_j}\frac{dA(x)}{\max(|w-x|,s)^2}.
\]
All the squares $Q_j$ are contained in $D(w,R_1)$ with $R':=|w|+R_0+2$. Summing over $j$, we get
\[
\sum_{j=1}^N\frac{\eps_j}{|w-z_j|^2}\le4M\int_{D(w,R')}\frac{dA(x)}{\max(|w-x|,s)^2}=4M\Big(\pi+2\pi\log\frac{R'}s\Big)\le C\log\frac1s .
\]

(3) For $l\ne j$ and $x\in Q_l$ we have $|z_j-x|\le|z_{jl}|+s/\sqrt2\le2|z_{jl}|$ and $s\le|z_{jl}|$. The proof of (2) with $z_j$ in place of $w$ and with $R':=2R_0+4$ gives (3).
\end{proof}

\begin{lemma}\label{I:lem:disc}
Let $q_s$ and $H_s$ be as in \eqref{I:eq:absys}. Then $q_s\to q(w)$ and $H_s\to H(w)$ as $s\to0$.
\end{lemma}

\begin{proof}
\emph{Step 1: The matrix $A$ as an integral operator.} Let $\kappa_s$ be the function on $B\times B$ given by
\[
\kappa_s(x,y):=\frac1{z_{jl}}\quad(x\in Q_j,\ y\in Q_l,\ j\ne l),\qquad\kappa_s(x,y):=0\quad(x,y\in Q_j),
\]
and let $k_s$ be the operator on $L^2(B)$ with the kernel $\sqrt{\rho(x)\rho(y)}\,\kappa_s(x,y)$. For $\eps_j>0$ put $e_j:=\eps_j^{-1/2}\sqrt\rho\,1_{Q_j}$. These functions are real and orthonormal in $L^2(B)$; let $\mathcal X$ be their linear span. If $\eps_j=0$, then $\rho=0$ almost everywhere on $Q_j$, the $j$-th row and the $j$-th column of $A$ vanish, and $\mathbf v_j=\mathbf a_j=\mathbf b_j=0$; such indices may be disregarded. For $\varphi\in L^2(B)$ we have $\int_{Q_l}\sqrt\rho\,\varphi\,dA=\sqrt{\eps_l}\,\ip\varphi{e_l}$, and therefore
\[
k_s\varphi=\sum_j\sqrt\rho\,1_{Q_j}\sum_{l\ne j}\frac{\sqrt{\eps_l}\,\ip\varphi{e_l}}{z_{jl}}=\sum_j\Big(\sum_lA_{jl}\,\ip\varphi{e_l}\Big)e_j .
\]
Thus $k_s$ maps $L^2(B)$ into $\mathcal X$, it vanishes on the orthogonal complement of $\mathcal X$, and on $\mathcal X$ it is given by the matrix $A$ in the basis $(e_j)$. Moreover $\sqrt\rho=\sum_j\mathbf v_je_j$. Hence the functions
\[
a_s:=\sum_j\mathbf a_je_j,\qquad b_s:=\sum_j\mathbf b_je_j
\]
satisfy, by \eqref{I:eq:absys} and \eqref{I:eq:absys2},
\begin{equation}\label{I:eq:abs}
a_s=(I+k_sk_s^*)^{-1}\sqrt\rho,\qquad b_s=k_s\conj{a_s},\qquad a_s=\sqrt\rho+k_s\conj{b_s}.
\end{equation}

\emph{Step 2: Convergence in $L^2$.} Let $x\in Q_j$ and $y\in Q_l$ with $x\neq y$. If $j\ne l$, then $|(x-y)-z_{jl}|\le\sqrt2\,s$ and $|z_{jl}|\ge s$ by \eqref{I:eq:gridsize}. Hence $|x-y|\le|z_{jl}|+\sqrt2\,s\le3|z_{jl}|$, and
\begin{equation}\label{I:eq:kappabound}
|\kappa_s(x,y)|\le\frac3{|x-y|},\qquad\Big|\kappa_s(x,y)-\frac1{x-y}\Big|\le\frac{\sqrt2\,s}{|x-y|\,|z_{jl}|}\le\frac{5s}{|x-y|^2}.
\end{equation}
If $j=l$, then $|x-y|\le\sqrt2\,s$, so $\big|\kappa_s(x,y)-\frac1{x-y}\big|=\frac1{|x-y|}\le\frac{\sqrt2\,s}{|x-y|^2}$, and \eqref{I:eq:kappabound} holds in this case too. The first bound in \eqref{I:eq:kappabound} also gives $\big|\kappa_s(x,y)-\frac1{x-y}\big|\le\frac4{|x-y|}$. Consequently, for every $x\in B$,
\[
\int_B\Big|\kappa_s(x,y)-\frac1{x-y}\Big|\,dA(y)\le5\int_{|y|\le2R_0}\min\Big(\frac s{|y|^2},\frac1{|y|}\Big)dA(y)=10\pi s\Big(1+\log\frac{2R_0}s\Big)\le Cs\log\frac1s .
\]
The same bound holds with the roles of $x$ and $y$ exchanged, because $\kappa_s(y,x)=-\kappa_s(x,y)$. Since $\rho\le M$, Lemma~\ref{I:lem:kernel}(2) gives $\norm{k_s-k}\le Cs\log\frac1s\to0$. As in the proof of Lemma~\ref{I:lem:conv}, it follows from \eqref{I:eq:abs} and Lemma~\ref{lem:system}(2) that $a_s\to a$ and $b_s\to b$ in $L^2(B)$.

\emph{Step 3: Convergence in $L^3$.} By \eqref{I:eq:kappabound}, the kernel of $k_s$ is bounded by $3M/|x-y|$, and $\norm{a_s}_2\le\norm{\sqrt\rho}_2\le C$. By \eqref{I:eq:abs} and Lemma~\ref{I:lem:kernel}(3), we get successively
\[
\norm{b_s}_6\le C\norm{a_s}_2\le C,\qquad\norm{a_s}_\infty\le\sqrt M+C\norm{b_s}_6\le C,\qquad\norm{b_s}_\infty\le C\norm{a_s}_6\le C,
\]
uniformly in $s$. Since $\norm\varphi_3^3\le\norm\varphi_\infty\norm\varphi_2^2$, it follows that $a_s\to a$ and $b_s\to b$ in $L^3(B)$.

\emph{Step 4: Evaluation at $w$.} For $x\in B$ let $\kappa_s^w(x):=1/(w-z_j)$ if $x\in Q_j$. Since $\int_{Q_j}\sqrt\rho\,e_j\,dA=\sqrt{\eps_j}$, we have
\[
H_s=\sum_j\frac{\sqrt{\eps_j}\,\conj{\mathbf a_j}}{w-z_j}=\int_B\kappa_s^w\,\sqrt\rho\,\conj{a_s}\,dA,\qquad q_s=1+\int_B\kappa_s^w\,\sqrt\rho\,\conj{b_s}\,dA .
\]
As $w$ is a vertex of the grid, \eqref{I:eq:gridsize} gives $|w-x|\le|w-z_j|+s/\sqrt2\le2|w-z_j|$ for $x\in Q_j$, i.e., $|\kappa_s^w(x)|\le2/|w-x|$. Moreover, $\kappa_s^w(x)\to1/(w-x)$ as $s\to0$ for every $x\ne w$. Since $|w-x|^{-3/2}$ is integrable on $B$, the dominated convergence theorem shows that $\kappa_s^w\to1/(w-\cdot)$ in $L^{3/2}(B)$. By Step~3, $\sqrt\rho\,\conj{a_s}\to\sqrt\rho\,\conj a=\conj q\,\rho$ and $\sqrt\rho\,\conj{b_s}\to\sqrt\rho\,\conj b=\conj H\,\rho$ in $L^3(B)$. By H\"older's inequality and \eqref{I:eq:system},
\[
H_s\to\int_B\frac{\conj q\,\rho}{w-x}\,dA(x)=H(w),\qquad q_s\to1+\int_B\frac{\conj H\,\rho}{w-x}\,dA(x)=q(w).\qedhere
\]
\end{proof}

\subsection{Two sums over minors}\label{I:ssec:minors}

For a matrix $X$ and sets $I,J$ of row and column indices, $X_{IJ}$ denotes the submatrix of $X$ with rows in $I$ and columns in $J$; we put $\det X_{\emptyset\emptyset}:=1$. We shall use three standard facts about determinants.
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item If $X$ is an $n\times m$ matrix and $Y$ is an $m\times n$ matrix, then $\det(I+XY)=\det(I+YX)$ (Sylvester's identity). Both sides are equal to the determinant of the block matrix $\begin{pmatrix}I&-X\\Y&I\end{pmatrix}$, as one sees by eliminating one or the other off-diagonal block.
\item If $X$ is an $n\times n$ matrix and $\Lambda$ is a diagonal matrix with diagonal entries $\lambda_1,\dots,\lambda_n$, then $\det(\Lambda+X)=\sum_S\big(\prod_{m\notin S}\lambda_m\big)\det X_{SS}$, where $S$ runs through the subsets of $\{1,\dots,n\}$. This follows by expanding the determinant, which is linear in each row.
\item If $X$ and $Y$ are $n\times n$ matrices, then
\[
\det(I+XY)=\sum_{|I|=|J|}\det X_{IJ}\,\det Y_{JI},
\]
where $I$ and $J$ run through the subsets of $\{1,\dots,n\}$. Indeed, by (D2) the left side is $\sum_I\det(XY)_{II}$, and $\det(XY)_{II}=\sum_{|J|=|I|}\det X_{IJ}\det Y_{JI}$ by the Cauchy--Binet formula.
\end{enumerate}

For $1\le j\le N$ let $\vt_j\in\R$ be such that
\[
e^{i\vt_j}=\frac{z_j-w}{\conj{z_j-w}}.
\]
We define
\[
Z:=\sum_{|I|=|J|}|\det A_{IJ}|^2,\qquad P:=\sum_{|I|=|J|}|\det A_{IJ}|^2\exp\Big(i\sum_{j\in I}\vt_j-i\sum_{j\in J}\vt_j\Big),
\]
where $I$ and $J$ run through the subsets of $\{1,\dots,N\}$. Since $\conj{\det A_{IJ}}=\det(A^*)_{JI}$, (D3) gives $Z=\det(I+AA^*)$. The term with $I=J=\emptyset$ is $1$, so $Z\ge1$.

We collect the properties of the matrix that occurs in the computation of $Z$ and $P$. Let
\[
\cA:=\begin{pmatrix}I&A\\\conj A&I\end{pmatrix},\qquad\Gamma:=(I+AA^*)^{-1},\qquad T:=A(I+A^*A)^{-1}.
\]

\begin{lemma}\label{I:lem:inverse}
Let $\cA$, $\Gamma$ and $T$ be as above. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\det\cA=Z$, and $\cA$ is invertible with $\norm{\cA^{-1}}\le1$.
\item $T^T=-T$. In particular, $T_{jj}=0$ for $1\le j\le N$.
\item $\cA^{-1}=\begin{pmatrix}\Gamma&-T\\-\conj T&\conj\Gamma\end{pmatrix}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Eliminating the upper right block, we get $\det\cA=\det(I-A\conj A)$, which is $\det(I+AA^*)=Z$ by \eqref{I:eq:Abar}. By \eqref{I:eq:Abar}, the matrix $\cA-I=\begin{pmatrix}0&A\\-A^*&0\end{pmatrix}$ satisfies $(\cA-I)^*=-(\cA-I)$. Hence $\re\ip{(\cA-I)x}{x}=0$ and $\norm{\cA x}^2=\norm{x}^2+\norm{(\cA-I)x}^2\ge\norm{x}^2$ for every $x\in\C^{2N}$. This proves (1).

(2) From $A^T=-A$ and \eqref{I:eq:Abar} we get $(A^*A)^T=A^T\conj A=AA^*$. Therefore
\[
T^T=(I+AA^*)^{-1}A^T=-(I+AA^*)^{-1}A=-A(I+A^*A)^{-1}=-T,
\]
where we used the relation $A(I+A^*A)=(I+AA^*)A$.

(3) By \eqref{I:eq:Abar}, $\conj\Gamma=(I+\conj A\,\conj{A^*})^{-1}=(I+A^*A)^{-1}$, because $\conj{A^*}=A^T=-A$. Hence $T=A\conj\Gamma=\Gamma A$ and $\conj T=\conj A\,\Gamma$. The product of $\cA$ and the matrix on the right side of (3) has the first row
\[
\Gamma-A\conj T=\Gamma-A\conj A\,\Gamma=(I+AA^*)\Gamma=I,\qquad-T+A\conj\Gamma=0 .
\]
The second row is obtained from the first by complex conjugation and exchange of the two entries.
\end{proof}

We can now state the main result of this section. In its proof, the conjugation of $A$ by the diagonal matrix with the entries $z_j-w$ and the resulting correction of low rank follow Zhong \cite[Section~3.3]{Zho26}, who uses them for operators with a Cauchy kernel on radial slits.

\begin{proposition}\label{prop:det}
Let $P$ and $Z$ be as above. Then $P/Z\to\Psi_\rho(w)$ as $s\to0$.
\end{proposition}

\begin{proof}
\emph{Step 1: $P$ is a determinant.} Let $\mathcal D$ be the diagonal matrix with the entries $z_j-w$, and put $\tilde A:=\mathcal DA\mathcal D^{-1}$. For $|I|=|J|$ we have
\[
\det\tilde A_{IJ}=\frac{\prod_{j\in I}(z_j-w)}{\prod_{j\in J}(z_j-w)}\det A_{IJ},\qquad\conj{\det(\mathcal D^{-1}A\mathcal D)_{IJ}}=\frac{\prod_{j\in J}\conj{(z_j-w)}}{\prod_{j\in I}\conj{(z_j-w)}}\,\conj{\det A_{IJ}}.
\]
By the definition of $\vt_j$, the product of these two numbers is the term with index $(I,J)$ in $P$. On the other hand, since $A^T=-A$,
\[
(\mathcal D^{-1}A\mathcal D)^*=\conj{(\mathcal D^{-1}A\mathcal D)^T}=\conj{\mathcal DA^T\mathcal D^{-1}}=-\conj{\tilde A},
\]
so $\conj{\det(\mathcal D^{-1}A\mathcal D)_{IJ}}=\det\big((\mathcal D^{-1}A\mathcal D)^*\big)_{JI}=\det(-\conj{\tilde A})_{JI}$. By (D3),
\begin{equation}\label{I:eq:Pdet}
P=\sum_{|I|=|J|}\det\tilde A_{IJ}\,\det(-\conj{\tilde A})_{JI}=\det\big(I-\tilde A\,\conj{\tilde A}\big).
\end{equation}
Next we compute $\tilde A$. For $j\ne l$,
\[
\frac{z_j-w}{(z_j-z_l)(z_l-w)}=\frac1{z_j-z_l}+\frac1{z_l-w},
\]
and multiplication by $\sqrt{\eps_j\eps_l}$ gives $\tilde A_{jl}=A_{jl}-\mathbf v_j\mathbf u_l$. The diagonal entries of $\tilde A$ and of $A$ are $0$. Hence
\begin{equation}\label{I:eq:Atilde}
\tilde A=A-\mathbf v\mathbf u^T+\delta,\qquad\text{where }\delta\text{ is the diagonal matrix with the entries }\mathbf v_j\mathbf u_j .
\end{equation}

\emph{Step 2: Reduction to a $2\times2$ determinant.} Put
\[
U:=\begin{pmatrix}\mathbf v&0\\0&\mathbf v\end{pmatrix},\qquad W^T:=\begin{pmatrix}0&\mathbf u^T\\\mathbf u^*&0\end{pmatrix},\qquad\Delta:=\begin{pmatrix}0&\delta\\\conj\delta&0\end{pmatrix}.
\]
Thus $U$ and $W$ are $2N\times2$ matrices and $\Delta$ is a $2N\times2N$ matrix. Since $\mathbf v$ is real, \eqref{I:eq:Atilde} gives
\[
\begin{pmatrix}I&\tilde A\\\conj{\tilde A}&I\end{pmatrix}=\cA-UW^T+\Delta .
\]
Eliminating the upper right block, we see from \eqref{I:eq:Pdet} that
\begin{equation}\label{I:eq:Pblock}
P=\det(\cA-UW^T+\Delta).
\end{equation}
By \eqref{I:eq:absys2}, $\mathbf a-A\conj{\mathbf b}=\mathbf v$ and $\conj A\mathbf a-\conj{\mathbf b}=0$. These equations and their complex conjugates say that
\[
\cA\begin{pmatrix}\mathbf a\\-\conj{\mathbf b}\end{pmatrix}=\begin{pmatrix}\mathbf v\\0\end{pmatrix},\qquad\cA\begin{pmatrix}-\mathbf b\\\conj{\mathbf a}\end{pmatrix}=\begin{pmatrix}0\\\mathbf v\end{pmatrix},\qquad\text{i.e.,}\qquad\cA^{-1}U=\begin{pmatrix}\mathbf a&-\mathbf b\\-\conj{\mathbf b}&\conj{\mathbf a}\end{pmatrix}.
\]
Therefore, with $I_2$ the $2\times2$ identity matrix and by \eqref{I:eq:absys},
\begin{equation}\label{I:eq:two}
\det\big(I_2-W^T\cA^{-1}U\big)=\det\begin{pmatrix}1+\mathbf u^T\conj{\mathbf b}&-\mathbf u^T\conj{\mathbf a}\\-\mathbf u^*\mathbf a&1+\mathbf u^*\mathbf b\end{pmatrix}=\det\begin{pmatrix}q_s&-H_s\\-\conj{H_s}&\conj{q_s}\end{pmatrix}=|q_s|^2-|H_s|^2 .
\end{equation}

\emph{Step 3: The contribution of $\Delta$ tends to $0$.} Put $X:=\cA^{-1}\Delta$, and let $\norm{\cdot}_{HS}$ be the Hilbert--Schmidt norm. By Lemma~\ref{I:lem:inverse}(1), by $\eps_j\le Ms^2$ and by Lemma~\ref{I:lem:sums}(2),
\begin{equation}\label{I:eq:XHS}
\norm{X}_{HS}^2\le\norm{\Delta}_{HS}^2=2\sum_j|\mathbf v_j\mathbf u_j|^2=2\sum_j\frac{\eps_j^2}{|w-z_j|^2}\le Cs^2\log\frac1s .
\end{equation}
By Lemma~\ref{I:lem:inverse}(3), the diagonal blocks of $X$ are $-T\conj\delta$ and $-\conj T\delta$. Since $\delta$ is diagonal and the diagonal entries of $T$ are $0$ by Lemma~\ref{I:lem:inverse}(2), we have $\tr X=0$.

From now on let $s$ be so small that $\norm{X}_{HS}\le\frac12$. Then the eigenvalues $\mu$ of $X$ satisfy $|\mu|\le\frac12$, and expanding $\log(1+\mu)$ we get $\det(I+X)=e^L$ with
\[
L:=\sum_{m\ge1}\frac{(-1)^{m+1}}m\tr X^m=\sum_{m\ge2}\frac{(-1)^{m+1}}m\tr X^m .
\]
For $m\ge2$ the Cauchy--Schwarz inequality gives $|\tr X^m|\le\norm{X}_{HS}\norm{X^{m-1}}_{HS}\le\norm{X}_{HS}^m$. Hence
\begin{equation}\label{I:eq:detX}
|L|\le\sum_{m\ge2}\frac1m\norm{X}_{HS}^m\le\frac12\norm{X}_{HS}^2\sum_{m\ge0}2^{-m}=\norm{X}_{HS}^2\to0,\qquad\text{so}\qquad\det(I+X)\to1 .
\end{equation}
By \eqref{I:eq:Pblock}, $\det\cA=Z$ and (D1),
\begin{equation}\label{I:eq:PZ}
\frac PZ=\det\big(I+X-\cA^{-1}UW^T\big)=\det(I+X)\,\det\big(I_2-W^T(I+X)^{-1}\cA^{-1}U\big).
\end{equation}
We compare the last determinant with \eqref{I:eq:two}. By Lemma~\ref{I:lem:sums}(1),(2),
\[
\norm{U}^2=\sum_j\eps_j\le C,\qquad\norm{W}^2=\sum_j\frac{\eps_j}{|w-z_j|^2}\le C\log\frac1s .
\]
Moreover $(I+X)^{-1}-I=-(I+X)^{-1}X$ has norm at most $2\norm{X}$. With \eqref{I:eq:XHS} we get
\[
\big\|W^T\big((I+X)^{-1}-I\big)\cA^{-1}U\big\|\le2\norm{W}\norm{X}\norm{U}\le C\Big(\log\frac1s\Big)^{1/2}s\Big(\log\frac1s\Big)^{1/2}=Cs\log\frac1s\to0 .
\]
The entries of $W^T\cA^{-1}U$ are, by \eqref{I:eq:two}, equal to $1-q_s$, $H_s$, $\conj{H_s}$ and $1-\conj{q_s}$, and they stay bounded as $s\to0$ by Lemma~\ref{I:lem:disc}. Since the determinant of a $2\times2$ matrix is uniformly continuous on bounded sets,
\[
\det\big(I_2-W^T(I+X)^{-1}\cA^{-1}U\big)-\big(|q_s|^2-|H_s|^2\big)\to0 .
\]
Together with \eqref{I:eq:detX}, \eqref{I:eq:PZ} and Lemma~\ref{I:lem:disc}, this gives $P/Z\to|q(w)|^2-|H(w)|^2=\Psi_\rho(w)$.
\end{proof}

The next lemma shows that the pairs $(I,J)$ with $I\cap J\ne\emptyset$ contribute little to $Z$, and hence little to $P$.

\begin{lemma}\label{I:lem:dbl}
There is a constant $C$, which depends only on $R_0$, $M$ and $w$, such that for $0<s<\frac12$
\[
\sum_{\substack{|I|=|J|\\I\cap J\ne\emptyset}}|\det A_{IJ}|^2\le C\,s^2\Big(\log\frac1s\Big)^2Z .
\]
\end{lemma}

\begin{proof}
\emph{Step 1: A formula for principal minors.} Let $\mathcal N:=\cA-I=\begin{pmatrix}0&A\\-A^*&0\end{pmatrix}$. We index its rows and columns by the disjoint union of two copies of $\{1,\dots,N\}$, and we write $I\sqcup J$ for the set that consists of $I$ in the first copy and $J$ in the second copy. Then
\[
\mathcal N_{I\sqcup J}:=\begin{pmatrix}0&A_{IJ}\\-(A^*)_{JI}&0\end{pmatrix}
\]
is the principal submatrix of $\mathcal N$ with index set $I\sqcup J$. If $|I|=|J|=n$, then its determinant is $(-1)^n\det A_{IJ}\cdot\det(-(A_{IJ})^*)=|\det A_{IJ}|^2$. If $|I|>|J|$, then its first $|I|$ rows are linearly dependent, because their nonzero entries lie in $|J|$ columns; the case $|I|<|J|$ is similar. Thus the determinant is $0$ if $|I|\ne|J|$.

For a set $S$ of indices let $\mathcal N_S$ be the principal submatrix of $\mathcal N$ with the index set $S$; every $S$ has the form $I\sqcup J$. Let $K$ be a set of indices, and let $1_K$ be the diagonal matrix with the entry $1$ at the indices in $K$ and $0$ at the others. By (D2) with $\Lambda=I-1_K$, by $I+\mathcal N=\cA$ and by (D1),
\begin{equation}\label{I:eq:LK}
\sum_{S\supset K}\det\mathcal N_S=\det(I-1_K+\mathcal N)=\det\cA\,\det\big(I-\cA^{-1}1_K\big)=Z\,\det\big((I-\cA^{-1})_{KK}\big).
\end{equation}

\emph{Step 2: The pairs with $j\in I\cap J$.} Fix $j$, and let $K$ consist of the two copies of $j$. By Step~1, the left side of \eqref{I:eq:LK} is the sum of $|\det A_{IJ}|^2$ over all $I,J$ with $|I|=|J|$ and $j\in I\cap J$. By Lemma~\ref{I:lem:inverse}(2),(3), the matrix $(I-\cA^{-1})_{KK}$ is diagonal with the entries $1-\Gamma_{jj}$ and $1-\conj{\Gamma_{jj}}$. Since $\Gamma$ is Hermitian, both are equal to
\[
p_j:=1-\Gamma_{jj}=\big(AA^*(I+AA^*)^{-1}\big)_{jj}.
\]
Therefore
\[
\sum_{\substack{|I|=|J|\\j\in I\cap J}}|\det A_{IJ}|^2=p_j^2\,Z .
\]
Since $0\le AA^*(I+AA^*)^{-1}\le AA^*$ in the sense of quadratic forms, Lemma~\ref{I:lem:sums}(3) gives
\[
0\le p_j\le(AA^*)_{jj}=\eps_j\sum_{l\ne j}\frac{\eps_l}{|z_{jl}|^2}\le Cs^2\log\frac1s .
\]

\emph{Step 3: Conclusion.} Every pair $(I,J)$ with $I\cap J\ne\emptyset$ occurs in Step~2 for some $j$, and $N\le Cs^{-2}$. Hence the sum in the lemma is at most
\[
Z\sum_{j=1}^Np_j^2\le Z\cdot Cs^{-2}\cdot s^4\Big(\log\frac1s\Big)^2=C\,s^2\Big(\log\frac1s\Big)^2Z .\qedhere
\]
\end{proof}

\section{A two-component Coulomb gas}\label{sec:gas}

We keep the notation of Section~\ref{sec:det}. In this section we replace the sums $Z$ and $P$, up to relative errors that tend to $0$, by the values at two points of a function $\Xi$ that has a representation by Gaussian expectations. If we regard $\sigma\in\Z^N$ as a distribution of charges $\sigma_j$ at the points $z_j$, then $\Xi(0)$ is the partition function of a neutral Coulomb gas on the grid. That such a gas with charges $\pm1$ can be solved at one special temperature by means of Cauchy's determinant is due to Gaudin \cite{Gau85} and Cornu--Jancovici \cite{CJ87}.

\subsection{Cauchy's determinant and the energy matrix}\label{I:ssec:energy}

The minors $\det A_{IJ}$ with $I\cap J=\emptyset$ are computed by the following formula of Cauchy.

\begin{result}[Cauchy; see {\cite[(2.7)]{Kra99}}]\label{I:res:cauchy}
Let $n\ge1$ and let $x_1,\dots,x_n,y_1,\dots,y_n\in\C$ be such that $x_j\ne y_l$ for all $j,l$. Then
\[
\det\Big(\frac1{x_j-y_l}\Big)_{j,l=1}^n=\frac{\prod_{j<l}(x_j-x_l)(y_l-y_j)}{\prod_{j,l}(x_j-y_l)}.
\]
\end{result}

Let $I,J\subset\{1,\dots,N\}$ with $|I|=|J|$ and $I\cap J=\emptyset$, and put $\sigma:=1_I-1_J\in\{-1,0,1\}^N$, i.e., $\sigma_j=1$ for $j\in I$, $\sigma_j=-1$ for $j\in J$ and $\sigma_j=0$ otherwise. Since $A_{jl}=\sqrt{\eps_j\eps_l}/(z_j-z_l)$ for $j\in I$ and $l\in J$, Result~\ref{I:res:cauchy} gives
\begin{equation}\label{I:eq:cauchy}
|\det A_{IJ}|^2=\prod_{j=1}^N\eps_j^{|\sigma_j|}\prod_{j<l}|z_{jl}|^{2\sigma_j\sigma_l}\qquad(\eps_j^0:=1).
\end{equation}
Indeed, $\sigma_j\sigma_l=1$ if $j$ and $l$ both belong to $I$ or both belong to $J$, and $\sigma_j\sigma_l=-1$ if one of them belongs to $I$ and the other to $J$.

Let $\mathsf C$ be the real symmetric $N\times N$ matrix with the entries
\[
\mathsf C_{jl}:=-\log|z_{jl}|\quad(j\ne l),\qquad\mathsf C_{jj}:=-\log\frac s2 .
\]
We need a positivity property of $\mathsf C$ and of a modification of $\mathsf C$ in which one diagonal entry is changed. It is an instance of the well-known fact that the logarithmic energy of a signed measure of total mass $0$ is nonnegative; see \cite[Lemma~I.1.8]{ST97}. We include a proof for the case at hand. We write $\mathbf 1$ for the vector with all entries equal to $1$.

\begin{lemma}\label{I:lem:pos}
Let $n\ge1$, let $\xi_1,\dots,\xi_n\in\C$, and let $t_1,\dots,t_n>0$ be such that $|\xi_j-\xi_l|\ge t_j+t_l$ for all $j\ne l$. Let $\mathsf E$ be the real symmetric $n\times n$ matrix with the entries $\mathsf E_{jl}:=-\log|\xi_j-\xi_l|$ for $j\ne l$ and $\mathsf E_{jj}:=-\log t_j$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $c^T\mathsf Ec>0$ for every $c\in\R^n\setminus\{0\}$ with $\sum_jc_j=0$.
\item There is $R_1>0$ such that the matrix $\mathsf E+R\,\mathbf 1\mathbf 1^T$ is positive definite for every $R\ge R_1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) \emph{Step 1: $\mathsf E$ is a matrix of mutual energies.} Let $m_j$ be the uniform probability measure on the circle $\{|x-\xi_j|=t_j\}$, and let
\[
\phi_j(x):=\int-\log|x-y|\,dm_j(y)=-\log\max(|x-\xi_j|,t_j)\qquad(x\in\C).
\]
We claim that $\int\phi_j\,dm_l=\mathsf E_{jl}$ for all $j,l$. For $l=j$ this holds because $\phi_j=-\log t_j$ on the circle $\{|x-\xi_j|=t_j\}$. Let $l\ne j$. On the circle $\{|x-\xi_l|=t_l\}$ we have $|x-\xi_j|\ge|\xi_j-\xi_l|-t_l\ge t_j$, so $\phi_j=-\log|x-\xi_j|$ there. Since $|x-\xi_j|\ge t_j>0$ on $\Dbar(\xi_l,t_l)$, the function $\log|x-\xi_j|$ is harmonic on a neighborhood of this disk. By the mean value property, $\int\phi_j\,dm_l=-\log|\xi_l-\xi_j|$. This proves the claim. Thus, for $c\in\R^n$ with $\sum_jc_j=0$ and
\[
\nu:=\sum_jc_jm_j,\qquad\phi:=\sum_jc_j\phi_j,
\]
we have $c^T\mathsf Ec=\int\phi\,d\nu$.

\emph{Step 2: The energy is a Dirichlet integral.} The function $\phi$ is Lipschitz. Since $\sum_jc_j=0$, for large $|x|$ we have
\[
\phi(x)=-\sum_jc_j\log\Big|1-\frac{\xi_j}x\Big|=O\Big(\frac1{|x|}\Big),\qquad|\nabla\phi(x)|=\Big|\sum_jc_j\Big(\frac{x-\xi_j}{|x-\xi_j|^2}-\frac x{|x|^2}\Big)\Big|=O\Big(\frac1{|x|^2}\Big).
\]
Let $\psi$ be a real Lipschitz function on $\C$ with compact support. The function $\phi_j$ is constant on $D(\xi_j,t_j)$, and $\phi_j=-\log|x-\xi_j|$ outside this disk. In polar coordinates $x=\xi_j+te^{i\theta}$ we get
\[
\int_\C\nabla\phi_j\cdot\nabla\psi\,dA=-\int_0^{2\pi}\int_{t_j}^\infty\frac1t\,\frac{\partial}{\partial t}\psi(\xi_j+te^{i\theta})\,t\,dt\,d\theta=\int_0^{2\pi}\psi(\xi_j+t_je^{i\theta})\,d\theta=2\pi\int\psi\,dm_j .
\]
Hence
\begin{equation}\label{I:eq:weak}
\int_\C\nabla\phi\cdot\nabla\psi\,dA=2\pi\int\psi\,d\nu .
\end{equation}
Let $\chi\in C_c^\infty(\C)$ with $0\le\chi\le1$, $\chi=1$ on $D(0,1)$ and $\chi=0$ outside $D(0,2)$, and for $r>0$ put $\chi_r(x):=\chi(x/r)$. For large $r$ we have $\chi_r=1$ on the support of $\nu$, and \eqref{I:eq:weak} with $\psi:=\chi_r\phi$ gives
\[
\int_\C\chi_r|\nabla\phi|^2\,dA+\int_\C\phi\,\nabla\phi\cdot\nabla\chi_r\,dA=2\pi\int\phi\,d\nu .
\]
Since $|\nabla\chi_r|=O(1/r)$ and $\nabla\chi_r$ vanishes outside $\{r\le|x|\le2r\}$, a set of area $3\pi r^2$, the second integral is $O(r^{-1}\cdot r^{-2}\cdot r^{-1}\cdot r^2)=O(r^{-2})$. Letting $r\to\infty$, we obtain
\[
c^T\mathsf Ec=\int\phi\,d\nu=\frac1{2\pi}\int_\C|\nabla\phi|^2\,dA\ge0 .
\]

\emph{Step 3: Strict positivity.} Suppose that $c^T\mathsf Ec=0$. Then $\nabla\phi=0$ almost everywhere, and \eqref{I:eq:weak} gives $\int\psi\,d\nu=0$ for every real Lipschitz function $\psi$ with compact support. Hence $\nu=0$. Since $|\xi_j-\xi_l|\ge t_j+t_l$, any two of the circles $\{|x-\xi_j|=t_j\}$ have at most one point in common. Therefore each circle contains an arc that does not meet the others, and $\nu=0$ gives $c_j=0$ for every $j$. This proves (1).

(2) If $n=1$, then the matrix is the number $-\log t_1+R$, which is positive for large $R$. Let $n\ge2$. By (1) and compactness,
\[
\mu:=\min\big\{c^T\mathsf Ec:c\in\R^n,\ \textstyle\sum_jc_j=0,\ |c|=1\big\}>0 .
\]
Every $x\in\R^n$ can be written as $x=c+t\mathbf 1$ with $\sum_jc_j=0$ and $t\in\R$. Since $\mathbf 1^Tx=tn$,
\[
x^T(\mathsf E+R\,\mathbf 1\mathbf 1^T)x\ge\mu|c|^2-2|t|\,|c|\,|\mathsf E\mathbf 1|+t^2\big(Rn^2-|\mathbf 1^T\mathsf E\mathbf 1|\big).
\]
If $\mu(Rn^2-|\mathbf 1^T\mathsf E\mathbf 1|)>|\mathsf E\mathbf 1|^2$, then the right side is a positive definite quadratic form in $(|c|,|t|)$, and so it is positive for $x\ne0$. This holds for all sufficiently large $R$, which proves (2).
\end{proof}

By \eqref{I:eq:gridsize}, Lemma~\ref{I:lem:pos} applies to $\mathsf C$, with $\xi_j=z_j$ and $t_j=s/2$ for all $j$. Hence there is $R_1=R_1(s)$ such that, for every $R\ge R_1$, there exists a centered Gaussian vector $Y=Y^{(R)}$ in $\R^N$ with the covariance matrix $2(\mathsf C+R\,\mathbf 1\mathbf 1^T)$. We write $\EE$ for the expectation. For $\sigma\in\Z^N$ we write $\sigma\cdot Y:=\sum_j\sigma_jY_j$; then
\begin{equation}\label{I:eq:char}
\EE\,e^{i\sigma\cdot Y}=\exp\Big(-\sigma^T\mathsf C\sigma-R\Big(\sum_j\sigma_j\Big)^2\Big).
\end{equation}

\subsection{The function \texorpdfstring{$\Xi$}{Xi}}\label{I:ssec:Xi}

For $n\in\Z_{\ge0}$ and $\zeta\ge0$ let
\[
I_n(2\zeta)=\sum_{m\ge0}\frac{\zeta^{2m+n}}{m!\,(m+n)!}
\]
be the modified Bessel function. Multiplying the power series of $e^{\zeta e^{it}}$ and $e^{\zeta e^{-it}}$, we get the absolutely convergent expansion (see \cite[10.35.1]{DLMF})
\begin{equation}\label{I:eq:bessel}
e^{2\zeta\cos t}=\sum_{n\in\Z}I_{|n|}(2\zeta)\,e^{int}\qquad(t\in\R).
\end{equation}
Put $c_n(\zeta):=I_n(2\zeta)/I_0(2\zeta)$. Since $(m+n)!\ge m!\,n!$,
\begin{equation}\label{I:eq:cn}
c_0(\zeta)=1,\qquad0\le c_n(\zeta)\le\frac{\zeta^n}{n!}\qquad(n\ge0).
\end{equation}
By \eqref{I:eq:bessel}, $c_1(\zeta)$ is the mean of $\cos t$ with respect to the probability measure on $[0,2\pi]$ whose density is proportional to $e^{2\zeta\cos t}$. The derivative of this mean with respect to $\zeta$ is twice the variance of $\cos t$, which is positive. As $\zeta\to\infty$, these measures concentrate at the points where $\cos t=1$. Hence $c_1$ is strictly increasing on $[0,\infty)$, $c_1(0)=0$, $c_1<1$, and $c_1(\zeta)\to1$ as $\zeta\to\infty$.

Let $s$ be so small that $2Ms<1$. Then $0\le2\eps_j/s\le2Ms<1$, and we can define $\zeta_j\ge0$ by
\begin{equation}\label{I:eq:zeta}
c_1(\zeta_j)=\frac{2\eps_j}s\qquad(1\le j\le N).
\end{equation}
We fix $s_0\in(0,\frac12)$, which depends only on $M$, such that $2Ms_0\le c_1(\frac12)$, and from now on we assume that $0<s<s_0$. Then $\zeta_j\le\frac12$. For $0\le\zeta\le\frac12$ we have $I_1(2\zeta)\ge\zeta$ and $I_0(2\zeta)\le I_0(1)\le\sum_{m\ge0}4^{-m}\le2$, so $c_1(\zeta)\ge\zeta/2$. Therefore
\begin{equation}\label{I:eq:zetabound}
0\le\zeta_j\le\min\big(\tfrac12,4Ms\big)\qquad(1\le j\le N).
\end{equation}

For $\sigma\in\Z^N$ and $\vt\in\R^N$ we define
\[
\omega(\sigma):=e^{-\sigma^T\mathsf C\sigma}\prod_{j=1}^Nc_{|\sigma_j|}(\zeta_j)\ge0,\qquad\Xi(\vt):=\sum_{\substack{\sigma\in\Z^N\\\sum_j\sigma_j=0}}\omega(\sigma)\,e^{i\sigma\cdot\vt}.
\]
We call $\sigma\in\Z^N$ \emph{neutral} if $\sum_j\sigma_j=0$. The next lemma contains the Gaussian representation of $\Xi$.

\begin{lemma}\label{I:lem:gauss}
Let $0<s<s_0$ and $\vt\in\R^N$, and put
\[
G_j(t):=\frac{e^{2\zeta_j\cos t}}{I_0(2\zeta_j)}>0\qquad(t\in\R,\ 1\le j\le N).
\]
Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The series defining $\Xi(\vt)$ converges absolutely.
\item $\displaystyle\Xi(\vt)=\lim_{R\to\infty}\EE\prod_{j=1}^NG_j\big(Y_j^{(R)}+\vt_j\big)$.
\item Let $\mathcal F\subset\{1,\dots,N\}$, let $m\in\{1,\dots,N\}\setminus\mathcal F$ and let $n\in\Z$. Then
\[
\lim_{R\to\infty}\EE\Big[e^{inY_m^{(R)}}\prod_{j\in\mathcal F}G_j\big(Y_j^{(R)}\big)\Big]=\sum_\sigma e^{-\sigma^T\mathsf C\sigma}\prod_{j\in\mathcal F}c_{|\sigma_j|}(\zeta_j),
\]
where $\sigma$ runs through the neutral vectors in $\Z^N$ with $\sigma_m=n$ and $\sigma_j=0$ for $j\notin\mathcal F\cup\{m\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \eqref{I:eq:bessel}, $G_j(t)=\sum_{n\in\Z}c_{|n|}(\zeta_j)e^{int}$, and $\sum_{n\in\Z}c_{|n|}(\zeta_j)=e^{2\zeta_j}/I_0(2\zeta_j)<\infty$. Hence
\begin{equation}\label{I:eq:summable}
\sum_{\sigma\in\Z^N}\prod_{j=1}^Nc_{|\sigma_j|}(\zeta_j)=\prod_{j=1}^N\frac{e^{2\zeta_j}}{I_0(2\zeta_j)}<\infty .
\end{equation}

(1) If $\sigma$ is neutral, then $e^{-\sigma^T\mathsf C\sigma}\le1$ by Lemma~\ref{I:lem:pos}(1). So (1) follows from \eqref{I:eq:summable}.

(2) Let $R\ge R_1$. We expand the product into an absolutely convergent series. By \eqref{I:eq:summable} and Fubini's theorem we may take the expectation term by term, and \eqref{I:eq:char} gives
\[
\EE\prod_{j=1}^NG_j(Y_j+\vt_j)=\sum_{\sigma\in\Z^N}\Big(\prod_{j=1}^Nc_{|\sigma_j|}(\zeta_j)\Big)e^{i\sigma\cdot\vt}\exp\Big(-\sigma^T\mathsf C\sigma-R\Big(\sum_j\sigma_j\Big)^2\Big).
\]
Since $\mathsf C+R\,\mathbf 1\mathbf 1^T$ is positive definite, the last exponential is at most $1$. Thus the terms are bounded by the terms of the convergent series \eqref{I:eq:summable}, which do not depend on $R$. As $R\to\infty$, the terms with $\sum_j\sigma_j\ne0$ tend to $0$, and the terms with neutral $\sigma$ do not depend on $R$. Now (2) follows from the dominated convergence theorem.

(3) The proof is the same: we expand $\prod_{j\in\mathcal F}G_j(Y_j)$, and the factor $e^{inY_m}$ adds the entry $\sigma_m=n$ to each $\sigma$.
\end{proof}

Next we compare $\omega$ with the minors of $A$. Let $\sigma\in\{-1,0,1\}^N$ be neutral, and let $I:=\{j:\sigma_j=1\}$ and $J:=\{j:\sigma_j=-1\}$. Then $|I|=|J|$ and $I\cap J=\emptyset$. By the definition of $\mathsf C$,
\[
e^{-\sigma^T\mathsf C\sigma}=\prod_{j=1}^N\Big(\frac s2\Big)^{\sigma_j^2}\prod_{j<l}|z_{jl}|^{2\sigma_j\sigma_l},
\]
and $c_1(\zeta_j)\cdot\frac s2=\eps_j$ by \eqref{I:eq:zeta}. Hence \eqref{I:eq:cauchy} gives
\begin{equation}\label{I:eq:omegadet}
\omega(\sigma)=\prod_{j=1}^N\eps_j^{|\sigma_j|}\prod_{j<l}|z_{jl}|^{2\sigma_j\sigma_l}=|\det A_{IJ}|^2 .
\end{equation}
Moreover $\Xi(0)\ge\omega(0)=1$.

\begin{lemma}\label{I:lem:multi}
There is a constant $C$, which depends only on $R_0$, $M$ and $w$, such that for $0<s<s_0$ the sum of $\omega(\sigma)$ over all neutral $\sigma\in\Z^N$ with $|\sigma_j|\ge2$ for some $j$ is at most $C\sqrt s\,\Xi(0)$.
\end{lemma}

\begin{proof}
Fix $m\in\{1,\dots,N\}$. For $n\in\Z$ let $S_n$ be the sum of $\omega(\sigma)$ over all neutral $\sigma$ with $\sigma_m=n$. By Lemma~\ref{I:lem:gauss}(3),
\begin{equation}\label{I:eq:Sn}
S_n=c_{|n|}(\zeta_m)\lim_{R\to\infty}\EE\Big[e^{inY_m}\prod_{j\ne m}G_j(Y_j)\Big].
\end{equation}

\emph{Step 1: Charges $|n|\ge3$.} Since $G_j>0$ and $c_0=1$, the limit in \eqref{I:eq:Sn} has modulus at most $\lim_R\EE\prod_{j\ne m}G_j(Y_j)=S_0\le\Xi(0)$. Hence, by \eqref{I:eq:cn} and \eqref{I:eq:zetabound},
\begin{equation}\label{I:eq:three}
\sum_{|n|\ge3}S_n\le2\sum_{n\ge3}\frac{\zeta_m^n}{n!}\,\Xi(0)\le C\zeta_m^3\,\Xi(0)\le Cs^3\,\Xi(0).
\end{equation}

\emph{Step 2: Near and far points.} Now let $n=\pm2$, and put $\ell:=s^{3/4}$. Since $s<1$, we have $\ell>s$. We call an index $j\ne m$ \emph{far} if $|z_{mj}|\ge\ell+s/2$, and \emph{near} otherwise. If $j$ is near, then $Q_j\subset D(z_m,3\ell)$. Hence there are at most $9\pi(\ell/s)^2$ near indices. Since $1\le I_0(2\zeta)\le e^{2\zeta}$, we have $|\log G_j|\le4\zeta_j\le Cs$ by \eqref{I:eq:zetabound}. Therefore
\[
\Big|\log\prod_{j\text{ near}}G_j\Big|\le C\Big(\frac\ell s\Big)^2s=C\,\frac{\ell^2}s=C\sqrt s,\qquad\text{so}\qquad\Big|\prod_{j\text{ near}}G_j-1\Big|\le C\sqrt s .
\]
It follows that
\begin{equation}\label{I:eq:nearfar}
\Big|\EE\Big[e^{inY_m}\prod_{j\ne m}G_j(Y_j)\Big]\Big|\le\Big|\EE\Big[e^{inY_m}\prod_{j\text{ far}}G_j(Y_j)\Big]\Big|+C\sqrt s\;\EE\prod_{j\text{ far}}G_j(Y_j).
\end{equation}

\emph{Step 3: The first term on the right of \eqref{I:eq:nearfar}.} Let $\mathcal F$ be the set of far indices. Let $\mathsf C'$ be the matrix with the index set $\{m\}\cup\mathcal F$ that is obtained from $\mathsf C$ by restriction and by replacing the entry $\mathsf C_{mm}=-\log(s/2)$ by $-\log\ell$. Lemma~\ref{I:lem:pos} applies to $\mathsf C'$, with $t_m=\ell$ and $t_j=s/2$ for $j\in\mathcal F$, because $|z_{mj}|\ge\ell+s/2$ for $j\in\mathcal F$ and $|z_{jl}|\ge s$ for $j\ne l$. Hence there is $R_2$, which depends on $s$ and $m$, such that for $R\ge R_2$ there exists a centered Gaussian vector $Y'=(Y'_j)_{j\in\{m\}\cup\mathcal F}$ with the covariance matrix $2(\mathsf C'+R\,\mathbf 1\mathbf 1^T)$.

Let $R\ge\max(R_1,R_2)$. We expand the product over $\mathcal F$ and take the expectation term by term, as in the proof of Lemma~\ref{I:lem:gauss}. Each term contains a vector $\sigma$ with index set $\{m\}\cup\mathcal F$ and $\sigma_m=n$, and
\[
\sigma^T\mathsf C\sigma=\sigma^T\mathsf C'\sigma+n^2\Big(-\log\frac s2+\log\ell\Big),\qquad\text{i.e.,}\qquad e^{-\sigma^T\mathsf C\sigma}=\Big(\frac s{2\ell}\Big)^{n^2}e^{-\sigma^T\mathsf C'\sigma}.
\]
The factor $(s/2\ell)^{n^2}=(s/2\ell)^4$ is the same for all terms. Summing the terms again, we get
\[
\EE\Big[e^{inY_m}\prod_{j\in\mathcal F}G_j(Y_j)\Big]=\Big(\frac s{2\ell}\Big)^4\EE\Big[e^{inY'_m}\prod_{j\in\mathcal F}G_j(Y'_j)\Big].
\]
The vectors $(Y'_j)_{j\in\mathcal F}$ and $(Y_j)_{j\in\mathcal F}$ have the same covariance matrix, and so the same law. Since $G_j>0$ and $(s/2\ell)^4=s/16$, we conclude that
\begin{equation}\label{I:eq:gain}
\Big|\EE\Big[e^{inY_m}\prod_{j\in\mathcal F}G_j(Y_j)\Big]\Big|\le\frac s{16}\;\EE\prod_{j\in\mathcal F}G_j(Y_j).
\end{equation}

\emph{Step 4: Conclusion.} By Lemma~\ref{I:lem:gauss}(3) with $n=0$, $\lim_R\EE\prod_{j\in\mathcal F}G_j(Y_j)$ is the sum of $\omega(\sigma)$ over the neutral $\sigma$ with $\sigma_j=0$ for $j\notin\mathcal F$; so it is at most $\Xi(0)$. By \eqref{I:eq:cn} and \eqref{I:eq:zetabound}, $c_2(\zeta_m)\le\zeta_m^2/2\le Cs^2$. Hence, by \eqref{I:eq:Sn}, \eqref{I:eq:nearfar} and \eqref{I:eq:gain},
\[
S_2+S_{-2}\le Cs^2\Big(\frac s{16}+C\sqrt s\Big)\Xi(0)\le Cs^{5/2}\,\Xi(0).
\]
Together with \eqref{I:eq:three} this shows that the sum of $\omega(\sigma)$ over the neutral $\sigma$ with $|\sigma_m|\ge2$ is at most $Cs^{5/2}\,\Xi(0)$. Summing over the $N\le Cs^{-2}$ indices $m$, we obtain the lemma.
\end{proof}

\begin{proposition}\label{prop:gas}
Let $\vt=(\vt_1,\dots,\vt_N)$ be the vector of the phases defined in Section~\ref{I:ssec:minors}. Then
\[
\Psi_\rho(w)=\lim_{s\to0}\frac{\Xi(\vt)}{\Xi(0)}.
\]
\end{proposition}

\begin{proof}
For $\theta\in\{\vt,0\}$ let $\Xi_1(\theta)$ be the sum of $\omega(\sigma)e^{i\sigma\cdot\theta}$ over the neutral $\sigma\in\{-1,0,1\}^N$. The map $(I,J)\mapsto1_I-1_J$ is a bijection from the set of pairs $(I,J)$ with $|I|=|J|$ and $I\cap J=\emptyset$ onto the set of these $\sigma$, and $\sigma\cdot\vt=\sum_{j\in I}\vt_j-\sum_{j\in J}\vt_j$. By \eqref{I:eq:omegadet}, $\Xi_1(\vt)$ and $\Xi_1(0)$ are therefore the parts of the sums $P$ and $Z$ that belong to the pairs with $I\cap J=\emptyset$. By Lemmas~\ref{I:lem:dbl} and~\ref{I:lem:multi} there are numbers $\eta_s$ with $\eta_s\to0$ as $s\to0$ such that
\[
|P-\Xi_1(\vt)|\le\eta_sZ,\quad|Z-\Xi_1(0)|\le\eta_sZ,\quad|\Xi(\vt)-\Xi_1(\vt)|\le\eta_s\Xi(0),\quad|\Xi(0)-\Xi_1(0)|\le\eta_s\Xi(0).
\]
The second and the fourth inequality give $|Z-\Xi(0)|\le\eta_s(Z+\Xi(0))$, so $Z/\Xi(0)\to1$. The first and the third give $|P-\Xi(\vt)|\le\eta_s(Z+\Xi(0))$. Since $|\Xi(\vt)|\le\Xi(0)$,
\[
\Big|\frac PZ-\frac{\Xi(\vt)}{\Xi(0)}\Big|\le\frac{|P-\Xi(\vt)|}Z+|\Xi(\vt)|\,\Big|\frac1Z-\frac1{\Xi(0)}\Big|\le\eta_s\Big(1+\frac{\Xi(0)}Z\Big)+\Big|\frac{\Xi(0)}Z-1\Big|\to0 .
\]
Now the proposition follows from Proposition~\ref{prop:det}.
\end{proof}

\section{Ginibre's inequality and the proof of Theorem \ref{thm:mono}}\label{sec:ginibre}

In this section we prove that the ratio $\Xi(\vt)/\Xi(0)$ does not increase when $\rho$ increases, and we complete the proof of Theorem~\ref{thm:mono}. The following lemma is a form of Ginibre's inequality \cite{Gin70}; its use for two-component gases goes back to Fr\"ohlich--Park \cite[Theorem~3.1]{FP78}. We include the proof, which is Ginibre's argument with two independent copies, because we need the inequality with the phases $\vt_j$.

\begin{lemma}\label{lem:ginibre}
Let $N\ge1$, let $Y$ be a centered Gaussian vector in $\R^N$, and let $\vt\in\R^N$. For $\zeta\in[0,\infty)^N$ put
\[
F(\zeta,\vt):=\EE\exp\Big(\sum_{j=1}^N2\zeta_j\cos(Y_j+\vt_j)\Big).
\]
Then $F(\zeta,\vt)/F(\zeta,0)$ is a nonincreasing function of each of the variables $\zeta_1,\dots,\zeta_N$.
\end{lemma}

\begin{proof}
Fix $m\in\{1,\dots,N\}$. Let $Y'$ be an independent copy of $Y$, and put $\alpha_j:=Y_j+\vt_j$ and $\beta_j:=Y'_j$. The functions $F(\cdot,\vt)$ and $F(\cdot,0)$ are positive, and since the cosine is bounded we may differentiate under the expectation. Using the independence of $Y$ and $Y'$, we get
\begin{align*}
\frac{\partial}{\partial\zeta_m}\log\frac{F(\zeta,\vt)}{F(\zeta,0)}
&=\frac{\EE\big[2\cos\alpha_m\,e^{\sum_j2\zeta_j\cos\alpha_j}\big]}{F(\zeta,\vt)}-\frac{\EE\big[2\cos\beta_m\,e^{\sum_j2\zeta_j\cos\beta_j}\big]}{F(\zeta,0)}\\
&=-\frac{2}{F(\zeta,\vt)F(\zeta,0)}\,\EE\Big[(\cos\beta_m-\cos\alpha_m)\exp\Big(\sum_{j=1}^N2\zeta_j(\cos\alpha_j+\cos\beta_j)\Big)\Big].
\end{align*}
Hence it suffices to show that the last expectation is nonnegative. Put
\[
x_j:=\frac{\alpha_j+\beta_j}2=\frac{Y_j+Y'_j}2+\frac{\vt_j}2,\qquad y_j:=\frac{\alpha_j-\beta_j}2=\frac{Y_j-Y'_j}2+\frac{\vt_j}2 .
\]
The vectors $Y+Y'$ and $Y-Y'$ are jointly Gaussian and centered. They have the same covariance matrix, and they are uncorrelated, because $\EE[(Y_j+Y'_j)(Y_l-Y'_l)]=\EE[Y_jY_l]-\EE[Y'_jY'_l]=0$. Hence they are independent. Consequently the vectors $x=(x_j)$ and $y=(y_j)$ are independent and have the same law. Since
\[
\cos\alpha_j+\cos\beta_j=2\cos x_j\cos y_j\qquad\text{and}\qquad\cos\beta_m-\cos\alpha_m=2\sin x_m\sin y_m,
\]
the expectation is equal to
\[
\EE\Big[2\sin x_m\sin y_m\exp\Big(\sum_{j=1}^N4\zeta_j\cos x_j\cos y_j\Big)\Big].
\]
We expand the exponential into a power series. The series is dominated by $\prod_je^{4\zeta_j}$, so we may take the expectation term by term. Since $x$ and $y$ are independent and have the same law, the expectation is equal to
\[
2\sum_{n\in\Z_{\ge0}^N}\Big(\prod_{j=1}^N\frac{(4\zeta_j)^{n_j}}{n_j!}\Big)\Big(\EE\Big[\sin x_m\prod_{j=1}^N\cos^{n_j}x_j\Big]\Big)^2\ge0 .
\]
This completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mono}]
Let $\rho$ and $\rho'$ be densities with $\rho\le\rho'$ almost everywhere, and let $w\in\C$. We choose $R_0$ and $M$ for both densities simultaneously, and we use the same squares $Q_1,\dots,Q_N$ for both. The points $z_j$, the phases $\vt_j$, the matrix $\mathsf C$, the number $R_1(s)$ and the vector $Y^{(R)}$ depend only on the grid and on $w$, and not on the density. Let $\eps_j,\zeta_j,\Xi_\rho$ and $\eps'_j,\zeta'_j,\Xi_{\rho'}$ be the objects of Sections~\ref{sec:det} and~\ref{sec:gas} for $\rho$ and for $\rho'$, respectively. Since $\rho\le\rho'$, we have $\eps_j\le\eps'_j$. As $c_1$ is strictly increasing, \eqref{I:eq:zeta} gives $\zeta_j\le\zeta'_j$ for every $j$.

Let $s$ be small and let $R\ge R_1(s)$. We apply Lemma~\ref{lem:ginibre} to $Y=Y^{(R)}$. In the quotient of the expectations in Lemma~\ref{I:lem:gauss}(2) for $\vt$ and for $0$ the factors $I_0(2\zeta_j)$ cancel, so this quotient is $F(\zeta,\vt)/F(\zeta,0)$. Increasing the variables from $\zeta_j$ to $\zeta'_j$ one at a time, we get
\[
0\le\frac{F(\zeta',\vt)}{F(\zeta',0)}\le\frac{F(\zeta,\vt)}{F(\zeta,0)}.
\]
Now we let $R\to\infty$. By Lemma~\ref{I:lem:gauss}(2), and since $\Xi_\rho(0)\ge1$ and $\Xi_{\rho'}(0)\ge1$, we obtain
\[
0\le\frac{\Xi_{\rho'}(\vt)}{\Xi_{\rho'}(0)}\le\frac{\Xi_\rho(\vt)}{\Xi_\rho(0)}.
\]
Finally, we let $s\to0$ and apply Proposition~\ref{prop:gas} to $\rho'$ and to $\rho$. This gives $0\le\Psi_{\rho'}(w)\le\Psi_\rho(w)$ and completes the proof.
\end{proof}

\section{Circle domains}\label{sec:circle}

In this section we fix the notation for circle domains, quote the results of \cite{Sar26} that are used in the rest of the paper, and explain how Result~\ref{res:main} is deduced from each of the main theorems of this paper, and how it implies the subadditivity of $\gamma$.

\subsection{Notations and conventions}\label{II:ssec:notation}

The notation introduced in Sections~\ref{sec:soft}--\ref{sec:ginibre} is local to those sections, except for $\C$, $\Chat$, $\gamma$, $dA$ and the definition of an admissible function for a compact set. From now on we use the following notation, which is that of \cite{Sar26}.

\begin{itemize}
\item For $z\in\C$ and $r>0$, $D(z,r)$ and $\Dbar(z,r)$ denote the open and the closed disk with center $z$ and radius $r$. We fix an integer $n\ge1$ and pairwise distinct points $z_1,\dots,z_n\in\C$. A vector $r=(r_1,\dots,r_n)\in(0,\infty)^n$ is said to be \emph{admissible} if $|z_j-z_k|>r_j+r_k$ for all $j\ne k$. Unless stated otherwise, we also fix an admissible $r$ and write
\[
D_j:=D(z_j,r_j),\qquad E:=\bigcup_{j=1}^n\Dbar_j,\qquad\Om:=\Chat\setminus E.
\]
A domain $\Om$ of this form is called a \emph{circle domain}. Thus $\infty\in\Om$ and $\partial\Om=\partial E=\bigcup_{j=1}^n\partial D_j$. When the radii vary, we write $E_r$ and $\Om_r$, and we attach the index $r$ to the objects associated with $\Om_r$.

\item Each circle $\partial D_j$ is oriented counterclockwise, i.e., as the boundary of $D_j$. For $\zeta\in\partial D_j$ let
\[
\tau(\zeta):=\frac{i(\zeta-z_j)}{r_j},\qquad\mathbf n(\zeta):=-i\tau(\zeta)=\frac{\zeta-z_j}{r_j}
\]
be the unit tangent vector in the direction of the orientation and the unit normal vector pointing into $\Om$. We write $ds$ for arc length; along $\partial E$ we have $d\zeta=\tau\,ds$.

\item For a function $F$ defined near a point $\zeta\in\partial E$, $\partial_nF(\zeta):=\frac{d}{dt}F(\zeta+t\,\mathbf n(\zeta))\big|_{t=0}$ is the derivative in the direction of $\Om$. A prime denotes the derivative of a holomorphic function.

\item For $\lambda\in(0,1]$ let
\[
U_\lambda:=\{z\in\Chat:|z-z_j|>\lambda r_j\text{ for all }j\}.
\]
Thus $U_1=\Om$, and $U_\lambda\subset U_\mu$ if $\mu\le\lambda$. If $\lambda<1$, then $U_\lambda$ is an open neighborhood of $\conj\Om$ in $\Chat$. The set $U_\lambda$ is connected, since it is the complement in $\Chat$ of finitely many pairwise disjoint closed disks. Holomorphy and real-analyticity near the point $\infty$ always refer to the coordinate $1/z$. We put
\[
\lambda_0:=\max_{i\ne j}\frac{r_i}{|z_i-z_j|-r_j}\quad\text{if }n\ge2,\qquad\lambda_0:=0\quad\text{if }n=1.
\]
Then $\lambda_0<1$, because $r_i+r_j<|z_i-z_j|$ for $i\ne j$.
\end{itemize}

\subsection{The functions \texorpdfstring{$S$, $L$, $q$, $H$ and $\Psi_\Om$}{S, L, q, H and Psi}}\label{II:ssec:kernels}

We recall the coordinates of \cite[Section~2.2]{Sar26}. Let $\cH:=\bigoplus_{j=1}^n\ell^2(\N)$. We write its elements as $c=(c_{j,k})_{1\le j\le n,\,k\ge1}$, and we put $x^Ty:=\sum_{j,k}x_{j,k}\,y_{j,k}$ for $x,y\in\cH$. For $z\in\Chat\setminus\{z_1,\dots,z_n\}$ let
\[
\varphi_{j,k}(z):=r_j^{k-1/2}(z-z_j)^{-k},\qquad\Phi(z):=(\varphi_{j,k}(z))_{j,k}.
\]
Since $|\varphi_{j,k}(z)|=r_j^{-1/2}(r_j/|z-z_j|)^k$, we have $\Phi(z)\in\cH$ for $z\in\Om$; moreover, $\Phi(\infty)=0$. For $i\ne j$ and $k,l\ge1$ put
\begin{equation}\label{II:eq:Kentries}
(K_{ji})_{lk}:=(-1)^{l-1}\binom{k+l-2}{l-1}\frac{r_i^{k-1/2}\,r_j^{l-1/2}}{(z_j-z_i)^{k+l-1}}.
\end{equation}
These numbers are the coefficients in the expansion of $\varphi_{i,k}$ on another disk: for $i\ne j$ and $\zeta\in\Dbar_j$ we have $\varphi_{i,k}(\zeta)=\sum_{l\ge1}(K_{ji})_{lk}\,r_j^{1/2-l}(\zeta-z_j)^{l-1}$; see \cite[(2.2)]{Sar26}. Put $K_{jj}:=0$, and let $\cK$ be the operator on $\cH$ with blocks $K_{ji}$, i.e., $(\cK c)_j:=\sum_{i\ne j}K_{ji}c_i$. For an operator $\mathcal A$ on $\cH$ we write $\mathcal A^T$ for the transposed operator, $\conj{\mathcal A}$ for the operator with the complex conjugate matrix entries, and $\mathcal A^*=\conj{\mathcal A}^{\,T}$ for the adjoint. By \cite[Lemma~2.1]{Sar26}, $\cK$ is bounded. We put
\[
\cB:=I+\cK^*\cK.
\]
Since $\cB\ge I$ and $I+\cK\cK^*\ge I$, both of these operators are invertible. The kernels $S$ and $L$ below are defined by means of $\cK$, and we shall compute with them by the following rules.

\begin{result}[{\cite[Lemma~2.1 and~(2.6)]{Sar26}}]\label{res:laurent}
Let $\cK$ and $\cB$ be as above. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\cK$ is a Hilbert--Schmidt operator, $\cK^T=-\cK$, and $\conj{\cK}=-\cK^*$.
\item $\conj{\cB}=\cB^T=I+\cK\cK^*$, $(\cK\cB^{-1})^T=-\cK\cB^{-1}$, and $\conj{\cK\cB^{-1}}=-\cK^*(I+\cK\cK^*)^{-1}$.
\end{enumerate}
\end{result}

For $w\in\Om\setminus\{\infty\}$ we define, as in \cite[(2.7)]{Sar26},
\begin{equation}\label{II:eq:SL}
S(z,w):=\Phi(z)^T\cB^{-1}\conj{\Phi(w)},\qquad L(z,w):=\frac1{z-w}-\Phi(z)^T\,\conj{\cK\cB^{-1}}\,\Phi(w).
\end{equation}
The function $S$ is the \emph{Szeg\H{o} kernel} of $\Om$: if $G$ is holomorphic on $\Om$ and continuous on $\conj\Om$, and if $G(\infty)=0$, then $G(w)=\frac1{2\pi}\int_{\partial E}G\,\conj{S(\cdot,w)}\,ds$; see \cite[Lemma~2.3 and Proposition~2.4]{Sar26}. The function $L$ is the \emph{Garabedian kernel} of $\Om$. The following result contains the properties of the two kernels on which Section~\ref{sec:hopf} is based.

\begin{result}[{\cite[Section~2.3 and Proposition~2.4]{Sar26}}]\label{res:kernels}
Let $w\in\Om\setminus\{\infty\}$, and let $\lambda\in(\lambda_0,1)$ be such that $\lambda>r_j/|w-z_j|$ for every $j$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The functions $S(\cdot,w)$ and $L(\cdot,w)-1/(\cdot-w)$ are holomorphic on $U_\lambda$ and vanish at $\infty$. In particular, $L(\cdot,w)$ has a simple pole at $w$, with residue $1$, and no other pole in $U_\lambda$.
\item $S(z,w)=\conj{S(w,z)}$ for all $z\in\Om\setminus\{\infty\}$, and $L(z,w)=-L(w,z)$ for all $z\in\Om\setminus\{w,\infty\}$.
\item For every $\zeta\in\partial E$,
\begin{equation}\label{II:eq:SLbdry}
\conj{S(\zeta,w)}=i\,L(\zeta,w)\,\tau(\zeta).
\end{equation}
\end{enumerate}
\end{result}

Next, let $v\in\cH$ be the vector with entries $v_{j,1}:=r_j^{1/2}$ and $v_{j,k}:=0$ for $k\ge2$, and define, as in \cite[(2.9)]{Sar26},
\begin{equation}\label{II:eq:qH}
H(z):=\Phi(z)^T\cB^{-1}v,\qquad q(z):=1+\Phi(z)^T\,\conj{\cK\cB^{-1}v}.
\end{equation}
We need the relation of $q$ and $H$ to the kernels $L$ and $S$, their boundary values, and their dependence on the radii.

\begin{result}[{\cite[Section~2.4 and Lemma~2.5]{Sar26}}]\label{res:qH}
Let $q$ and $H$ be defined by \eqref{II:eq:qH}. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $\lambda\in(\lambda_0,1)$, the functions $q$ and $H$ are holomorphic on $U_\lambda$. Moreover, $q(\infty)=1$ and $H(\infty)=0$.
\item Let $\mu\in(\lambda_0,1)$. Then, as $a\to\infty$, $\conj a\,S(z,a)\to H(z)$ locally uniformly on $U_\mu$, and $-a\,L(z,a)\to q(z)$ locally uniformly on $U_\mu\setminus\{\infty\}$.
\item For every $\zeta\in\partial E$,
\begin{equation}\label{II:eq:qHbdry}
\conj{H(\zeta)}=-i\,q(\zeta)\,\tau(\zeta),\qquad\conj{q(\zeta)}=-i\,H(\zeta)\,\tau(\zeta).
\end{equation}
\item Let $r^0$ be admissible. Then there exist $\lambda\in(0,1)$ and a neighborhood $\cV$ of $r^0$ in $\R^n$, consisting of admissible vectors, such that, with $U:=\{z\in\Chat:|z-z_j|>\lambda r^0_j\text{ for all }j\}$, the functions $(r,z)\mapsto H_r(z)$ and $(r,z)\mapsto q_r(z)$ are real-analytic on $\cV\times U$ and holomorphic in $z\in U$.
\end{enumerate}
\end{result}

The kernels $S$ and $L$ also depend real-analytically on the radii \cite[Proposition~2.4]{Sar26}. We put
\[
\Psi_\Om:=|q|^2-|H|^2.
\]
By part~(4) of Result~\ref{res:qH}, for fixed $w\in\C$ the function $r\mapsto\Psi_{\Om_r}(w)$ is real-analytic on the set of all admissible $r$ with $w\in\Om_r$. The next result relates $q$, $H$ and $\Psi_\Om$ to analytic capacity. We shall divide by $\Psi_\Om(w)$, and for this we need its positivity. Recall that an \emph{Ahlfors function} of $E$ is an admissible function $f$ for $E$ with $f'(\infty)=\gamma(E)$.

\begin{result}[{\cite[Lemmas~2.5 and~2.8]{Sar26}}]\label{res:Psi}
Let $q$, $H$ and $\Psi_\Om$ be as above. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The function $q$ has no zeros on $\conj\Om$, and $f:=H/q$ is an Ahlfors function of $E$.
\item $\gamma(E)=\lim_{z\to\infty}zH(z)$, and $r\mapsto\gamma(E_r)$ is a real-analytic function on the set of admissible vectors.
\item $\Psi_\Om>0$ on $\Om$, and $\Psi_\Om=0$ on $\partial E$.
\end{enumerate}
\end{result}

Part~(1) rests on a theorem of Bell on the zeros of the Szeg\H{o} and Garabedian kernels, namely \cite[Theorem~13.1]{Bel16}, quoted in \cite[Result~2.7]{Sar26}. Parts~(2) and~(3) are deduced from part~(1) in \cite{Sar26}, and so they rest on Bell's theorem as well.

\subsection{The derivatives with respect to the radii}\label{II:ssec:variation}

We now recall the functions that occur in Theorem~\ref{thm:hopf}.

\begin{definition}[{\cite[Definition~3.2]{Sar26}}]\label{def:FGK}
Let $w\in\Om\setminus\{\infty\}$, and let $\lambda$ be as in Result~\ref{res:kernels}. For $z\in U_\lambda\setminus\{w\}$ we define
\begin{equation}\label{II:eq:FGL}
\begin{aligned}
F_w(z)&:=\conj{q(w)}\,L(z,w)-H(w)\,S(z,w),\qquad G_w(z):=q(w)\,S(z,w)-\conj{H(w)}\,L(z,w),\\
\Lambda_w(z)&:=q(z)\,F_w(z)+H(z)\,G_w(z),
\end{aligned}
\end{equation}
and for $\zeta\in\partial E$ we define
\[
K_w(\zeta):=-2\re\Big[\big(q(\zeta)\,F_w'(\zeta)-q'(\zeta)\,F_w(\zeta)\big)\,\tau(\zeta)^2\Big].
\]
\end{definition}

By part~(1) of Result~\ref{res:kernels} and part~(1) of Result~\ref{res:qH}, the functions $F_w$, $G_w$ and $\Lambda_w$ are holomorphic on $U_\lambda\setminus\{w\}$ and have at most a simple pole at $w$, with residues $\conj{q(w)}$, $-\conj{H(w)}$ and $\Psi_\Om(w)$, respectively; moreover, $F_w(\infty)=G_w(\infty)=0$. The following result expresses the derivative of $\Psi_\Om(w)$ with respect to a radius as an integral of $K_w$; we shall use it to deduce Result~\ref{res:main} from lower bounds for $K_w$.

\begin{result}[{\cite[Corollary~3.3]{Sar26}}]\label{res:variation}
Let $w\in\Om\setminus\{\infty\}$, and let $F_w$, $G_w$, $\Lambda_w$ and $K_w$ be as in Definition~\ref{def:FGK}. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For each $j\in\{1,\dots,n\}$, the quantity $\Psi_\Om(w)$, regarded as a function of $r_j$ with the centers and the other radii fixed, is differentiable, and
\[
\frac{\partial\Psi_\Om(w)}{\partial r_j}=-\frac1{2\pi}\int_{\partial D_j}K_w\,ds.
\]
\item On $\partial E$ we have
\begin{equation}\label{II:eq:FGbdry}
\conj{F_w}=iG_w\tau,\qquad\conj{G_w}=iF_w\tau,\qquad\Lambda_w\tau\in\R,
\end{equation}
and
\begin{equation}\label{II:eq:Kw2}
K_w=-\Big[\big(qF_w'-q'F_w\big)+\big(HG_w'-H'G_w\big)\Big]\tau^2.
\end{equation}
\end{enumerate}
\end{result}

The differentiability in part~(1) is contained in part~(4) of Result~\ref{res:qH}. The function $\Psi_\Om$ is related to the change of $\gamma$ in two ways. The first is the Hadamard formula for $\gamma$, which is used in the deduction quoted in Result~\ref{res:deduce} below.

\begin{result}[{\cite[Corollary~3.4]{Sar26}}]\label{res:hadamard}
For each $j\in\{1,\dots,n\}$,
\[
\frac{\partial\gamma(E)}{\partial r_j}=\frac1{4\pi}\int_{\partial D_j}\partial_n\Psi_\Om\,ds.
\]
\end{result}

The second is the following expansion due to Smith, which we shall use in the proof of Corollary~\ref{cor:first}. It says that $\Psi_\Om(w)$ is the rate at which $\gamma$ increases when a small disk centered at $w$ is added to $E$.

\begin{result}[Smith, {\cite[Theorems~2.2 and~3.1]{Smi74}}]\label{II:res:smith}
Let $w\in\Om\setminus\{\infty\}$. Then
\[
\gamma\big(E\cup\Dbar(w,\varepsilon)\big)=\gamma(E)+\varepsilon\,\Psi_\Om(w)+O(\varepsilon^2)\qquad(\varepsilon\to0^+).
\]
\end{result}

The expansion is \cite[Theorem~2.2]{Smi74}, and the formula for the coefficient of $\varepsilon$ is \cite[Theorem~3.1]{Smi74}; in the present normalization the result is \cite[(1.3)]{Sar26}.

\subsection{From the monotonicity of \texorpdfstring{$\Psi_\Om$}{Psi} to subadditivity}\label{II:ssec:deduce}

Result~\ref{res:main} implies the subadditivity of $\gamma$. This deduction is carried out in \cite{Sar26}, and we use it in the following form.

\begin{result}[paraphrasing {\cite[Sections~6.1--6.3]{Sar26}}]\label{res:deduce}
Suppose that $\partial\Psi_\Om(w)/\partial r_j\le0$ for every circle domain $\Om$, every $w\in\Om\setminus\{\infty\}$ and every $j$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Let $N\ge1$, let $\Dbar_1,\dots,\Dbar_N$ be pairwise disjoint closed disks in $\C$, and for $T\subset\{1,\dots,N\}$ write $E_T:=\bigcup_{j\in T}\Dbar_j$. Then
\[
\gamma(E_{A\cup B})+\gamma(E_{A\cap B})\le\gamma(E_A)+\gamma(E_B)\qquad\text{for all }A,B\subset\{1,\dots,N\}.
\]
\item $\gamma(E\cup F)\le\gamma(E)+\gamma(F)$ for all compact sets $E,F\subset\C$.
\end{enumerate}
\end{result}

Parts~(1) and~(2) are \cite[Theorem~1.2]{Sar26} and \cite[Theorem~1.4]{Sar26}. Part~(2) follows from part~(1) by the reduction of Younsi--Ransford \cite[Theorem~7.1]{YR13} to finite unions of pairwise disjoint disks. Apart from this reduction, the proofs in \cite[Sections~6.1--6.3]{Sar26} use only Lemmas~2.5 and~2.8 and Corollary~3.4 of \cite{Sar26}, i.e., Results~\ref{res:qH}, \ref{res:Psi} and~\ref{res:hadamard}, and the inequality of Result~\ref{res:main}. Among the statements used there, that inequality is the only one whose proof in \cite{Sar26} depends on Sections~4 and~5 of that paper, where the Schottky double and theta functions are used. In \cite[Section~6.4]{Sar26} the inequality of Theorem~\ref{thm:strong}, for all compact sets $E$ and $F$, is deduced from part~(1). Therefore every proof of Result~\ref{res:main} that is independent of \cite[Sections~4 and~5]{Sar26} gives, by means of these deductions, a proof of Theorem~\ref{thm:strong} that is independent of those sections.

\subsection{The proofs of Result \texorpdfstring{\ref{res:main}}{on the radii}}\label{II:ssec:proofs}

We now explain how Result~\ref{res:main} follows from the theorems of this paper. We begin with its deduction from Theorem~\ref{thm:strong}, whose proof in Sections~\ref{sec:soft}--\ref{sec:ginibre} does not use circle domains. Both parts of the following corollary are contained in \cite[Corollary~1.10]{Sar26}.

\begin{corollary}\label{cor:first}
Let $E_r$ and $\Om_r$, for admissible vectors $r$, be as in Section~\ref{II:ssec:notation}. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $r$ and $r'$ are admissible and $r_j\le r'_j$ for every $j$, then $\Psi_{\Om_{r'}}(w)\le\Psi_{\Om_r}(w)$ for every $w\in\Om_{r'}$.
\item If $i\ne j$, then
\[
\frac{\partial^2\gamma(E_r)}{\partial r_i\,\partial r_j}\le0\qquad\text{for every admissible }r.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(1) At $w=\infty$ both sides are equal to $1$, since $q(\infty)=1$ and $H(\infty)=0$ for every circle domain. So let $w\in\Om_{r'}\setminus\{\infty\}$. Let $\varepsilon>0$ be so small that $\Dbar(w,\varepsilon)\cap E_{r'}=\emptyset$. Since $E_r\subset E_{r'}$, we have
\[
\big(E_r\cup\Dbar(w,\varepsilon)\big)\cup E_{r'}=E_{r'}\cup\Dbar(w,\varepsilon),\qquad\big(E_r\cup\Dbar(w,\varepsilon)\big)\cap E_{r'}=E_r.
\]
Hence Theorem~\ref{thm:strong}, applied to the compact sets $E_r\cup\Dbar(w,\varepsilon)$ and $E_{r'}$, gives
\[
\gamma\big(E_{r'}\cup\Dbar(w,\varepsilon)\big)-\gamma(E_{r'})\le\gamma\big(E_r\cup\Dbar(w,\varepsilon)\big)-\gamma(E_r).
\]
By Result~\ref{II:res:smith}, applied to $\Om_{r'}$ and to $\Om_r$, the left side is $\varepsilon\Psi_{\Om_{r'}}(w)+O(\varepsilon^2)$ and the right side is $\varepsilon\Psi_{\Om_r}(w)+O(\varepsilon^2)$. Dividing by $\varepsilon$ and letting $\varepsilon\to0^+$, we get (1).

(2) Let $r$ be admissible, and let $e_i$ and $e_j$ be the $i$-th and the $j$-th unit vectors of $\R^n$. For all sufficiently small $s,t>0$ the vector $r+se_i+te_j$ is admissible. Then the $n$ closed disks of $E_{r+se_i+te_j}$ are pairwise disjoint, and since $i\ne j$, it follows that
\[
E_{r+se_i}\cup E_{r+te_j}=E_{r+se_i+te_j},\qquad E_{r+se_i}\cap E_{r+te_j}=E_r.
\]
Hence Theorem~\ref{thm:strong} gives
\[
\gamma(E_{r+se_i+te_j})-\gamma(E_{r+se_i})-\gamma(E_{r+te_j})+\gamma(E_r)\le0.
\]
By part~(2) of Result~\ref{res:Psi}, $r\mapsto\gamma(E_r)$ is real-analytic, so the left side divided by $st$ tends to $\partial^2\gamma(E_r)/\partial r_i\partial r_j$ as $s,t\to0^+$. This proves (2).
\end{proof}

\smallskip\noindent\emph{The first proof of Result~\ref{res:main}.} Let $r$ be admissible, let $w\in\Om_r\setminus\{\infty\}$, and fix $j$. By part~(1) of Result~\ref{res:variation}, $\Psi_{\Om_r}(w)$ is a differentiable function of $r_j$. By part~(1) of Corollary~\ref{cor:first}, it is a nonincreasing function of $r_j$. Hence its derivative is nonpositive.

\smallskip\noindent\emph{The second proof.} Let $\Om$ be a circle domain and let $w\in\Om\setminus\{\infty\}$. By Theorem~\ref{thm:hopf} and the positivity of $\Psi_\Om(w)$, we have $K_w\ge0$ on $\partial E$. Hence part~(1) of Result~\ref{res:variation} gives Result~\ref{res:main}. Theorem~\ref{thm:hopf} is proved in Section~\ref{sec:hopf}.

\smallskip\noindent\emph{The third proof.} In Section~\ref{sec:formula} we express $\Psi_\Om(w)$ by lattice sums, and in Theorem~\ref{thm:B} we determine the sign of its derivative with respect to $r_j$ from this expression; this gives Result~\ref{res:main} without the function $K_w$.

\smallskip\noindent\emph{The fourth proof.} In Theorem~\ref{thm:identity} we prove a formula for $K_w$ for $n\ge2$ that shows again that $K_w\ge0$ on $\partial E$ (for $n=1$ see Remark~\ref{IV:rem:n1}), and Result~\ref{res:main} follows as in the second proof.

\smallskip
The last three proofs do not use Sections~\ref{sec:soft}--\ref{sec:ginibre}. By Result~\ref{res:deduce}, each of them also gives a proof of the subadditivity of $\gamma$.

\section{The kernel \texorpdfstring{$K_w$}{K\_w} and the Hopf lemma}\label{sec:hopf}

In this section we prove Theorem~\ref{thm:hopf}. For a point $\zeta\in\partial E$ we construct a harmonic function $u$ on a neighborhood of $\conj\Om$ that is constant on each boundary circle and satisfies $K_w(\zeta)=|\Lambda_w(\zeta)|^2/\Psi_\Om(w)+\Psi_\Om(w)\,\partial_nu(\zeta)$, and we determine the sign of $\partial_nu(\zeta)$ by the maximum principle and the Hopf lemma. The construction uses the kernel $L$ with one variable on $\partial E$, or with both. We therefore first extend $S$ and $L$ in both variables.

\subsection{The kernels up to the boundary in both variables}\label{II:ssec:ext}

In Section~\ref{II:ssec:kernels} the second variable of $S$ and $L$ is a point of $\Om$. The next lemma allows it to be a point of $\partial E$.

\begin{lemma}\label{lem:ext}
Let $\Om$ be a circle domain, and let $S$ and $L$ be its kernels. Then there exists $\mu\in(0,1)$, which depends only on the centers and the radii of the disks, such that the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There is a holomorphic function $\ell$ on $U_\mu\times U_\mu$ such that
\begin{equation}\label{II:eq:ell}
L(z,w)=\frac1{z-w}+\ell(z,w)\qquad\text{for all }z,w\in\Om\setminus\{\infty\}\text{ with }z\ne w.
\end{equation}
Moreover, $\ell(z,w)=-\ell(w,z)$ and $\ell(\infty,w)=0$ for all $z,w\in U_\mu$.
\item $S$ extends to a continuous function on the set of all pairs $(z,w)$ of points of $\conj\Om\setminus\{\infty\}$ that are not of the form $(\zeta,\zeta)$ with $\zeta\in\partial E$.
\item If $L$ is extended by \eqref{II:eq:ell} to all $z,w\in U_\mu\setminus\{\infty\}$ with $z\ne w$, then
\begin{equation}\label{II:eq:Lreal}
\conj{L(x,\zeta)}=\tau(x)\,\tau(\zeta)\,L(x,\zeta)\qquad\text{for all }x,\zeta\in\partial E\text{ with }x\ne\zeta.
\end{equation}
\end{enumerate}
\end{lemma}

The relation \eqref{II:eq:Lreal} is a consequence of the classical relation \eqref{II:eq:SLbdry} between the two kernels, for which we refer the reader to \cite[(7.1)]{Bel16}.

\begin{proof}
\emph{Step 1: the vectors $a(w)$.} We construct $\mu\in(0,1)$ and a function $a\colon U_\mu\longrightarrow\cH$ such that $a(w)=\cK^*\Phi(w)$ for $w\in\Om$. If $n=1$, then $\cK=0$, and we take any $\mu\in(0,1)$ and $a:=0$; then \eqref{II:eq:adecay} below holds with $\theta:=\mu/2$. Let $n\ge2$ and write $d_{ij}:=|z_i-z_j|$. Since $r_i+r_j<d_{ij}$ for $i\ne j$, we can choose $\mu\in(0,1)$ such that
\[
\frac{r_i+r_j}\mu<d_{ij}\qquad\text{for all }i\ne j.
\]
Let $w\in U_\mu$. Then $|\varphi_{j,l}(w)|=r_j^{-1/2}(r_j/|w-z_j|)^l\le r_j^{-1/2}\mu^{-l}$. Recall that $\sum_{l\ge1}\binom{k+l-2}{l-1}t^{l-1}=(1-t)^{-k}$ for $|t|<1$. We apply this with $t=r_j/(\mu d_{ij})$, which is less than $1$ by the choice of $\mu$. By \eqref{II:eq:Kentries}, for $i\ne j$ and $k\ge1$,
\begin{equation}\label{II:eq:abound}
\begin{aligned}
\sum_{l\ge1}|(K_{ji})_{lk}|\,r_j^{-1/2}\mu^{-l}
&=\frac{r_i^{k-1/2}}{\mu\,d_{ij}^{\,k}}\sum_{l\ge1}\binom{k+l-2}{l-1}\Big(\frac{r_j}{\mu d_{ij}}\Big)^{l-1}\\
&=\frac{r_i^{k-1/2}}{\mu\,d_{ij}^{\,k}}\Big(1-\frac{r_j}{\mu d_{ij}}\Big)^{-k}
=\frac1{\mu\,r_i^{1/2}}\Big(\frac{r_i}{d_{ij}-r_j/\mu}\Big)^k.
\end{aligned}
\end{equation}
Put $\theta:=\max_{i\ne j}r_i/(d_{ij}-r_j/\mu)$. By the choice of $\mu$ we have $r_i/\mu<d_{ij}-r_j/\mu$ for $i\ne j$, and hence $0<\theta<\mu$. For $w\in U_\mu$ we define
\[
a_{i,k}(w):=\sum_{j\ne i}\sum_{l\ge1}\conj{(K_{ji})_{lk}}\,\varphi_{j,l}(w),\qquad a(w):=(a_{i,k}(w))_{i,k}.
\]
By \eqref{II:eq:abound}, whose left side does not depend on $w$, these series converge absolutely and uniformly on $U_\mu$, and there is a constant $C$ such that
\begin{equation}\label{II:eq:adecay}
|a_{i,k}(w)|\le C\,\theta^k\qquad\text{for all }w\in U_\mu\text{ and all }i,k.
\end{equation}
Hence each $a_{i,k}$ is holomorphic on $U_\mu$, and $a_{i,k}(\infty)=0$ because $\varphi_{j,l}(\infty)=0$. Since $\theta<1$, \eqref{II:eq:adecay} gives $a(w)\in\cH$. The matrix entry of $\cK^*$ with indices $(i,k)$ and $(j,l)$ is $\conj{(K_{ji})_{lk}}$; therefore $a(w)=\cK^*\Phi(w)$ for $w\in\Om$.

We shall use the following consequence of \eqref{II:eq:adecay}. For $M\ge1$ let $a^{(M)}(w)$ be the vector obtained from $a(w)$ by replacing the entries with $k>M$ by $0$. Then $a^{(M)}\to a$ in the norm of $\cH$, uniformly on $U_\mu$. If $\mathcal A$ is a bounded operator on $\cH$, then $a^{(M)}(z)^T\mathcal A\,a^{(M)}(w)$ is a finite sum of products of holomorphic functions, and it converges to $a(z)^T\mathcal A\,a(w)$ uniformly on $U_\mu\times U_\mu$. Hence
\begin{equation}\label{II:eq:ahol}
(z,w)\longmapsto a(z)^T\mathcal A\,a(w)\ \text{ is holomorphic on }U_\mu\times U_\mu.
\end{equation}
In the same way, $(z,w)\longmapsto a(z)^T\mathcal A\,\conj{a(w)}$ is continuous on $U_\mu\times U_\mu$.

\emph{Step 2: the function $\ell$.} For $z,w\in U_\mu$ put
\[
\ell_1(z,w):=\sum_{i,k}\varphi_{i,k}(z)\,a_{i,k}(w).
\]
By \eqref{II:eq:adecay} and the bound $|\varphi_{i,k}(z)|\le r_i^{-1/2}\mu^{-k}$, the terms of this series are bounded by $C\,r_i^{-1/2}(\theta/\mu)^k$. Since $\theta<\mu$, the series converges uniformly on $U_\mu\times U_\mu$, and $\ell_1$ is holomorphic there. Moreover, $\ell_1(\infty,w)=0$.

Now let $z,w\in\Om\setminus\{\infty\}$ with $z\ne w$. Then $\Phi(z),\Phi(w)\in\cH$, and $\ell_1(z,w)=\Phi(z)^Ta(w)$. Since $(\cK^*)^T=\conj{\cK}=-\cK^*$ by Result~\ref{res:laurent}(1), we have
\begin{equation}\label{II:eq:PhiK}
\Phi(z)^T\cK^*=\big(\conj{\cK}\,\Phi(z)\big)^T=-a(z)^T.
\end{equation}
Furthermore,
\[
(I+\cK\cK^*)\big(I-\cK\cB^{-1}\cK^*\big)=I+\cK\cK^*-\cK(I+\cK^*\cK)\cB^{-1}\cK^*=I,
\]
and so $(I+\cK\cK^*)^{-1}=I-\cK\cB^{-1}\cK^*$. By \eqref{II:eq:SL}, Result~\ref{res:laurent}(2) and \eqref{II:eq:PhiK} we get
\begin{equation}\label{II:eq:ellformula}
\begin{aligned}
L(z,w)-\frac1{z-w}&=\Phi(z)^T\cK^*(I+\cK\cK^*)^{-1}\Phi(w)\\
&=\Phi(z)^T\cK^*\Phi(w)-\Phi(z)^T\cK^*\,\cK\cB^{-1}\,\cK^*\Phi(w)\\
&=\ell_1(z,w)+a(z)^T\cK\cB^{-1}a(w).
\end{aligned}
\end{equation}
We define $\ell(z,w)$, for all $z,w\in U_\mu$, to be the last expression in \eqref{II:eq:ellformula}. By \eqref{II:eq:ahol}, $\ell$ is holomorphic on $U_\mu\times U_\mu$. It satisfies \eqref{II:eq:ell}, and $\ell(\infty,w)=0$ because $\ell_1(\infty,w)=0$ and $a(\infty)=0$. By Result~\ref{res:kernels}(2), $\ell(z,w)+\ell(w,z)=0$ for all $z\ne w$ in $\Om\setminus\{\infty\}$. Since $U_\mu\times U_\mu$ is connected, the identity theorem gives $\ell(z,w)=-\ell(w,z)$ on $U_\mu\times U_\mu$. This proves (1).

\emph{Step 3: the kernel $S$.} From $\cB\cB^{-1}=I$ we get $\cB^{-1}=I-\cK^*\cK\cB^{-1}$, and from $(I+\cK\cK^*)\cK=\cK\cB$ we get $\cK\cB^{-1}=(I+\cK\cK^*)^{-1}\cK$. Thus
\[
\cB^{-1}=I-\cK^*(I+\cK\cK^*)^{-1}\cK.
\]
Let $z,w\in\Om\setminus\{\infty\}$. Then $\cK\,\conj{\Phi(w)}=\conj{\conj{\cK}\,\Phi(w)}=-\conj{a(w)}$. Together with \eqref{II:eq:PhiK} this gives
\begin{equation}\label{II:eq:Sformula}
S(z,w)=S_0(z,w)-a(z)^T(I+\cK\cK^*)^{-1}\,\conj{a(w)},\qquad S_0(z,w):=\Phi(z)^T\conj{\Phi(w)}.
\end{equation}
Summing the geometric series, we find
\[
S_0(z,w)=\sum_{j=1}^n\sum_{k\ge1}\frac1{r_j}\bigg(\frac{r_j^2}{(z-z_j)\,\conj{(w-z_j)}}\bigg)^{k}=\sum_{j=1}^n\frac{r_j}{(z-z_j)\,\conj{(w-z_j)}-r_j^2}.
\]
By Step~1, the second term in \eqref{II:eq:Sformula} is defined and continuous on $U_\mu\times U_\mu$. Let $z,w\in\conj\Om\setminus\{\infty\}$, and suppose that the $j$-th denominator in the last sum vanishes. Since $|z-z_j|\ge r_j$ and $|w-z_j|\ge r_j$, it follows that $|z-z_j|=|w-z_j|=r_j$, and then $(z-z_j)\,\conj{(w-z_j)}=r_j^2=(w-z_j)\,\conj{(w-z_j)}$ gives $z=w\in\partial D_j$. Hence the last sum is continuous on the set in (2). This proves (2).

\emph{Step 4: two boundary points.} We denote the extensions of $S$ and $L$ in (2) and (3) by the same letters. Let $w\in\Om\setminus\{\infty\}$. The functions $S(\cdot,w)$ and $L(\cdot,w)$ of Result~\ref{res:kernels} and the extended functions with the same second variable are continuous on $\conj\Om\setminus\{w,\infty\}$ and agree on $\Om\setminus\{w,\infty\}$. Hence they agree on $\partial E$, and \eqref{II:eq:SLbdry} holds for the extended functions.

Let $x,\zeta\in\partial E$ with $x\ne\zeta$. By \eqref{II:eq:SLbdry}, $\conj{S(x,w)}=iL(x,w)\tau(x)$ for $w\in\Om\setminus\{\infty\}$. Letting $w\to\zeta$, we get
\begin{equation}\label{II:eq:SLbdry2}
\conj{S(x,\zeta)}=i\,L(x,\zeta)\,\tau(x).
\end{equation}
Similarly, the relation $S(z,w)=\conj{S(w,z)}$ in Result~\ref{res:kernels}(2) gives $S(x,\zeta)=\conj{S(\zeta,x)}$ by continuity. Taking complex conjugates in \eqref{II:eq:SLbdry2} and using $|\tau(x)|=1$, we get $\conj{L(x,\zeta)}=iS(x,\zeta)\tau(x)$. Now we use \eqref{II:eq:SLbdry2} once more, with $x$ and $\zeta$ interchanged, and the antisymmetry $L(\zeta,x)=-L(x,\zeta)$, which follows from (1):
\[
\conj{L(x,\zeta)}=i\,S(x,\zeta)\,\tau(x)=i\,\conj{S(\zeta,x)}\,\tau(x)=i\cdot i\,L(\zeta,x)\,\tau(\zeta)\,\tau(x)=\tau(x)\,\tau(\zeta)\,L(x,\zeta).
\]
This proves (3) and completes the proof of the lemma.
\end{proof}

\subsection{The functions \texorpdfstring{$\Pi$ and $N$}{Pi and N}}\label{II:ssec:PiN}

For the rest of this section we fix $w\in\Om\setminus\{\infty\}$ and write
\[
F:=F_w,\qquad G:=G_w,\qquad\Lambda:=\Lambda_w,\qquad\Psi:=\Psi_\Om(w).
\]
By Result~\ref{res:Psi}(3), $\Psi>0$. The assertions of Lemma~\ref{lem:ext} remain true if $\mu$ is replaced by a larger number in $(0,1)$. Hence we can fix $\mu\in(\lambda_0,1)$ such that Lemma~\ref{lem:ext} holds with this $\mu$ and such that $\mu>r_j/|w-z_j|$ for every $j$. Then $w\in U_\mu$, the functions $q$ and $H$ are holomorphic on $U_\mu$, and $F$ and $G$ are holomorphic on $U_\mu\setminus\{w\}$. We extend $L$ to all pairs of distinct points of $U_\mu$ by
\[
L(x,y):=\frac1{x-y}+\ell(x,y),\qquad\text{where }\frac1{x-y}:=0\text{ if }x=\infty\text{ or }y=\infty.
\]
Then $L(x,y)=-L(y,x)$, and by Step~4 of the proof of Lemma~\ref{lem:ext} this is consistent with the values $L(\zeta,w)$, $\zeta\in\partial E$, in Result~\ref{res:kernels} and Definition~\ref{def:FGK}. For $x\in U_\mu\setminus\{w\}$ and $y\in U_\mu$ we put
\begin{equation}\label{II:Pi}
\Pi(x,y):=\frac{F(x)\,q(y)+G(x)\,H(y)}{\Psi},
\end{equation}
and, if moreover $x\ne y$,
\begin{equation}\label{II:N}
N(x,y):=L(x,y)-\Pi(x,y).
\end{equation}

The proof of Theorem~\ref{thm:hopf} uses the Hopf boundary point lemma in the following special case.

\begin{result}[Hopf; see {\cite[Lemma~3.4]{GT01}}]\label{II:res:hopf}
Let $B\subset\C$ be an open disk, let $x_0\in\partial B$, and let $u$ be a real-valued harmonic function on a neighborhood of $\conj B$. Suppose that $u(x)>u(x_0)$ for every $x\in B$. Then the derivative of $u$ at $x_0$ in the direction of the unit normal to $\partial B$ pointing into $B$ is positive.
\end{result}

In \cite{GT01} the lemma is stated for subsolutions of elliptic equations of second order and for the outer normal derivative at a maximum; the form above is obtained by applying it to $-u$.

\subsection{The proof of Theorem \texorpdfstring{\ref{thm:hopf}}{on K\_w}}\label{II:ssec:hopfproof}

\begin{proof}[Proof of Theorem~\ref{thm:hopf}]
We keep the notation of Section~\ref{II:ssec:PiN}. Fix $i\in\{1,\dots,n\}$ and $\zeta\in\partial D_i$. For $x\in U_\mu\setminus\{w,\zeta\}$ put
\begin{equation}\label{II:eq:chi}
\chi(x):=L(x,\zeta)^2+N(x,\zeta)\,N(\zeta,x).
\end{equation}

\emph{Step 1: $\chi$ extends to a holomorphic function on $U_\mu$, and $\chi(x)=O(x^{-2})$ as $x\to\infty$.} The function $\chi$ is holomorphic on $U_\mu\setminus\{w,\zeta,\infty\}$. Since $L(\zeta,x)=-L(x,\zeta)$, we have $N(\zeta,x)=-L(x,\zeta)-\Pi(\zeta,x)$. Multiplying out in \eqref{II:eq:chi}, we get
\begin{equation}\label{II:eq:chi2}
\chi(x)=L(x,\zeta)\big[\Pi(x,\zeta)-\Pi(\zeta,x)\big]+\Pi(x,\zeta)\,\Pi(\zeta,x).
\end{equation}

\emph{The point $\zeta$.} The functions $x\mapsto\Pi(x,\zeta)$ and $x\mapsto\Pi(\zeta,x)$ are holomorphic near $x=\zeta$, and both have the value $\Lambda(\zeta)/\Psi$ at $x=\zeta$. By \eqref{II:Pi}, the derivative of $\Pi(x,\zeta)-\Pi(\zeta,x)$ with respect to $x$ at $x=\zeta$ is
\[
\frac{F'(\zeta)q(\zeta)+G'(\zeta)H(\zeta)-F(\zeta)q'(\zeta)-G(\zeta)H'(\zeta)}{\Psi}.
\]
Since $L(\cdot,\zeta)$ has a simple pole at $\zeta$ with residue $1$, \eqref{II:eq:chi2} shows that $\chi$ is holomorphic at $\zeta$, and that
\begin{equation}\label{II:eq:chizeta}
\chi(\zeta)=\frac{(qF'-q'F)(\zeta)+(HG'-H'G)(\zeta)}{\Psi}+\frac{\Lambda(\zeta)^2}{\Psi^2}.
\end{equation}

\emph{The point $w$.} The function $L(\cdot,\zeta)$ is holomorphic at $w$, and $N(\cdot,\zeta)$ has at most a simple pole at $w$, because this is true of $F$ and $G$. The function $x\mapsto N(\zeta,x)$ is holomorphic at $w$. It vanishes there, since by \eqref{II:eq:FGL}
\[
\begin{aligned}
F(\zeta)q(w)+G(\zeta)H(w)&=\big(|q(w)|^2-|H(w)|^2\big)L(\zeta,w)+\big(-H(w)q(w)+q(w)H(w)\big)S(\zeta,w)\\
&=\Psi\,L(\zeta,w),
\end{aligned}
\]
i.e., $\Pi(\zeta,w)=L(\zeta,w)$. Hence $x\mapsto N(x,\zeta)N(\zeta,x)$ is holomorphic at $w$, and so is $\chi$.

\emph{The point $\infty$.} The functions $L(\cdot,\zeta)$, $F$ and $G$ are holomorphic at $\infty$ and vanish there. Hence the same is true of $N(\cdot,\zeta)$. Moreover, $x\mapsto N(\zeta,x)=-L(x,\zeta)-\Pi(\zeta,x)$ is holomorphic at $\infty$, and in particular bounded near $\infty$. We claim that
\begin{equation}\label{II:eq:limits}
xL(x,w)\to q(w),\qquad xS(x,w)\to\conj{H(w)},\qquad xL(x,\zeta)\to q(\zeta)\qquad(x\to\infty).
\end{equation}
By Result~\ref{res:qH}(2), $-xL(w,x)\to q(w)$ and $\conj x\,S(w,x)\to H(w)$ as $x\to\infty$; so the first two limits follow from the symmetries $L(x,w)=-L(w,x)$ and $S(x,w)=\conj{S(w,x)}$. For the third limit we need a point $\zeta$ of $\partial E$ in place of the point $w$ of $\Om$. Let $x\in\Om\setminus\{\infty\}$ with $|x|$ so large that $r_j/|x-z_j|<\mu$ for every $j$. By Result~\ref{res:kernels}(1) the function $L(\cdot,x)$ defined by \eqref{II:eq:SL} is holomorphic on $U_\mu\setminus\{x\}$. By \eqref{II:eq:ell} it coincides with $1/(\cdot-x)+\ell(\cdot,x)$ on $\Om\setminus\{x,\infty\}$, and hence on $U_\mu\setminus\{x\}$, by the identity theorem; in particular, the two functions coincide at $\zeta$. The convergence $-xL(z,x)\to q(z)$ in Result~\ref{res:qH}(2) is locally uniform for $z\in U_\mu\setminus\{\infty\}$, and this set contains $\partial E$. Taking $z=\zeta$ and using $L(x,\zeta)=-L(\zeta,x)$, we get $xL(x,\zeta)=-xL(\zeta,x)\to q(\zeta)$. This proves \eqref{II:eq:limits}.

By \eqref{II:eq:FGL} and \eqref{II:eq:limits}, as $x\to\infty$,
\[
xF(x)\to|q(w)|^2-|H(w)|^2=\Psi,\qquad xG(x)\to q(w)\,\conj{H(w)}-\conj{H(w)}\,q(w)=0.
\]
Hence $xN(x,\zeta)\to q(\zeta)-q(\zeta)=0$. Since $N(\cdot,\zeta)$ is holomorphic at $\infty$, this gives $N(x,\zeta)=O(x^{-2})$. As $L(x,\zeta)=O(x^{-1})$ and $N(\zeta,x)$ is bounded near $\infty$, we get $\chi(x)=O(x^{-2})$ from \eqref{II:eq:chi}.

\emph{Step 2: the boundary values of $\chi$.} Let $x\in\partial E$ with $x\ne\zeta$. By \eqref{II:eq:FGbdry} and \eqref{II:eq:qHbdry},
\[
\begin{aligned}
\Psi\,\conj{\Pi(x,\zeta)}&=\conj{F(x)}\,\conj{q(\zeta)}+\conj{G(x)}\,\conj{H(\zeta)}\\
&=\big(iG(x)\tau(x)\big)\big(-iH(\zeta)\tau(\zeta)\big)+\big(iF(x)\tau(x)\big)\big(-iq(\zeta)\tau(\zeta)\big)
=\tau(x)\,\tau(\zeta)\,\Psi\,\Pi(x,\zeta).
\end{aligned}
\]
The same computation with $x$ and $\zeta$ interchanged gives $\conj{\Pi(\zeta,x)}=\tau(x)\tau(\zeta)\Pi(\zeta,x)$. Together with \eqref{II:eq:Lreal} we obtain
\begin{equation}\label{II:eq:Nreal}
\conj{N(x,\zeta)}=\tau(x)\,\tau(\zeta)\,N(x,\zeta),\qquad\conj{N(\zeta,x)}=\tau(x)\,\tau(\zeta)\,N(\zeta,x).
\end{equation}
By \eqref{II:eq:chi}, \eqref{II:eq:Lreal} and \eqref{II:eq:Nreal}, $\conj{\chi(x)}=(\tau(x)\tau(\zeta))^2\chi(x)$. Since $|\tau(x)\tau(\zeta)|=1$, this says that
\begin{equation}\label{II:eq:chireal}
\tau(x)\,\tau(\zeta)\,\chi(x)\in\R\qquad\text{for every }x\in\partial E,
\end{equation}
where the case $x=\zeta$ follows by continuity.

\emph{Step 3: a harmonic function.} Put
\[
h:=-i\,\tau(\zeta)\,\chi,\qquad u(x):=\re\int_\infty^xh\,dz\qquad(x\in U_\mu),
\]
where the integral is taken along a path in $U_\mu$. By Step~1, $h$ is holomorphic on $U_\mu$ and $h=O(z^{-2})$ at $\infty$, so $h\,dz$ is a holomorphic differential on $U_\mu$, also at $\infty$, and the integral converges. We show that $u(x)$ does not depend on the path. On $\partial E$ we have $dz=\tau\,ds$, and by \eqref{II:eq:chireal}
\begin{equation}\label{II:eq:tangential}
\re(h\,\tau)=\re\big(-i\,\tau(\zeta)\,\tau\,\chi\big)=0\qquad\text{on }\partial E.
\end{equation}
Therefore $\re\int_{\partial D_j}h\,dz=0$ for every $j$. The set $U_\mu$ is the complement in $\Chat$ of the $n$ disjoint closed disks $\Dbar(z_j,\mu r_j)$, and so every closed curve in $U_\mu$ is homologous in $U_\mu$ to a linear combination of $\partial D_1,\dots,\partial D_n$ with integral coefficients. Hence the real part of the integral of $h\,dz$ over every closed curve in $U_\mu$ is $0$. Thus $u$ is a well-defined harmonic function on $U_\mu$, which is a neighborhood of $\conj\Om$ in $\Chat$.

For $x\in U_\mu\setminus\{\infty\}$ the derivative of $u$ at $x$ in the direction of a unit vector $e\in\C$ is $\re(h(x)\,e)$. By \eqref{II:eq:tangential}, the tangential derivative of $u$ on $\partial E$ is $0$, so $u$ is constant on each circle $\partial D_j$. Since $\mathbf n=-i\tau$, the normal derivative of $u$ is
\begin{equation}\label{II:eq:dn}
\partial_nu(x)=\re\big(h(x)\cdot(-i\,\tau(x))\big)=-\tau(x)\,\tau(\zeta)\,\chi(x)\qquad(x\in\partial E),
\end{equation}
where we used \eqref{II:eq:chireal}. Now \eqref{II:eq:Kw2} and \eqref{II:eq:chizeta} give the first equality in
\begin{equation}\label{II:eq:Kid}
K_w(\zeta)=-\Psi\Big(\chi(\zeta)-\frac{\Lambda(\zeta)^2}{\Psi^2}\Big)\tau(\zeta)^2=\frac{|\Lambda(\zeta)|^2}{\Psi}+\Psi\,\partial_nu(\zeta).
\end{equation}
The second equality follows from \eqref{II:eq:dn} with $x=\zeta$ and from $(\Lambda(\zeta)\tau(\zeta))^2=|\Lambda(\zeta)|^2$, which holds because $\Lambda\tau$ is real on $\partial E$ by \eqref{II:eq:FGbdry} and $|\tau|=1$. Since $\Psi>0$, it remains to show that $\partial_nu(\zeta)\ge0$.

\emph{Step 4: on each circle $\partial D_j$ with $j\ne i$ there is a point at which $\partial_nu\le0$.} Let $j\ne i$ and put $x(t):=z_j+r_je^{it}$, $0\le t\le2\pi$. Then $\tau(x(t))=ie^{it}$. Let $c$ be a square root of $i\tau(\zeta)$ and put
\[
\varrho(t):=c\,e^{it/2},\qquad\nu(t):=\varrho(t)\,N(x(t),\zeta)\qquad(0\le t\le2\pi).
\]
Then $|\varrho|=1$ and $\varrho(t)^2=i\tau(\zeta)e^{it}=\tau(x(t))\tau(\zeta)$. Hence, by \eqref{II:eq:Nreal},
\[
\conj{\nu(t)}=\conj{\varrho(t)}\,\varrho(t)^2\,N(x(t),\zeta)=\varrho(t)\,N(x(t),\zeta)=\nu(t),
\]
so $\nu$ is real-valued. It is continuous on $[0,2\pi]$, because $\zeta\notin\partial D_j$ and $w\notin\partial E$. Since $x(2\pi)=x(0)$ and $\varrho(2\pi)=-\varrho(0)$, we have $\nu(2\pi)=-\nu(0)$. By the intermediate value theorem $\nu$ has a zero, i.e., there is a point $x_j\in\partial D_j$ with $N(x_j,\zeta)=0$. At this point \eqref{II:eq:chi} gives $\chi(x_j)=L(x_j,\zeta)^2$, and by \eqref{II:eq:dn} and \eqref{II:eq:Lreal},
\[
\partial_nu(x_j)=-\tau(x_j)\,\tau(\zeta)\,L(x_j,\zeta)^2=-\conj{L(x_j,\zeta)}\,L(x_j,\zeta)=-|L(x_j,\zeta)|^2\le0.
\]

\emph{Step 5: the maximum principle.} If $u$ is constant, then $\partial_nu(\zeta)=0$. Suppose that $u$ is not constant. Since $U_\mu$ is connected, $u$ is not constant on $\Om$ either. The set $\conj\Om$ is compact in $\Chat$ and $u$ is continuous on it, so $u$ attains its minimum over $\conj\Om$. As $\Om$ is connected, the maximum principle shows that the minimum is not attained in $\Om$. Hence it is attained at a point of some circle $\partial D_k$. Since $u$ is constant on $\partial D_k$, it is attained at every point of $\partial D_k$, and $u$ is larger than this minimum on $\Om$.

Let $k$ be any index for which the minimum is attained on $\partial D_k$, and let $x_0\in\partial D_k$. For sufficiently small $s>0$ the disk $B:=D(x_0+s\,\mathbf n(x_0),s)$ lies in $\Om$, its closure lies in $U_\mu$, and $x_0\in\partial B$; indeed, $B$ is externally tangent to $D_k$ at $x_0$, and $\Dbar_k$ has positive distance from the other disks. The unit normal to $\partial B$ at $x_0$ pointing into $B$ is $\mathbf n(x_0)$. By Result~\ref{II:res:hopf}, $\partial_nu(x_0)>0$. Thus $\partial_nu>0$ at every point of $\partial D_k$, and by Step~4 we have $k\ne j$ for every $j\ne i$. Hence $k=i$. Since there is at least one such index $k$, the minimum is attained on $\partial D_i$, and $\partial_nu(\zeta)>0$.

In both cases $\partial_nu(\zeta)\ge0$, and \eqref{II:eq:Kid} gives
\[
K_w(\zeta)\ge\frac{|\Lambda_w(\zeta)|^2}{\Psi_\Om(w)}.
\]
Since $\zeta\in\partial E$ is arbitrary, this completes the proof.
\end{proof}

\begin{remark}\label{II:rem:hopf}
If $n=1$, then $u$ is constant on the only boundary circle, and hence constant, by the maximum principle. In this case \eqref{II:eq:Kid} reads $K_w=|\Lambda_w|^2/\Psi_\Om(w)$. For $n\ge2$, a comparison of \eqref{II:eq:Kid} with \cite[(5.7)]{Sar26} shows that $\Psi_\Om(w)\,\partial_nu(\zeta)$ is the second term there, i.e.,
\[
\partial_nu(\zeta)=\pi^2\,\partial_n\bom(\zeta)^T\,\Gamma(w)\,\partial_n\bom(\zeta),
\]
where $\partial_n\bom(\zeta)\in\R^{n-1}$ is the vector of the normal derivatives at $\zeta$ of the harmonic measures of $\partial D_1,\dots,\partial D_{n-1}$, and $\Gamma(w)$ is the matrix defined in \cite[Section~5]{Sar26}. Thus the proof above shows that this quadratic form is nonnegative at the vectors $\partial_n\bom(\zeta)$, $\zeta\in\partial E$. We do not use this relation.

The argument of Step~4, applied to $L(\cdot,\zeta)$ and \eqref{II:eq:Lreal} in place of $N(\cdot,\zeta)$ and \eqref{II:eq:Nreal}, shows that $L(\cdot,\zeta)$ has a zero on each circle $\partial D_j$ with $j\ne i$. The existence of these zeros is due to Bell \cite[Section~2]{Bel11}.
\end{remark}

\section{A formula for \texorpdfstring{$\Psi_\Om$}{Psi}}\label{sec:formula}

In this section we state a formula for $\Psi_\Om(w)$ as a quotient of two sums over the lattice of integer vectors with zero sum, and we deduce from it a formula for the derivative of $\Psi_\Om(w)$ with respect to a radius, which shows the sign of this derivative. The formula for $\Psi_\Om(w)$ is \cite[Lemma~5.1]{Sar26} in a form that involves neither the Schottky double nor its prime forms; the values of the theta function that occur there are replaced by explicit lattice sums. The proof given in Section~\ref{sec:minors} is independent of Sections~3--5 of \cite{Sar26}. From Section~\ref{sec:circle} we use only the operator $\cK$, the vectors $\Phi(z)$ and $v$ and the functions $q$ and $H$, together with Results~\ref{res:laurent} and~\ref{res:qH}.

\subsection{Radii and lattices}\label{III:ssec:radii}

Throughout Sections~\ref{sec:formula} and~\ref{sec:minors} we fix an integer $n\ge1$, pairwise distinct points $z_1,\dots,z_n\in\C$ and a point $w\in\C\setminus\{z_1,\dots,z_n\}$. The radii vary. The numbers $\lambda$ and $\lambda_0$ and the sets $U_\lambda$ of Section~\ref{II:ssec:notation} do not occur in these two sections; below, $\lambda(e)$ and $\lambda^\mu$ denote sequences, and $U_m$ denotes a number. We use the following notation.

\begin{itemize}
\item $\cA_w$ is the set of all $r\in(0,\infty)^n$ such that $r_i+r_j<|z_i-z_j|$ for all $i\ne j$ and $r_j<|w-z_j|$ for all $j$. Thus $r\in\cA_w$ if and only if $\Om_r:=\Chat\setminus\bigcup_{j=1}^n\Dbar(z_j,r_j)$ is a circle domain and $w\in\Om_r\setminus\{\infty\}$. As an intersection of finitely many open half-spaces, $\cA_w$ is open and convex, and $tr\in\cA_w$ whenever $r\in\cA_w$ and $0<t\le1$.

\item $\cD_w$ is the set of all $r\in\C^n$ such that $|r_i|+|r_j|<|z_i-z_j|$ for all $i\ne j$ and $|r_j|<|w-z_j|$ for all $j$. It is an open set that contains $\cA_w$ and a neighborhood of $0$.

\item $\LL:=\{m\in\Z^n:\sum_jm_j=0\}$ and $\LL_\R:=\{\mu\in\R^n:\sum_j\mu_j=0\}$. We write $|\mu|$ for the Euclidean norm of $\mu\in\R^n$.

\item $J:=\{1,\dots,n\}\times\N$, so that the space $\cH$ of Section~\ref{sec:circle} is $\ell^2(J)$. For sequences $x$ and $y$ indexed by $J$ (or by a subset of $J$) the dot denotes the \emph{bilinear} pairing $x\cdot y:=\sum_{j,k}x_{j,k}\,y_{j,k}$. We write $x_j:=(x_{j,k})_{k\ge1}$ for the blocks of $x$. The norm $\norm{\cdot}$ is the norm of $\ell^2(J)$ or the corresponding operator norm.

\item If $X$ is a matrix or a sequence whose entries are functions of $r\in\cD_w$, then $X^\sharp(r):=\conj{X(\conj r)}$, where the conjugation is taken entry by entry. If the entries of $X$ are constants times monomials in $r_1,\dots,r_n$, then $X^\sharp$ is obtained by conjugating the constants; thus the entries of $X^\sharp$ are holomorphic in $r$ as well, and $X^\sharp=\conj X$ for real $r$.
\end{itemize}

\subsection{The matrix \texorpdfstring{$T$}{T} and the vectors \texorpdfstring{$\lambda(e)$}{lambda(e)}}\label{III:ssec:T}

Let $r\in\cD_w$. For $i\ne j$ and $k,l\in\N$ we put
\begin{equation}\label{III:eq:T}
T_{(j,l),(i,k)}:=(-1)^l\sqrt{\frac lk}\binom{k+l-1}{l}\frac{r_i^k\,r_j^l}{(z_j-z_i)^{k+l}},\qquad T_{(j,l),(j,k)}:=0,
\end{equation}
and we write $T_{ji}$ for the block $(T_{(j,l),(i,k)})_{l,k}$. For $j\in\{1,\dots,n\}$ and $e\in\C$ with $|e-z_j|>|r_j|$ let $\lambda(e)_j$ be the sequence with the entries
\begin{equation}\label{III:eq:lambda}
\lambda(e)_{j,k}:=-\frac1{\sqrt k}\Big(\frac{r_j}{e-z_j}\Big)^k,\qquad k\in\N.
\end{equation}
If this condition holds for every $j$, then $\lambda(e):=(\lambda(e)_j)_j$ is an element of $\ell^2(J)$. These numbers are normalized Taylor coefficients. Indeed, suppose that $r_j\ne0$, and let $z=z_j+t$ with $|t|$ small. Then
\begin{equation}\label{III:eq:taylor}
\begin{aligned}
\log(z-e)&=\mathrm{const}+\sum_{l\ge1}\lambda(e)_{j,l}\,\frac1{\sqrt l}\Big(\frac t{r_j}\Big)^l&&(|t|<|e-z_j|),\\
\frac1{\sqrt k}\Big(\frac{r_i}{z-z_i}\Big)^k&=\mathrm{const}+\sum_{l\ge1}T_{(j,l),(i,k)}\,\frac1{\sqrt l}\Big(\frac t{r_j}\Big)^l&&(|t|<|z_j-z_i|,\ i\ne j),
\end{aligned}
\end{equation}
where the constants are independent of $t$. The first expansion follows from $\log(z_j-e+t)=\log(z_j-e)-\sum_{l\ge1}\frac1l\big(\frac t{e-z_j}\big)^l$, and the second one from the binomial series $(d+t)^{-k}=\sum_{l\ge0}(-1)^l\binom{k+l-1}l\,t^l\,d^{-k-l}$ with $d=z_j-z_i$.

Part~(3) of the next lemma is an inequality of Grunsky type, and it is proved by means of the area theorem.

\begin{lemma}\label{III:lem:T}
Let $T$ and $\lambda(e)$ be defined by \eqref{III:eq:T} and \eqref{III:eq:lambda}. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $T^T=T$ for every $r\in\cD_w$.
\item Let $X\subset\cD_w$ be a compact set. Then there exists $\vartheta\in(0,1)$, which depends only on $X$, $w$ and the centers, such that
\[
\sum_{(j,l),(i,k)}\vartheta^{-k-l}\sup_{r\in X}|T_{(j,l),(i,k)}|<\infty,\qquad \sup_{r\in X}|\lambda(w)_{j,k}|\le\vartheta^k,\qquad \sup_{r\in X}|\lambda(z_i)_{j,k}|\le\vartheta^k
\]
for all $j$, all $i\ne j$ and all $k\in\N$.
\item $\norm T<1$ for every $r\in\cA_w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The number
\[
\sqrt{\frac lk}\binom{k+l-1}l=\frac{(k+l-1)!}{(l-1)!\,(k-1)!\,\sqrt{kl}}
\]
is symmetric in $k$ and $l$, and $(-1)^l(z_j-z_i)^{-k-l}=(-1)^k(z_i-z_j)^{-k-l}$. Hence $T_{(j,l),(i,k)}=T_{(i,k),(j,l)}$.

(2) Since $(k-1)(l-1)\ge0$, we have $k+l-1\le kl$, and therefore
\begin{equation}\label{III:eq:Tbound}
\sqrt{\frac lk}\binom{k+l-1}l=\binom{k+l-2}{l-1}\frac{k+l-1}{\sqrt{kl}}\le\sqrt{kl}\,\binom{k+l-2}{l-1}.
\end{equation}
By covering $X$ with finitely many compact sets, we may assume that the numbers $\bar r_j:=\sup_{r\in X}|r_j|$ satisfy $\bar r_i+\bar r_j<|z_i-z_j|$ for $i\ne j$ and $\bar r_j<|w-z_j|$. Choose $\vartheta\in(0,1)$ such that $\bar r_i+\bar r_j<\vartheta^2|z_i-z_j|$ for $i\ne j$ and $\bar r_j\le\vartheta|w-z_j|$. The bounds for $\lambda(w)$ and $\lambda(z_i)_j$ are then immediate. Fix $i\ne j$ and put $x:=\vartheta^{-2}\bar r_i/|z_i-z_j|$ and $y:=\vartheta^{-2}\bar r_j/|z_i-z_j|$, so that $x+y<1$. There is a constant $C$, which depends only on $\vartheta$, such that $\sqrt{kl}\,\vartheta^{k+l}\le C$ for all $k,l$. Hence, by \eqref{III:eq:Tbound},
\[
\sum_{k,l\ge1}\vartheta^{-k-l}\sup_{r\in X}|T_{(j,l),(i,k)}|\le C\sum_{k,l\ge1}\binom{k+l-2}{l-1}x^ky^l=C\,xy\sum_{\nu\ge0}(x+y)^\nu=\frac{C\,xy}{1-x-y}<\infty.
\]

(3) Let $r\in\cA_w$ and $\Om=\Om_r$. For $b\in\ell^2(J)$ put
\[
g_b(z):=\sum_{j,k}b_{j,k}\,\frac1{\sqrt k}\Big(\frac{r_j}{z-z_j}\Big)^k.
\]
By the Cauchy--Schwarz inequality this series converges locally uniformly on $\Om$, so $g_b$ is holomorphic on $\Om$, and $g_b(\infty)=0$. Suppose first that $b$ has finite support. Then $g_b$ is holomorphic on a neighborhood of $\conj\Om$. By \eqref{III:eq:taylor}, on the circle $z=z_j+r_je^{i\theta}$ we have
\[
g_b=\mathrm{const}+\sum_kb_{j,k}\frac1{\sqrt k}e^{-ik\theta}+\sum_l(Tb)_{j,l}\frac1{\sqrt l}e^{il\theta}.
\]
If a function $g$ that is holomorphic near this circle has the Fourier expansion $g=\sum_\nu c_\nu e^{i\nu\theta}$ on it, then $\frac1{2\pi i}\int_{\partial D_j}\conj g\,g'\,dz=\sum_\nu\nu|c_\nu|^2$. Applying this to $g_b$, we get
\[
\frac1{2\pi i}\int_{\partial D_j}\conj{g_b}\,g_b'\,dz=-\sum_k|b_{j,k}|^2+\sum_l|(Tb)_{j,l}|^2 .
\]
The circles $\partial D_j$ are oriented counterclockwise, so the positively oriented boundary of $\Om$ is $-\bigcup_j\partial D_j$; moreover, $\conj{g_b}\,g_b'=O(|z|^{-3})$ at $\infty$. Hence Green's formula gives
\begin{equation}\label{III:eq:area}
0\le\frac1\pi\int_\Om|g_b'|^2\,dA=-\sum_j\frac1{2\pi i}\int_{\partial D_j}\conj{g_b}\,g_b'\,dz=\norm b^2-\norm{Tb}^2 .
\end{equation}
By density, $\norm{Tb}\le\norm b$ for every $b\in\ell^2(J)$, i.e., $\norm T\le1$.

Assume, to get a contradiction, that $\norm T=1$. By (2), $T$ is a Hilbert--Schmidt operator, hence compact, so there is $b\ne0$ in $\ell^2(J)$ with $\norm{Tb}=\norm b$. Let $b^N$ be finitely supported with $b^N\to b$ in $\ell^2(J)$. Then $g_{b^N}'\to g_b'$ locally uniformly on $\Om\setminus\{\infty\}$, and Fatou's lemma and \eqref{III:eq:area} give
\[
\int_\Om|g_b'|^2\,dA\le\liminf_{N\to\infty}\pi\big(\norm{b^N}^2-\norm{Tb^N}^2\big)=\pi\big(\norm b^2-\norm{Tb}^2\big)=0 .
\]
Hence $g_b$ is constant, and since $g_b(\infty)=0$, we get $g_b\equiv0$. Fix $j$ and $k$, and integrate $g_b(z)(z-z_j)^{k-1}$ over a circle $|z-z_j|=r_j+\eta$ with $\eta>0$ so small that this circle and the disks $\Dbar(z_i,r_i)$, $i\ne j$, do not meet and the latter lie outside it. The series defining $g_b$ converges uniformly on this circle. The terms with first index $i\ne j$ are holomorphic inside the circle and contribute $0$, and the terms with first index $j$ contribute $2\pi i\,b_{j,k}k^{-1/2}r_j^k$. Hence $b_{j,k}=0$ for all $j$ and $k$, which is a contradiction. This completes the proof.
\end{proof}

A matrix with absolutely summable entries is the sum of rank-one operators, one for each entry; hence it defines a trace class operator, whose trace norm is at most the sum of the absolute values of the entries. By part~(2) of Lemma~\ref{III:lem:T}, the finite sections of $T$, of $T^\sharp$, of $\lambda(w)$ and of $\lambda(z_i)_j$ converge locally uniformly on $\cD_w$. Thus $T$ and $T^\sharp$ are holomorphic functions on $\cD_w$ with values in the trace class operators on $\ell^2(J)$, and $\lambda(w)$, $\lambda(w)^\sharp$, $\lambda(z_i)_j$ and $\lambda(z_i)_j^\sharp$ are holomorphic with values in the $\ell^2$-spaces.

\subsection{A linear system}\label{III:ssec:system}

For $\mu\in\LL_\R$ let $\lambda^\mu\in\ell^2(J)$ be the vector with the blocks
\[
\lambda^\mu_j:=\sum_{i\ne j}\mu_i\,\lambda(z_i)_j,\qquad j=1,\dots,n.
\]
For $\mu\in\LL_\R$ and $\kappa\in\{0,1\}$ we put
\[
\ell:=\lambda^\mu+\kappa\,\lambda(w),\qquad \ell':=-\lambda^{\mu\sharp}+\kappa\,\lambda(w)^\sharp,
\]
and we consider the system of linear equations
\begin{equation}\label{III:eq:sys}
\eta=\ell-T\zeta,\qquad \zeta=-\ell'-T^\sharp\eta
\end{equation}
for $\zeta,\eta\in\ell^2(J)$. Eliminating $\eta$, we get $(I-T^\sharp T)\zeta=-\ell'-T^\sharp\ell$. Hence \eqref{III:eq:sys} has a unique solution if $I-T^\sharp T$ is invertible. Let $\cD_w^0$ be the set of all $r\in\cD_w$ for which $I-T^\sharp T$ is invertible. It is open. It contains $0$, and it contains $\cA_w$, because for $r\in\cA_w$ we have $T^\sharp=\conj T=T^*$ by Lemma~\ref{III:lem:T}(1) and $\norm T<1$ by Lemma~\ref{III:lem:T}(3). On $\cD_w^0$ the solution $(\zeta,\eta)$ is a holomorphic function of $r$ with values in $\ell^2(J)\times\ell^2(J)$, and we put
\begin{equation}\label{III:eq:Qdef}
Q:=\tfrac12\big(\zeta\cdot\ell-\eta\cdot\ell'\big).
\end{equation}
The solution is linear in $(\mu,\kappa)$. We write $\zeta=\zeta^{(\mu)}+\kappa\,\zeta^{(w)}$ and $\eta=\eta^{(\mu)}+\kappa\,\eta^{(w)}$, where $(\zeta^{(\mu)},\eta^{(\mu)})$ is the solution for $\kappa=0$ and $(\zeta^{(w)},\eta^{(w)})$ is the solution for $\mu=0$, $\kappa=1$.

We shall use four properties of this system.

\emph{Decay.} Let $X\subset\cD_w^0$ be compact and let $\vartheta$ be as in Lemma~\ref{III:lem:T}(2). Since $|(T\zeta)_{j,l}|\le\norm\zeta\,\vartheta^l\sum_{(i,k)}\vartheta^{-l}|T_{(j,l),(i,k)}|$, and similarly for $T^\sharp\eta$, \eqref{III:eq:sys} gives
\begin{equation}\label{III:eq:decay}
|\zeta_{j,k}|+|\eta_{j,k}|\le C(1+|\mu|)\,\vartheta^k\qquad\text{for all }(j,k)\in J\text{ and }r\in X,
\end{equation}
with a constant $C$ that depends only on $X$, $w$ and the centers.

\emph{Critical point.} Since $T$ and $T^\sharp$ are symmetric, \eqref{III:eq:sys} says that $(\zeta,\eta)$ is the unique critical point of the quadratic polynomial
\begin{equation}\label{III:eq:S}
\cS(\zeta,\eta):=-\zeta\cdot\eta+\zeta\cdot\ell-\eta\cdot\ell'-\tfrac12\,\zeta\cdot T\zeta-\tfrac12\,\eta\cdot T^\sharp\eta
\end{equation}
on $\ell^2(J)\times\ell^2(J)$: the derivative with respect to $\zeta$ is $-\eta+\ell-T\zeta$, and the derivative with respect to $\eta$ is $-\zeta-\ell'-T^\sharp\eta$. At a critical point, twice the quadratic part of $\cS$ plus the linear part vanishes, so the critical value of $\cS$ is half of the linear part, which is $Q$.

\emph{Real radii.} Let $r\in\cA_w$. Then $T^\sharp=\conj T$ and $\ell'=-\conj{\lambda^\mu}+\kappa\,\conj{\lambda(w)}$. Taking complex conjugates in \eqref{III:eq:sys}, we see that $(\conj\eta,\conj\zeta)$ solves \eqref{III:eq:sys} if $\kappa=0$, and that $(-\conj\eta,-\conj\zeta)$ solves it if $\mu=0$ and $\kappa=1$. By uniqueness,
\begin{equation}\label{III:eq:real}
\eta^{(\mu)}=\conj{\zeta^{(\mu)}},\qquad \eta^{(w)}=-\conj{\zeta^{(w)}}\qquad(r\in\cA_w).
\end{equation}

\emph{Dependence of $Q$ on $\mu$ and $\kappa$.} Let $(\zeta_1,\eta_1)$ and $(\zeta_2,\eta_2)$ be the solutions of \eqref{III:eq:sys} with the right-hand sides $(\ell_1,\ell_1')$ and $(\ell_2,\ell_2')$. By \eqref{III:eq:sys},
\[
\zeta_1\cdot\ell_2-\eta_1\cdot\ell_2'=\zeta_1\cdot(\eta_2+T\zeta_2)+\eta_1\cdot(\zeta_2+T^\sharp\eta_2),
\]
which is symmetric in the indices $1$ and $2$, since $T$ and $T^\sharp$ are symmetric. Therefore the two mixed terms in \eqref{III:eq:Qdef} are equal, and, since $\kappa^2=\kappa$,
\begin{equation}\label{III:eq:Qsplit}
\begin{gathered}
Q=Q^{\mu\mu}+\kappa\,Q^{\mu w}+\kappa\,Q^{ww},\qquad Q^{\mu\mu}:=\tfrac12\big(\zeta^{(\mu)}\cdot\lambda^\mu+\eta^{(\mu)}\cdot\lambda^{\mu\sharp}\big),\\
Q^{\mu w}:=\zeta^{(\mu)}\cdot\lambda(w)-\eta^{(\mu)}\cdot\lambda(w)^\sharp,\qquad Q^{ww}:=\tfrac12\big(\zeta^{(w)}\cdot\lambda(w)-\eta^{(w)}\cdot\lambda(w)^\sharp\big).
\end{gathered}
\end{equation}
For $r\in\cA_w$, \eqref{III:eq:real} gives
\begin{equation}\label{III:eq:Qreal}
Q^{\mu\mu}=\re\big(\zeta^{(\mu)}\cdot\lambda^\mu\big),\qquad Q^{\mu w}=2i\im\big(\zeta^{(\mu)}\cdot\lambda(w)\big),\qquad Q^{ww}=\re\big(\zeta^{(w)}\cdot\lambda(w)\big).
\end{equation}

\subsection{The quantities \texorpdfstring{$\eps$, $V_m$ and $\cE(w)$}{in the formula}}\label{III:ssec:data}

We can now define the quantities that occur in the formula for $\Psi_\Om(w)$. For each $j$ we fix the value of $\arg(w-z_j)$ in $(-\pi,\pi]$.

\begin{definition}\label{III:def:data}
Let $r\in\cA_w$. For $\mu\in\LL_\R$ we put
\begin{align}
\eps(\mu)&:=-\sum_j\mu_j^2\log r_j-2\sum_{i<j}\mu_i\mu_j\log|z_i-z_j|-\re\big(\zeta^{(\mu)}\cdot\lambda^\mu\big),\label{III:eq:eps}\\
V_\mu&:=\sum_j\mu_j\arg(w-z_j)+\im\big(\zeta^{(\mu)}\cdot\lambda(w)\big),\notag
\end{align}
and we put
\[
\cE(w):=\re\big(\zeta^{(w)}\cdot\lambda(w)\big),\qquad U_m:=-\eps(m)+\cE(w)+2iV_m\quad(m\in\LL).
\]
\end{definition}

Thus $\eps$ is a real quadratic form and $\mu\mapsto V_\mu$ is a real linear form on $\LL_\R$. Another choice of the values of the arguments changes $V_m$, $m\in\LL$, by an integral multiple of $2\pi$, and does not change $e^{U_m}$. The form $\eps$ does not depend on $w$. We write $\eps(\mu;r)$ and so on when we want to indicate the radii.

\smallskip\noindent\emph{Complex radii.} Let $\cD_w^+$ be the set of all $r\in\cD_w^0$ with $\re r_j>0$ for every $j$; it is an open set that contains $\cA_w$. For $r\in\cD_w^+$ we define $\eps(\mu)$, $\cE(w)$ and $V_\mu$ by
\[
\begin{gathered}
-\eps(\mu)=\sum_j\mu_j^2\operatorname{Log}r_j+2\sum_{i<j}\mu_i\mu_j\log|z_i-z_j|+Q^{\mu\mu},\qquad \cE(w)=Q^{ww},\\
2iV_\mu=2i\sum_j\mu_j\arg(w-z_j)+Q^{\mu w},
\end{gathered}
\]
where $\operatorname{Log}$ is the principal branch, and $U_m:=-\eps(m)+\cE(w)+2iV_m$ as before. By \eqref{III:eq:Qreal}, these definitions agree with Definition~\ref{III:def:data} for $r\in\cA_w$. All these quantities are holomorphic functions of $r\in\cD_w^+$; for fixed $r$, $\eps$ is a quadratic form and $\mu\mapsto V_\mu$ is a linear form with complex coefficients. By \eqref{III:eq:Qsplit},
\begin{equation}\label{III:eq:U}
U_m=\sum_jm_j^2\operatorname{Log}r_j+Q+2\sum_{i<j}m_im_j\log|z_i-z_j|+2i\sum_jm_j\arg(w-z_j)\qquad(m\in\LL),
\end{equation}
where $Q$ is taken for $\mu=m$ and $\kappa=1$; for $\mu=m$ and $\kappa=0$ the same formula without the last term gives $-\eps(m)$.

\begin{lemma}\label{III:lem:pos}
Let $r\in\cA_w$. Then $\eps$ is a positive definite quadratic form on $\LL_\R$.
\end{lemma}

We show that $2\pi\eps(\mu)$ is the Dirichlet integral of a harmonic function on $\Om_r$ that is constant on each boundary circle and has flux $2\pi\mu_j$ through $\partial D_j$.

\begin{proof}
Let $\mu\in\LL_\R$, write $(\zeta,\eta):=(\zeta^{(\mu)},\eta^{(\mu)})$ and $\Om:=\Om_r$, and put
\[
F(z):=\sum_j\mu_j\log(z-z_j)+\lambda(z)\cdot\zeta=\sum_j\mu_j\log(z-z_j)-\sum_{j,k}\frac1{\sqrt k}\Big(\frac{r_j}{z-z_j}\Big)^k\zeta_{j,k}.
\]
By \eqref{III:eq:decay}, the last series converges locally uniformly on $\{z\in\Chat:|z-z_j|>\vartheta r_j\text{ for all }j\}$ for some $\vartheta\in(0,1)$. Since $\sum_j\mu_j=0$, it follows that $F$ is holomorphic on a neighborhood of $\conj\Om$, including the point $\infty$, up to additive periods in $2\pi i\R$. Hence $u:=\re F$ is a single valued harmonic function on this neighborhood.

\emph{Step 1: boundary values.} Let $z=z_j+r_je^{i\theta}$. By \eqref{III:eq:taylor}, applied to $\log(z-z_i)$ and to the terms of $\lambda(z)\cdot\zeta$ with first index $i\ne j$, where the double series that arise converge absolutely by Lemma~\ref{III:lem:T}(2), we have
\[
F(z)=\mu_j\log(r_je^{i\theta})+c_j+\sum_l\frac1{\sqrt l}\big(\lambda^\mu-T\zeta\big)_{j,l}\,e^{il\theta}-\sum_k\frac1{\sqrt k}\,\zeta_{j,k}\,e^{-ik\theta},
\]
where $c_j:=\sum_{i\ne j}\big(\mu_i\log(z_j-z_i)+\lambda(z_j)_i\cdot\zeta_i\big)$. By \eqref{III:eq:sys} with $\kappa=0$, $\lambda^\mu-T\zeta=\eta$, and $\eta=\conj\zeta$ by \eqref{III:eq:real}. Therefore
\[
F(z)=\mu_j\log(r_je^{i\theta})+c_j+\sum_k\frac1{\sqrt k}\big(\conj{\zeta_{j,k}e^{-ik\theta}}-\zeta_{j,k}e^{-ik\theta}\big),
\]
and the last sum is purely imaginary. Hence $u$ is equal to the constant $u_j:=\mu_j\log r_j+\re c_j$ on $\partial D_j$. Moreover,
\[
\sum_j\mu_j\sum_{i\ne j}\lambda(z_j)_i\cdot\zeta_i=\sum_i\Big(\sum_{j\ne i}\mu_j\lambda(z_j)_i\Big)\cdot\zeta_i=\lambda^\mu\cdot\zeta,
\]
so that $\sum_j\mu_ju_j=-\eps(\mu)$ by \eqref{III:eq:eps}.

\emph{Step 2: Green's formula.} The derivative of $\lambda(z)\cdot\zeta$ has the single valued primitive $\lambda(z)\cdot\zeta$ near $\partial D_j$. Hence $\int_{\partial D_j}F'\,dz=2\pi i\mu_j$, and by the Cauchy--Riemann equations the flux $\int_{\partial D_j}\partial_nu\,ds$, where the normal points into $\Om$, is equal to $2\pi\mu_j$. As $z\to\infty$, $u$ is bounded and $\nabla u=O(|z|^{-2})$. Hence Green's formula gives
\[
\int_\Om|\nabla u|^2\,dA=-\sum_j\int_{\partial D_j}u\,\partial_nu\,ds=-\sum_ju_j\cdot2\pi\mu_j=2\pi\,\eps(\mu).
\]
Thus $\eps(\mu)\ge0$. If $\eps(\mu)=0$, then $u$ is constant on $\Om$, so all the fluxes $2\pi\mu_j$ vanish, and $\mu=0$. This proves the lemma.
\end{proof}

\begin{lemma}\label{III:lem:conv}
Let $r^0\in\cA_w$. Then there exist a neighborhood $\cV\subset\cD_w^+$ of $r^0$ in $\C^n$ and constants $c_0,C>0$, which depend only on $r^0$, $w$ and the centers, such that
\[
\big|e^{-\eps(m;r)}\big|\le e^{-c_0|m|^2}\quad\text{and}\quad\big|e^{U_m(r)}\big|\le Ce^{-c_0|m|^2}\qquad\text{for all }m\in\LL\text{ and }r\in\cV.
\]
\end{lemma}

\begin{proof}
The coefficients of the quadratic form $\eps(\cdot\,;r)$ are continuous in $r\in\cD_w^+$, and $\eps(\cdot\,;r^0)$ is real and positive definite by Lemma~\ref{III:lem:pos}. Hence there are $c_0>0$ and a neighborhood $\cV$ of $r^0$, which we may take relatively compact in $\cD_w^+$, such that $\re\eps(\mu;r)\ge2c_0|\mu|^2$ for all $\mu\in\LL_\R$ and $r\in\cV$. This gives the first estimate. The function $\cE(w)$ is bounded on $\cV$, and since $\mu\mapsto V_\mu$ is linear with coefficients that are bounded on $\cV$, we have $|\im V_m|\le C_1|m|$ on $\cV$ with a constant $C_1$. Hence $|e^{U_m}|\le e^{-2c_0|m|^2+C_1+2C_1|m|}$ after enlarging $C_1$, and the second estimate follows.
\end{proof}

By Lemma~\ref{III:lem:conv} and Weierstrass' theorem, the series $\sum_{m\in\LL}e^{U_m}$ and $\sum_{m\in\LL}e^{-\eps(m)}$ converge absolutely for $r\in\cA_w$. Near each $r^0\in\cA_w$ they converge uniformly to holomorphic functions of the complex radii, and they may be differentiated term by term. For $r\in\cA_w$ the second sum is positive. We can now state the formula for $\Psi_\Om(w)$.

\begin{theorem}\label{thm:A}
Let $\Om=\Chat\setminus\bigcup_{j=1}^n\Dbar(z_j,r_j)$ be a circle domain, let $w\in\Om\setminus\{\infty\}$, and let $\eps$, $V_m$, $\cE(w)$ and $U_m$ be as in Definition~\ref{III:def:data}. Then
\[
\Psi_\Om(w)=\frac{\sum_{m\in\LL}e^{U_m}}{\sum_{m\in\LL}e^{-\eps(m)}}=e^{\cE(w)}\,\frac{\sum_{m\in\LL}e^{-\eps(m)}\cos2V_m}{\sum_{m\in\LL}e^{-\eps(m)}}.
\]
\end{theorem}

The two expressions agree, because $\eps(-m)=\eps(m)$ and $V_{-m}=-V_m$. The proof of Theorem~\ref{thm:A} is given in Section~\ref{sec:minors}.

\begin{remark}\label{III:rem:A}
If $n=1$, then $\LL=\{0\}$, $T=0$ and $\zeta^{(w)}=-\conj{\lambda(w)}$. Hence $\cE(w)=-\sum_k\frac1k\big(r_1/|w-z_1|\big)^{2k}=\log\big(1-r_1^2/|w-z_1|^2\big)$, and Theorem~\ref{thm:A} reads $\Psi_\Om(w)=1-r_1^2/|w-z_1|^2$. This is in accordance with $q=1$ and $H(z)=r_1/(z-z_1)$. For general $n$, Theorem~\ref{thm:A} should be compared with \cite[Lemma~5.1]{Sar26}, where $\Psi_\Om(w)$ is a quotient of values of the theta function of the Schottky double multiplied by a quotient of prime forms.
\end{remark}

\subsection{An inequality for lattice sums}\label{III:ssec:RSD}

We shall find the sign of the derivative of $\Psi_\Om(w)$ by means of an inequality of Regev and Stephens-Davidowitz. By the Poisson summation formula, part~(1) of the next lemma is \cite[Theorem~2.1]{RSD17} for the lattice dual to $\mathbb M$, and part~(3) is the corresponding inequality for variances, which is contained in \cite[Corollary~3.2]{RSD17}; cf.\ \cite[Lemma~5.5]{Sar26}. We include the short proof.

Let $\mathcal X$ be a real vector space of finite dimension, let $\mathbb M\subset\mathcal X$ be a lattice, i.e., a discrete subgroup that spans $\mathcal X$, and let $\eps$ be a positive definite quadratic form on $\mathcal X$. For a linear form $y\colon\mathcal X\longrightarrow\R$ we put
\[
\Theta(y):=\sum_{m\in\mathbb M}e^{-\eps(m)}e^{iy(m)}.
\]
The series converges absolutely, and $\Theta(y)$ is real and $\Theta(-y)=\Theta(y)$, because $\mathbb M=-\mathbb M$ and $\eps(-m)=\eps(m)$. If $\Theta(x)\ne0$ and $f$ is a function on $\mathbb M$ of at most polynomial growth, then we put
\[
\langle f\rangle_x:=\frac1{\Theta(x)}\sum_{m\in\mathbb M}f(m)\,e^{-\eps(m)}e^{ix(m)},\qquad \Var_x(f):=\langle f^2\rangle_x-\langle f\rangle_x^2 .
\]

\begin{lemma}\label{lem:RSD}
Let $\mathbb M\subset\mathcal X$, $\eps$ and $\Theta$ be as above, and let $x$, $y$ and $\beta$ be linear forms on $\mathcal X$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\Theta(x)^2\,\Theta(y)^2\le\Theta(0)^2\,\Theta(x+y)\,\Theta(x-y)$.
\item $\Theta(x)>0$.
\item $\Var_x(\beta)$ is real, and $\Var_x(\beta)\le\Var_0(\beta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For a coset $c\in\mathbb M/2\mathbb M$ and a linear form $z$ put $\Theta_c(z):=\sum_{a\in c}e^{-\eps(a)/2}e^{iz(a)}$. This number is real, since $-c=c$. The map $(m,m')\mapsto(a,a'):=(m+m',m-m')$ is a bijection of $\mathbb M^2$ onto the set of pairs $(a,a')\in\mathbb M^2$ with $a-a'\in2\mathbb M$. We have
\[
\eps(m)+\eps(m')=\tfrac12\big(\eps(a)+\eps(a')\big),\qquad x(m)+y(m')=\frac{x+y}2(a)+\frac{x-y}2(a').
\]
Therefore
\begin{equation}\label{III:eq:cosets}
\Theta(x)\,\Theta(y)=\sum_{c\in\mathbb M/2\mathbb M}\Theta_c\Big(\frac{x+y}2\Big)\,\Theta_c\Big(\frac{x-y}2\Big).
\end{equation}
Taking $y=0$ in \eqref{III:eq:cosets}, we get $\Theta(x)\Theta(0)=\sum_c\Theta_c(x/2)^2$ for every linear form $x$. Hence, by \eqref{III:eq:cosets} and the Cauchy--Schwarz inequality,
\[
\Theta(x)^2\,\Theta(y)^2\le\sum_c\Theta_c\Big(\frac{x+y}2\Big)^2\sum_c\Theta_c\Big(\frac{x-y}2\Big)^2=\Theta(0)^2\,\Theta(x+y)\,\Theta(x-y).
\]

(2) Note that $\Theta(0)>0$. By (1), applied to the pair $(x/2,x/2)$, we have $\Theta(x/2)^4\le\Theta(0)^3\,\Theta(x)$. Hence $\Theta(x)>0$ whenever $\Theta(x/2)\ne0$. Since $\Theta(2^{-N}x)\to\Theta(0)>0$ as $N\to\infty$, we have $\Theta(2^{-N}x)>0$ for some $N$, and applying the previous sentence $N$ times we get $\Theta(x)>0$.

(3) For $t\in\R$ let $\chi(t):=\log\Theta(x+t\beta)$ and $\chi_0(t):=\log\Theta(t\beta)$. These functions are smooth, since the series may be differentiated term by term. Taking logarithms in (1) with $y=t\beta$, we get
\[
\chi(t)+\chi(-t)-2\chi(0)\ge2\big(\chi_0(t)-\chi_0(0)\big).
\]
We divide by $t^2$ and let $t\to0$. Since $\chi_0$ is even, this gives $\chi''(0)\ge\chi_0''(0)$. On the other hand,
\[
\chi''(0)=\frac{\frac{d^2}{dt^2}\Theta(x+t\beta)\big|_{t=0}}{\Theta(x)}-\bigg(\frac{\frac d{dt}\Theta(x+t\beta)\big|_{t=0}}{\Theta(x)}\bigg)^2=-\langle\beta^2\rangle_x-\big(i\langle\beta\rangle_x\big)^2=-\Var_x(\beta),
\]
and similarly $\chi_0''(0)=-\Var_0(\beta)$. Hence $-\Var_x(\beta)\ge-\Var_0(\beta)$, as required.
\end{proof}

\subsection{The derivative of \texorpdfstring{$\Psi_\Om(w)$}{Psi} with respect to a radius}\label{III:ssec:derivative}

Let $r\in\cA_w$ and $j\in\{1,\dots,n\}$. We need some notation before we can state our next result. For $\theta\in[0,2\pi]$ and $\mu\in\LL_\R$ we put
\begin{equation}\label{III:eq:alphabeta}
\beta_j(\mu;\theta):=\mu_j+2\sum_{k\ge1}\sqrt k\,\re\big(\zeta^{(\mu)}_{j,k}e^{-ik\theta}\big),\qquad \alpha_j(\theta):=2\sum_{k\ge1}\sqrt k\,\im\big(\zeta^{(w)}_{j,k}e^{-ik\theta}\big).
\end{equation}
By \eqref{III:eq:decay} the series converge uniformly in $\theta$. The function $\alpha_j$ is real, and $\mu\mapsto\beta_j(\mu;\theta)$ is a real linear form on $\LL_\R$. We apply the notation of Section~\ref{III:ssec:RSD} to the lattice $\LL\subset\LL_\R$, the form $\eps$ and the linear form $x(\mu):=2V_\mu$. By Lemma~\ref{lem:RSD}(2),
\[
\Theta(x)=\sum_{m\in\LL}e^{-\eps(m)}\cos2V_m>0,
\]
and we put
\begin{equation}\label{III:eq:sigmaR}
\begin{aligned}
\sigma_j(\theta)&:=\frac{\sum_{m\in\LL}\beta_j(m;\theta)\,e^{-\eps(m)}\sin2V_m}{\sum_{m\in\LL}e^{-\eps(m)}\cos2V_m},\\
R_j(\theta)&:=\Var_0\big(\beta_j(\cdot\,;\theta)\big)-\Var_x\big(\beta_j(\cdot\,;\theta)\big).
\end{aligned}
\end{equation}

\begin{theorem}\label{thm:B}
Let $\Om=\Chat\setminus\bigcup_{j=1}^n\Dbar(z_j,r_j)$ be a circle domain, let $w\in\Om\setminus\{\infty\}$, let $j\in\{1,\dots,n\}$, and let $\alpha_j$, $\sigma_j$ and $R_j$ be defined by \eqref{III:eq:alphabeta} and \eqref{III:eq:sigmaR}. Then $\Psi_\Om(w)>0$, the quantity $\Psi_\Om(w)$, regarded as a function of $r_j$ with the centers and the other radii fixed, is differentiable, and the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\displaystyle\frac{\partial\log\Psi_\Om(w)}{\partial r_j}=-\frac1{2\pi r_j}\int_0^{2\pi}\Big[\big(\alpha_j(\theta)+\sigma_j(\theta)\big)^2+R_j(\theta)\Big]\,d\theta$.
\item $R_j(\theta)\ge0$ for every $\theta\in[0,2\pi]$.
\item $\displaystyle\frac{\partial\Psi_\Om(w)}{\partial r_j}\le0$.
\end{enumerate}
\end{theorem}

The differentiability of $\Psi_\Om(w)$ and part~(3) of Theorem~\ref{thm:B} are the assertions of Result~\ref{res:main}. We now deduce Theorem~\ref{thm:B} from Theorem~\ref{thm:A}. To this end, we compute the derivatives of $U_m$ and $\eps(m)$.

\begin{lemma}\label{III:lem:var}
Let $r\in\cA_w$, $m\in\LL$ and $j\in\{1,\dots,n\}$. Then
\[
\frac{\partial U_m}{\partial r_j}=\frac1{2\pi r_j}\int_0^{2\pi}\big(\beta_j(m;\theta)+i\alpha_j(\theta)\big)^2\,d\theta\qquad\text{and}\qquad -\frac{\partial\eps(m)}{\partial r_j}=\frac1{2\pi r_j}\int_0^{2\pi}\beta_j(m;\theta)^2\,d\theta .
\]
\end{lemma}

\begin{proof}
Let $\kappa\in\{0,1\}$, and let $(\zeta,\eta)$ be the solution of \eqref{III:eq:sys} with $\mu=m$. We first compute the derivative of $Q$. Let $\cN$ be the operator that multiplies the entry with the index $(j,k)$ by $k$, for every $k\in\N$, and all entries of the other blocks by $0$.

Recall that $Q(r)=\cS(\zeta(r),\eta(r);r)$, where $\cS$ is the polynomial \eqref{III:eq:S}, whose coefficients $T$, $T^\sharp$, $\ell$ and $\ell'$ are holomorphic in $r$, and $r\mapsto(\zeta(r),\eta(r))$ is holomorphic with values in $\ell^2(J)\times\ell^2(J)$. By the chain rule, $\partial Q/\partial r_j$ is the sum of the derivative of $\cS$ in the direction $(\partial\zeta/\partial r_j,\partial\eta/\partial r_j)$ and of the derivative of the coefficients of $\cS$ at the fixed point $(\zeta,\eta)$. The first term vanishes, because $(\zeta,\eta)$ is a critical point of $\cS$. The radius $r_j$ enters $T$ and $\ell$ through the factors $r_j^k$ of the entries with an index $(j,k)$. Hence
\[
r_j\frac{\partial T}{\partial r_j}=\cN T+T\cN,\qquad r_j\frac{\partial\ell}{\partial r_j}=\cN\ell,
\]
and likewise for $T^\sharp$ and $\ell'$. By Lemma~\ref{III:lem:T}(2) these are bounded operators and elements of $\ell^2(J)$, respectively, and by \eqref{III:eq:decay} the vectors $\cN\zeta$ and $\cN\eta$ lie in $\ell^2(J)$. Since $T$ and $T^\sharp$ are symmetric, we get
\begin{align*}
r_j\frac{\partial Q}{\partial r_j}&=\zeta\cdot\cN\ell-\eta\cdot\cN\ell'-\tfrac12\zeta\cdot(\cN T+T\cN)\zeta-\tfrac12\eta\cdot(\cN T^\sharp+T^\sharp\cN)\eta\\
&=\cN\zeta\cdot(\ell-T\zeta)-\cN\eta\cdot(\ell'+T^\sharp\eta)=\cN\zeta\cdot\eta+\cN\eta\cdot\zeta=2\sum_{k\ge1}k\,\zeta_{j,k}\,\eta_{j,k},
\end{align*}
where we used \eqref{III:eq:sys} in the last line. By \eqref{III:eq:U}, $U_m$ (for $\kappa=1$) and $-\eps(m)$ (for $\kappa=0$) are equal to $\sum_im_i^2\log r_i+Q$ plus a term that does not depend on $r$. Hence their derivatives with respect to $r_j$, multiplied by $r_j$, are equal to
\[
m_j^2+2\sum_{k\ge1}k\,\zeta_{j,k}\,\eta_{j,k}=\frac1{2\pi}\int_0^{2\pi}\Big(m_j+\sum_{k\ge1}\sqrt k\,\big(\eta_{j,k}e^{ik\theta}+\zeta_{j,k}e^{-ik\theta}\big)\Big)^2d\theta .
\]
It remains to identify the function in the parentheses. Since $\zeta=\zeta^{(m)}+\kappa\zeta^{(w)}$ and, by \eqref{III:eq:real}, $\eta=\conj{\zeta^{(m)}}-\kappa\,\conj{\zeta^{(w)}}$, this function is equal to
\[
m_j+\sum_{k\ge1}\sqrt k\cdot2\re\big(\zeta^{(m)}_{j,k}e^{-ik\theta}\big)+\kappa\sum_{k\ge1}\sqrt k\cdot2i\im\big(\zeta^{(w)}_{j,k}e^{-ik\theta}\big)=\beta_j(m;\theta)+i\kappa\,\alpha_j(\theta).
\]
This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}, assuming Theorem~\ref{thm:A}]
Let $r\in\cA_w$ be the vector of the radii of $\Om$, and let $x(\mu)=2V_\mu$. By Theorem~\ref{thm:A} and Lemma~\ref{lem:RSD}(2),
\[
\Psi_\Om(w)=e^{\cE(w)}\,\frac{\Theta(x)}{\Theta(0)}>0 .
\]
As we noted before Theorem~\ref{thm:A}, the two series in the first formula of that theorem may be differentiated term by term. Hence $\Psi_\Om(w)$ is differentiable with respect to $r_j$. Since $e^{U_m}=e^{\cE(w)}e^{-\eps(m)}e^{ix(m)}$, Lemma~\ref{III:lem:var} gives
\begin{equation}\label{III:eq:logder}
\frac{\partial\log\Psi_\Om(w)}{\partial r_j}=\frac1{2\pi r_j}\int_0^{2\pi}\Big(\big\langle(\beta_j+i\alpha_j)^2\big\rangle_x-\big\langle\beta_j^2\big\rangle_0\Big)\,d\theta,
\end{equation}
where $\beta_j=\beta_j(\cdot\,;\theta)$ and $\alpha_j=\alpha_j(\theta)$. The integral and the sums over $m$ may be interchanged, because $|\beta_j(m;\theta)|\le C|m|$ and $|\alpha_j(\theta)|\le C$ with a constant $C$ that does not depend on $m$ and $\theta$.

We compute the integrand for a fixed $\theta$. Since $m\mapsto\beta_j(m;\theta)$ is odd and $\eps$ is even, $\langle\beta_j\rangle_0=0$ and $\langle\beta_j\rangle_x=i\sigma_j$, where $\sigma_j$ is the real number defined in \eqref{III:eq:sigmaR}. Hence $\langle\beta_j^2\rangle_0=\Var_0(\beta_j)$ and $\langle\beta_j^2\rangle_x=\Var_x(\beta_j)+\langle\beta_j\rangle_x^2=\Var_x(\beta_j)-\sigma_j^2$. Therefore
\begin{align*}
\big\langle(\beta_j+i\alpha_j)^2\big\rangle_x-\big\langle\beta_j^2\big\rangle_0&=\langle\beta_j^2\rangle_x+2i\alpha_j\langle\beta_j\rangle_x-\alpha_j^2-\langle\beta_j^2\rangle_0\\
&=\Var_x(\beta_j)-\sigma_j^2-2\alpha_j\sigma_j-\alpha_j^2-\Var_0(\beta_j)=-(\alpha_j+\sigma_j)^2-R_j .
\end{align*}
Inserting this into \eqref{III:eq:logder}, we obtain (1). Part~(2) is Lemma~\ref{lem:RSD}(3) with $\beta=\beta_j(\cdot\,;\theta)$. Since $\Psi_\Om(w)>0$, (3) follows from (1) and (2). This completes the proof.
\end{proof}

\begin{remark}\label{III:rem:B}
The positivity of $\Psi_\Om(w)$, which is contained in Result~\ref{res:Psi} and is deduced in \cite{Sar26} from a theorem of Bell, is not used in the proof of Theorem~\ref{thm:B}; it is obtained here from Theorem~\ref{thm:A} and Lemma~\ref{lem:RSD}. Thus Theorem~\ref{thm:B} gives a proof of Result~\ref{res:main} that uses only Section~2 of \cite{Sar26}, without Bell's theorem.
\end{remark}

\section{Proof of the formula}\label{sec:minors}

In this section we prove Theorem~\ref{thm:A}. We write $\Psi_\Om(w)$ as a quotient of two determinants, expand the numerator in minors of $\cK$, which are given by Cauchy's determinant formula, and sum the expansion over one disk after another. This proves the formula for small radii, and it is then extended to all radii by analytic continuation. The scheme of expanding a determinant in Cauchy minors and of identifying the result with a lattice sum follows Tuite--Zuevsky~\cite{TZ11}, who treated a determinant that arises in genus two.

The notation of Section~\ref{III:ssec:radii} remains in force. The set $J=\{1,\dots,n\}\times\N$ is ordered lexicographically, and minors are formed with respect to this order. For $N\in\Z$ we put $s_N:=(-1)^{N(N-1)/2}$, so that
\begin{equation}\label{III:eq:sN}
s_{N+1}=(-1)^N s_N\qquad\text{for all }N\in\Z .
\end{equation}
For a finite ordered family $x=(x_1,\dots,x_N)$ of complex numbers or variables let $\Delta(x):=\prod_{i<i'}(x_i-x_{i'})$. We shall use Cauchy's determinant formula, see \cite[(2.7)]{Kra99}, in the form
\begin{equation}\label{III:eq:cauchy}
\det\Big(\frac1{x_i-y_{i'}}\Big)_{i,i'=1}^N=s_N\,\frac{\Delta(x)\,\Delta(y)}{\prod_{i,i'}(x_i-y_{i'})} .
\end{equation}

\subsection{Expansion in minors}\label{III:ssec:minors}

We need some facts about Fredholm determinants. For a trace class operator $X$ on a separable Hilbert space, $\norm X_1$ denotes the trace norm and $\det(I+X)$ the Fredholm determinant. The following facts will be used to give a meaning to the determinants below and to compute them by finite sections.

\begin{result}[see {\cite{Sim05}}; for part~(2) see {\cite[Theorem~3.5(a)]{Sim05}}]\label{III:res:fredholm}
Let $X$ and $Y$ be trace class operators on a separable Hilbert space. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $|\det(I+X)-\det(I+Y)|\le\norm{X-Y}_1\exp\big(1+\norm X_1+\norm Y_1\big)$.
\item $\det\big((I+X)(I+Y)\big)=\det(I+X)\,\det(I+Y)$.
\item Let $(X_{ab})_{a,b\in\mathcal I}$ be the matrix of $X$ with respect to an orthonormal basis indexed by a countable set $\mathcal I$, and let $\mathcal I_1\subset\mathcal I_2\subset\cdots$ be finite sets with union $\mathcal I$. Then $\det(I+X)=\lim_{N\to\infty}\det\big((\delta_{ab}+X_{ab})_{a,b\in\mathcal I_N}\big)$.
\end{enumerate}
\end{result}

By part~(3), the determinant of a block triangular operator of the form $I+X$ is the product of the determinants of its diagonal blocks. We shall also use the following consequence of the Cauchy--Binet formula. Let $Y=(Y_{b,a})$ be a matrix whose rows and columns are indexed by countable ordered sets, and suppose that $\norm Y_2^2:=\sum_{a,b}|Y_{b,a}|^2<\infty$. For finite sets $B$ of row indices and $A$ of column indices let $Y_{B,A}$ be the corresponding submatrix. Then
\begin{equation}\label{III:eq:CB}
\sum_{|A|=|B|<\infty}|\det Y_{B,A}|^2\le\exp\big(\norm Y_2^2\big).
\end{equation}
It suffices to prove this for finite matrices $Y$. In this case, expanding $\det(I+Y^*Y)$ in principal minors and applying the Cauchy--Binet formula to each of them, we get
\begin{equation}\label{III:eq:CBfin}
\det(I+Y^*Y)=\sum_A\det\big((Y^*Y)_{A,A}\big)=\sum_{|A|=|B|}|\det Y_{B,A}|^2,
\end{equation}
and if $\nu_1,\nu_2,\dots\ge0$ are the eigenvalues of $Y^*Y$, then $\det(I+Y^*Y)=\prod_i(1+\nu_i)\le\exp\big(\sum_i\nu_i\big)=\exp(\norm Y_2^2)$.

\smallskip
Let $r\in\cA_w$ and $\Om=\Om_r$. We write $\cK_{b,a}$, $a,b\in J$, for the matrix entries of $\cK$; thus $\cK_{(j,l),(i,k)}=(K_{ji})_{lk}$ is given by \eqref{II:eq:Kentries} if $i\ne j$, and it is $0$ if $i=j$. Let $v$ be the vector in \eqref{II:eq:qH}. We write $\Phi:=\Phi(w)=(\Phi_a)_{a\in J}$ and $\Phi^*:=\conj\Phi^{\,T}$. For finite sets $A,B\subset J$ with $|A|=|B|$ we put
\[
P_{B,A}:=\det\begin{pmatrix}1&(\Phi_a)_{a\in A}\\(v_b)_{b\in B}&(\cK_{b,a})_{b\in B,\,a\in A}\end{pmatrix}.
\]
Since $\cK$ is a Hilbert--Schmidt operator, $\cK^*\cK$ is of trace class, and we put $D:=\det(I+\cK^*\cK)$. Since $\cK^*\cK\ge0$, we have $D\ge1$.

\begin{lemma}\label{III:lem:minor}
Let $r\in\cA_w$ and let $P_{B,A}$ and $D$ be as above. Then the following hold, where the sums are over all pairs of finite subsets $A,B$ of $J$ with $|A|=|B|$ and converge absolutely:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $D\,\Psi_\Om(w)=\sum_{|A|=|B|}(-1)^{|A|}\,P_{B,A}\,\conj{P_{A,B}}$.
\item $D=\sum_{|A|=|B|}|\det\cK_{B,A}|^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: absolute summability.} Let $i\ne j$, $d:=|z_i-z_j|$, $x:=r_i/d$ and $y:=r_j/d$, so that $x+y<1$. By \eqref{II:eq:Kentries},
\[
\sum_{k,l\ge1}|\cK_{(j,l),(i,k)}|=\frac d{\sqrt{r_ir_j}}\sum_{k,l\ge1}\binom{k+l-2}{l-1}x^ky^l=\frac d{\sqrt{r_ir_j}}\cdot\frac{xy}{1-x-y}<\infty .
\]
Hence the entries of $\cK$ are absolutely summable, and so are those of $\Phi$, because $r_j<|w-z_j|$ for all $j$, and those of $v$. In particular, $\cK$ is a trace class operator.

\emph{Step 2: two block operators.} By Result~\ref{res:laurent}, $\cK^*=-\conj\cK$, so that $\cB=I+\cK^*\cK=I-\conj\cK\cK$. On $\ell^2(J)\oplus\ell^2(J)$ and on $\C^2\oplus\ell^2(J)\oplus\ell^2(J)$, respectively, we consider the operators
\[
\mathcal M:=\begin{pmatrix}I&\conj\cK\\\cK&I\end{pmatrix},\qquad
\widehat{\mathcal M}:=\begin{pmatrix}1&0&\Phi^T&0\\0&1&0&\Phi^*\\0&v&I&\conj\cK\\v&0&\cK&I\end{pmatrix}=\begin{pmatrix}I_2&Y\\Z&\mathcal M\end{pmatrix},
\]
where
\[
Y:=\begin{pmatrix}\Phi^T&0\\0&\Phi^*\end{pmatrix},\qquad Z:=\begin{pmatrix}0&v\\v&0\end{pmatrix}.
\]
By Step~1, $\mathcal M-I$ and $\widehat{\mathcal M}-I$ are of trace class, so both operators have Fredholm determinants. From
\[
\mathcal M=\begin{pmatrix}I&\conj\cK\\0&I\end{pmatrix}\begin{pmatrix}I-\conj\cK\cK&0\\\cK&I\end{pmatrix}
\]
and Result~\ref{III:res:fredholm} we get $\det\mathcal M=\det(I-\conj\cK\cK)=D$. Next, $\conj\cB=I-\cK\conj\cK$, and hence $\cB\conj\cK=\conj\cK\,\conj\cB$, i.e., $\cB^{-1}\conj\cK=\conj\cK\,\conj\cB^{\,-1}$. Using this identity, one verifies by multiplication that
\[
\mathcal M^{-1}=\begin{pmatrix}\cB^{-1}&-\cB^{-1}\conj\cK\\-\cK\cB^{-1}&\conj\cB^{\,-1}\end{pmatrix}.
\]
Put $u:=\cB^{-1}v$. Since $v$ is real, $\conj\cB^{\,-1}v=\conj u$ and $\cB^{-1}\conj\cK v=\conj\cK\,\conj u=\conj{\cK u}$. Therefore
\[
\mathcal M^{-1}Z=\begin{pmatrix}-\conj{\cK u}&u\\\conj u&-\cK u\end{pmatrix}
\]
and
\[
I_2-Y\mathcal M^{-1}Z=\begin{pmatrix}1+\Phi^T\conj{\cK u}&-\Phi^Tu\\-\conj{\Phi^Tu}&1+\conj{\Phi^T\conj{\cK u}}\end{pmatrix}=\begin{pmatrix}q(w)&-H(w)\\-\conj{H(w)}&\conj{q(w)}\end{pmatrix},
\]
by \eqref{II:eq:qH}. The determinant of this matrix is $|q(w)|^2-|H(w)|^2=\Psi_\Om(w)$. From the factorization
\[
\widehat{\mathcal M}=\begin{pmatrix}I_2-Y\mathcal M^{-1}Z&Y\mathcal M^{-1}\\0&I\end{pmatrix}\begin{pmatrix}I_2&0\\Z&\mathcal M\end{pmatrix}
\]
and Result~\ref{III:res:fredholm} we conclude that $\det\widehat{\mathcal M}=D\,\Psi_\Om(w)$.

\emph{Step 3: finite sections.} Let $\mathcal F\subset J$ be finite, and let $\widehat{\mathcal M}_{\mathcal F}$ be the submatrix of $\widehat{\mathcal M}$ whose rows and columns are the first two together with those with indices in $\mathcal F$ in the third and in the fourth block. We expand $\det\widehat{\mathcal M}_{\mathcal F}$ with respect to the terms $1$ on the diagonal of the third and the fourth block. This expresses it as the sum, over all $A,B\subset\mathcal F$, of the principal minors of
\[
\widehat{\mathcal M}_{\mathcal F}-(0\oplus I\oplus I)
\]
with the first two indices, the indices $A$ in the third block and the indices $B$ in the fourth block. In such a minor the rows $1$ and $B$ have nonzero entries only in the columns $1$ and $A$, and the rows $2$ and $A$ have nonzero entries only in the columns $2$ and $B$. Hence the minor vanishes unless $|A|=|B|$. Let $|A|=|B|=N$. We bring the rows into the order $1,B,2,A$ and the columns into the order $1,A,2,B$. For the rows, the $N$ rows $B$ are moved past $N+1$ rows, which gives the sign $(-1)^{N(N+1)}=1$; for the columns, the $N$ columns $A$ are moved past one column, which gives the sign $(-1)^N$. The matrix is now block diagonal with the blocks
\[
\begin{pmatrix}1&(\Phi_a)_{a\in A}\\(v_b)_{b\in B}&\cK_{B,A}\end{pmatrix}\qquad\text{and}\qquad\begin{pmatrix}1&(\conj{\Phi_b})_{b\in B}\\(v_a)_{a\in A}&\conj{\cK_{A,B}}\end{pmatrix},
\]
whose determinants are $P_{B,A}$ and $\conj{P_{A,B}}$. Hence
\begin{equation}\label{III:eq:finite}
\det\widehat{\mathcal M}_{\mathcal F}=\sum_{A,B\subset\mathcal F,\ |A|=|B|}(-1)^{|A|}\,P_{B,A}\,\conj{P_{A,B}} .
\end{equation}

\emph{Step 4: passage to the limit.} The numbers $P_{B,A}$ are minors of the matrix $\begin{pmatrix}1&\Phi^T\\v&\cK\end{pmatrix}$, whose entries are square summable. By \eqref{III:eq:CB}, $\sum|P_{B,A}|^2<\infty$, and the Cauchy--Schwarz inequality shows that the series in (1) converges absolutely. We let $\mathcal F$ increase to $J$. By Result~\ref{III:res:fredholm}(3), the left side of \eqref{III:eq:finite} tends to $\det\widehat{\mathcal M}=D\,\Psi_\Om(w)$. This proves (1). For (2), let $\cK_{\mathcal F}$ be the submatrix of $\cK$ with row and column indices in $\mathcal F$, extended by $0$. Then $\cK_{\mathcal F}\to\cK$ in the Hilbert--Schmidt norm, and hence $\cK_{\mathcal F}^*\cK_{\mathcal F}\to\cK^*\cK$ in the trace norm. By Result~\ref{III:res:fredholm}(1) and \eqref{III:eq:CBfin},
\[
D=\lim_{\mathcal F}\det\big(I+\cK_{\mathcal F}^*\cK_{\mathcal F}\big)=\lim_{\mathcal F}\sum_{A,B\subset\mathcal F,\ |A|=|B|}|\det\cK_{B,A}|^2,
\]
which is (2). This completes the proof.
\end{proof}

\subsection{The minors as coefficients}\label{III:ssec:coef}

Let $A,B\subset J$ be finite with $|A|=|B|=N$. We group these sets by disks: for $j\in\{1,\dots,n\}$ let $A_j:=\{k:(j,k)\in A\}$ and $B_j:=\{l:(j,l)\in B\}$, and put
\[
a_j:=|A_j|,\qquad b_j:=|B_j|,\qquad m_j:=b_j-a_j .
\]
Then $\sum_ja_j=\sum_jb_j=N$ and $\sum_jm_j=0$. For finite sets $A',B'\subset\N$ we put
\[
\wt(A',B'):=\sum_{l\in B'}(2l-1)+\sum_{k\in A'}(2k-1).
\]
To each $b=(j,l)\in B$ we attach a variable $x_b=z_j+s_b$, and to each $a=(i,k)\in A$ a variable $y_a=z_i+t_a$; we say that $x_b$ belongs to the disk $j$ and $y_a$ to the disk $i$. For a function $f$ of these variables we denote by $[f]_{B,A}$ the coefficient of
\[
\prod_{b=(j,l)\in B}s_b^{\,l-1}\prod_{a=(i,k)\in A}t_a^{\,k-1}
\]
in the Laurent expansion of $f$ in the region where all $s_b$ and $t_a$ are small and $|t_a|<|s_b|$ whenever $a$ and $b$ belong to the same disk. All functions $f$ below are products of a holomorphic function of the small variables $s_b,t_a$ and of factors $(x_b-y_a)^{-1}=(s_b-t_a)^{-1}$ with $a$ and $b$ in the same disk, and in this region
\begin{equation}\label{III:eq:geom}
\frac1{s-t}=\sum_{\nu\ge0}t^\nu s^{-\nu-1}\qquad(|t|<|s|).
\end{equation}
The symbol $[f]_{A,B}$ has the same meaning with the roles of $A$ and $B$ interchanged, i.e., the variables $x$ are attached to the elements of $A$ and the variables $y$ to the elements of $B$.

We claim that
\begin{equation}\label{III:eq:coef}
P_{B,A}=\prod_{(j,l)\in B}r_j^{\,l-1/2}\prod_{(i,k)\in A}r_i^{\,k-1/2}\ \left[\det\begin{pmatrix}1&\big(\frac1{w-y_a}\big)_{a\in A}\\(1)_{b\in B}&\big(\frac1{x_b-y_a}\big)_{b\in B,\,a\in A}\end{pmatrix}\right]_{B,A}.
\end{equation}

\noindent\emph{Proof of the claim.} We compare the Leibniz expansions of the two determinants. In each term of the determinant on the right side, the variable $x_b$ occurs only in the factor taken from the row $b$, and $y_a$ only in the factor taken from the column $a$. So we may extract the coefficient factor by factor. The coefficient of $t^{k-1}$ in $1/(w-z_i-t)$ is $(w-z_i)^{-k}$, which multiplied by $r_i^{k-1/2}$ is $\Phi_{(i,k)}$. The coefficient of $s^{l-1}$ in the constant $1$ is $1$ for $l=1$ and $0$ for $l\ge2$, which multiplied by $r_j^{l-1/2}$ is $v_{(j,l)}$. For $i\ne j$ and $d:=z_j-z_i$,
\[
\frac1{z_j+s-z_i-t}=\sum_{\nu\ge0}(-1)^\nu\frac{(s-t)^\nu}{d^{\nu+1}},
\]
and here the coefficient of $s^{l-1}t^{k-1}$ is
\[
(-1)^{k+l-2}(-1)^{k-1}\binom{k+l-2}{l-1}d^{-(k+l-1)}=(-1)^{l-1}\binom{k+l-2}{l-1}d^{-(k+l-1)},
\]
which multiplied by $r_j^{l-1/2}r_i^{k-1/2}$ is $\cK_{(j,l),(i,k)}$ by \eqref{II:eq:Kentries}. Finally, let $a$ and $b=(j,l)$ belong to the same disk. By \eqref{III:eq:geom}, $1/(x_b-y_a)$ contains only negative powers of $s_b$. A term of the Leibniz expansion that contains this factor therefore does not contribute to the coefficient of $s_b^{l-1}$, $l\ge1$; and the corresponding entry $\cK_{b,a}$ is $0$. This proves the claim.

\smallskip
Next we evaluate the determinant in \eqref{III:eq:coef}. We apply \eqref{III:eq:cauchy} to the $N+1$ points $w,(x_b)$ and the $N+1$ points $y_0,(y_a)$, multiply the first column by $-y_0$ and let $y_0\to\infty$. The first column then tends to the column with all entries $1$, and on the right side
\[
-y_0\cdot\frac{\prod_a(y_0-y_a)}{(w-y_0)\prod_b(x_b-y_0)}\longrightarrow-(-1)^{N+1}=(-1)^N .
\]
Since $(-1)^Ns_{N+1}=s_N$ by \eqref{III:eq:sN}, we obtain
\begin{equation}\label{III:eq:bordered}
\det\begin{pmatrix}1&\frac1{w-y_a}\\1&\frac1{x_b-y_a}\end{pmatrix}=s_N\,\frac{\prod_b(w-x_b)\,\Delta(x)\,\Delta(y)}{\prod_a(w-y_a)\,\prod_{a,b}(x_b-y_a)} .
\end{equation}
We give each variable $x_b$ the charge $\varsigma(x_b):=1$ and each variable $y_a$ the charge $\varsigma(y_a):=-1$, and for one disk we put
\[
\cI(x,y):=\frac{\Delta(x)\,\Delta(y)}{\prod_{b,a}(x_b-y_a)} .
\]
Let $\cI_j$ be this expression for the variables that belong to the disk $j$. In \eqref{III:eq:bordered} we arrange the factors by disks. For $i<j$, for $a$ in the disk $i$ and $b$ in the disk $j$ we replace $x_b-y_a$ by $-(y_a-x_b)$; there are $a_ib_j$ such factors for each pair $i<j$. Hence the determinant in \eqref{III:eq:bordered} is equal to
\begin{equation}\label{III:eq:charges}
s_N\,(-1)^{\sum_{i<j}a_ib_j}\ \prod_j\cI_j\ \prod_{i<j}\ \prod_{\substack{e\text{ in disk }i\\e'\text{ in disk }j}}(e-e')^{\varsigma(e)\varsigma(e')}\ \prod_e(w-e)^{\varsigma(e)},
\end{equation}
where $e$ and $e'$ run through the variables. For $P_{A,B}$ we have the same formula with the roles of $A$ and $B$ interchanged: now the variables attached to $A$ have the charge $1$ and those attached to $B$ the charge $-1$, i.e., all these charges are reversed, and the sign is $s_N(-1)^{\sum_{i<j}b_ia_j}$. Thus the product of $(-1)^N$ and of the signs of $P_{B,A}$ and $\conj{P_{A,B}}$ is
\begin{equation}\label{III:eq:sign}
(-1)^{N+\sum_{i<j}(a_ib_j+b_ia_j)}=(-1)^{\sum_ja_jb_j},
\end{equation}
because $N\equiv N^2=\sum_ia_i\sum_jb_j=\sum_ja_jb_j+\sum_{i<j}(a_ib_j+b_ia_j)\pmod2$. Hence the sign is a product of signs that belong to the single disks. This allows us to sum the series in Lemma~\ref{III:lem:minor}(1) over the sets $A_j,B_j$ of one disk at a time.

\subsection{One disk}\label{III:ssec:one}

Let $h$ be a holomorphic function without zeros near $0\in\C$. We write
\begin{equation}\label{III:eq:hk}
\log\frac{h(t)}{h(0)}=\sum_{k\ge1}h_k\,t^k .
\end{equation}
For finite sets $A,B\subset\N$ let $c_{B,A}[h]$ be the coefficient of $\prod_{l\in B}x_l^{\,l-1}\prod_{k\in A}y_k^{\,k-1}$ in the Laurent expansion of
\[
\cI(x,y)\ \frac{\prod_{l\in B}h(x_l)}{\prod_{k\in A}h(y_k)}
\]
in the region where all variables are small and $|y_k|<|x_l|$ for all $k$ and $l$. Here the first index set always labels the variables $x$, so $c_{A,B}[g]$ is the coefficient of $\prod_{k\in A}x_k^{\,k-1}\prod_{l\in B}y_l^{\,l-1}$ in the expansion of $\cI(x,y)\prod_{k\in A}g(x_k)/\prod_{l\in B}g(y_l)$. The following lemma is the main step in the proof of Theorem~\ref{thm:A}.

\begin{lemma}\label{III:lem:one}
Let $m\in\Z$, and let $h$ and $g$ be holomorphic functions without zeros near $0\in\C$. Then, as formal power series in $\rho$,
\[
\sum_{|B|-|A|=m}(-1)^{|A||B|}\,\rho^{\,\wt(A,B)}\,c_{B,A}[h]\,\conj{c_{A,B}[g]}
=\rho^{\,m^2}\,h(0)^m\,\conj{g(0)}^{\,-m}\,\exp\Big(-\sum_{k\ge1}k\,\rho^{2k}\,h_k\,\conj{g_k}\Big),
\]
where the sum is over all pairs of finite sets $A,B\subset\N$ with $|B|-|A|=m$.
\end{lemma}

We prove the identity for rational functions $h$ and $g$ by computing a determinant in two ways, and then we use a density argument.

\begin{proof}
\emph{Step 1: reduction to rational functions.} For each $N_0$ there are only finitely many pairs $(A,B)$ with $\wt(A,B)=N_0$, so both sides are well defined formal power series. After division by $h(0)^m\,\conj{g(0)}^{\,-m}$ the coefficient of each power of $\rho$, on either side, is a polynomial in finitely many of the numbers $h_k$ and $\conj{g_k}$. For the right side this is immediate. For the left side note that
\[
\frac{\prod_{l\in B}h(x_l)}{\prod_{k\in A}h(y_k)}=h(0)^{|B|-|A|}\exp\Big(\sum_{\nu\ge1}h_\nu\Big(\sum_{l\in B}x_l^\nu-\sum_{k\in A}y_k^\nu\Big)\Big),
\]
and that the part of the exponential that is homogeneous of a given degree $\nu_0$ in the variables is a polynomial in the variables and in $h_1,\dots,h_{\nu_0}$. Since $\cI(x,y)$ is homogeneous, only one such degree contributes to the coefficient $c_{B,A}[h]$. Hence $h(0)^{-m}c_{B,A}[h]$ is a polynomial in finitely many of the $h_k$, and the same holds for $g$.

Fix a power of $\rho$ and let $k_0$ be so large that only the numbers $h_k,g_k$ with $k\le k_0$ occur in its coefficients. By continuity it suffices to prove the identity for a set of pairs $(h,g)$ for which the vectors $(h_1,\dots,h_{k_0},g_1,\dots,g_{k_0})$ are dense in $\C^{2k_0}$. We take
\begin{equation}\label{III:eq:rational}
\begin{aligned}
h(t)&=\frac{\prod_{i=1}^p(u_i-t)}{\prod_{i=1}^{p'}(v_i-t)},&p'-p&=m,\\
g(t)&=\frac{\prod_{i=1}^d(\tilde u_i-t)}{\prod_{i=1}^{d'}(\tilde v_i-t)},&d-d'&=m,
\end{aligned}
\end{equation}
where the points $u_i,v_i$ are nonzero and pairwise distinct, and the points $\tilde u_i,\tilde v_i$ are nonzero and pairwise distinct. For such $h$ and $g$ we have
\begin{equation}\label{III:eq:hkrat}
h_k=-\frac1k\Big(\sum_iu_i^{-k}-\sum_iv_i^{-k}\Big),\qquad g_k=-\frac1k\Big(\sum_i\tilde u_i^{\,-k}-\sum_i\tilde v_i^{\,-k}\Big).
\end{equation}
To see that the set is dense, let $h_1,\dots,h_{k_0}\in\C$ be given, and let $\Pi(t)$ be the Taylor polynomial of degree at most $k_0$ at $0$ of $\exp\big(-\sum_{k\le k_0}h_kt^k\big)$. Then $\Pi(0)=1$, so the zeros of $\Pi$ are different from $0$, and $1/\Pi$ is of the form \eqref{III:eq:rational}, up to a constant factor and except that $p'-p$ is not prescribed and that the zeros of $\Pi$ may be multiple; its first $k_0$ coefficients in the sense of \eqref{III:eq:hk} are $h_1,\dots,h_{k_0}$. Now we move the zeros slightly to make them distinct, and we add points $u_i$ or $v_i$ of large modulus to obtain $p'-p=m$. By \eqref{III:eq:hkrat} the resulting change of $h_1,\dots,h_{k_0}$ is as small as we please. The same argument applies to $g$, and the two choices are independent of each other.

From now on let $h$ and $g$ be as in \eqref{III:eq:rational}. Let $\rho_1>0$ be the smallest of the moduli of the points $u_i,v_i,\tilde u_i,\tilde v_i$ (we take $\rho_1:=1$ if there are no such points), and let $0<\rho<\rho_1$. We put
\[
c_h:=\frac{\Delta(u)\,\Delta(v)}{\prod_{i,i'}(u_i-v_{i'})},\qquad c_g:=\frac{\Delta(\tilde u)\,\Delta(\tilde v)}{\prod_{i,i'}(\tilde u_i-\tilde v_{i'})}.
\]
These numbers are different from $0$.

\emph{Step 2: the coefficients as determinants.} Let $A,B\subset\N$ be finite sets with $a:=|A|$, $b:=|B|$ and $b-a=m$. Then $p+b=p'+a$ and $d+a=d'+b$. We apply \eqref{III:eq:cauchy} to the $p+b$ points $u_i,x_l$ $(l\in B)$ and the $p'+a$ points $v_i,y_k$ $(k\in A)$. We have $\Delta(u,x)=\Delta(u)\Delta(x)\prod(u_i-x_l)$ and $\Delta(v,y)=\Delta(v)\Delta(y)\prod(v_i-y_k)$, and $\prod(x_l-v_i)=(-1)^{bp'}\prod(v_i-x_l)$. Hence the Cauchy determinant is equal to
\[
s_{p+b}\,(-1)^{bp'}\,c_h\,\cI(x,y)\,\frac{\prod_{l\in B}h(x_l)}{\prod_{k\in A}h(y_k)} .
\]
We extract the coefficient of $\prod_{l\in B}x_l^{\,l-1}\prod_{k\in A}y_k^{\,k-1}$ in the region $|y_k|<|x_l|$. In the Leibniz expansion of the determinant each variable occurs in only one factor of each term, and
\[
\frac1{u-y}=\sum_{k\ge1}y^{k-1}u^{-k},\qquad\frac1{x-v}=-\sum_{l\ge1}x^{l-1}v^{-l},
\]
while, by \eqref{III:eq:geom}, the terms that contain a factor $1/(x_l-y_k)$ do not contribute. It follows that
\begin{equation}\label{III:eq:M}
M_{B,A}:=\det\begin{pmatrix}\frac1{u_i-v_{i'}}&(u_i^{-k})_{k\in A}\\-(v_{i'}^{-l})_{l\in B}&0\end{pmatrix}=s_{p+b}\,(-1)^{bp'}\,c_h\,c_{B,A}[h] .
\end{equation}
In the same way, with the points $\tilde u_i,x_k$ $(k\in A)$ and $\tilde v_i,y_l$ $(l\in B)$, we get
\begin{equation}\label{III:eq:Mtilde}
\widetilde M_{A,B}:=\det\begin{pmatrix}\frac1{\tilde u_i-\tilde v_{i'}}&(\tilde u_i^{\,-l})_{l\in B}\\-(\tilde v_{i'}^{\,-k})_{k\in A}&0\end{pmatrix}=s_{d+a}\,(-1)^{ad'}\,c_g\,c_{A,B}[g] .
\end{equation}

\emph{Step 3: absolute convergence.} The number $\rho^{\wt(A,B)/2}M_{B,A}$ is a minor of the matrix
\[
\begin{pmatrix}\frac1{u_i-v_{i'}}&(\rho^{k-1/2}u_i^{-k})_{k\ge1}\\-(\rho^{l-1/2}v_{i'}^{-l})_{l\ge1}&0\end{pmatrix},
\]
whose entries are square summable, because $\rho<\rho_1$. By \eqref{III:eq:CB}, $\sum_{A,B}\rho^{\wt(A,B)}|M_{B,A}|^2<\infty$, and similarly $\sum_{A,B}\rho^{\wt(A,B)}|\widetilde M_{A,B}|^2<\infty$. Since $c_h$ and $c_g$ are not $0$, the Cauchy--Schwarz inequality, \eqref{III:eq:M} and \eqref{III:eq:Mtilde} give
\begin{equation}\label{III:eq:abs}
\sum_{|B|-|A|=m}\rho^{\,\wt(A,B)}\,|c_{B,A}[h]|\,|c_{A,B}[g]|<\infty\qquad(0<\rho<\rho_1).
\end{equation}
We denote by $\Sigma(\rho)$ the sum of the left side of the lemma. By \eqref{III:eq:abs}, it is a power series in $\rho$ that converges absolutely for $|\rho|<\rho_1$.

\emph{Step 4: summation.} Let $M\in\N$. We consider the matrix $\mathcal R_M$ with the row blocks $u,\tilde u,\{1,\dots,M\},\{1,\dots,M\}$ and the column blocks $v,\tilde v,\{1,\dots,M\},\{1,\dots,M\}$,
\[
\mathcal R_M:=\begin{pmatrix}\frac1{u-v}&0&\rho^{k-\frac12}u^{-k}&0\\0&\conj{\big(\frac1{\tilde u-\tilde v}\big)}&0&\rho^{l-\frac12}\,\conj{\tilde u}^{\,-l}\\0&-\rho^{k-\frac12}\,\conj{\tilde v}^{\,-k}&I&0\\-\rho^{l-\frac12}v^{-l}&0&0&I\end{pmatrix},
\]
where the indices of the points are omitted, and $k$ and $l$ are the indices in the third and the fourth block. It is a square matrix, since $p+d=p'+d'$. We expand $\det\mathcal R_M$ with respect to the terms $1$ on the diagonal of the last two blocks. The result is the sum over $A,B\subset\{1,\dots,M\}$ of the minors with the rows $u,\tilde u,A,B$ and the columns $v,\tilde v,A,B$ of the matrix obtained from $\mathcal R_M$ by replacing the two blocks $I$ by $0$. We bring the rows into the order $u,B,\tilde u,A$ and the columns into the order $v,A,\tilde v,B$. This gives the signs $(-1)^{b(d+a)}$ and $(-1)^{ad'}$, and the matrix becomes block diagonal. Its blocks have the sizes $(p+b)\times(p'+a)$ and $(d+a)\times(d'+b)$, so the minor vanishes unless $b-a=m$, and in this case the determinants of the two blocks are $\rho^{\wt(A,B)/2}M_{B,A}$ and $\rho^{\wt(A,B)/2}\,\conj{\widetilde M_{A,B}}$. Therefore
\[
\det\mathcal R_M=\sum_{\substack{A,B\subset\{1,\dots,M\}\\b-a=m}}(-1)^{ab+bd+ad'}\,\rho^{\,\wt(A,B)}\,M_{B,A}\,\conj{\widetilde M_{A,B}} .
\]
We insert \eqref{III:eq:M} and \eqref{III:eq:Mtilde}. The sign $(-1)^{ad'}$ occurs twice, and we get
\begin{equation}\label{III:eq:RM}
\begin{gathered}
\det\mathcal R_M=c_h\,\conj{c_g}\sum_{\substack{A,B\subset\{1,\dots,M\}\\b-a=m}}\epsilon_a\,(-1)^{ab}\,\rho^{\,\wt(A,B)}\,c_{B,A}[h]\,\conj{c_{A,B}[g]},\\
\epsilon_a:=s_{p+b}\,s_{d+a}\,(-1)^{b(d+p')},\qquad b=a+m .
\end{gathered}
\end{equation}
The sign $\epsilon_a$ does not depend on $a$. Indeed, we may define $\epsilon_a$ by the same formula for all $a\in\Z$, and by \eqref{III:eq:sN}, passing from $a$ to $a+1$ multiplies $\epsilon_a$ by
\[
(-1)^{(p+b)+(d+a)+(d+p')}=(-1)^{(p+p')+(a+b)}=(-1)^{m+m}=1 .
\]
Taking $a=-m$, we have $b=0$ and $\epsilon_a=s_p\,s_{d-m}=s_p\,s_{d'}$. As $M\to\infty$, the sum in \eqref{III:eq:RM} therefore tends to $s_ps_{d'}\Sigma(\rho)$, by \eqref{III:eq:abs}.

On the other hand, eliminating the last two blocks of $\mathcal R_M$, we see that $\det\mathcal R_M$ is the determinant of the matrix
\[
\begin{pmatrix}\frac1{u-v}&\sum_{k\le M}\rho^{2k-1}(u\,\conj{\tilde v})^{-k}\\\sum_{l\le M}\rho^{2l-1}(\conj{\tilde u}\,v)^{-l}&\frac1{\conj{\tilde u}-\conj{\tilde v}}\end{pmatrix}.
\]
Letting $M\to\infty$ and summing the geometric series, we obtain
\begin{equation}\label{III:eq:delta1}
\mathfrak D=s_p\,s_{d'}\,c_h\,\conj{c_g}\,\Sigma(\rho),\qquad\text{where}\quad\mathfrak D:=\det\begin{pmatrix}\frac1{u-v}&\frac\rho{u\,\conj{\tilde v}-\rho^2}\\[3pt]\frac\rho{\conj{\tilde u}\,v-\rho^2}&\frac1{\conj{\tilde u}-\conj{\tilde v}}\end{pmatrix}.
\end{equation}

\emph{Step 5: evaluation of $\mathfrak D$.} Put $\tilde u_i^*:=\rho^2/\conj{\tilde u_i}$ and $\tilde v_i^*:=\rho^2/\conj{\tilde v_i}$. These points have moduli smaller than $\rho$, so they are different from all $u_i$ and $v_i$. We have
\[
\frac\rho{u\,\conj{\tilde v}-\rho^2}=\frac\rho{\conj{\tilde v}}\cdot\frac1{u-\tilde v^*},\qquad
\frac\rho{\conj{\tilde u}\,v-\rho^2}=-\frac\rho{\conj{\tilde u}}\cdot\frac1{\tilde u^*-v},\qquad
\frac1{\conj{\tilde u}-\conj{\tilde v}}=-\frac\rho{\conj{\tilde u}}\cdot\frac\rho{\conj{\tilde v}}\cdot\frac1{\tilde u^*-\tilde v^*} .
\]
We take the factor $-\rho/\conj{\tilde u_i}$ out of each row $\tilde u_i$ and the factor $\rho/\conj{\tilde v_i}$ out of each column $\tilde v_i$. Thus $\mathfrak D$ is equal to
\[
(-1)^d\,\rho^{\,d+d'}\prod\conj{\tilde u}^{\,-1}\prod\conj{\tilde v}^{\,-1}
\]
times the Cauchy determinant of size $p+d$ for the points $u,\tilde u^*$ and the points $v,\tilde v^*$; here and below, a product without indices is over all the points that occur in it. By \eqref{III:eq:cauchy}, this Cauchy determinant is equal to
\[
s_{p+d}\,c_h\ \frac{\Delta(\tilde u^*)\,\Delta(\tilde v^*)}{\prod(\tilde u^*-\tilde v^*)}\ (-1)^{dp'}\ \frac{\prod(u-\tilde u^*)\prod(v-\tilde v^*)}{\prod(u-\tilde v^*)\prod(v-\tilde u^*)},
\]
where $(-1)^{dp'}$ comes from $\tilde u^*-v=-(v-\tilde u^*)$. Since
\[
\tilde u_i^*-\tilde u_{i'}^*=-\rho^2\,\frac{\conj{\tilde u_i}-\conj{\tilde u_{i'}}}{\conj{\tilde u_i}\,\conj{\tilde u_{i'}}},
\]
and similarly for the differences $\tilde v_i^*-\tilde v_{i'}^*$ and $\tilde u_i^*-\tilde v_{i'}^*$, we get
\[
\frac{\Delta(\tilde u^*)\,\Delta(\tilde v^*)}{\prod(\tilde u^*-\tilde v^*)}=(-\rho^2)^{\frac{d(d-1)+d'(d'-1)}2-dd'}\ \conj{c_g}\ \prod\conj{\tilde u}^{\,d'-d+1}\prod\conj{\tilde v}^{\,d-d'+1},
\]
and the exponent of $-\rho^2$ is equal to $\frac12(m^2-d-d')$, because $d-d'=m$. Since $\conj{g(0)}=\prod\conj{\tilde u}\,/\prod\conj{\tilde v}$, it follows that
\begin{equation}\label{III:eq:delta2}
\mathfrak D=(-1)^{d+\frac{m^2-d-d'}2+dp'}\,s_{p+d}\ \rho^{\,m^2}\,c_h\,\conj{c_g}\ \conj{g(0)}^{\,-m}\ \frac{\prod(u-\tilde u^*)\prod(v-\tilde v^*)}{\prod(u-\tilde v^*)\prod(v-\tilde u^*)} .
\end{equation}
In the last quotient we write $u-\tilde u^*=u\big(1-\rho^2/(u\,\conj{\tilde u})\big)$, and similarly for the other factors. The factors in front contribute $\prod u^{\,d-d'}\prod v^{\,d'-d}=h(0)^m$. Taking logarithms of the remaining factors, in which $\rho^2/(u\,\conj{\tilde u})$ and the three similar quotients have modulus smaller than $1$, we see that their quotient is equal to
\[
\exp\Big(-\sum_{k\ge1}\frac{\rho^{2k}}k\Big(\sum u^{-k}-\sum v^{-k}\Big)\Big(\sum\conj{\tilde u}^{\,-k}-\sum\conj{\tilde v}^{\,-k}\Big)\Big)=\exp\Big(-\sum_{k\ge1}k\,\rho^{2k}\,h_k\,\conj{g_k}\Big),
\]
by \eqref{III:eq:hkrat}.

\emph{Step 6: comparison of the signs.} By \eqref{III:eq:delta1} and \eqref{III:eq:delta2}, $\Sigma(\rho)$ is equal to the right side of the lemma if
\begin{equation}\label{III:eq:signs}
s_p\,s_{d'}=(-1)^{d+\frac{m^2-d-d'}2+dp'}\,s_{p+d} .
\end{equation}
We have $s_{p+d}=s_p\,s_d\,(-1)^{pd}$ and $s_d\,s_{d'}=(-1)^{\frac{d^2+d'^2-d-d'}2}$, and
\[
\frac{m^2-d-d'}2=\frac{d^2+d'^2-d-d'}2-dd' .
\]
Hence \eqref{III:eq:signs} says that $d+d(p+p')+dd'$ is even. Since $p+p'\equiv m$ and $m+d'=d$, this number is congruent to $d+d^2$ modulo $2$, which is even.

Thus the two sides of the lemma agree for $0<\rho<\rho_1$. The left side is a power series that converges for $|\rho|<\rho_1$ by Step~3, and the right side is holomorphic there, because $|h_k|\le(p+p')\rho_1^{-k}$ and $|g_k|\le(d+d')\rho_1^{-k}$ by \eqref{III:eq:hkrat}. Hence they have the same coefficients. This completes the proof.
\end{proof}

\subsection{Linearization}\label{III:ssec:lin}

In order to use Lemma~\ref{III:lem:one} for several disks, we write the exponential in it as an average of exponentials that are linear in the $h_k$ and in the $\conj{g_k}$. Let $\xi=(\xi_k)_{k\ge1}$ be a sequence of independent standard complex Gaussian random variables, i.e., the distribution of $\xi_k$ is $\pi^{-1}e^{-|\xi_k|^2}dA(\xi_k)$. Then
\begin{equation}\label{III:eq:moments}
\EE\big(\xi_k^{\,\nu}\,\conj{\xi_k}^{\,\nu'}\big)=\delta_{\nu\nu'}\,\nu!\qquad(\nu,\nu'\ge0).
\end{equation}
In this subsection and in the next one, $\EE$ is applied only to polynomials in finitely many of the variables $\xi_k,\conj{\xi_k}$, and to formal power series with such coefficients, coefficient by coefficient. By \eqref{III:eq:moments},
\[
\EE\exp\big(\xi_k\,c-\conj{\xi_k}\,c'\big)=\sum_{\nu\ge0}\frac{c^\nu(-c')^\nu}{(\nu!)^2}\,\nu!=e^{-cc'}
\]
as formal power series in $c$ and $c'$. Taking $c=\sqrt k\,\rho^kh_k$ and $c'=\sqrt k\,\rho^k\,\conj{g_k}$, we see that the exponential in Lemma~\ref{III:lem:one} is, as a formal power series in $\rho$, equal to
\begin{equation}\label{III:eq:lin}
\EE\exp\Big(\sum_{k\ge1}\xi_k\,\sqrt k\,\rho^k\,h_k-\sum_{k\ge1}\conj{\xi_k}\,\sqrt k\,\rho^k\,\conj{g_k}\Big).
\end{equation}

\subsection{Summation over the disks}\label{III:ssec:all}

By Lemma~\ref{III:lem:minor}(1), \eqref{III:eq:coef}, \eqref{III:eq:charges} and \eqref{III:eq:sign}, $D\,\Psi_{\Om_r}(w)$ is the sum of an absolutely convergent series of monomials in $r_1,\dots,r_n$: the pair $(A,B)$ contributes a constant times $\prod_jr_j^{\wt(A_j,B_j)}$, and for each monomial there are only finitely many pairs $(A,B)$ that contribute to it. In this subsection we regard the series as a formal power series in the real indeterminates $r_1,\dots,r_n$. All identities are identities of formal power series, and in all of them only finitely many terms contribute to each monomial, so the order of summation is immaterial. We compute the series by summing over $(A_1,B_1)$, then over $(A_2,B_2)$, and so on.

To describe the result after $p$ steps, $0\le p\le n$, fix $m_1,\dots,m_p\in\Z$ and finite sets $A_j,B_j\subset\N$ for $p<j\le n$, and let $A:=\{(j,k):j>p,\,k\in A_j\}$ and $B:=\{(j,l):j>p,\,l\in B_j\}$. Let $\xi^1,\dots,\xi^p$ be independent copies of the sequence $\xi$ of Section~\ref{III:ssec:lin}. We consider two systems of points with charges. Both contain the points
\[
w,\ z_1,\dots,z_p .
\]
The first system contains moreover the variables $x_b$ $(b\in B)$ and $y_a$ $(a\in A)$, and its charges are
\[
\varsigma(w)=1,\quad\varsigma(z_j)=m_j\ (j\le p),\quad\varsigma(x_b)=1,\quad\varsigma(y_a)=-1 .
\]
The second system contains moreover the variables $x_a$ $(a\in A)$ and $y_b$ $(b\in B)$, and its charges are
\[
\varsigma^\flat(w)=1,\quad\varsigma^\flat(z_j)=-m_j\ (j\le p),\quad\varsigma^\flat(x_a)=1,\quad\varsigma^\flat(y_b)=-1 .
\]
Thus all charges except that of $w$ are reversed. We say that $z_j$ belongs to the disk $j$ and that $w$ belongs to the disk $0$. We define
\begin{equation}\label{III:eq:W}
\begin{aligned}
W_p&:=\prod(e-e')^{\varsigma(e)\varsigma(e')}\cdot\exp\Big(\sum_{j\le p}\ \sum_{e\notin\text{disk }j}\varsigma(e)\,\xi^j\cdot\lambda(e)_j-\sum_{i<j\le p}\xi^i\cdot T_{ij}\,\xi^j\Big),\\
W_p^\flat&:=\prod(e-e')^{\varsigma^\flat(e)\varsigma^\flat(e')}\cdot\exp\Big(-\sum_{j\le p}\ \sum_{e\notin\text{disk }j}\varsigma^\flat(e)\,\xi^j\cdot\lambda(e)_j-\sum_{i<j\le p}\xi^i\cdot T_{ij}\,\xi^j\Big).
\end{aligned}
\end{equation}
Here the products are over all pairs of points $e,e'$ of the respective system that belong to different disks, where $e$ belongs to the disk with the smaller number, and the inner sums are over all points $e$ of the system that do not belong to the disk $j$. Thus $W_p^\flat$ arises from the formula for $W_p$ by reversing all charges except that of $w$ and by replacing $\xi^j$ by $-\xi^j$. By \eqref{III:eq:T} and \eqref{III:eq:lambda}, $W_p$ and $W_p^\flat$ are formal power series in $r_1,\dots,r_p$ whose coefficients are polynomials in the $\xi^j_k$ and holomorphic functions of the variables near the respective centers. For $j>p$ let $\cI_j$ be the expression $\cI(x,y)$ for the variables of the respective system that belong to the disk $j$.

\smallskip\noindent\emph{Claim.} For $0\le p\le n$, $D\,\Psi_{\Om_r}(w)$ is, as a formal power series in $r$, equal to
\begin{equation}\label{III:eq:claim}
\sum_{m_1,\dots,m_p}\ \sum_{(A_j,B_j)_{j>p}}\ \prod_{j\le p}r_j^{m_j^2}\prod_{j>p}(-1)^{a_jb_j}r_j^{\wt(A_j,B_j)}\
\EE\Big(\Big[W_p\prod_{j>p}\cI_j\Big]_{B,A}\ \conj{\Big[W_p^\flat\prod_{j>p}\cI_j\Big]_{A,B}}\Big),
\end{equation}
where the sums are over all $m_1,\dots,m_p\in\Z$ and all finite sets $A_j,B_j\subset\N$, $j>p$, such that $\sum_{j\le p}m_j+\sum_{j>p}(b_j-a_j)=0$, with $a_j:=|A_j|$ and $b_j:=|B_j|$.

\smallskip\noindent\emph{Proof of the claim.} We use induction on $p$. For $p=0$ there are no variables $\xi^j$, and the claim follows from Lemma~\ref{III:lem:minor}(1), \eqref{III:eq:coef}, \eqref{III:eq:charges} (for both $P_{B,A}$ and $P_{A,B}$) and \eqref{III:eq:sign}.

Suppose that the claim holds for some $p<n$, and put $j:=p+1$. We fix $m_1,\dots,m_p$, the sets $A_i,B_i$ for $i>j$, and an integer $m_j$, and we sum over all $(A_j,B_j)$ with $b_j-a_j=m_j$.

\emph{The first bracket.} We consider $W_p$ as a function of the variables $x_b=z_j+s_b$ and $y_a=z_j+t_a$ of the disk $j$, for fixed values, near their centers, of the variables of the disks $i>j$. Let
\begin{equation}\label{III:eq:h}
h(t):=(w-z_j-t)\ \prod_{i\le p}(z_i-z_j-t)^{m_i}\ \prod_e(z_j+t-e)^{\varsigma(e)}\ \exp\Big(\sum_{i\le p}\xi^i\cdot\lambda(z_j+t)_i\Big),
\end{equation}
where $e$ runs through the variables of the first system in the disks $i>j$. By \eqref{III:eq:W}, $W_p=W_p^0\,\prod_bh(s_b)\,/\prod_ah(t_a)$, where $W_p^0$ is the product of all the factors that do not involve the variables of the disk $j$. The function $h$ is holomorphic and without zeros near $t=0$; more precisely, it is a formal power series in $r_1,\dots,r_p$ with coefficients that are holomorphic near $t=0$, and its constant term has no zeros there. The coefficients $h_k$ in \eqref{III:eq:hk} are computed from \eqref{III:eq:taylor}. The first line of \eqref{III:eq:taylor} gives the contribution of the factors $(w-z_j-t)$, $(z_i-z_j-t)^{m_i}$ and $(z_j+t-e)^{\varsigma(e)}$. The second line gives
\[
\xi^i\cdot\lambda(z_j+t)_i=-\sum_{k\ge1}\xi^i_k\,\frac1{\sqrt k}\Big(\frac{r_i}{z_j+t-z_i}\Big)^k=\mathrm{const}-\sum_{l\ge1}(T_{ji}\,\xi^i)_l\,\frac1{\sqrt l}\Big(\frac t{r_j}\Big)^l .
\]
Therefore
\begin{equation}\label{III:eq:hkW}
\sqrt k\,r_j^k\,h_k=\sum_e\varsigma(e)\,\lambda(e)_{j,k}-\sum_{i\le p}(T_{ji}\,\xi^i)_k ,
\end{equation}
where $e$ now runs through all points of the first system that do not belong to the disk $j$, i.e., $w$, $z_1,\dots,z_p$ and the variables of the disks $i>j$. The numbers $h_k$ do not depend on $r_j$.

\emph{The second bracket.} In the same way, $W_p^\flat=W_p^{\flat,0}\,\prod_ag(s_a)\,/\prod_bg(t_b)$, where the variables of the disk $j$ are $x_a=z_j+s_a$ $(a\in A_j)$ and $y_b=z_j+t_b$ $(b\in B_j)$, $W_p^{\flat,0}$ does not involve them, and
\[
g(t):=(w-z_j-t)\ \prod_{i\le p}(z_i-z_j-t)^{-m_i}\ \prod_e(z_j+t-e)^{\varsigma^\flat(e)}\ \exp\Big(-\sum_{i\le p}\xi^i\cdot\lambda(z_j+t)_i\Big),
\]
where $e$ runs through the variables of the second system in the disks $i>j$. As above,
\begin{equation}\label{III:eq:gkW}
\sqrt k\,r_j^k\,\conj{g_k}=\sum_e\varsigma^\flat(e)\,\conj{\lambda(e)_{j,k}}+\sum_{i\le p}(\conj{T_{ji}}\ \conj{\xi^i})_k ,
\end{equation}
where $e$ runs through all points of the second system that do not belong to the disk $j$.

\emph{Application of Lemma~\ref{III:lem:one}.} The coefficients with respect to the variables of the disk $j$ and with respect to the variables of the disks $i>j$ may be taken one after the other, and the variables in the two brackets are independent of each other. The coefficients of $\cI_j\prod_bh(s_b)/\prod_ah(t_a)$ and of $\cI_j\prod_ag(s_a)/\prod_bg(t_b)$ with respect to the variables of the disk $j$ are $c_{B_j,A_j}[h]$ and $c_{A_j,B_j}[g]$, respectively. After division by $h(0)^{m_j}\,\conj{g(0)}^{\,-m_j}$, Lemma~\ref{III:lem:one} is, for each power of $\rho$, an identity between polynomials in the $h_k$ and $\conj{g_k}$. Hence it also holds when the $h_k$ and $\conj{g_k}$ are formal power series in $r_1,\dots,r_p$ with coefficients that are polynomials in the $\xi^i_k$, $\conj{\xi^i_k}$ and functions of the remaining variables. We apply it with $\rho=r_j$, and we write the exponential in the form \eqref{III:eq:lin} with $\xi=\xi^j$. This gives
\begin{multline*}
\sum_{b_j-a_j=m_j}(-1)^{a_jb_j}\,r_j^{\wt(A_j,B_j)}\,c_{B_j,A_j}[h]\,\conj{c_{A_j,B_j}[g]}\\
=r_j^{m_j^2}\ \EE_{\xi^j}\Big(h(0)^{m_j}\exp\Big(\sum_k\xi^j_k\sqrt k\,r_j^kh_k\Big)\cdot\conj{g(0)^{-m_j}\exp\Big(-\sum_k\xi^j_k\sqrt k\,r_j^kg_k\Big)}\Big).
\end{multline*}
It remains to show that
\begin{equation}\label{III:eq:step}
W_p^0\,h(0)^{m_j}\exp\Big(\sum_k\xi^j_k\sqrt k\,r_j^kh_k\Big)=W_{p+1},\qquad
W_p^{\flat,0}\,g(0)^{-m_j}\exp\Big(-\sum_k\xi^j_k\sqrt k\,r_j^kg_k\Big)=W_{p+1}^\flat ,
\end{equation}
where $W_{p+1}$ and $W_{p+1}^\flat$ are formed with the point $z_j$ and the charge $m_j$, respectively $-m_j$, in place of the variables of the disk $j$. By \eqref{III:eq:h},
\[
h(0)^{m_j}=(w-z_j)^{m_j}\prod_{i\le p}(z_i-z_j)^{m_im_j}\prod_e(z_j-e)^{m_j\varsigma(e)}\exp\Big(\sum_{i\le p}m_j\,\xi^i\cdot\lambda(z_j)_i\Big).
\]
These are exactly the factors of the product in $W_{p+1}$ that involve $z_j$, and the terms with $e=z_j$ in the exponent of $W_{p+1}$ that involve $\xi^1,\dots,\xi^p$. By \eqref{III:eq:hkW},
\[
\sum_k\xi^j_k\sqrt k\,r_j^kh_k=\sum_{e\notin\text{disk }j}\varsigma(e)\,\xi^j\cdot\lambda(e)_j-\sum_{i\le p}\xi^j\cdot T_{ji}\,\xi^i ,
\]
and $\xi^j\cdot T_{ji}\xi^i=\xi^i\cdot T_{ij}\xi^j$ by Lemma~\ref{III:lem:T}(1). These are the terms in the exponent of $W_{p+1}$ that involve $\xi^j$. This proves the first identity in \eqref{III:eq:step}. For the second one, we have
\[
g(0)^{-m_j}=(w-z_j)^{-m_j}\prod_{i\le p}(z_i-z_j)^{m_im_j}\prod_e(z_j-e)^{-m_j\varsigma^\flat(e)}\exp\Big(\sum_{i\le p}m_j\,\xi^i\cdot\lambda(z_j)_i\Big),
\]
which are the factors and the terms that belong to the point $z_j$ with the charge $\varsigma^\flat(z_j)=-m_j$, since $(-m_i)(-m_j)=m_im_j$ and $-\varsigma^\flat(z_j)=m_j$; and, taking complex conjugates in \eqref{III:eq:gkW},
\[
-\sum_k\xi^j_k\sqrt k\,r_j^kg_k=-\sum_{e\notin\text{disk }j}\varsigma^\flat(e)\,\xi^j\cdot\lambda(e)_j-\sum_{i\le p}\xi^i\cdot T_{ij}\,\xi^j .
\]
This proves \eqref{III:eq:step}. Inserting the result into \eqref{III:eq:claim} and summing over $m_j\in\Z$ and over the remaining sets, we obtain the claim for $p+1$. Hence the claim.

\smallskip
We now take $p=n$ in the claim. Then no variables are left, and the sum is over $m\in\LL$. In the first system the exponent in \eqref{III:eq:W} is
\[
\sum_j\xi^j\cdot\Big(\lambda(w)_j+\sum_{i\ne j}m_i\,\lambda(z_i)_j\Big)-\sum_{i<j}\xi^i\cdot T_{ij}\,\xi^j=\xi\cdot\ell-\tfrac12\,\xi\cdot T\xi ,
\]
where $\xi:=(\xi^1,\dots,\xi^n)$ and $\ell=\lambda^m+\lambda(w)$ is the vector in \eqref{III:eq:sys} for $\mu=m$ and $\kappa=1$. In the second system the complex conjugate of the exponent is
\[
-\conj\xi\cdot\big(\conj{\lambda(w)}-\conj{\lambda^m}\big)-\tfrac12\,\conj\xi\cdot\conj T\,\conj\xi=-\conj\xi\cdot\ell'-\tfrac12\,\conj\xi\cdot T^\sharp\,\conj\xi .
\]
Moreover, the product of the factors in front of the exponentials is
\begin{multline*}
\prod_{i<j}(z_i-z_j)^{m_im_j}\prod_j(w-z_j)^{m_j}\cdot\conj{\prod_{i<j}(z_i-z_j)^{m_im_j}\prod_j(w-z_j)^{-m_j}}\\
=\prod_{i<j}|z_i-z_j|^{2m_im_j}\,e^{2i\sum_jm_j\arg(w-z_j)} .
\end{multline*}
We have proved the following identity of formal power series in $r$:
\begin{equation}\label{III:eq:formal}
\begin{gathered}
D\,\Psi_{\Om_r}(w)=\sum_{m\in\LL}\ \prod_jr_j^{m_j^2}\,\prod_{i<j}|z_i-z_j|^{2m_im_j}\,e^{2i\sum_jm_j\arg(w-z_j)}\,G_m,\\
G_m:=\EE\exp\big(\xi\cdot\ell-\conj\xi\cdot\ell'-\tfrac12\,\xi\cdot T\xi-\tfrac12\,\conj\xi\cdot T^\sharp\,\conj\xi\big).
\end{gathered}
\end{equation}

\subsection{Proof of Theorem~\ref{thm:A}}\label{III:ssec:proofA}

We first prove Theorem~\ref{thm:A} for small radii, where we show that the formal series in \eqref{III:eq:formal} converge and compute the Gaussian integrals $G_m$. Then we extend the result to $\cA_w$ by analytic continuation in the radii.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
\emph{Step 1: bounds for small radii.} Let $\delta>0$ be such that $|z_i-z_j|\ge\delta$ for all $i\ne j$ and $|w-z_j|\ge\delta$ for all $j$. Let $0<\rho_0\le\delta/(8n)$, and let $\mathcal P:=\{r\in\C^n:|r_j|\le\rho_0\text{ for all }j\}$. Since $2\rho_0<\delta$, we have $\mathcal P\subset\cD_w$ and $(0,\rho_0]^n\subset\cA_w$. Put $t:=\rho_0/\delta\le1/(8n)$. For $r\in\mathcal P$, \eqref{III:eq:Tbound} and the inequality $\sqrt{kl}\le\frac12(k+l)\le2^{k+l-2}$ give
\[
\sum_{k,l\ge1}|T_{(j,l),(i,k)}|\le\sum_{k,l\ge1}\binom{k+l-2}{l-1}2^{k+l-2}\,t^{k+l}=\frac{t^2}{1-4t}\le2t^2
\]
for all $i\ne j$. Hence the sum of the absolute values of all entries of $T$, and of $T^\sharp$, is at most $2n^2t^2\le\frac1{32}$, and in particular
\begin{equation}\label{III:eq:half}
\norm T\le\tfrac12,\qquad\norm{T^\sharp}\le\tfrac12\qquad(r\in\mathcal P).
\end{equation}
Thus $\mathcal P\subset\cD_w^0$. Moreover, $|\lambda(w)_{j,k}|\le t^k$ and $|\lambda(z_i)_{j,k}|\le t^k$, so that $\norm{\lambda(w)}\le\sqrt n$ and $\norm{\lambda^m}\le\sqrt n\,\sum_i|m_i|\le n|m|$. Hence
\begin{equation}\label{III:eq:ellbound}
\norm\ell\le n(1+|m|),\qquad\norm{\ell'}\le n(1+|m|)\qquad(r\in\mathcal P,\ m\in\LL),
\end{equation}
where $\ell$ and $\ell'$ are taken for $\mu=m$ and $\kappa=1$. From $(I-T^\sharp T)\zeta=-\ell'-T^\sharp\ell$ and \eqref{III:eq:half} we get $\norm\zeta\le\frac43\cdot\frac32\,n(1+|m|)=2n(1+|m|)$, and then $\norm\eta\le\norm\ell+\frac12\norm\zeta\le2n(1+|m|)$. We write $Q_m$ for the quantity $Q$ in \eqref{III:eq:Qdef} for $\mu=m$ and $\kappa=1$. Then
\begin{equation}\label{III:eq:Qbound}
|Q_m|\le\tfrac12\big(\norm\zeta\,\norm\ell+\norm\eta\,\norm{\ell'}\big)\le2n^2(1+|m|)^2\le4n^2(1+|m|^2)\qquad(r\in\mathcal P).
\end{equation}

\emph{Step 2: truncated Gaussian integrals.} Let $M\in\N$, and let $T_M$, $T_M^\sharp$, $\ell_M$ and $\ell_M'$ be the restrictions of $T$, $T^\sharp$, $\ell$ and $\ell'$ to the indices $(j,k)$ with $k\le M$. The estimates of Step~1 hold for them as well. For $r\in\mathcal P$ put
\[
G_{m,M}(r):=\int_{\C^{nM}}\exp\big(\xi\cdot\ell_M-\conj\xi\cdot\ell_M'-\tfrac12\,\xi\cdot T_M\xi-\tfrac12\,\conj\xi\cdot T_M^\sharp\,\conj\xi\big)\,\pi^{-nM}e^{-|\xi|^2}\,d\xi ,
\]
where $d\xi$ is Lebesgue measure. By \eqref{III:eq:half} and \eqref{III:eq:ellbound} the absolute value of the integrand is at most
\[
\pi^{-nM}\exp\big(2n(1+|m|)\,|\xi|-\tfrac12|\xi|^2\big).
\]
Hence the integral converges absolutely and uniformly for $r\in\mathcal P$, and $G_{m,M}$ is continuous on $\mathcal P$ and holomorphic in its interior. By Cauchy's formula for the Taylor coefficients and Fubini's theorem, the Taylor coefficients of $G_{m,M}$ at $r=0$ are the integrals of those of the integrand. The latter are polynomials in $\xi$ and $\conj\xi$ times $\pi^{-nM}e^{-|\xi|^2}$, and their integrals are given by \eqref{III:eq:moments}. Since an index $(j,k)$ in $T$, $T^\sharp$, $\ell$ or $\ell'$ is accompanied by the factor $r_j^k$, indices with $k>M$ do not occur in the coefficients of monomials of total degree at most $M$. Hence the Taylor coefficients of $G_{m,M}$ of total degree at most $M$ are the coefficients of the formal power series $G_m$ in \eqref{III:eq:formal}.

We now compute $G_{m,M}$. We claim that
\begin{equation}\label{III:eq:gauss}
G_{m,M}=c_M\,e^{Q_{m,M}},\qquad c_M:=\int_{\C^{nM}}\exp\big(-\tfrac12\,\xi\cdot T_M\xi-\tfrac12\,\conj\xi\cdot T_M^\sharp\,\conj\xi\big)\,\pi^{-nM}e^{-|\xi|^2}\,d\xi ,
\end{equation}
where $Q_{m,M}$ is the quantity $Q$ formed with the truncated data. The exponent in the integral $G_{m,M}$, including $-|\xi|^2$, is $\cS_M(\xi,\conj\xi)$, where $\cS_M$ is the polynomial \eqref{III:eq:S} for the truncated data. We write $\xi=x+iy$ with $x,y\in\R^{nM}$ and $X=(x,y)$. Then
\[
\cS_M(x+iy,x-iy)=-\tfrac12\,X\cdot\mathsf S X+\mathsf b\cdot X
\]
with a complex symmetric matrix $\mathsf S$ whose real part is positive definite, by \eqref{III:eq:half}, and a vector $\mathsf b\in\C^{2nM}$. We have
\[
\int_{\R^{2nM}}\exp\big(-\tfrac12\,X\cdot\mathsf SX+\mathsf b\cdot X\big)\,dX=e^{\frac12\mathsf b\cdot\mathsf S^{-1}\mathsf b}\int_{\R^{2nM}}\exp\big(-\tfrac12\,X\cdot\mathsf SX\big)\,dX .
\]
Indeed, for $\mathsf b=\mathsf Sa$ with $a\in\R^{2nM}$ this follows from the translation $X\mapsto X+a$; both sides are entire functions of $a\in\C^{2nM}$ if we put $\mathsf b=\mathsf Sa$, so the identity holds for all $a\in\C^{2nM}$, i.e., for all $\mathsf b$. The number $\frac12\mathsf b\cdot\mathsf S^{-1}\mathsf b$ is the critical value of the polynomial $-\frac12X\cdot\mathsf SX+\mathsf b\cdot X$ on $\C^{2nM}$. Since $(x,y)\mapsto(x+iy,x-iy)$ is an invertible linear map of $\C^{2nM}$, it is the critical value of $\cS_M$, which is $Q_{m,M}$ by Section~\ref{III:ssec:system}. This proves \eqref{III:eq:gauss}.

Next we show that
\begin{equation}\label{III:eq:cM}
c_M^2=\det\big(I-T_M^\sharp T_M\big)^{-1},\qquad c_M(0)=1 .
\end{equation}
The second identity holds, since $T_M=T_M^\sharp=0$ for $r=0$. For complex symmetric matrices $\mathsf S$ of size $2nM$ with positive definite real part we have $\big(\int\exp(-\frac12X\cdot\mathsf SX)\,dX\big)^2=(2\pi)^{2nM}/\det\mathsf S$; this holds for real $\mathsf S$, and it extends by analytic continuation, because the set of these matrices is convex. In the coordinates $(\zeta,\eta)=(x+iy,x-iy)$ the quadratic part of $-\cS_M$ has the matrix $\begin{pmatrix}T_M&I\\I&T_M^\sharp\end{pmatrix}$, whose determinant is $(-1)^{nM}\det(I-T_M^\sharp T_M)$, and the determinant of the linear map $(x,y)\mapsto(\zeta,\eta)$ is $(-2i)^{nM}$. Hence
\[
\det\mathsf S=(-2i)^{2nM}\,(-1)^{nM}\det(I-T_M^\sharp T_M)=4^{nM}\det(I-T_M^\sharp T_M),
\]
and $c_M^2=\pi^{-2nM}(2\pi)^{2nM}/\det\mathsf S=\det(I-T_M^\sharp T_M)^{-1}$.

\emph{Step 3: the limit $M\to\infty$.} As $M\to\infty$, the truncated matrices and vectors, extended by $0$, converge to $T$, $T^\sharp$, $\ell$ and $\ell'$ in the Hilbert--Schmidt norm and in $\ell^2(J)$, respectively, uniformly for $r\in\mathcal P$, since their entries are bounded on $\mathcal P$ by the terms of convergent series that do not depend on $r$. By \eqref{III:eq:half}, the solutions of the truncated systems converge as well, and hence $Q_{m,M}\to Q_m$ uniformly on $\mathcal P$. Moreover, $T_M^\sharp T_M\to T^\sharp T$ in the trace norm, uniformly on $\mathcal P$. By Result~\ref{III:res:fredholm}(1), $\det(I-T_M^\sharp T_M)\to\det(I-T^\sharp T)$ uniformly on $\mathcal P$. The limit has no zeros on $\mathcal P$, since $\norm{T^\sharp T}\le\frac14$. Since $\mathcal P$ is convex, there is a unique continuous function $c$ on $\mathcal P$ with $c^2=\det(I-T^\sharp T)^{-1}$ and $c(0)=1$; it is holomorphic in the interior of $\mathcal P$. By \eqref{III:eq:cM}, $(c_M/c)^2\to1$ uniformly on $\mathcal P$, and since $c_M/c$ is continuous on the connected set $\mathcal P$ and equal to $1$ at $r=0$, it follows that $c_M\to c$ uniformly on $\mathcal P$. The function $c$ does not depend on $m$ and $w$.

Thus $G_{m,M}\to c\,e^{Q_m}$ uniformly on $\mathcal P$, and the Taylor coefficients at $0$ converge. By Step~2, the formal power series $G_m$ is the Taylor series at $0$ of the function $c\,e^{Q_m}$, which is holomorphic in the interior of $\mathcal P$.

\emph{Step 4: the sum over $m$.} Let $\Lambda_0:=\max_{i<j}\big|\log|z_i-z_j|\big|$ if $n\ge2$, and $\Lambda_0:=0$ if $n=1$. Since $2|m_im_j|\le m_i^2+m_j^2$, we have
\[
\prod_{i<j}|z_i-z_j|^{2m_im_j}\le\exp\Big(\Lambda_0\sum_{i<j}2|m_im_j|\Big)\le e^{(n-1)\Lambda_0|m|^2} .
\]
By \eqref{III:eq:Qbound}, the $m$-th term in \eqref{III:eq:formal}, with $G_m$ replaced by $c\,e^{Q_m}$, is on $\mathcal P$ bounded by
\[
|c|\,\rho_0^{|m|^2}\,e^{(n-1)\Lambda_0|m|^2}\,e^{4n^2(1+|m|^2)}\le|c|\,e^{C'}\big(\rho_0\,e^{C'}\big)^{|m|^2},\qquad C':=4n^2+(n-1)\Lambda_0 .
\]
The constant $C'$ depends only on $n$ and the centers. We now fix
\[
\rho_0:=\min\Big\{\frac\delta{8n},\ \tfrac12\,e^{-C'}\Big\},
\]
which depends only on $\delta$, $n$ and the centers. Then $\rho_0e^{C'}<1$, and the series converges uniformly on $\mathcal P$. Its sum is continuous on $\mathcal P$ and holomorphic in the interior, and its Taylor coefficients at $0$ are the coefficients of the formal power series on the right side of \eqref{III:eq:formal}.

The left side of \eqref{III:eq:formal} is the series of Lemma~\ref{III:lem:minor}(1). Its terms are constants times monomials in $r$, and it converges absolutely for $r=(\rho_0,\dots,\rho_0)\in\cA_w$. Hence it defines a power series in $r$ that converges absolutely on $\mathcal P$, and for $r\in(0,\rho_0]^n$ its sum is $D\,\Psi_{\Om_r}(w)$. By \eqref{III:eq:formal} the two power series have the same coefficients. By \eqref{III:eq:U}, we conclude that
\begin{equation}\label{III:eq:small}
D\,\Psi_{\Om_r}(w)=c\sum_{m\in\LL}e^{U_m}\qquad\text{for all }r\in(0,\rho_0)^n .
\end{equation}

\emph{Step 5: the value of $D$.} Fix $r\in(0,\rho_0)^n$. Since $\rho_0$ depends only on $\delta$, $n$ and the centers, \eqref{III:eq:small} holds for this $r$ and for every $w'\in\C$ with $|w'-z_j|\ge\delta$ for all $j$ in place of $w$. We let $w'\to\infty$. The numbers $D$, $c$ and $\eps(m)$ do not depend on $w'$. By Result~\ref{res:qH}(1), $\Psi_{\Om_r}(w')\to|q(\infty)|^2-|H(\infty)|^2=1$. By \eqref{III:eq:lambda}, $\lambda(w')\to0$ in $\ell^2(J)$, and hence also $\zeta^{(w')}\to0$ and $\cE(w')\to0$. For fixed $m\in\LL$ we have $\zeta^{(m)}\cdot\lambda(w')\to0$ and, since $\sum_jm_j=0$,
\[
e^{2i\sum_jm_j\arg(w'-z_j)}=\prod_j\bigg(\frac{w'-z_j}{|w'-z_j|}\cdot\frac{|w'|}{w'}\bigg)^{2m_j}\longrightarrow1 .
\]
Thus $e^{U_m}\to e^{-\eps(m)}$ for each $m\in\LL$. Moreover, $|e^{U_m}|=e^{\cE(w')}e^{-\eps(m)}$, where $\cE(w')$ is bounded for large $|w'|$ and $\sum_me^{-\eps(m)}<\infty$ by Lemma~\ref{III:lem:pos}. By dominated convergence, \eqref{III:eq:small} gives
\[
D=c\sum_{m\in\LL}e^{-\eps(m)} .
\]
Since $D\ge1$, both factors on the right are different from $0$. Dividing \eqref{III:eq:small} by this identity, we obtain
\begin{equation}\label{III:eq:cube}
\Psi_{\Om_r}(w)=\frac{\sum_{m\in\LL}e^{U_m}}{\sum_{m\in\LL}e^{-\eps(m)}}\qquad\text{for all }r\in(0,\rho_0)^n .
\end{equation}

\emph{Step 6: all radii.} The centers and $w$ are fixed, and we regard both sides of \eqref{III:eq:cube} as functions of $r\in\cA_w$. By Result~\ref{res:qH}(4), the left side is real-analytic on $\cA_w$. Let $r^0\in\cA_w$. By Lemma~\ref{III:lem:conv}, the numerator and the denominator on the right side extend to holomorphic functions of the complex radii in a neighborhood of $r^0$ in $\C^n$, and the denominator is positive at $r^0$. Hence the right side is real-analytic on $\cA_w$ as well. The set $\cA_w$ is open and convex, hence connected, and it contains the open cube $(0,\rho_0)^n$, on which the two sides agree by \eqref{III:eq:cube}. By the identity theorem for real-analytic functions, they agree on $\cA_w$. This is the first formula in the theorem. The second formula follows, because $U_m=-\eps(m)+\cE(w)+2iV_m$, $\eps(-m)=\eps(m)$ and $V_{-m}=-V_m$. This completes the proof.
\end{proof}

\section{Twisted kernels and a determinant}\label{sec:twisted}

In this section we attach to a circle domain $\Om$ a family of pairs of kernels $(S^\lambda,L^\lambda)$, $\lambda\in(\C\setminus\{0\})^n$, which satisfy the boundary relation \eqref{II:eq:SLbdry} up to a constant factor $\lambda_j$ on each circle $\partial D_j$. We prove Theorem~\ref{thm:detB}, the precise form of Theorem~\ref{thm:det}, which expresses a Fredholm determinant that belongs to this family by lattice sums. In Section~\ref{sec:identity} the kernels and the determinant are used to prove a formula for $K_w$. The proofs do not use the Schottky double of $\Om$ or any result of \cite[Sections~4 and~5]{Sar26}.

In Sections~\ref{sec:twisted} and~\ref{sec:identity} we use the notation of Section~\ref{sec:circle}. The notation of Sections~\ref{sec:formula} and~\ref{sec:minors} is not used, except where we apply a result of these sections. We write $\C^*:=\C\setminus\{0\}$. We assume that $n\ge2$ and put
\[
d:=n-1;
\]
the case $n=1$ is treated in Remark~\ref{IV:rem:n1}.

\subsection{Harmonic measures and lattice Gaussians}\label{IV:ssec:harmonic}

We first recall the residue formula \cite[(2.1)]{Sar26}. Since the positively oriented boundary of $\Om$ is $-\partial E$, we have
\begin{equation}\label{IV:eq:res}
\frac i{2\pi}\int_{\partial E}Y(\zeta)\,d\zeta=\sum_{p\in\Om}\Res_{\zeta=p}Y
\end{equation}
for every function $Y$ that is meromorphic on a neighborhood of $\conj\Om$, has no poles on $\partial E$, and satisfies $Y(z)=O(z^{-2})$ as $z\to\infty$.

We shall integrate functions along paths in neighborhoods of $\conj\Om$. Every neighborhood of $\conj\Om$ in $\Chat$ contains one of the sets $U_\mu$, $\mu\in(0,1)$. The set $U_\mu$ is the complement in $\Chat$ of $n$ pairwise disjoint closed disks, and so every closed curve $c$ in $U_\mu$ is homologous in $U_\mu$ to a linear combination $\sum_jN_j\,\partial D_j$ with $N_j\in\Z$. Let $Y$ be holomorphic on $U_\mu\setminus\{\infty\}$ with $Y(z)=O(z^{-2})$ as $z\to\infty$. Then $Y\,dz$ is a holomorphic differential on $U_\mu$, also at $\infty$, and therefore
\begin{equation}\label{IV:eq:periods}
\int_cY\,d\zeta=\sum_{j=1}^nN_j\int_{\partial D_j}Y\,d\zeta\qquad\text{and}\qquad\sum_{j=1}^n\int_{\partial D_j}Y\,d\zeta=0,
\end{equation}
where the second identity is a case of \eqref{IV:eq:res}. In particular, if the integrals of $Y$ over $\partial D_1,\dots,\partial D_n$ are all equal to $0$, then $\int_\infty^zY\,d\zeta$, taken along a path in $U_\mu$, does not depend on the path.

\smallskip\noindent\emph{Harmonic measures.} For $k=1,\dots,d$ let $\omega_k$ be the harmonic measure of $\partial D_k$ in $\Om$, i.e., the bounded harmonic function on $\Om$ with the boundary values $\omega_k=\delta_{jk}$ on $\partial D_j$, $j=1,\dots,n$. By reflection in the circles $\partial D_j$, each $\omega_k$ extends to a harmonic function on a neighborhood of $\conj\Om$ in $\Chat$. We put $\bom:=(\omega_1,\dots,\omega_d)^T$, $\partial_n\bom:=(\partial_n\omega_1,\dots,\partial_n\omega_d)^T$ and
\[
\eta_k:=2i\,\partial_z\omega_k,\qquad\bet:=(\eta_1,\dots,\eta_d)^T,\qquad P_{jk}:=-\frac1{2\pi}\int_{\partial D_j}\partial_n\omega_k\,ds\quad(1\le j,k\le d).
\]
The functions $\eta_k$ and the matrix $P=(P_{jk})$ are those of \cite[Section~4.1]{Sar26}. We include the proofs of the properties that we need. Each $\eta_k$ is holomorphic on $U_\mu\setminus\{\infty\}$ for some $\mu\in(0,1)$, and $\eta_k(z)=O(z^{-2})$ as $z\to\infty$, because $\omega_k$ is harmonic at $\infty$. Let $\omega$ be a real-valued harmonic function near a point of $\partial E$, and let $\partial_s\omega$ be its derivative in the direction of $\tau$. If $\tau=e^{i\phi}$, then $\mathbf n=-i\tau$ is the vector $(\sin\phi,-\cos\phi)$, and
\[
2\,\partial_z\omega\cdot\tau=(\partial_x\omega-i\,\partial_y\omega)(\cos\phi+i\sin\phi)=\partial_s\omega+i\,\partial_n\omega .
\]
Since $\omega_k$ is constant on each circle $\partial D_j$, this gives
\begin{equation}\label{IV:eq:eta}
\eta_k\,\tau=-\partial_n\omega_k\in\R\quad\text{on }\partial E,\qquad\text{and hence}\qquad\int_{\partial D_j}\eta_k\,d\zeta=2\pi P_{jk}\quad(1\le j,k\le d).
\end{equation}
Since $\omega_j=1$ on $\partial D_j$ and $\omega_j=0$ on the other circles, and since $-\mathbf n$ is the outer normal of $\Om$, Green's formula gives
\[
2\pi P_{jk}=-\int_{\partial E}\omega_j\,\partial_n\omega_k\,ds=\int_\Om\nabla\omega_j\cdot\nabla\omega_k\,dA ;
\]
the contribution of a large circle tends to $0$, because $\nabla\omega_k=O(|z|^{-2})$. Hence $P$ is real and symmetric. It is also positive definite. Indeed, if $a\in\R^d$ and $a^TPa=0$, then $\sum_ka_k\omega_k$ is constant on $\Om$; since it is equal to $0$ on $\partial D_n$ and to $a_k$ on $\partial D_k$, we get $a=0$.

The following lemma characterizes the linear combinations of the functions $\eta_k$ with real coefficients. It will be used in Section~\ref{IV:ssec:bilinear}.

\begin{lemma}\label{IV:lem:real}
Let $\mu\in(0,1)$, and let $Y$ be a holomorphic function on $U_\mu\setminus\{\infty\}$ with $Y(z)=O(z^{-2})$ as $z\to\infty$. Suppose that $Y(\zeta)\tau(\zeta)\in\R$ for every $\zeta\in\partial E$. Then there is a vector $t\in\R^d$ such that $Y=\sum_{k=1}^dt_k\eta_k$ on $\conj\Om\setminus\{\infty\}$.
\end{lemma}

\begin{proof}
For every $j$ the integral $\int_{\partial D_j}Y\,d\zeta=\int_{\partial D_j}Y\tau\,ds$ is real. By \eqref{IV:eq:periods}, the integral of $Y$ over every closed curve in $U_\mu$ is real. Hence
\[
v(z):=\im\int_\infty^zY\,d\zeta
\]
is a well-defined harmonic function on $U_\mu$. The derivative of $v$ along $\partial E$ with respect to arc length is $\im(Y\tau)=0$. Thus $v$ is equal to a constant $b_j$ on $\partial D_j$, for $j=1,\dots,n$. The function
\[
v-b_n-\sum_{k=1}^d(b_k-b_n)\,\omega_k
\]
is harmonic on $\Om$, continuous on $\conj\Om$, and equal to $0$ on $\partial E$. By the maximum principle it vanishes identically. If $V$ is a holomorphic function on an open subset of $\Om\setminus\{\infty\}$ with $\im V=v$, then $V'=2i\,\partial_zv$, by the Cauchy--Riemann equations. Hence $Y=2i\,\partial_zv=\sum_k(b_k-b_n)\,\eta_k$ on $\Om\setminus\{\infty\}$, and by continuity on $\conj\Om\setminus\{\infty\}$.
\end{proof}

By \eqref{IV:eq:eta}, the coefficients in Lemma~\ref{IV:lem:real} are given by $t=\frac1{2\pi}P^{-1}\big(\int_{\partial D_j}Y\,d\zeta\big)_{1\le j\le d}$. The same computation with complex coefficients shows that $\eta_1,\dots,\eta_d$ are linearly independent over $\C$ as functions on $\Om$.

\smallskip\noindent\emph{Lattice Gaussians.} For $x\in\R^d$ we put
\begin{equation}\label{IV:eq:gauss}
\begin{gathered}
Z(x):=\sum_{m\in\Z^d}e^{-\pi^2(m+x)^TP(m+x)},\qquad\mu_x(\{m\}):=\frac{e^{-\pi^2(m+x)^TP(m+x)}}{Z(x)}\quad(m\in\Z^d),\\
\Theta(x):=\sum_{k\in\Z^d}e^{-k^TP^{-1}k+2\pi i\,k^Tx}.
\end{gathered}
\end{equation}
Since $P$ is positive definite, the series converge absolutely. Thus $\mu_x$ is a probability measure on $\Z^d$, and we denote its covariance matrix by $\Cov_{\mu_x}$. The functions $Z$ and $\Theta$ and the measures $\mu_x$ are those of \cite[Sections~4.1 and~5.3]{Sar26}; the matrix $T$ there is $\pi^{-1}P^{-1}$, so that $\pi k^TTk=k^TP^{-1}k$. For $k\in\Z^d$ we have $\mu_{x+k}(\{m\})=\mu_x(\{m+k\})$, and moreover $\mu_{-x}(\{m\})=\mu_x(\{-m\})$. Hence
\begin{equation}\label{IV:eq:covper}
\Cov_{\mu_{x+k}}=\Cov_{\mu_x}\quad(k\in\Z^d)\qquad\text{and}\qquad\Cov_{\mu_{-x}}=\Cov_{\mu_x}.
\end{equation}

\subsection{The determinant}\label{IV:ssec:det}

We now define the determinant to which the title of this section refers. For $j=1,\dots,n$ let $I_j$ be the orthogonal projection of $\cH=\bigoplus_j\ell^2(\N)$ onto its $j$-th block, and for $\lambda=(\lambda_1,\dots,\lambda_n)\in(\C^*)^n$ let
\[
\Dl:=\sum_{j=1}^n\lambda_jI_j ,
\]
i.e., $\Dl$ multiplies the $j$-th block by $\lambda_j$. The operator $\Dl$ is bounded and invertible, and $\Dl^{-1}=\sum_j\lambda_j^{-1}I_j$. We put
\begin{equation}\label{IV:eq:A}
A_\lambda:=\cK\Dl^{-1}\cK^*\Dl=\sum_{i,j=1}^n\lambda_i^{-1}\lambda_j\,\cK I_i\cK^*I_j .
\end{equation}
By Result~\ref{res:laurent}(1), $\cK$ and $\cK^*$ are Hilbert--Schmidt operators. A product of two Hilbert--Schmidt operators is of trace class, and so is the product of a trace class operator and a bounded operator. Hence each operator $\cK I_i\cK^*I_j$ is of trace class, and $A_\lambda$ is a Laurent polynomial in $\lambda$ whose coefficients are trace class operators. In particular, $A_\lambda$ has a Fredholm determinant, and we put
\begin{equation}\label{IV:eq:D}
\detf(\lambda):=\det(I+A_\lambda)\qquad(\lambda\in(\C^*)^n).
\end{equation}
Thus $\detf(1,\dots,1)=\det(I+\cK\cK^*)$, which is at least $1$ by Lemma~\ref{IV:lem:fredholm}(6) below. For $\theta\in\R^n$ we write
\begin{equation}\label{IV:eq:xtheta}
e^{i\theta}:=(e^{i\theta_1},\dots,e^{i\theta_n})\in(\C^*)^n,\qquad x(\theta):=\Big(\frac{\theta_1-\theta_n}{2\pi},\dots,\frac{\theta_d-\theta_n}{2\pi}\Big)\in\R^d .
\end{equation}
With this notation, we can state the main result of this section.

\begin{theorem}\label{thm:detB}
Let $\Om$ be a circle domain with $n\ge2$ boundary circles, let $\cK$ be the operator of Result~\ref{res:laurent}, and let $Z$ and $\Theta$ be defined by \eqref{IV:eq:gauss}. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $\lambda\in(\C^*)^n$ the operator $\cK\Dl^{-1}\cK^*\Dl$ is of trace class.
\item For every $\theta\in\R^n$, with $x=x(\theta)$,
\[
\frac{\det\big(I+\cK\Delta_{e^{i\theta}}^{-1}\cK^*\Delta_{e^{i\theta}}\big)}{\det(I+\cK\cK^*)}=\frac{\Theta(x)}{\Theta(0)}=\frac{Z(x)}{Z(0)} .
\]
\end{enumerate}
\end{theorem}

Part~(1) was shown before the theorem. The proof of part~(2) is given in Section~\ref{IV:ssec:proofdet}.

\begin{remark}\label{IV:rem:detB}
The function $\Theta$ is the restriction to $\R^d$ of the theta function of the Schottky double of $\Om$, with the period matrix of \cite[Lemma~4.1]{Sar26}. That determinants of this kind are theta functions is known for compact Riemann surfaces in the formulation of conformal field theory; see Tuite--Zuevsky \cite{TZ11} for genus two. The proof below uses only functions on neighborhoods of $\conj\Om$.
\end{remark}

\subsection{Facts about Fredholm determinants}\label{IV:ssec:fredholm}

We shall use the determinants \eqref{IV:eq:D} through the facts collected in the next lemma. They are well known; see \cite{Sim05} and \cite{GGK00}. We include the proofs, which use only Result~\ref{III:res:fredholm}. For $\lambda\in(\C^*)^n$ and $k\in\Z^n$ we write $\lambda^k:=\prod_j\lambda_j^{k_j}$, and similarly with $d$ in place of $n$. The transposed operator $A^T$ is formed with respect to the standard basis of $\cH$, as in Section~\ref{II:ssec:kernels}. By $\norm\cdot$, $\norm\cdot_{HS}$ and $\norm\cdot_1$ we denote the operator norm, the Hilbert--Schmidt norm and the trace norm.

\begin{lemma}\label{IV:lem:fredholm}
Let $A$ be a trace class operator on $\cH$, and let $A(\lambda)=\sum_{k\in\mathcal Z}\lambda^kA_k$, $\lambda\in(\C^*)^n$, where $\mathcal Z\subset\Z^n$ is a finite set and the $A_k$ are trace class operators on $\cH$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The function $\lambda\mapsto\det(I+A(\lambda))$ is holomorphic on $(\C^*)^n$.
\item $\det(I+A)\ne0$ if and only if $I+A$ is invertible.
\item Let $\lambda\in(\C^*)^n$ be such that $I+A(\lambda)$ is invertible. Then, for $j=1,\dots,n$,
\[
\frac{\partial}{\partial\lambda_j}\log\det(I+A(\lambda))=\tr\Big((I+A(\lambda))^{-1}\,\frac{\partial A(\lambda)}{\partial\lambda_j}\Big).
\]
\item Let $X$ and $Y$ be bounded operators on $\cH$, and suppose that both are Hilbert--Schmidt operators or that one of them is of trace class. Then $\det(I+XY)=\det(I+YX)$.
\item $\det(I+A^T)=\det(I+A)$.
\item If $A\ge0$, then $\det(I+A)\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
We arrange the standard basis of $\cH$ in a sequence. Let $R_N$ be the orthogonal projection onto the span of its first $N$ elements, and for a bounded operator $A$ put $A_N:=R_NAR_N$. We use two facts.

First, if $A$ is of trace class, then $\norm{A_N-A}_1\to0$ as $N\to\infty$. Indeed, $A=BC$ with Hilbert--Schmidt operators $B$ and $C$, and
\[
\norm{R_NBCR_N-BC}_1\le\norm{R_NB-B}_{HS}\norm C_{HS}+\norm B_{HS}\norm{CR_N-C}_{HS}\longrightarrow0 .
\]
Therefore $\det(I+A_N)\to\det(I+A)$ by Result~\ref{III:res:fredholm}(1). By Result~\ref{III:res:fredholm}(3), $\det(I+A_N)$ is the determinant of the $N\times N$ matrix of the restriction of $I+A_N$ to $R_N\cH$.

Second, if $A$ is of trace class and $A=R_NA$ or $A=AR_N$ for some $N$, then
\begin{equation}\label{IV:eq:corner}
\det(I+A)=\det(I+R_NAR_N).
\end{equation}
Indeed, let $N'\ge N$. With respect to the decomposition $R_{N'}\cH=R_N\cH\oplus(R_{N'}-R_N)\cH$, the matrix of $I+R_{N'}AR_{N'}$ is block triangular, and its diagonal blocks are the matrix of $I+R_NAR_N$ on $R_N\cH$ and an identity matrix. Hence $\det(I+R_{N'}AR_{N'})=\det(I+R_NAR_N)$, and \eqref{IV:eq:corner} follows by letting $N'\to\infty$.

(1) The function $\lambda\mapsto\det(I+A(\lambda)_N)$ is a Laurent polynomial, and
\[
\norm{A(\lambda)_N-A(\lambda)}_1\le\sum_{k\in\mathcal Z}|\lambda^k|\,\norm{(A_k)_N-A_k}_1\longrightarrow0
\]
locally uniformly on $(\C^*)^n$. By Result~\ref{III:res:fredholm}(1), $\det(I+A(\lambda)_N)\to\det(I+A(\lambda))$ locally uniformly. By Weierstrass' theorem the limit is holomorphic.

(2) Suppose that $I+A$ is invertible. Then $(I+A)^{-1}=I-(I+A)^{-1}A$, and $(I+A)^{-1}A$ is of trace class. By Result~\ref{III:res:fredholm}(2),
\[
\det(I+A)\,\det\big(I-(I+A)^{-1}A\big)=\det I=1 ,
\]
so $\det(I+A)\ne0$. Conversely, suppose that $I+A$ is not invertible. Since $A$ is compact, there is a unit vector $e\in\cH$ with $(I+A)e=0$. Let $R$ be the orthogonal projection onto $\C e$. Then $(I+A)(I-R)=I+A$, and hence $\det(I+A)=\det(I+A)\det(I-R)$. By Result~\ref{III:res:fredholm}(3), applied with an orthonormal basis that contains $e$, we have $\det(I-R)=0$. Hence $\det(I+A)=0$.

(3) The set of all $\lambda$ for which $I+A(\lambda)$ is invertible is open. Locally uniformly on it, $A(\lambda)_N\to A(\lambda)$ in the operator norm. Hence, near a given point of this set, $I+A(\lambda)_N$ is invertible for all large $N$, and $(I+A(\lambda)_N)^{-1}\to(I+A(\lambda))^{-1}$ in the operator norm. By Jacobi's formula for the derivative of a determinant,
\[
\frac\partial{\partial\lambda_j}\det(I+A(\lambda)_N)=\det(I+A(\lambda)_N)\,\tr\Big((I+A(\lambda)_N)^{-1}\Big(\frac{\partial A(\lambda)}{\partial\lambda_j}\Big)_N\Big).
\]
By the locally uniform convergence in (1), the left side converges to $\partial_{\lambda_j}\det(I+A(\lambda))$. Since $\partial_{\lambda_j}A(\lambda)$ is of trace class, $(\partial_{\lambda_j}A(\lambda))_N$ converges to it in the trace norm, and since $|\tr(BC)|\le\norm B\,\norm C_1$ for a bounded operator $B$ and a trace class operator $C$, the right side converges to $\det(I+A(\lambda))\,\tr\big((I+A(\lambda))^{-1}\partial_{\lambda_j}A(\lambda)\big)$. By (2), $\det(I+A(\lambda))\ne0$, and we can divide by it.

(4) By the symmetry of the assertion in $X$ and $Y$, we may assume that both operators are Hilbert--Schmidt operators or that $X$ is of trace class. The operator $X_NY$ has its range in $R_N\cH$, and $YX_N=YX_NR_N$. By \eqref{IV:eq:corner}, and since $R_NX_NYR_N=X_NY_N$ and $R_NYX_NR_N=Y_NX_N$,
\[
\det(I+X_NY)=\det(I+X_NY_N)=\det(I+Y_NX_N)=\det(I+YX_N),
\]
where the second equality is the corresponding identity for $N\times N$ matrices. If $X$ and $Y$ are Hilbert--Schmidt operators, then $X_N\to X$ in the Hilbert--Schmidt norm; if $X$ is of trace class, then $X_N\to X$ in the trace norm. In both cases $X_NY\to XY$ and $YX_N\to YX$ in the trace norm, and (4) follows from Result~\ref{III:res:fredholm}(1).

(5) If $A=BC$ with Hilbert--Schmidt operators $B$ and $C$, then $A^T=C^TB^T$ is of trace class. We have $(A^T)_N=(A_N)^T$, and so $\det(I+(A^T)_N)=\det(I+A_N)$. Letting $N\to\infty$, we get (5).

(6) If $A\ge0$, then $A_N\ge0$, so all eigenvalues of the matrix of $I+A_N$ on $R_N\cH$ are at least $1$. Hence $\det(I+A_N)\ge1$, and (6) follows by letting $N\to\infty$.
\end{proof}

We apply Lemma~\ref{IV:lem:fredholm} to $A(\lambda)=A_\lambda$. By part~(1), $\detf$ is holomorphic on $(\C^*)^n$. Since $\Delta_{c\lambda}=c\Dl$ for $c\in\C^*$, we have
\begin{equation}\label{IV:eq:scaling}
A_{c\lambda}=A_\lambda\qquad\text{and}\qquad\detf(c\lambda)=\detf(\lambda)\qquad(c\in\C^*,\ \lambda\in(\C^*)^n).
\end{equation}

\subsection{Functions defined by coordinate vectors}\label{IV:ssec:coord}

The twisted kernels are defined by coordinate vectors in $\cH$. We recall from \cite[Section~2.2]{Sar26} how the boundary values of a function on $\Om$ are expressed by its coordinate vector. For $\mu\in(0,1]$ let
\[
\cH_\mu:=\Big\{c\in\cH:\norm c_\mu^2:=\sum_{j,k}\mu^{-2k}|c_{j,k}|^2<\infty\Big\} ;
\]
thus $\cH_1=\cH$. For $c\in\cH$ let $\varphi_c(z):=\sum_{j,k}c_{j,k}\varphi_{j,k}(z)=\Phi(z)^Tc$. For $\zeta\in\partial D_j$ and $k,l\ge1$ let
\[
e^+_{j,k}(\zeta):=\varphi_{j,k}(\zeta)=r_j^{k-1/2}(\zeta-z_j)^{-k},\qquad e^-_{j,l}(\zeta):=r_j^{1/2-l}(\zeta-z_j)^{l-1}.
\]
If $\zeta=z_j+r_je^{i\phi}$, then $e^+_{j,k}(\zeta)=r_j^{-1/2}e^{-ik\phi}$ and $e^-_{j,l}(\zeta)=r_j^{-1/2}e^{i(l-1)\phi}$. Hence $\{e^+_{j,k}\}_{k\ge1}\cup\{e^-_{j,l}\}_{l\ge1}$ is an orthonormal basis of $L^2(\partial D_j,ds/2\pi)$. For $c\in\cH$ we define the \emph{boundary function} $\beta(c)\in L^2(\partial E)$ by
\[
\beta(c)|_{\partial D_j}:=\sum_{k\ge1}c_{j,k}\,e^+_{j,k}+\sum_{l\ge1}(\cK c)_{j,l}\,e^-_{j,l},\qquad j=1,\dots,n.
\]
The next result, together with the relations \eqref{IV:eq:erel} below, reduces boundary relations such as \eqref{II:eq:SLbdry} to identities between coordinate vectors.

\begin{result}[{\cite[Section~2.2, Lemmas~2.1 and~2.2]{Sar26}}]\label{IV:res:coord}
Let $\lambda_0$ be as in Section~\ref{II:ssec:notation}. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $\mu\in(\lambda_0,1)$ the operator $\cK^*$ maps $\cH$ boundedly into $\cH_\mu$.
\item Let $\mu\in(0,1]$ and $c\in\cH_\mu$. Then $\varphi_c$ is holomorphic on $U_\mu$, and $\varphi_c(\infty)=0$. Moreover, for every $\mu'\in(\mu,1]$ there is a constant $C$, which depends only on $\mu$, $\mu'$ and the radii, such that $\sup_{U_{\mu'}}|\varphi_c|\le C\norm c_\mu$.
\item Let $\mu\in(0,1)$ and $c\in\cH_\mu$. Then $\varphi_c=\beta(c)$ on $\partial E$, and the two series in the definition of $\beta(c)$ converge absolutely and uniformly on each circle $\partial D_j$.
\item Let $G$ be holomorphic on $\Om$ and continuous on $\conj\Om$, with $G(\infty)=0$. Then there is $c\in\cH$ such that $G=\varphi_c$ on $\Om$ and $G|_{\partial E}=\beta(c)$ in $L^2(\partial E)$.
\end{enumerate}
\end{result}

Since $\cK=-\conj{\cK^*}$ by Result~\ref{res:laurent}(1), we have $\cK c=-\conj{\cK^*\conj c}$. Hence part~(1) holds for $\cK$ as well. In polar coordinates, where $\tau=ie^{i\phi}$, one reads off the relations
\begin{equation}\label{IV:eq:erel}
\begin{gathered}
\conj{e^+_{j,k}}=e^-_{j,k+1}\ \ (k\ge1),\qquad\conj{e^-_{j,1}}=e^-_{j,1},\qquad\conj{e^-_{j,l}}=e^+_{j,l-1}\ \ (l\ge2),\\
\tau e^+_{j,1}=i\,e^-_{j,1},\qquad\tau e^+_{j,k}=i\,e^+_{j,k-1}\ \ (k\ge2),\qquad\tau e^-_{j,l}=i\,e^-_{j,l+1}\ \ (l\ge1);
\end{gathered}
\end{equation}
they are used in the same way in the proof of \cite[Proposition~2.4]{Sar26}.

\subsection{Twisted kernels}\label{IV:ssec:twisted}

Let $\lambda\in(\C^*)^n$ with $\detf(\lambda)\ne0$. By Lemma~\ref{IV:lem:fredholm}(2), $I+A_\lambda$ is invertible, and we put
\begin{equation}\label{IV:eq:M}
M_\lambda:=\Dl^{-1}\cK^*\Dl\,(I+A_\lambda)^{-1}.
\end{equation}
For $w\in\Om\setminus\{\infty\}$ let
\begin{equation}\label{IV:eq:sy}
s^\lambda_w:=\conj{\Dl(I+A_\lambda)^{-1}\Phi(w)}\in\cH,\qquad y^\lambda_w:=M_\lambda\Phi(w)\in\cH,
\end{equation}
and for $z\in\Om\setminus\{\infty\}$, with $z\ne w$ in the second formula, let
\[
S^\lambda(z,w):=\Phi(z)^Ts^\lambda_w,\qquad L^\lambda(z,w):=\frac1{z-w}+\Phi(z)^Ty^\lambda_w=\frac1{z-w}+\Phi(z)^TM_\lambda\Phi(w).
\]
We call $(S^\lambda,L^\lambda)$ the pair of \emph{twisted kernels} of $\Om$ with parameter $\lambda$. It is defined only if $\detf(\lambda)\ne0$. We put $\rho(w):=\max_jr_j/|w-z_j|$, which is less than $1$ for $w\in\Om$. The next proposition says that the twisted kernels satisfy a boundary relation with constant factors, and that this relation determines them.

\begin{proposition}\label{IV:prop:tw}
Let $\lambda\in(\C^*)^n$ with $\detf(\lambda)\ne0$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Let $w\in\Om\setminus\{\infty\}$ and $\mu\in(\max\{\lambda_0,\rho(w)\},1)$. Then $s^\lambda_w,y^\lambda_w\in\cH_\mu$. The functions $S^\lambda(\cdot,w)$ and $L^\lambda(\cdot,w)-1/(\cdot-w)$ extend to holomorphic functions on $U_\mu$ that vanish at $\infty$, and the extensions satisfy
\begin{equation}\label{IV:eq:twbdry}
\conj{S^\lambda(\zeta,w)}=i\,\lambda_j\,L^\lambda(\zeta,w)\,\tau(\zeta)\qquad\text{for all }\zeta\in\partial D_j\text{ and }j=1,\dots,n.
\end{equation}
\item Let $G$ and $F$ be holomorphic on $\Om$ and continuous on $\conj\Om$, with $G(\infty)=F(\infty)=0$. Suppose that $\conj G=i\lambda_jF\tau$ on $\partial D_j$ for every $j$. Then $G=F=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: comparison of coefficients.} Let $s,y,p\in\cH$. We claim that the relations
\begin{equation}\label{IV:eq:comp1}
\conj{\beta(s)}=i\,\lambda_j\Big(\beta(y)-\sum_{l\ge1}p_{j,l}\,e^-_{j,l}\Big)\tau\quad\text{in }L^2(\partial D_j),\qquad j=1,\dots,n,
\end{equation}
hold if and only if
\begin{equation}\label{IV:eq:comp2}
y=\Dl^{-1}\cK^*\conj s\qquad\text{and}\qquad\conj s=\Dl\big(p-\cK y\big).
\end{equation}
Fix $j$. Complex conjugation and multiplication by $\tau$ are isometric on $L^2(\partial D_j)$, so they may be applied to the expansions term by term. By \eqref{IV:eq:erel},
\begin{align*}
\conj{\beta(s)}&=\sum_{m\ge1}\conj{s_{j,m}}\,e^-_{j,m+1}+\conj{(\cK s)_{j,1}}\,e^-_{j,1}+\sum_{m\ge1}\conj{(\cK s)_{j,m+1}}\,e^+_{j,m},\\
i\lambda_j\Big(\beta(y)-\sum_lp_{j,l}e^-_{j,l}\Big)\tau&=-\lambda_j\Big(y_{j,1}\,e^-_{j,1}+\sum_{m\ge1}y_{j,m+1}\,e^+_{j,m}+\sum_{m\ge1}\big((\cK y)_{j,m}-p_{j,m}\big)e^-_{j,m+1}\Big).
\end{align*}
Comparing the coefficients of $e^-_{j,1}$ and $e^+_{j,m}$, and then those of $e^-_{j,m+1}$, we see that \eqref{IV:eq:comp1} is equivalent to
\[
\conj{(\cK s)_{j,l}}=-\lambda_j\,y_{j,l}\quad(l\ge1),\qquad\conj{s_{j,m}}=\lambda_j\big(p_{j,m}-(\cK y)_{j,m}\big)\quad(m\ge1),
\]
for all $j$, i.e., to $y=-\Dl^{-1}\,\conj{\cK s}$ and $\conj s=\Dl(p-\cK y)$. Since $\conj\cK=-\cK^*$ by Result~\ref{res:laurent}(1), we have $-\conj{\cK s}=\cK^*\conj s$. This proves the claim.

\emph{Step 2: proof of \textup{(1)}.} Write $s:=s^\lambda_w$ and $y:=y^\lambda_w$. The operators $\Dl^{\pm1}$ map each space $\cH_\mu$ into itself. Hence, by Result~\ref{IV:res:coord}(1), which also holds for $\cK$, the operator $A_\lambda$ maps $\cH$ boundedly into $\cH_\mu$. Since $(I+A_\lambda)^{-1}=I-A_\lambda(I+A_\lambda)^{-1}$, the operator $(I+A_\lambda)^{-1}$ maps $\cH_\mu$ into itself. The entries of $\Phi(w)$ satisfy $|\varphi_{j,k}(w)|\le r_j^{-1/2}\rho(w)^k$, and $\rho(w)<\mu$; so $\Phi(w)\in\cH_\mu$. Hence $s\in\cH_\mu$. By \eqref{IV:eq:M} and \eqref{IV:eq:sy},
\[
y=\Dl^{-1}\cK^*\Dl(I+A_\lambda)^{-1}\Phi(w)=\Dl^{-1}\cK^*\conj s ,
\]
and so $y\in\cH_\mu$. By Result~\ref{IV:res:coord}(2), $S^\lambda(\cdot,w)=\varphi_s$ and $L^\lambda(\cdot,w)-1/(\cdot-w)=\varphi_y$ extend to holomorphic functions on $U_\mu$ that vanish at $\infty$, and by Result~\ref{IV:res:coord}(3) their boundary values are $\beta(s)$ and $\beta(y)$. For $\zeta\in\partial D_j$ we have $|\zeta-z_j|<|w-z_j|$, and therefore
\[
\frac1{\zeta-w}=-\sum_{l\ge1}\frac{(\zeta-z_j)^{l-1}}{(w-z_j)^l}=-\sum_{l\ge1}\varphi_{j,l}(w)\,e^-_{j,l}(\zeta),
\]
where the series converges uniformly on $\partial D_j$. Hence, on $\partial D_j$, $S^\lambda(\cdot,w)=\beta(s)$ and $L^\lambda(\cdot,w)=\beta(y)-\sum_lp_{j,l}e^-_{j,l}$ with $p:=\Phi(w)$. By Step~1 and the continuity of both sides of \eqref{IV:eq:twbdry}, it remains to verify \eqref{IV:eq:comp2} for $p=\Phi(w)$. The first relation was noted above. For the second one, we note that $\cK y=\cK\Dl^{-1}\cK^*\Dl(I+A_\lambda)^{-1}\Phi(w)=A_\lambda(I+A_\lambda)^{-1}\Phi(w)$, and so
\[
\Dl\big(\Phi(w)-\cK y\big)=\Dl\big(I-A_\lambda(I+A_\lambda)^{-1}\big)\Phi(w)=\Dl(I+A_\lambda)^{-1}\Phi(w)=\conj s .
\]

\emph{Step 3: proof of \textup{(2)}.} By Result~\ref{IV:res:coord}(4) there are $s,y\in\cH$ such that $G=\varphi_s$ and $F=\varphi_y$ on $\Om$, and $G=\beta(s)$ and $F=\beta(y)$ in $L^2(\partial E)$. By Step~1 with $p=0$, we have $y=\Dl^{-1}\cK^*\conj s$ and $\conj s=-\Dl\cK y$. Hence
\[
\big(I+\Dl\cK\Dl^{-1}\cK^*\big)\conj s=0 .
\]
Since $I+\Dl\cK\Dl^{-1}\cK^*=\Dl(I+A_\lambda)\Dl^{-1}$ is invertible, $s=0$. Then $y=0$, and $G=F=0$.
\end{proof}

We keep the notation $S^\lambda(\cdot,w)$ and $L^\lambda(\cdot,w)$ for the extensions in Proposition~\ref{IV:prop:tw}(1). Thus $L^\lambda(\cdot,w)$ has a simple pole at $w$, with residue $1$, and no other pole in a neighborhood of $\conj\Om$. For $z,w\in\Om\setminus\{\infty\}$ we put
\begin{equation}\label{IV:eq:ell}
\ell^\lambda(z,w):=\Phi(z)^TM_\lambda\Phi(w),\qquad a^\lambda(z):=\ell^\lambda(z,z),
\end{equation}
so that $L^\lambda(z,w)=1/(z-w)+\ell^\lambda(z,w)$ if $z\ne w$. The next lemma describes the dependence of these functions on $\lambda$ and $w$.

\begin{lemma}\label{IV:lem:dep}
Let $\mathcal W:=\{\lambda\in(\C^*)^n:\detf(\lambda)\ne0\}$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The function $(\lambda,z,w)\mapsto\ell^\lambda(z,w)$ is holomorphic on $\mathcal W\times(\Om\setminus\{\infty\})\times(\Om\setminus\{\infty\})$.
\item The functions $(\lambda,\zeta,w)\mapsto S^\lambda(\zeta,w)$ and $(\lambda,\zeta,w)\mapsto L^\lambda(\zeta,w)$ are continuous on $\mathcal W\times\partial E\times(\Om\setminus\{\infty\})$.
\item If $\lambda\in\mathcal W$ and $c\in\C^*$, then $L^{c\lambda}=L^\lambda$ and $S^{c\lambda}=\conj c\,S^\lambda$. If $\lambda=(1,\dots,1)$, then $S^\lambda=S$ and $L^\lambda=L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The coordinates of $\Phi(z)$ are holomorphic in $z\in\Om\setminus\{\infty\}$, and $\norm{\Phi(z)}$ is locally bounded. Hence $z\mapsto\Phi(z)\in\cH$ is holomorphic. By \eqref{IV:eq:A}, $\lambda\mapsto A_\lambda$ is holomorphic in the operator norm. Hence $\lambda\mapsto(I+A_\lambda)^{-1}$ and $\lambda\mapsto M_\lambda$ are holomorphic on $\mathcal W$ in the operator norm. This gives (1).

(2) Fix $\mu\in(\lambda_0,1)$, and let $\lambda\in\mathcal W$ and $w\in\Om\setminus\{\infty\}$ with $\rho(w)<\mu$. We show that $s^\lambda_w$ and $y^\lambda_w$ depend continuously on $(\lambda,w)$ as elements of $\cH_\mu$. First, $w\mapsto\Phi(w)\in\cH_\mu$ is continuous on $\{\rho(w)<\mu\}$. Indeed, the coordinates of $\Phi(w)$ are continuous, and if $\rho(w)\le\mu''<\mu$, then $|\varphi_{j,k}(w)|\le r_j^{-1/2}(\mu'')^k$, which is square summable with respect to the weights $\mu^{-2k}$. Next, let $\iota\colon\cH_\mu\longrightarrow\cH$ be the inclusion. As an operator on $\cH_\mu$,
\[
(I+A_\lambda)^{-1}=I-A_\lambda\,(I+A_\lambda)^{-1}\,\iota ,
\]
where on the right side $(I+A_\lambda)^{-1}$ acts on $\cH$ and $A_\lambda\colon\cH\longrightarrow\cH_\mu$ is a Laurent polynomial in $\lambda$ whose coefficients $\cK I_i\cK^*I_j$ are bounded operators from $\cH$ to $\cH_\mu$. Hence $(I+A_\lambda)^{-1}$ depends continuously on $\lambda\in\mathcal W$ in the norm of operators on $\cH_\mu$. By \eqref{IV:eq:sy} and the relation $y^\lambda_w=\Dl^{-1}\cK^*\,\conj{s^\lambda_w}$, the vectors $s^\lambda_w$ and $y^\lambda_w$ are continuous functions of $(\lambda,w)$ with values in $\cH_\mu$.

Let $\mu'\in(\mu,1)$. Then $\partial E\subset U_{\mu'}$. By Result~\ref{IV:res:coord}(2) the map $\cH_\mu\ni c\mapsto\varphi_c$ is continuous with respect to the supremum norm on $U_{\mu'}$. Hence $S^\lambda(\zeta,w)=\varphi_{s^\lambda_w}(\zeta)$ and $L^\lambda(\zeta,w)-1/(\zeta-w)=\varphi_{y^\lambda_w}(\zeta)$ are continuous functions of $(\lambda,\zeta,w)$ for $\lambda\in\mathcal W$, $\zeta\in\partial E$ and $\rho(w)<\mu$. Since $\mu\in(\lambda_0,1)$ is arbitrary, (2) follows.

(3) By \eqref{IV:eq:scaling}, $A_{c\lambda}=A_\lambda$; hence $M_{c\lambda}=M_\lambda$, and $s^{c\lambda}_w=\conj c\,s^\lambda_w$. This gives the first assertion. Let $\lambda=(1,\dots,1)$. Then $\Dl=I$ and $A_\lambda=\cK\cK^*$. By Result~\ref{res:laurent}(2),
\[
s^\lambda_w=\conj{(I+\cK\cK^*)^{-1}}\;\conj{\Phi(w)}=\cB^{-1}\,\conj{\Phi(w)},\qquad y^\lambda_w=\cK^*(I+\cK\cK^*)^{-1}\Phi(w)=-\conj{\cK\cB^{-1}}\,\Phi(w),
\]
and a comparison with \eqref{II:eq:SL} gives $S^\lambda=S$ and $L^\lambda=L$.
\end{proof}

\begin{remark}\label{IV:rem:tw}
Let $\lambda\in(0,\infty)^n$, let $w\in\Om\setminus\{\infty\}$, and let $G$ be holomorphic on a neighborhood of $\conj\Om$, with $G(\infty)=0$. We have $\detf(\lambda)\ne0$ by Step~1 of the proof of Proposition~\ref{IV:prop:Dhat} below. By \eqref{IV:eq:res}, applied to $G\,L^\lambda(\cdot,w)$, and by \eqref{IV:eq:twbdry},
\[
G(w)=\sum_{j=1}^n\frac1{2\pi\lambda_j}\int_{\partial D_j}G\;\conj{S^\lambda(\cdot,w)}\,ds .
\]
Thus $S^\lambda$ is the Szeg\H o kernel of $\Om$ for the weight that is equal to $1/\lambda_j$ on $\partial D_j$. Kernels of this kind, in the formulation of Hardy spaces of functions with a character, go back to Widom~\cite{Wid69} and Abrahamse~\cite{Abr79}; for their expression by theta functions see Ball--Clancey~\cite{BC96}. We use complex parameters $\lambda$, and mainly parameters with $|\lambda_j|=1$. This remark is not used below.
\end{remark}

\subsection{The logarithmic derivative of the determinant}\label{IV:ssec:logder}

We fix a number $\varrho>0$ that is smaller than all the gaps $|z_i-z_j|-r_i-r_j$, $i\ne j$, and for $j=1,\dots,n$ we let $C_j$ be the circle $|\zeta-z_j|=r_j+\varrho$, oriented counterclockwise. Then $C_j\subset\Om\setminus\{\infty\}$, and the closed disk bounded by $C_j$ contains $\Dbar_j$ and does not meet the disks $\Dbar_i$, $i\ne j$. In particular, if $Y$ is holomorphic on a neighborhood of $\conj\Om\setminus\{\infty\}$, then the integrals of $Y$ over $C_j$ and over $\partial D_j$ are equal. The derivatives of $\log\detf$ are integrals of the function $a^\lambda$ defined in \eqref{IV:eq:ell}.

\begin{lemma}\label{IV:lem:trace}
Let $\lambda\in(\C^*)^n$ with $\detf(\lambda)\ne0$, and let $j\in\{1,\dots,n\}$. Then
\[
\lambda_j\,\frac{\partial\log\detf}{\partial\lambda_j}(\lambda)=\frac1{2\pi i}\int_{C_j}a^\lambda(\zeta)\,d\zeta .
\]
\end{lemma}

\begin{proof}
Write $A:=A_\lambda$, $M:=M_\lambda$ and $\Delta:=\Dl$. We show that both sides are equal to $\tr\big(M(I_j\cK-\cK I_j)\big)$.

\emph{Step 1: the left side.} We have $\lambda_j\partial_{\lambda_j}\Delta=\lambda_jI_j=\Delta I_j$ and $\lambda_j\partial_{\lambda_j}\Delta^{-1}=-\lambda_j^{-1}I_j=-I_j\Delta^{-1}$. Hence
\[
\lambda_j\partial_{\lambda_j}A=-\cK I_j\Delta^{-1}\cK^*\Delta+\cK\Delta^{-1}\cK^*\Delta\,I_j=-\cK I_j\Delta^{-1}\cK^*\Delta+A\,I_j .
\]
Recall that $\tr(XY)=\tr(YX)$ if $X$ and $Y$ are both Hilbert--Schmidt operators, or if one of them is of trace class and the other one is bounded. By \eqref{IV:eq:M} we have $(I+A)^{-1}A=A(I+A)^{-1}=\cK M$ and $\Delta^{-1}\cK^*\Delta(I+A)^{-1}=M$; in particular, $M$ is a Hilbert--Schmidt operator. By Lemma~\ref{IV:lem:fredholm}(3) and since $I_j^2=I_j$,
\begin{align*}
\lambda_j\partial_{\lambda_j}\log\detf(\lambda)&=\tr\big((I+A)^{-1}\,\lambda_j\partial_{\lambda_j}A\big)\\
&=-\tr\big((I+A)^{-1}\cK I_j\cdot I_j\Delta^{-1}\cK^*\Delta\big)+\tr\big((I+A)^{-1}A\,I_j\big)\\
&=-\tr\big(I_j\,\Delta^{-1}\cK^*\Delta(I+A)^{-1}\,\cK I_j\big)+\tr\big(\cK MI_j\big)\\
&=-\tr\big(M\cK I_j\big)+\tr\big(MI_j\cK\big)=\tr\big(M(I_j\cK-\cK I_j)\big).
\end{align*}
In the third equality we interchanged the Hilbert--Schmidt operators $(I+A)^{-1}\cK I_j$ and $I_j\Delta^{-1}\cK^*\Delta$, and in the fourth one we interchanged $I_j$ with the trace class operator $M\cK I_j$, and $\cK$ with $MI_j$.

\emph{Step 2: the right side.} We use indices $\alpha=(a,k)$ and $\beta=(b,l)$ with $a,b\in\{1,\dots,n\}$ and $k,l\ge1$, and we write $M_{\alpha\beta}$ for the matrix entries of $M$. By the Cauchy--Schwarz inequality,
\[
\sum_{\alpha,\beta}|M_{\alpha\beta}|\,|\varphi_\alpha(\zeta)|\,|\varphi_\beta(\zeta)|\le\norm M_{HS}\,\norm{\Phi(\zeta)}^2 ,
\]
and the right side is bounded on $C_j$. Hence we may integrate $a^\lambda=\sum_{\alpha,\beta}M_{\alpha\beta}\,\varphi_\alpha\varphi_\beta$ over $C_j$ term by term. Let
\[
\mathcal R_{\alpha\beta}:=\int_{C_j}\varphi_\alpha\,\varphi_\beta\,d\zeta .
\]
If $a\ne j$ and $b\ne j$, then the integrand is holomorphic on the closed disk bounded by $C_j$, and $\mathcal R_{\alpha\beta}=0$. If $a=b=j$, then the integrand is $r_j^{k+l-1}(\zeta-z_j)^{-k-l}$ with $k+l\ge2$, and again $\mathcal R_{\alpha\beta}=0$.

Let $a=j\ne b$. By the expansion that follows \eqref{II:eq:Kentries}, $\varphi_{b,l}(\zeta)=\sum_{m\ge1}(K_{jb})_{ml}\,r_j^{1/2-m}(\zeta-z_j)^{m-1}$ near $z_j$. The function $\varphi_{b,l}$ is holomorphic on the disk $|\zeta-z_j|<|z_b-z_j|$, which contains $C_j$. Therefore the only pole of $\varphi_{j,k}\varphi_{b,l}=r_j^{k-1/2}(\zeta-z_j)^{-k}\varphi_{b,l}$ inside $C_j$ is $z_j$, and its residue there is $r_j^{k-1/2}\,(K_{jb})_{kl}\,r_j^{1/2-k}=(K_{jb})_{kl}$. Hence $\mathcal R_{\alpha\beta}=2\pi i\,(K_{jb})_{kl}=2\pi i\,(I_j\cK)_{\alpha\beta}$. If $b=j\ne a$, then, by symmetry, $\mathcal R_{\alpha\beta}=\mathcal R_{\beta\alpha}=2\pi i\,(I_j\cK)_{\beta\alpha}$.

The entry $(I_j\cK)_{\alpha\beta}$ is equal to $0$ if $a\ne j$, and also if $a=b=j$, because $K_{jj}=0$. Hence in all cases $\mathcal R_{\alpha\beta}=2\pi i\big((I_j\cK)_{\alpha\beta}+(I_j\cK)_{\beta\alpha}\big)$. Since $\cK^T=-\cK$, this says that
\[
\mathcal R=2\pi i\big(I_j\cK+(I_j\cK)^T\big)=2\pi i\big(I_j\cK-\cK I_j\big),\qquad\mathcal R^T=\mathcal R .
\]
Therefore
\[
\int_{C_j}a^\lambda\,d\zeta=\sum_{\alpha,\beta}M_{\alpha\beta}\,\mathcal R_{\alpha\beta}=\tr(M\mathcal R^T)=2\pi i\,\tr\big(M(I_j\cK-\cK I_j)\big).
\]
Together with Step~1 this proves the lemma.
\end{proof}

\subsection{Multiplication by functions of constant modulus}\label{IV:ssec:units}

If the parameters $\lambda_j$ are multiplied by certain positive numbers, then the twisted kernels change by simple factors. These factors come from functions without zeros whose modulus is constant on each circle $\partial D_j$.

\begin{lemma}\label{IV:lem:unit}
Let $\uu$ be a holomorphic function without zeros on a neighborhood of $\conj\Om$ in $\Chat$, and suppose that there are $\kappa_1,\dots,\kappa_n\in\R$ such that $|\uu|=e^{\kappa_j}$ on $\partial D_j$ for every $j$. Let $\lambda\in(\C^*)^n$ and $\lambda':=(\lambda_je^{2\kappa_j})_{1\le j\le n}$, and suppose that $\detf(\lambda)\ne0$ and $\detf(\lambda')\ne0$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $L^{\lambda'}(z,w)=L^\lambda(z,w)\,\dfrac{\uu(w)}{\uu(z)}$ for all $z,w\in\Om\setminus\{\infty\}$ with $z\ne w$.
\item $a^{\lambda'}=a^\lambda-\dfrac{\uu'}\uu$ on $\Om\setminus\{\infty\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix $w\in\Om\setminus\{\infty\}$, and put
\[
\widetilde L(z):=L^\lambda(z,w)\,\frac{\uu(w)}{\uu(z)},\qquad\widetilde S(z):=S^\lambda(z,w)\,\uu(z)\,\conj{\uu(w)} .
\]
The functions $\widetilde S$ and $\widetilde L-1/(\cdot-w)$ are holomorphic on a neighborhood of $\conj\Om$ and vanish at $\infty$. On $\partial D_j$ we have $\uu\,\conj\uu=e^{2\kappa_j}$. Hence, by \eqref{IV:eq:twbdry},
\[
\conj{\widetilde S}=\conj{S^\lambda(\cdot,w)}\;\conj\uu\;\uu(w)=i\lambda_j\,L^\lambda(\cdot,w)\,\tau\,\frac{e^{2\kappa_j}}\uu\,\uu(w)=i\lambda_j'\,\widetilde L\,\tau\qquad\text{on }\partial D_j .
\]
By Proposition~\ref{IV:prop:tw}(1), the functions $S^{\lambda'}(\cdot,w)$ and $L^{\lambda'}(\cdot,w)$ satisfy the same relations. Hence $G:=\widetilde S-S^{\lambda'}(\cdot,w)$ and $F:=\widetilde L-L^{\lambda'}(\cdot,w)$ satisfy the hypotheses of Proposition~\ref{IV:prop:tw}(2) with $\lambda'$ in place of $\lambda$; note that the poles at $w$ cancel in $F$. Therefore $F=0$, which is (1).

(2) Subtracting $1/(z-w)$ from both sides of (1), we get
\[
\ell^{\lambda'}(z,w)=\ell^\lambda(z,w)\,\frac{\uu(w)}{\uu(z)}+\frac{\uu(w)-\uu(z)}{(z-w)\,\uu(z)} .
\]
We let $w\to z$. By Lemma~\ref{IV:lem:dep}(1) this gives $a^{\lambda'}(z)=a^\lambda(z)-\uu'(z)/\uu(z)$.
\end{proof}

We now construct such functions from the harmonic measures. For $m\in\Z^d$ let
\begin{equation}\label{IV:eq:um}
\uu_m(z):=\exp\Big(i\,m^TP^{-1}\int_\infty^z\bet(\zeta)\,d\zeta-m^TP^{-1}\bom(\infty)\Big),
\end{equation}
where the integral is taken along a path in a set $U_\mu$, $\mu\in(0,1)$, on which the functions $\omega_k$ are harmonic. It converges at $\infty$, because $\bet(z)=O(z^{-2})$.

\begin{lemma}\label{IV:lem:um}
Let $m\in\Z^d$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\uu_m(z)$ does not depend on the path in \eqref{IV:eq:um}, and $\uu_m$ is a holomorphic function without zeros on a neighborhood of $\conj\Om$ in $\Chat$.
\item $|\uu_m|=\exp(-m^TP^{-1}\bom)$. In particular, $|\uu_m|=e^{-(P^{-1}m)_j}$ on $\partial D_j$ for $j=1,\dots,d$, and $|\uu_m|=1$ on $\partial D_n$.
\item $\displaystyle\frac1{2\pi i}\int_{C_j}\frac{\uu_m'}{\uu_m}\,d\zeta=m_j$ for $j=1,\dots,d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \eqref{IV:eq:eta}, for $j\le d$ the integral $\int_{\partial D_j}\bet\,d\zeta$ is $2\pi$ times the $j$-th column of $P$. Hence
\[
i\,m^TP^{-1}\int_{\partial D_j}\bet\,d\zeta=2\pi i\,m_j\qquad(1\le j\le d).
\]
By the second identity in \eqref{IV:eq:periods}, the corresponding expression for $j=n$ is $-2\pi i(m_1+\dots+m_d)$. By the first identity in \eqref{IV:eq:periods}, the exponent in \eqref{IV:eq:um} changes by an element of $2\pi i\,\Z$ if the path is changed. This proves (1).

(2) Since $\omega_k$ is real-valued, $d\omega_k=2\re(\partial_z\omega_k\,dz)=\im(2i\,\partial_z\omega_k\,dz)=\im(\eta_k\,dz)$. Hence $\im\int_\infty^z\bet\,d\zeta=\bom(z)-\bom(\infty)$, and
\[
\log|\uu_m(z)|=-m^TP^{-1}\big(\bom(z)-\bom(\infty)\big)-m^TP^{-1}\bom(\infty)=-m^TP^{-1}\bom(z).
\]
On $\partial D_j$, $j\le d$, the vector $\bom$ is the $j$-th unit vector of $\R^d$, and on $\partial D_n$ it is $0$. Since $P$ is symmetric, this gives (2).

(3) We have $\uu_m'/\uu_m=i\,m^TP^{-1}\bet$. The integral of this function over $C_j$ is equal to its integral over $\partial D_j$, which is $2\pi i\,m_j$, as we saw in the proof of (1).
\end{proof}

\subsection{Proof of Theorem \texorpdfstring{\ref{thm:detB}}{on the determinant}}\label{IV:ssec:proofdet}

For $\lambda\in(\C^*)^d$ we put
\[
\dethat(\lambda):=\detf(\lambda_1,\dots,\lambda_d,1).
\]
By \eqref{IV:eq:scaling},
\begin{equation}\label{IV:eq:Dhat}
\detf(\lambda)=\dethat\big(\lambda_1/\lambda_n,\dots,\lambda_d/\lambda_n\big)\qquad\text{for every }\lambda\in(\C^*)^n .
\end{equation}
We compute the Laurent coefficients of $\dethat$. The computation is based on a functional equation, which follows from Lemmas~\ref{IV:lem:trace}, \ref{IV:lem:unit} and~\ref{IV:lem:um}.

\begin{proposition}\label{IV:prop:Dhat}
There is a constant $c_0>0$, which depends only on $\Om$, such that
\[
\dethat(\lambda)=c_0\sum_{k\in\Z^d}e^{-k^TP^{-1}k}\,\lambda^k\qquad\text{for every }\lambda\in(\C^*)^d .
\]
\end{proposition}

\begin{proof}
\emph{Step 1: symmetry and positivity.} We show that
\begin{equation}\label{IV:eq:sympos}
\detf(\lambda)\ge1\quad\text{for }\lambda\in(0,\infty)^n,\qquad\detf(\lambda^{-1})=\detf(\lambda)\quad\text{for }\lambda\in(\C^*)^n,
\end{equation}
where $\lambda^{-1}:=(\lambda_1^{-1},\dots,\lambda_n^{-1})$. Let $\lambda\in(0,\infty)^n$, and let $\Dl^{\pm1/2}$ be the operator that multiplies the $j$-th block by $\lambda_j^{\pm1/2}$. Lemma~\ref{IV:lem:fredholm}(4), applied to the trace class operator $X:=\cK\Dl^{-1}\cK^*\Dl^{1/2}$ and the bounded operator $Y:=\Dl^{1/2}$, gives
\[
\detf(\lambda)=\det(I+XY)=\det(I+YX)=\det\big(I+\Dl^{1/2}\cK\Dl^{-1}\cK^*\Dl^{1/2}\big)=\det(I+\mathcal T\mathcal T^*),
\]
where $\mathcal T:=\Dl^{1/2}\cK\Dl^{-1/2}$ is a Hilbert--Schmidt operator. Since $\mathcal T\mathcal T^*\ge0$, Lemma~\ref{IV:lem:fredholm}(6) gives $\detf(\lambda)\ge1$.

Now let $\lambda\in(\C^*)^n$. By Result~\ref{res:laurent}(1), $\cK^T=-\cK$ and $(\cK^*)^T=\conj\cK=-\cK^*$. Hence
\[
A_\lambda^T=\big(\cK\Dl^{-1}\cK^*\Dl\big)^T=\Dl(\cK^*)^T\Dl^{-1}\cK^T=\Dl\cK^*\Dl^{-1}\cK .
\]
By parts~(5) and~(4) of Lemma~\ref{IV:lem:fredholm}, the latter applied to the Hilbert--Schmidt operators $\Dl\cK^*\Dl^{-1}$ and $\cK$,
\[
\detf(\lambda)=\det(I+A_\lambda^T)=\det\big(I+\Dl\cK^*\Dl^{-1}\cdot\cK\big)=\det\big(I+\cK\Dl\cK^*\Dl^{-1}\big)=\detf(\lambda^{-1}).
\]
This proves \eqref{IV:eq:sympos}. It follows that $\dethat\ge1$ on $(0,\infty)^d$ and $\dethat(\lambda^{-1})=\dethat(\lambda)$ for $\lambda\in(\C^*)^d$.

\emph{Step 2: a functional equation.} Fix $m\in\Z^d$, and for $\lambda\in(\C^*)^d$ let
\[
\sigma_m(\lambda):=\big(\lambda_j\,e^{-2(P^{-1}m)_j}\big)_{1\le j\le d}.
\]
We claim that there is a constant $C(m)\in\C$ such that
\begin{equation}\label{IV:eq:fe}
\dethat(\sigma_m(\lambda))=C(m)\,\lambda^{-m}\,\dethat(\lambda)\qquad\text{for every }\lambda\in(\C^*)^d .
\end{equation}

\emph{Proof of the claim.} Let $V$ be the set of all $\lambda\in(\C^*)^d$ with $\dethat(\lambda)\ne0$ and $\dethat(\sigma_m(\lambda))\ne0$. It is the complement of the zero set of the holomorphic function $\dethat\cdot(\dethat\circ\sigma_m)$ on the connected manifold $(\C^*)^d$, and by Step~1 this function is at least $1$ on $(0,\infty)^d$. Hence $V$ is open, dense and connected. Let $\lambda\in V$. By Lemma~\ref{IV:lem:um}(2), Lemma~\ref{IV:lem:unit} applies to $\uu=\uu_m$ with $\kappa_j=-(P^{-1}m)_j$ for $j\le d$ and $\kappa_n=0$, and to the points $(\lambda,1)$ and $(\sigma_m(\lambda),1)$ of $(\C^*)^n$. Part~(2) of that lemma gives
\[
a^{(\sigma_m(\lambda),1)}=a^{(\lambda,1)}-\frac{\uu_m'}{\uu_m}.
\]
Since $\sigma_m$ multiplies each coordinate by a constant, $\lambda_j\partial_{\lambda_j}(\log\dethat\circ\sigma_m)=(\lambda_j\partial_{\lambda_j}\log\dethat)\circ\sigma_m$. Hence, by Lemma~\ref{IV:lem:trace} and Lemma~\ref{IV:lem:um}(3), for $j=1,\dots,d$,
\[
\lambda_j\frac\partial{\partial\lambda_j}\Big[\log\dethat(\sigma_m(\lambda))-\log\dethat(\lambda)\Big]=\frac1{2\pi i}\int_{C_j}\big(a^{(\sigma_m(\lambda),1)}-a^{(\lambda,1)}\big)\,d\zeta=-m_j .
\]
Since $\lambda_j\partial_{\lambda_j}\lambda^m=m_j\lambda^m$, all first derivatives of the function $\dethat(\sigma_m(\lambda))\,\lambda^m/\dethat(\lambda)$ vanish on $V$. As $V$ is connected, this function is equal to a constant $C(m)$ on $V$. Thus \eqref{IV:eq:fe} holds on $V$, and by continuity on $(\C^*)^d$, because $V$ is dense. This proves the claim.

\emph{Step 3: the coefficients.} Being holomorphic on $(\C^*)^d$, the function $\dethat$ has a Laurent expansion $\dethat(\lambda)=\sum_{k\in\Z^d}c_k\lambda^k$, which converges absolutely and locally uniformly and has unique coefficients. We have $\sigma_m(\lambda)^k=e^{-2k^TP^{-1}m}\lambda^k$. Comparing the coefficients of $\lambda^k$ in \eqref{IV:eq:fe}, we get
\begin{equation}\label{IV:eq:ck}
c_k\,e^{-2k^TP^{-1}m}=C(m)\,c_{k+m}\qquad\text{for all }k,m\in\Z^d .
\end{equation}
Let $\mathbf 1:=(1,\dots,1)\in(\C^*)^d$. By \eqref{IV:eq:fe} with $\lambda=\mathbf 1$, we have $\dethat(\sigma_m(\mathbf 1))=C(m)\,\dethat(\mathbf 1)$. The points $\mathbf 1$ and $\sigma_m(\mathbf 1)$ lie in $(0,\infty)^d$, so both values of $\dethat$ are at least $1$ by Step~1. Hence
\begin{equation}\label{IV:eq:Cpos}
C(m)>0\qquad\text{for every }m\in\Z^d .
\end{equation}
By \eqref{IV:eq:ck} with $k=0$, $c_0=C(m)c_m$ for every $m$. If $c_0=0$, then $c_m=0$ for every $m$, and $\dethat\equiv0$, which contradicts Step~1. Hence $c_0\ne0$ and $c_m=c_0/C(m)$. By Step~1, $c_{-m}=c_m$, and therefore $C(-m)=C(m)$. Inserting $c_k=c_0/C(k)$ and $c_{k+m}=c_0/C(k+m)$ into \eqref{IV:eq:ck}, we get
\[
C(k+m)=C(k)\,C(m)\,e^{2k^TP^{-1}m}\qquad\text{for all }k,m\in\Z^d .
\]
Put $\chi(m):=C(m)\,e^{-m^TP^{-1}m}$. Since $(k+m)^TP^{-1}(k+m)=k^TP^{-1}k+2k^TP^{-1}m+m^TP^{-1}m$, we have $\chi(k+m)=\chi(k)\chi(m)$ for all $k,m\in\Z^d$, and $\chi(-m)=\chi(m)$. Moreover, $\chi(0)=1$, because $\chi(0)^2=\chi(0)$ and $\chi(0)\ne0$. Hence $\chi(m)^2=\chi(m)\chi(-m)=\chi(0)=1$. By \eqref{IV:eq:Cpos}, $\chi(m)>0$, and so $\chi(m)=1$. Consequently $C(m)=e^{m^TP^{-1}m}$ and
\[
c_m=c_0\,e^{-m^TP^{-1}m}\qquad\text{for every }m\in\Z^d .
\]
Finally, $c_0=\dethat(\mathbf 1)\big/\sum_ke^{-k^TP^{-1}k}>0$. This completes the proof.
\end{proof}

By Proposition~\ref{IV:prop:Dhat}, the determinant is a multiple of $\Theta$ at the points $\lambda=e^{i\theta}$. The next lemma relates $\Theta$ to $Z$ by the Poisson summation formula. It is \cite[Lemma~5.3]{Sar26}; we include the short proof.

\begin{lemma}\label{IV:lem:poisson}
Let $x\in\R^d$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\Theta(x)=\pi^{d/2}(\det P)^{1/2}\,Z(x)>0$.
\item $\nabla^2\log Z(x)=-2\pi^2P+4\pi^4\,P\,\Cov_{\mu_x}P$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The series for $Z$ and the series of its derivatives converge uniformly on compact sets. Hence $Z$ is smooth, and it is $\Z^d$-periodic. For $k\in\Z^d$ its Fourier coefficient is
\[
\int_{[0,1]^d}Z(x)\,e^{-2\pi i\,k^Tx}\,dx=\int_{\R^d}e^{-\pi^2y^TPy-2\pi i\,k^Ty}\,dy=\pi^{-d/2}(\det P)^{-1/2}\,e^{-k^TP^{-1}k},
\]
where we used the formula
\[
\int_{\R^d}e^{-y^TQy+b^Ty}\,dy=\pi^{d/2}(\det Q)^{-1/2}\,e^{b^TQ^{-1}b/4}\qquad(b\in\C^d)
\]
for positive definite $Q$, with $Q=\pi^2P$ and $b=-2\pi ik$. The Fourier series of a smooth periodic function converges to the function. This gives the equality in (1), and $Z(x)>0$ by definition.

(2) Write $Z=\sum_me^{-V_m}$ with $V_m(x):=\pi^2(m+x)^TP(m+x)$. Then $\nabla V_m=2\pi^2P(m+x)$ and $\nabla^2V_m=2\pi^2P$. Differentiating $\log Z$ twice, we get
\[
\nabla^2\log Z(x)=-\EE_{\mu_x}\big[\nabla^2V_m\big]+\Cov_{\mu_x}\big(\nabla V_m\big)=-2\pi^2P+4\pi^4\,P\,\Cov_{\mu_x}P ,
\]
where $\EE_{\mu_x}$ and $\Cov_{\mu_x}(\cdot)$ denote the expectation and the covariance matrix, with respect to $\mu_x$, of a function of $m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:detB}]
Part~(1) was proved in Section~\ref{IV:ssec:det}. Let $\theta\in\R^n$ and $x=x(\theta)$. By \eqref{IV:eq:Dhat}, $\detf(e^{i\theta})$ is the value of $\dethat$ at the point with the coordinates $e^{i(\theta_j-\theta_n)}=e^{2\pi ix_j}$, $1\le j\le d$. Hence Proposition~\ref{IV:prop:Dhat} gives
\begin{equation}\label{IV:eq:Dtheta}
\detf(e^{i\theta})=c_0\sum_{k\in\Z^d}e^{-k^TP^{-1}k+2\pi i\,k^Tx}=c_0\,\Theta(x(\theta)).
\end{equation}
For $\theta=0$ this reads $\det(I+\cK\cK^*)=c_0\,\Theta(0)$. Dividing, we obtain the first equality in (2), and the second one follows from Lemma~\ref{IV:lem:poisson}(1). This completes the proof.
\end{proof}

We record two consequences for the use in Section~\ref{sec:identity}.

\begin{corollary}\label{IV:cor:pos}
Let $\theta\in\R^n$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\detf(e^{i\theta})>0$. In particular, the twisted kernels with parameter $e^{i\theta}$ are defined.
\item For all $i,j\in\{1,\dots,d\}$,
\begin{equation}\label{IV:eq:hess}
\frac{\partial\log\detf(e^{i\theta})}{\partial\theta_j}=\frac1{2\pi}\int_{C_j}a^{e^{i\theta}}(\zeta)\,d\zeta,\qquad
\frac{\partial^2\log\detf(e^{i\theta})}{\partial\theta_i\,\partial\theta_j}=\Big(-\frac12P+\pi^2\,P\,\Cov_{\mu_{x(\theta)}}P\Big)_{ij}.
\end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
By \eqref{IV:eq:Dtheta} and Lemma~\ref{IV:lem:poisson}(1), $\detf(e^{i\theta})=c_0\,\pi^{d/2}(\det P)^{1/2}\,Z(x(\theta))>0$. This proves (1). If $\lambda_j=e^{i\theta_j}$, then $\partial_{\theta_j}=i\lambda_j\partial_{\lambda_j}$, and the first formula in \eqref{IV:eq:hess} follows from Lemma~\ref{IV:lem:trace}. By \eqref{IV:eq:xtheta}, $\partial_{\theta_j}$ acts on functions of $x(\theta)$ as $\frac1{2\pi}\partial_{x_j}$ for $j\le d$. Hence the second formula follows from Lemma~\ref{IV:lem:poisson}(2).
\end{proof}

\section{The identity for \texorpdfstring{$K_w$}{K\_w}}\label{sec:identity}

In this section we prove the formula \eqref{IV:eq:Kid} for $K_w$, which contains the inequality of Theorem~\ref{thm:hopf} for $n\ge2$ and gives a further proof of Result~\ref{res:main}. It is the formula \cite[(5.7)]{Sar26}, which was proved there by means of the Schottky double of $\Om$ and identities of Fay for theta functions. The proof below uses only function theory on neighborhoods of $\conj\Om$ and Theorem~\ref{thm:detB}. We show that the kernel $N$ of Section~\ref{II:ssec:PiN} is, up to a factor $h(z)/h(p)$, a twisted kernel $L^\lambda$ with $|\lambda_j|=1$ for every $j$. We then compute the products of twisted kernels that occur in $K_w$ by a bilinear identity, whose coefficients are derivatives of the logarithm of the determinant $\detf$.

As in Section~\ref{sec:twisted}, we assume that $n\ge2$ and put $d=n-1$. We use the notation of that section.

\subsection{The function \texorpdfstring{$h$}{h} and the statement of the theorem}\label{IV:ssec:h}

We fix $w\in\Om\setminus\{\infty\}$ and write $\Psi:=\Psi_\Om(w)$. By Result~\ref{res:Psi}(3), $\Psi>0$. Recall from Section~\ref{II:ssec:variation} that $F_w$, $G_w$ and $\Lambda_w$ are meromorphic on a neighborhood of $\conj\Om$ and have at most a simple pole, at $w$, with residues $\conj{q(w)}$, $-\conj{H(w)}$ and $\Psi$, respectively. We need their behavior at $\infty$. Let $p\in\Om\setminus\{\infty\}$. By Result~\ref{res:qH}(2), $-zL(p,z)\to q(p)$ and $\conj z\,S(p,z)\to H(p)$ as $z\to\infty$. By the symmetries in Result~\ref{res:kernels}(2),
\begin{equation}\label{IV:eq:lim}
zL(z,p)\to q(p),\qquad zS(z,p)\to\conj{H(p)}\qquad(z\to\infty).
\end{equation}
For $p=w$ this gives, by \eqref{II:eq:FGL}, $zF_w(z)\to|q(w)|^2-|H(w)|^2=\Psi$ and $zG_w(z)\to q(w)\conj{H(w)}-\conj{H(w)}q(w)=0$. Since $F_w$, $G_w$, $q$ and $H$ are holomorphic at $\infty$, and $q(\infty)=1$ and $H(\infty)=0$, we get
\begin{equation}\label{IV:eq:atinf}
F_w(z)=\frac\Psi z+O(z^{-2}),\qquad G_w(z)=O(z^{-2}),\qquad\Lambda_w(z)=\frac\Psi z+O(z^{-2})\qquad(z\to\infty).
\end{equation}

\begin{lemma}\label{IV:lem:h}
Let $w\in\Om\setminus\{\infty\}$. Then there are a holomorphic function $\xi$ on a neighborhood of $\conj\Om$ in $\Chat$, with $\xi(\infty)=0$, and numbers $\theta_1,\dots,\theta_n\in\R$ such that the function
\[
h(z):=\frac{e^{\xi(z)}}{z-w}
\]
satisfies
\begin{equation}\label{IV:eq:hbdry}
h(\zeta)=e^{i\theta_j}\,\conj{h(\zeta)}\qquad\text{for all }\zeta\in\partial D_j\text{ and }j=1,\dots,n.
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{II:eq:FGbdry}, $\Lambda_w\tau$ is real on $\partial E$, and so the numbers $p_j:=\Psi^{-1}\int_{\partial D_j}\Lambda_w\,d\zeta=\Psi^{-1}\int_{\partial D_j}\Lambda_w\tau\,ds$ are real. Let $t:=\frac1{2\pi}P^{-1}(p_1,\dots,p_d)^T\in\R^d$, and put
\[
Y_w:=-\frac{\Lambda_w}\Psi+\sum_{k=1}^dt_k\eta_k,\qquad Y(z):=Y_w(z)+\frac1{z-w}.
\]
The residue of $\Lambda_w/\Psi$ at $w$ is $1$; so $Y$ is holomorphic on $U_\mu\setminus\{\infty\}$ for some $\mu\in(0,1)$. By \eqref{IV:eq:atinf}, the terms with $1/z$ cancel, and $Y(z)=O(z^{-2})$ as $z\to\infty$. Let $1\le j\le d$. Since $w\notin\Dbar_j$, the integral of $1/(\zeta-w)$ over $\partial D_j$ is $0$. By \eqref{IV:eq:eta} and the symmetry of $P$,
\[
\int_{\partial D_j}Y\,d\zeta=\int_{\partial D_j}Y_w\,d\zeta=-p_j+2\pi(Pt)_j=0 .
\]
By the second identity in \eqref{IV:eq:periods}, the integral of $Y$ over $\partial D_n$ is $0$ as well. Hence, by \eqref{IV:eq:periods}, $\xi(z):=\int_\infty^zY\,d\zeta$ does not depend on the path in $U_\mu$, and it defines a holomorphic function on $U_\mu$ with $\xi(\infty)=0$.

Let $h(z):=e^{\xi(z)}/(z-w)$. Then $h'/h=Y-1/(z-w)=Y_w$. We parametrize $\partial D_j$ by arc length. By \eqref{II:eq:FGbdry} and \eqref{IV:eq:eta}, the logarithmic derivative of $h$ along $\partial D_j$ is
\[
\frac{h'}h\,\tau=Y_w\tau=-\frac{\Lambda_w\tau}\Psi-\sum_{k=1}^dt_k\,\partial_n\omega_k\in\R .
\]
Hence $\arg h$ is constant on $\partial D_j$. If we denote the constant by $\theta_j/2$, then $h=|h|e^{i\theta_j/2}$ on $\partial D_j$, and \eqref{IV:eq:hbdry} follows.
\end{proof}

The function $h$ is meromorphic on a neighborhood of $\conj\Om$. It has a simple pole at $w$, a simple zero at $\infty$, and no other zeros or poles.

We fix $\xi$, $h$ and $\theta_1,\dots,\theta_n$ as in Lemma~\ref{IV:lem:h}, and we put, with the notation \eqref{IV:eq:xtheta},
\begin{equation}\label{IV:eq:Gamma}
\theta(w):=(\theta_1,\dots,\theta_n),\qquad x(w):=x(\theta(w))\in\R^d,\qquad\Gamma(w):=\Cov_{\mu_{x(w)}}-\Cov_{\mu_0} .
\end{equation}
The function $h$ determines the numbers $\theta_j$ only modulo $2\pi$. Another choice of these numbers does not change $e^{i\theta(w)}$, and it changes $x(w)$ by a vector in $\Z^d$, which does not change $\Gamma(w)$, by \eqref{IV:eq:covper}. The results below hold for every function $h$ as in Lemma~\ref{IV:lem:h}, and by Proposition~\ref{IV:prop:xe}(2) the matrix $\Gamma(w)$ does not depend on the choice of $h$. By \eqref{IV:eq:hbdry}, the number $\pi x_j(w)$ is, modulo $\pi$, the difference of the constant values of $\arg h$ on $\partial D_j$ and on $\partial D_n$. Finally, as in \cite[(5.2)]{Sar26}, we put
\begin{equation}\label{IV:eq:Qw}
Q_w:=-\big(qF_w'-q'F_w\big)-\big(HG_w'-H'G_w\big)-\frac{\Lambda_w^2}{\Psi_\Om(w)} .
\end{equation}
This is a meromorphic function on a neighborhood of $\conj\Om$ without poles outside $w$. We can now state the main result of this section.

\begin{theorem}\label{thm:identity}
Let $\Om$ be a circle domain with $n\ge2$ boundary circles, let $w\in\Om\setminus\{\infty\}$, and let $Q_w$ and $\Gamma(w)$ be defined by \eqref{IV:eq:Qw} and \eqref{IV:eq:Gamma}. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $z\in\conj\Om\setminus\{w,\infty\}$,
\begin{equation}\label{IV:eq:Qid}
Q_w(z)=\pi^2\,\Psi_\Om(w)\,\bet(z)^T\,\Gamma(w)\,\bet(z).
\end{equation}
\item For every $\zeta\in\partial E$,
\begin{equation}\label{IV:eq:Kid}
K_w(\zeta)=\frac{|\Lambda_w(\zeta)|^2}{\Psi_\Om(w)}+\pi^2\,\Psi_\Om(w)\,\partial_n\bom(\zeta)^T\,\Gamma(w)\,\partial_n\bom(\zeta).
\end{equation}
\item The matrix $\Gamma(w)$ is positive semidefinite.
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:identity} is given in Section~\ref{IV:ssec:proofid}, after the preparations in Sections~\ref{IV:ssec:var}--\ref{IV:ssec:N}.

\begin{remark}\label{IV:rem:identity}
Since $\Psi_\Om(w)>0$ and $\partial_n\bom(\zeta)\in\R^d$, parts~(2) and~(3) give $K_w\ge|\Lambda_w|^2/\Psi_\Om(w)\ge0$ on $\partial E$. This is Theorem~\ref{thm:hopf} for $n\ge2$. By Result~\ref{res:variation}(1), it follows that $\partial\Psi_\Om(w)/\partial r_j=-\frac1{2\pi}\int_{\partial D_j}K_w\,ds\le0$ for every $j$, which is Result~\ref{res:main} for $n\ge2$; for $n=1$ see Remark~\ref{IV:rem:n1}. We have used the positivity of $\Psi_\Om(w)$, which rests on the theorem of Bell mentioned after Result~\ref{res:Psi}; it also follows from Theorem~\ref{thm:A} and Lemma~\ref{lem:RSD}(2). In Proposition~\ref{IV:prop:xe} we show that $\Gamma(w)$ is the matrix defined in \cite[(5.6)]{Sar26}. Thus \eqref{IV:eq:Kid} is part~(2) of \cite[Theorem~5.6]{Sar26}.
\end{remark}

\subsection{The dependence on the twist}\label{IV:ssec:var}

For $\theta\in\R^n$ we write
\[
S^\theta:=S^{e^{i\theta}},\qquad L^\theta:=L^{e^{i\theta}},\qquad\ell^\theta:=\ell^{e^{i\theta}},\qquad a^\theta:=a^{e^{i\theta}}.
\]
By Corollary~\ref{IV:cor:pos}(1) these functions are defined for every $\theta\in\R^n$, and by Lemma~\ref{IV:lem:dep}(3), $S^0=S$ and $L^0=L$. By \eqref{IV:eq:twbdry},
\begin{equation}\label{IV:eq:Lt}
L^\theta(\zeta,w)\,\tau(\zeta)=-i\,e^{-i\theta_j}\,\conj{S^\theta(\zeta,w)}\qquad(\zeta\in\partial D_j,\ w\in\Om\setminus\{\infty\}).
\end{equation}
In this subsection and in the next one, $z$ and $w$ are variable points of $\Om\setminus\{\infty\}$.

\begin{lemma}\label{IV:lem:var}
Let $\theta\in\R^n$. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $L^{-\theta}(w,z)=-L^\theta(z,w)$ for all $z,w\in\Om\setminus\{\infty\}$ with $z\ne w$. Moreover, $\ell^{-\theta}(w,z)=-\ell^\theta(z,w)$ and $a^{-\theta}(z)=-a^\theta(z)$ for all $z,w\in\Om\setminus\{\infty\}$; in particular, $a^0=0$.
\item For all $z,w\in\Om\setminus\{\infty\}$ and $j=1,\dots,n$,
\begin{equation}\label{IV:eq:dell}
\frac{\partial\ell^\theta(z,w)}{\partial\theta_j}=\frac1{2\pi}\int_{\partial D_j}L^\theta(\zeta,w)\,L^{-\theta}(\zeta,z)\,d\zeta .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: a residue computation.} Let $\theta,\theta'\in\R^n$ and $z\ne w$. The function $\zeta\mapsto L^\theta(\zeta,w)\,L^{-\theta'}(\zeta,z)$ is meromorphic on a neighborhood of $\conj\Om$ and $O(\zeta^{-2})$ at $\infty$. Its poles in $\Om$ are simple; they lie at $w$ and $z$, and the residues are $L^{-\theta'}(w,z)$ and $L^\theta(z,w)$, respectively. By \eqref{IV:eq:res},
\begin{equation}\label{IV:eq:resLL}
L^\theta(z,w)+L^{-\theta'}(w,z)=\frac i{2\pi}\int_{\partial E}L^\theta(\zeta,w)\,L^{-\theta'}(\zeta,z)\,d\zeta .
\end{equation}
Let $\zeta\in\partial D_j$. By \eqref{IV:eq:Lt}, applied to $\theta$ and to $-\theta'$,
\[
L^\theta(\zeta,w)\,L^{-\theta'}(\zeta,z)\,\tau^2=(-i)^2e^{-i(\theta_j-\theta_j')}\;\conj{S^\theta(\zeta,w)\,S^{-\theta'}(\zeta,z)} .
\]
We multiply by $\conj\tau\,ds$. Since $d\zeta=\tau\,ds$ and $|\tau|=1$, we get
\begin{equation}\label{IV:eq:LLSS}
L^\theta(\zeta,w)\,L^{-\theta'}(\zeta,z)\,d\zeta=-e^{-i(\theta_j-\theta_j')}\;\conj{S^\theta(\zeta,w)\,S^{-\theta'}(\zeta,z)\,d\zeta}\qquad\text{on }\partial D_j .
\end{equation}
Put $J_j:=\int_{\partial D_j}S^\theta(\zeta,w)\,S^{-\theta'}(\zeta,z)\,d\zeta$. The integrand is holomorphic on a neighborhood of $\conj\Om$ and $O(\zeta^{-2})$ at $\infty$. Hence $\sum_{j=1}^nJ_j=0$ by \eqref{IV:eq:res}, and \eqref{IV:eq:resLL} and \eqref{IV:eq:LLSS} give
\begin{equation}\label{IV:eq:diff}
L^\theta(z,w)+L^{-\theta'}(w,z)=-\frac i{2\pi}\sum_{j=1}^n\big(e^{-i(\theta_j-\theta_j')}-1\big)\,\conj{J_j}.
\end{equation}

\emph{Step 2: proof of \textup{(1)}.} For $\theta'=\theta$ the right side of \eqref{IV:eq:diff} is $0$, which gives the first assertion. Subtracting $1/(z-w)$, we get $\ell^{-\theta}(w,z)=-\ell^\theta(z,w)$ for $z\ne w$. By Lemma~\ref{IV:lem:dep}(1) both sides are continuous in $(z,w)$, and so this holds for $z=w$ as well. This means that $a^{-\theta}=-a^\theta$, and for $\theta=0$ we get $a^0=0$.

\emph{Step 3: proof of \textup{(2)}.} First let $z\ne w$. Let $e_j$ be the $j$-th unit vector of $\R^n$, let $\delta\in\R\setminus\{0\}$, and take $\theta':=\theta-\delta e_j$ in \eqref{IV:eq:diff}. By (1), applied to $\theta'$, the left side is equal to
\[
L^\theta(z,w)-L^{\theta'}(z,w)=\ell^\theta(z,w)-\ell^{\theta-\delta e_j}(z,w),
\]
and the right side is $-\frac i{2\pi}(e^{-i\delta}-1)\,\conj{J_j}$. By Lemma~\ref{IV:lem:dep}(2), $S^{-\theta'}(\zeta,z)\to S^{-\theta}(\zeta,z)$ uniformly for $\zeta\in\partial E$ as $\delta\to0$. We divide by $\delta$ and let $\delta\to0$. Since $(e^{-i\delta}-1)/\delta\to-i$ and $-\frac i{2\pi}\cdot(-i)=-\frac1{2\pi}$, we get
\[
\frac{\partial\ell^\theta(z,w)}{\partial\theta_j}=-\frac1{2\pi}\;\conj{\int_{\partial D_j}S^\theta(\zeta,w)\,S^{-\theta}(\zeta,z)\,d\zeta}=\frac1{2\pi}\int_{\partial D_j}L^\theta(\zeta,w)\,L^{-\theta}(\zeta,z)\,d\zeta ,
\]
where the last equality is \eqref{IV:eq:LLSS} with $\theta'=\theta$. The derivative on the left side exists and is continuous in $(z,w)\in(\Om\setminus\{\infty\})^2$ by Lemma~\ref{IV:lem:dep}(1), and the right side is continuous in $(z,w)$ by Lemma~\ref{IV:lem:dep}(2). Hence \eqref{IV:eq:dell} also holds for $z=w$. This proves the lemma.
\end{proof}

For $w=z$, \eqref{IV:eq:dell} reads
\begin{equation}\label{IV:eq:da}
\frac{\partial a^\theta(z)}{\partial\theta_j}=\frac1{2\pi}\int_{\partial D_j}L^\theta(\zeta,z)\,L^{-\theta}(\zeta,z)\,d\zeta\qquad(z\in\Om\setminus\{\infty\},\ j=1,\dots,n).
\end{equation}

\subsection{A bilinear identity}\label{IV:ssec:bilinear}

The next proposition expresses the product $L^\theta L^{-\theta}$ by the functions $\eta_k$ and by the covariance matrix of the discrete Gaussian with parameter $x(\theta)$.

\begin{proposition}\label{IV:prop:bilinear}
Let $\theta\in\R^n$. Then
\[
L^\theta(\zeta,z)\,L^{-\theta}(\zeta,z)-L(\zeta,z)^2=\pi^2\,\bet(\zeta)^T\big(\Cov_{\mu_{x(\theta)}}-\Cov_{\mu_0}\big)\bet(z)
\]
for all $\zeta,z\in\Om\setminus\{\infty\}$ with $\zeta\ne z$.
\end{proposition}

\begin{proof}
Let $\Upsilon(\zeta,z)$ be the left side of the asserted identity.

\emph{Step 1: regularity and symmetry.} Put $u_+:=\ell^\theta(\zeta,z)$, $u_-:=\ell^{-\theta}(\zeta,z)$ and $u_0:=\ell^0(\zeta,z)$. Multiplying out, we get
\[
\Upsilon(\zeta,z)=\frac{u_++u_--2u_0}{\zeta-z}+u_+u_--u_0^2 .
\]
By Lemma~\ref{IV:lem:dep}(1), $u_+$, $u_-$ and $u_0$ are holomorphic functions of $(\zeta,z)\in(\Om\setminus\{\infty\})^2$. By Lemma~\ref{IV:lem:var}(1), the numerator $u_++u_--2u_0$ is equal to $a^\theta(z)+a^{-\theta}(z)-2a^0(z)=0$ if $\zeta=z$. Hence the numerator is divisible by $\zeta-z$, and $\Upsilon$ extends to a holomorphic function on $(\Om\setminus\{\infty\})^2$, which we denote by the same letter. For fixed $z\in\Om\setminus\{\infty\}$, Proposition~\ref{IV:prop:tw}(1) shows that $\Upsilon(\cdot,z)$ is holomorphic on $U_\mu\setminus\{\infty\}$ for some $\mu\in(0,1)$, and that it is $O(\zeta^{-2})$ as $\zeta\to\infty$. By Lemma~\ref{IV:lem:var}(1),
\begin{equation}\label{IV:eq:Upssym}
\Upsilon(\zeta,z)=\big(-L^{-\theta}(z,\zeta)\big)\big(-L^\theta(z,\zeta)\big)-L(z,\zeta)^2=\Upsilon(z,\zeta).
\end{equation}

\emph{Step 2: the form of $\Upsilon(\cdot,z)$.} Fix $z\in\Om\setminus\{\infty\}$, and put
\[
\Upsilon^S(\zeta):=S^\theta(\zeta,z)\,S^{-\theta}(\zeta,z)-S(\zeta,z)^2 .
\]
This function is holomorphic on a neighborhood of $\conj\Om$ and $O(\zeta^{-2})$ at $\infty$. By \eqref{IV:eq:Lt} for $\theta$, $-\theta$ and $0$, we have $\Upsilon(\cdot,z)\,\tau^2=-\conj{\Upsilon^S}$ on $\partial E$; the constant factors $e^{-i\theta_j}$ and $e^{i\theta_j}$ cancel. Hence
\[
\Upsilon(\cdot,z)\,\tau=-\conj{\Upsilon^S\tau}\qquad\text{on }\partial E .
\]
Therefore the functions $Y_1:=\Upsilon(\cdot,z)-\Upsilon^S$ and $Y_2:=i\big(\Upsilon(\cdot,z)+\Upsilon^S\big)$ satisfy
\[
Y_1\tau=-2\re(\Upsilon^S\tau)\in\R,\qquad Y_2\tau=-2\im(\Upsilon^S\tau)\in\R\qquad\text{on }\partial E .
\]
By Lemma~\ref{IV:lem:real}, $Y_1$ and $Y_2$ are linear combinations of $\eta_1,\dots,\eta_d$ with real coefficients. Since $\Upsilon(\cdot,z)=\frac12(Y_1-iY_2)$, there are numbers $f_k(z)\in\C$ such that
\begin{equation}\label{IV:eq:fk}
\Upsilon(\zeta,z)=\sum_{k=1}^df_k(z)\,\eta_k(\zeta)\qquad\text{for all }\zeta\in\conj\Om\setminus\{\infty\}.
\end{equation}
Let $f:=(f_1,\dots,f_d)^T$. We integrate \eqref{IV:eq:fk} over $C_j$. By \eqref{IV:eq:eta}, where $\partial D_j$ may be replaced by $C_j$, we get
\[
f(z)=\frac1{2\pi}P^{-1}\Big(\int_{C_j}\Upsilon(\zeta,z)\,d\zeta\Big)_{1\le j\le d}.
\]
By Step~1, $\Upsilon$ is holomorphic on $(\Om\setminus\{\infty\})^2$, the diagonal included; so $z$ may also lie on $C_j$. Hence $f$ is holomorphic on $\Om\setminus\{\infty\}$.

\emph{Step 3: a bilinear form.} Let $\zeta,z\in\Om\setminus\{\infty\}$. By \eqref{IV:eq:fk} and \eqref{IV:eq:Upssym},
\[
\sum_{k=1}^df_k(z)\,\eta_k(\zeta)=\sum_{k=1}^df_k(\zeta)\,\eta_k(z).
\]
We integrate over $\zeta\in C_j$ and divide by $2\pi$. By \eqref{IV:eq:eta} this gives $P\,f(z)=B\,\bet(z)$ with the matrix $B_{jk}:=\frac1{2\pi}\int_{C_j}f_k\,d\zeta$. Thus, with $\widetilde B:=P^{-1}B$,
\begin{equation}\label{IV:eq:Btilde}
\Upsilon(\zeta,z)=\bet(\zeta)^T\,\widetilde B\,\bet(z)\qquad\text{for all }\zeta\in\conj\Om\setminus\{\infty\}\text{ and }z\in\Om\setminus\{\infty\}.
\end{equation}

\emph{Step 4: the matrix $\widetilde B$.} Let $1\le i,j\le d$. By \eqref{IV:eq:Btilde}, \eqref{IV:eq:eta} and the symmetry of $P$,
\begin{equation}\label{IV:eq:PBP1}
\frac1{(2\pi)^2}\int_{C_j}\bigg(\int_{\partial D_i}\Upsilon(\zeta,z)\,d\zeta\bigg)dz=\sum_{k,l=1}^dP_{ik}\,\widetilde B_{kl}\,P_{jl}=(P\widetilde BP)_{ij}.
\end{equation}
On the other hand, by \eqref{IV:eq:da} for the given $\theta$ and for $\theta=0$, the inner integral is
\[
\int_{\partial D_i}\Upsilon(\zeta,z)\,d\zeta=2\pi\bigg(\frac{\partial a^\theta(z)}{\partial\theta_i}-\frac{\partial a^\theta(z)}{\partial\theta_i}\bigg|_{\theta=0}\bigg).
\]
By Lemma~\ref{IV:lem:dep}(1), $a^\lambda(z)$ is holomorphic in $(\lambda,z)$. Hence $a^\theta(z)$ is a real-analytic function of $(\theta,z)$ that is holomorphic in $z$, and we may differentiate with respect to $\theta_i$ under the integral over $C_j$. By the first formula in \eqref{IV:eq:hess}, the left side of \eqref{IV:eq:PBP1} is therefore equal to
\[
\frac\partial{\partial\theta_i}\bigg(\frac1{2\pi}\int_{C_j}a^\theta(z)\,dz\bigg)-\frac\partial{\partial\theta_i}\bigg(\frac1{2\pi}\int_{C_j}a^\theta(z)\,dz\bigg)\bigg|_{\theta=0}
=\frac{\partial^2\log\detf(e^{i\theta})}{\partial\theta_i\,\partial\theta_j}-\frac{\partial^2\log\detf(e^{i\theta})}{\partial\theta_i\,\partial\theta_j}\bigg|_{\theta=0}.
\]
By the second formula in \eqref{IV:eq:hess}, this is $\pi^2\big(P(\Cov_{\mu_{x(\theta)}}-\Cov_{\mu_0})P\big)_{ij}$, since $x(0)=0$. Hence $P\widetilde BP=\pi^2P(\Cov_{\mu_{x(\theta)}}-\Cov_{\mu_0})P$. Since $P$ is invertible, $\widetilde B=\pi^2(\Cov_{\mu_{x(\theta)}}-\Cov_{\mu_0})$, and \eqref{IV:eq:Btilde} completes the proof.
\end{proof}

\subsection{The kernel \texorpdfstring{$N$}{N} is a twisted kernel}\label{IV:ssec:N}

We return to the point $w\in\Om\setminus\{\infty\}$ fixed in Section~\ref{IV:ssec:h} and to the objects defined there. Let $\Pi$ and $N$ be the functions defined in \eqref{II:Pi} and \eqref{II:N} for this $w$. Thus, for $p\in\Om\setminus\{w,\infty\}$ and $z\in\conj\Om\setminus\{w,p,\infty\}$,
\begin{equation}\label{IV:eq:N}
N(z,p)=L(z,p)-\Pi(z,p),\qquad\Pi(z,p)=\frac{F_w(z)\,q(p)+G_w(z)\,H(p)}\Psi .
\end{equation}
The function $N$ is the Schur complement in \cite[(5.4)]{Sar26}. We show that it differs from a twisted kernel by the factor $h(z)/h(p)$.

\begin{lemma}\label{IV:lem:N}
Let $p\in\Om\setminus\{w,\infty\}$ and $z\in\Om\setminus\{w,p,\infty\}$. Then
\[
N(z,p)=\frac{h(z)}{h(p)}\,L^{\theta(w)}(z,p).
\]
\end{lemma}

\begin{proof}
Fix $p$, and for $z\in\conj\Om\setminus\{w,\infty\}$ put
\[
N_S(z,p):=S(z,p)-\frac{G_w(z)\,\conj{q(p)}+F_w(z)\,\conj{H(p)}}\Psi .
\]
By \eqref{II:eq:SLbdry} and \eqref{II:eq:FGbdry}, on $\partial E$ we have
\begin{equation}\label{IV:eq:NNS}
i\,N(\cdot,p)\,\tau=\conj{S(\cdot,p)}-\frac{\conj{G_w}\,q(p)+\conj{F_w}\,H(p)}\Psi=\conj{N_S(\cdot,p)} .
\end{equation}
Both $N(\cdot,p)$ and $N_S(\cdot,p)$ are meromorphic on a neighborhood of $\conj\Om$. The function $N(\cdot,p)$ has a simple pole at $p$, with residue $1$; apart from this, both functions have at most a simple pole, at $w$. By \eqref{IV:eq:lim} and \eqref{IV:eq:atinf},
\[
zN(z,p)\to q(p)-q(p)=0,\qquad zN_S(z,p)\to\conj{H(p)}-\conj{H(p)}=0\qquad(z\to\infty).
\]
Since both functions are holomorphic at $\infty$, they are $O(z^{-2})$ there. Put
\[
\widetilde L(z):=N(z,p)\,\frac{h(p)}{h(z)},\qquad\widetilde S(z):=N_S(z,p)\,\frac{\conj{h(p)}}{h(z)} .
\]
The function $1/h=(z-w)e^{-\xi}$ has a simple zero at $w$, a simple pole at $\infty$, and no other zeros or poles in a neighborhood of $\conj\Om$. Hence $\widetilde S$ and $\widetilde L-1/(\cdot-p)$ are holomorphic on a neighborhood of $\conj\Om$ and vanish at $\infty$. By \eqref{IV:eq:NNS} and \eqref{IV:eq:hbdry}, on $\partial D_j$ we have
\[
\conj{\widetilde S}=\conj{N_S(\cdot,p)}\;\frac{h(p)}{\conj h}=i\,N(\cdot,p)\,\tau\,\frac{h(p)}{\conj h}=i\,\frac h{\conj h}\,\widetilde L\,\tau=i\,e^{i\theta_j}\,\widetilde L\,\tau .
\]
By Proposition~\ref{IV:prop:tw}(1), the functions $S^{\theta(w)}(\cdot,p)$ and $L^{\theta(w)}(\cdot,p)$ satisfy the same relations. Hence $G:=\widetilde S-S^{\theta(w)}(\cdot,p)$ and $F:=\widetilde L-L^{\theta(w)}(\cdot,p)$ satisfy the hypotheses of Proposition~\ref{IV:prop:tw}(2) with $\lambda=e^{i\theta(w)}$; recall that $\detf(e^{i\theta(w)})\ne0$ by Corollary~\ref{IV:cor:pos}(1). Therefore $F=0$, which is the assertion.
\end{proof}

\subsection{Proof of Theorem \texorpdfstring{\ref{thm:identity}}{on K\_w}}\label{IV:ssec:proofid}

Part~(3) of Theorem~\ref{thm:identity} is a case of the next lemma, which is \cite[Lemma~5.5]{Sar26}. We deduce it from Lemma~\ref{lem:RSD}, i.e., from the inequality of Regev and Stephens-Davidowitz \cite[Theorem~2.1]{RSD17}.

\begin{lemma}\label{IV:lem:cov}
Let $x\in\R^d$. Then the matrix $\Cov_{\mu_x}-\Cov_{\mu_0}$ is positive semidefinite.
\end{lemma}

\begin{proof}
We apply Lemma~\ref{lem:RSD}(1) to the space $\R^d$, the lattice $\Z^d$, the quadratic form $k\mapsto k^TP^{-1}k$, which is positive definite, and the linear forms $k\mapsto2\pi k^Tx$, where $x\in\R^d$. The sum associated there with the linear form $k\mapsto2\pi k^Tx$ is the number $\Theta(x)$ defined in \eqref{IV:eq:gauss}. Hence
\[
\Theta(x)^2\,\Theta(y)^2\le\Theta(0)^2\,\Theta(x+y)\,\Theta(x-y)\qquad\text{for all }x,y\in\R^d .
\]
By Lemma~\ref{IV:lem:poisson}(1) the quotient $\Theta/Z$ is a positive constant, so the same inequality holds for $Z$. Let $\psi:=\log Z$. This is a smooth function, and it is even, because $Z(-x)=Z(x)$. Taking logarithms, we get
\[
\psi(x+y)+\psi(x-y)-2\psi(x)\ge2\big(\psi(y)-\psi(0)\big)\qquad\text{for all }x,y\in\R^d .
\]
Let $u\in\R^d$ and take $y=tu$ with $t>0$. We divide by $t^2$ and let $t\to0$. Since $\nabla\psi(0)=0$, this gives
\[
u^T\,\nabla^2\psi(x)\,u\ge u^T\,\nabla^2\psi(0)\,u\qquad\text{for every }u\in\R^d .
\]
By Lemma~\ref{IV:lem:poisson}(2) this says that $4\pi^4P(\Cov_{\mu_x}-\Cov_{\mu_0})P$ is positive semidefinite. Since $P$ is symmetric and invertible, the lemma follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:identity}]
(1) \emph{Step 1: a limit at the diagonal.} Let $z\in\Om\setminus\{w,\infty\}$, and let $p_1\ne p_2$ be points of $\Om\setminus\{w,\infty\}$ near $z$. Since $L(p_2,p_1)=-L(p_1,p_2)$, we have
\[
N(p_1,p_2)=L(p_1,p_2)-\Pi(p_1,p_2),\qquad N(p_2,p_1)=-L(p_1,p_2)-\Pi(p_2,p_1),
\]
and hence
\begin{equation}\label{IV:eq:NN}
-N(p_1,p_2)\,N(p_2,p_1)-L(p_1,p_2)^2=L(p_1,p_2)\big[\Pi(p_2,p_1)-\Pi(p_1,p_2)\big]-\Pi(p_1,p_2)\,\Pi(p_2,p_1).
\end{equation}
We compute the limit of the right side as $p_1,p_2\to z$. By \eqref{IV:eq:N}, $\Pi$ is holomorphic near $(z,z)$, and $\Pi(z,z)=\Lambda_w(z)/\Psi$. The function $\Pi(p_2,p_1)-\Pi(p_1,p_2)$ is holomorphic near $(z,z)$ and vanishes for $p_1=p_2$. Hence it is equal to $(p_1-p_2)\,D(p_1,p_2)$ with a function $D$ that is holomorphic near $(z,z)$, and $D(z,z)$ is its derivative with respect to $p_1$ at $(z,z)$. Denoting by $\partial_1\Pi$ and $\partial_2\Pi$ the derivatives of $\Pi$ with respect to the first and the second variable, we get
\[
D(z,z)=(\partial_2\Pi-\partial_1\Pi)(z,z)=\frac{(F_wq'+G_wH')(z)-(F_w'q+G_w'H)(z)}\Psi .
\]
Since $L(p_1,p_2)=1/(p_1-p_2)+\ell^0(p_1,p_2)$ and $\ell^0$ is holomorphic near $(z,z)$, we have $(p_1-p_2)L(p_1,p_2)\to1$. Therefore the right side of \eqref{IV:eq:NN} tends to
\[
-\frac{(qF_w'-q'F_w)(z)+(HG_w'-H'G_w)(z)}\Psi-\frac{\Lambda_w(z)^2}{\Psi^2}=\frac{Q_w(z)}\Psi ,
\]
by \eqref{IV:eq:Qw}.

\emph{Step 2: the left side of \eqref{IV:eq:NN}.} Let $\theta:=\theta(w)$. By Lemma~\ref{IV:lem:N}, applied to $(z,p)=(p_1,p_2)$ and to $(z,p)=(p_2,p_1)$, the factors $h(p_1)/h(p_2)$ and $h(p_2)/h(p_1)$ cancel in the product. By Lemma~\ref{IV:lem:var}(1), $L^\theta(p_2,p_1)=-L^{-\theta}(p_1,p_2)$. Hence
\[
-N(p_1,p_2)\,N(p_2,p_1)=-L^\theta(p_1,p_2)\,L^\theta(p_2,p_1)=L^\theta(p_1,p_2)\,L^{-\theta}(p_1,p_2).
\]
By Proposition~\ref{IV:prop:bilinear} and \eqref{IV:eq:Gamma}, the left side of \eqref{IV:eq:NN} is equal to $\pi^2\,\bet(p_1)^T\,\Gamma(w)\,\bet(p_2)$, which tends to $\pi^2\,\bet(z)^T\,\Gamma(w)\,\bet(z)$ as $p_1,p_2\to z$. Together with Step~1 this gives
\[
Q_w(z)=\pi^2\,\Psi\,\bet(z)^T\,\Gamma(w)\,\bet(z)\qquad\text{for every }z\in\Om\setminus\{w,\infty\}.
\]
Both sides are holomorphic on a neighborhood of $\partial E$. Hence the identity holds on $\partial E$ as well, by continuity. This proves (1).

(2) By \eqref{II:eq:Kw2} and \eqref{IV:eq:Qw}, on $\partial E$ we have
\[
K_w=-\Big[\big(qF_w'-q'F_w\big)+\big(HG_w'-H'G_w\big)\Big]\tau^2=Q_w\,\tau^2+\frac{(\Lambda_w\tau)^2}{\Psi_\Om(w)} .
\]
By \eqref{II:eq:FGbdry}, $\Lambda_w\tau$ is real, and since $|\tau|=1$ we get $(\Lambda_w\tau)^2=|\Lambda_w|^2$. By (1) and since $\bet\tau=-\partial_n\bom$ on $\partial E$ by \eqref{IV:eq:eta},
\[
Q_w\,\tau^2=\pi^2\,\Psi_\Om(w)\,(\bet\tau)^T\,\Gamma(w)\,(\bet\tau)=\pi^2\,\Psi_\Om(w)\,\partial_n\bom^T\,\Gamma(w)\,\partial_n\bom .
\]
This proves \eqref{IV:eq:Kid}.

(3) This is Lemma~\ref{IV:lem:cov} with $x=x(w)$. The proof is complete.
\end{proof}

By \eqref{IV:eq:Qid}, $Q_w$ has a removable singularity at $w$, and it depends on $w$ only through the number $\Psi_\Om(w)$ and the class of $x(w)$ in $\R^d/\Z^d$.

\begin{remark}\label{IV:rem:n1}
Let $n=1$. Then $\cK=0$, so that $A_\lambda=0$, $\detf\equiv1$, $M_\lambda=0$ and $L^\lambda=L$ for every $\lambda\in\C^*$, and there are no functions $\eta_k$. The results of Section~\ref{IV:ssec:twisted} hold for $n=1$ as well, and the proofs of Lemmas~\ref{IV:lem:h} and~\ref{IV:lem:N} remain valid if the sums over $k$ are omitted. Hence the left side of \eqref{IV:eq:NN} is $L^\theta L^{-\theta}-L^2=0$, and Step~1 in the proof of Theorem~\ref{thm:identity} gives $Q_w\equiv0$, i.e.,
\[
K_w=\frac{|\Lambda_w|^2}{\Psi_\Om(w)}\qquad\text{on }\partial E .
\]
\end{remark}

\subsection{The point \texorpdfstring{$x(w)$}{x(w)}}\label{IV:ssec:xw}

In \cite{Sar26} the formula \eqref{IV:eq:Kid} is stated with a vector $\mathbf e(w)$ in place of $x(w)$. We now recall its definition and show that the matrix $\Gamma(w)$ is the same. Theorem~\ref{thm:identity} does not depend on this subsection. Let $\alpha$ be a simple, piecewise smooth arc in $\Om$ from $w$ to $\infty$ that is a line segment near $w$ and a ray near $\infty$; for example, a simple polygonal path in $\Om$, inside a large disk, followed by a ray. We put
\begin{equation}\label{IV:eq:ew}
\mathbf e(w):=\frac1\pi\,P^{-1}\re\int_\alpha\bet\,d\zeta\in\R^d .
\end{equation}
In \cite[Lemma~5.1(2)]{Sar26} this vector is written as $2\re\int_\alpha\nu$ with $\nu=\frac1{2\pi}P^{-1}\bet\,dz$, and it is shown that another path in $\Om$ from $w$ to $\infty$ changes $\mathbf e(w)$ only by a vector in $2\Z^d$. This also follows from \eqref{IV:eq:periods}, because $\frac1\pi P^{-1}\int_{\partial D_j}\bet\,d\zeta$ is twice the $j$-th unit vector if $j\le d$. The matrix in \cite[(5.6)]{Sar26} is $\Cov_{\mu_{\mathbf e(w)}}-\Cov_{\mu_0}$.

\begin{proposition}\label{IV:prop:xe}
Let $w\in\Om\setminus\{\infty\}$, let $x(w)$ and $\Gamma(w)$ be as in \eqref{IV:eq:Gamma}, and let $\alpha$ and $\mathbf e(w)$ be as above. Then the following hold:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item There is a sign $\varepsilon\in\{1,-1\}$ such that $x(w)-\varepsilon\,\mathbf e(w)\in\Z^d$.
\item $\Gamma(w)=\Cov_{\mu_{\mathbf e(w)}}-\Cov_{\mu_0}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(2) follows from (1) and \eqref{IV:eq:covper}. We prove (1).

\emph{Step 1: a branch of $\log h$.} Let $h=e^\xi/(z-w)$ be as in Lemma~\ref{IV:lem:h}. The set $\alpha\cap\C$ is connected and unbounded and contains $w$. Hence a closed curve in $\C\setminus\alpha$ has winding number $0$ about every point of $\alpha\cap\C$, and in particular about $w$. Therefore there is a branch of $\log(z-w)$ on $\C\setminus\alpha$. It extends continuously to $\alpha\setminus\{w,\infty\}$ from each of the two sides of $\alpha$. The difference of the two boundary values lies in $2\pi i\,\Z$ and is continuous along $\alpha\setminus\{w,\infty\}$, hence constant. Near $w$ the arc $\alpha$ is a line segment, and along a small circle around $w$, starting on one side of $\alpha$ and ending on the other side, $\log(z-w)$ changes by $\pm2\pi i$. Hence the constant is $\pm2\pi i$. Consequently
\[
\ell_h:=\xi-\log(z-w)
\]
is a branch of $\log h$ on $U_\mu\setminus(\alpha\cup\{\infty\})$ for some $\mu\in(0,1)$, and there is $\varepsilon\in\{1,-1\}$ such that
\begin{equation}\label{IV:eq:jump}
\ell_h^+-\ell_h^-=2\pi i\,\varepsilon\qquad\text{on }\alpha\setminus\{w,\infty\},
\end{equation}
where $\ell_h^+$ and $\ell_h^-$ are the boundary values of $\ell_h$ from the left and from the right side of $\alpha$, which is oriented from $w$ to $\infty$. By \eqref{IV:eq:hbdry}, $2\im\ell_h$ is equal to $\theta_j$ modulo $2\pi$ at each point of $\partial D_j$, and it is continuous on $\partial D_j$. Hence $\im\ell_h$ is equal to a constant $b_j$ on $\partial D_j$, and $2b_j\equiv\theta_j$ modulo $2\pi$. By \eqref{IV:eq:xtheta},
\begin{equation}\label{IV:eq:xb}
x_j(w)-\frac{b_j-b_n}\pi\in\Z\qquad(1\le j\le d).
\end{equation}

\emph{Step 2: Cauchy's theorem.} Fix $k\in\{1,\dots,d\}$. We claim that
\begin{equation}\label{IV:eq:cut}
\int_{\partial E}\ell_h\,\eta_k\,d\zeta=2\pi i\,\varepsilon\int_\alpha\eta_k\,d\zeta .
\end{equation}
The function $\ell_h\eta_k$ is holomorphic on $\Om\setminus(\alpha\cup\{\infty\})$. For small $\delta>0$ and large $R$ we apply Cauchy's theorem to this function on the set $\{z\in\Om\setminus\alpha:|z-w|>\delta,\ |z|<R\}$. Let $\alpha_{\delta,R}$ be the part of $\alpha$ in $\{|z-w|>\delta,\ |z|<R\}$. The boundary consists of the circles $\partial D_j$, traversed clockwise, of the circle $|z-w|=\delta$, traversed clockwise, of the circle $|z|=R$, traversed counterclockwise, and of the two sides of $\alpha_{\delta,R}$; the left side is traversed in the direction of $\alpha$ and the right side in the opposite direction. By \eqref{IV:eq:jump},
\begin{equation}\label{IV:eq:cauchycut}
\int_{\partial E}\ell_h\,\eta_k\,d\zeta=2\pi i\,\varepsilon\int_{\alpha_{\delta,R}}\eta_k\,d\zeta-\int_{|z-w|=\delta}\ell_h\,\eta_k\,dz+\int_{|z|=R}\ell_h\,\eta_k\,dz ,
\end{equation}
where the last two circles are traversed counterclockwise. Since $\alpha$ is a line segment near $w$, the branch of $\arg(z-w)$ is bounded near $w$, and $|\ell_h|\le C(1+|\log\delta|)$ on $|z-w|=\delta$ with a constant $C$. Since $\eta_k$ is bounded near $w$, the integral over this circle is $O(\delta(1+|\log\delta|))$, which tends to $0$ as $\delta\to0$. Since $\alpha$ is a ray near $\infty$, the branch of $\arg(z-w)$ is bounded near $\infty$, and $|\ell_h|\le C(1+\log R)$ on $|z|=R$. Since $\eta_k=O(z^{-2})$, the integral over $|z|=R$ is $O(R^{-1}(1+\log R))$, which tends to $0$ as $R\to\infty$. Hence \eqref{IV:eq:cauchycut} gives \eqref{IV:eq:cut}.

\emph{Step 3: imaginary parts.} By \eqref{IV:eq:eta}, on $\partial D_j$ the form $\eta_k\,d\zeta=-\partial_n\omega_k\,ds$ is real, and $\im\ell_h=b_j$. Moreover, $\int_{\partial D_j}\eta_k\,d\zeta=2\pi P_{jk}$ for $j\le d$, and $\int_{\partial D_n}\eta_k\,d\zeta=-2\pi\sum_{j=1}^dP_{jk}$ by \eqref{IV:eq:periods}. Hence the imaginary part of the left side of \eqref{IV:eq:cut} is $2\pi\sum_{j=1}^d(b_j-b_n)P_{jk}$. By \eqref{IV:eq:ew}, the imaginary part of the right side is
\[
2\pi\varepsilon\,\re\int_\alpha\eta_k\,d\zeta=2\pi^2\varepsilon\,\big(P\,\mathbf e(w)\big)_k .
\]
Since this holds for every $k\in\{1,\dots,d\}$ and $P$ is symmetric and invertible, $(b_j-b_n)/\pi=\varepsilon\,\mathbf e(w)_j$ for $j=1,\dots,d$. Together with \eqref{IV:eq:xb} this proves (1).
\end{proof}

\begin{remark}\label{IV:rem:same}
The lattice sums of Section~\ref{sec:formula} are values of $\Theta$. For $m\in\Z^n$ with $\sum_jm_j=0$ put $k:=(m_1,\dots,m_d)^T$. By the uniqueness in Remark~\ref{rem:formula}, $u_m=-k^TP^{-1}(\bom-\bom(\infty))$, because the right side has the fluxes $2\pi m_j$ by the definition of $P$. Hence $\eps(m)=k^TP^{-1}k$. Moreover, $u_m$ is the real part of $i\,k^TP^{-1}\int_\infty^z\bet\,d\zeta$, and so $V_m=-\pi\,k^T\mathbf e(w)$ modulo $2\pi$ by \eqref{IV:eq:ew}. Thus Theorem~\ref{thm:formula} says that $\Psi_\Om(w)=e^{\cE(w)}\,\Theta(\mathbf e(w))/\Theta(0)$.
\end{remark}

By Proposition~\ref{IV:prop:xe}(2), the identity \eqref{IV:eq:Kid} is \cite[(5.7)]{Sar26}, with the same matrix $\Gamma(w)$.

\begin{remark}\label{IV:rem:dict}
(1) By \eqref{IV:eq:hbdry}, $h$ maps each circle $\partial D_j$ into a ray from the origin, and it has a simple pole at $w$ and a simple zero at $\infty$. Hence $1/h$ has the properties that determine the radial slit mapping $h_w$ in Section~\ref{ssec:circledomains}, and by the uniqueness proved in Remark~\ref{rem:formula} we have $h=1/h_w$. Thus $\pi x_j(w)$ is, modulo $\pi$, the angle between the rays that contain $h(\partial D_j)$ and $h(\partial D_n)$.

(2) We compare the proof with that of \cite[(5.7)]{Sar26}. The function $\dethat$ corresponds to the theta function of the Schottky double, and \eqref{IV:eq:fe} to its quasi-periodicity. The pairs $(S^\theta,L^\theta)$ correspond to the Szeg\H o kernels of the double for the real points $x(\theta)$ of its Jacobian variety; in \cite{Sar26} only the kernel for $x(\theta)=0$ is used. Proposition~\ref{IV:prop:bilinear} and Lemma~\ref{IV:lem:N} take the place of Fay's determinant identity, which is applied in \cite[Section~5]{Sar26} to two and to three pairs of points, and of the expansion of the resulting quotient of theta functions. None of this is used in the proofs above.
\end{remark}

\section*{Declarations}

\noindent\textbf{AI declaration.} The idea of the proofs comes from the author's first paper~\cite{Sar26}. The author used the Opus~5.6 and Fable~5.2 models to find and to check the proofs presented in this article, and used Opus~5.6 for writing.

\end{document}